\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={Parameter transitions and integer obstructions for Straub's multivariate supercongruences},
  pdfauthor={Santiago Pineda Montoya},pdfkeywords={Supercongruences, parameter transitions, ordinary discs, p-adic lifting, integer parameters}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\vp}{v_p}

\newcommand{\nnV}{\boldsymbol n}
\newcommand{\xx}{\boldsymbol x}

\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\begin{document}

\title[Parameter transitions and integer obstructions]{Parameter transitions and integer obstructions for Straub's multivariate supercongruences}
\author{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\date{December 27, 2026}
\begin{abstract}
For $d\ge5$ and the coefficients of
$(1-\sum_{i=1}^d x_i+\lambda\prod_{i=1}^d x_i)^{-1}$
we compare successive scales $p^r$ and $p^{r-1}$ modulo $p^{kr}$
for $k=2,3$. At odd primes we construct an analytic contraction
between the two parameters on every ordinary residue disc at
quadratic precision. At primes $p\ge5$ we express the unchanged
comparisons through a prescribed height in terms of logarithmic
coefficients. In an ordinary class a single last-height test
decides the quadratic comparisons. Within the same ordinary class,
the admissible cubic parameters through height $R$ form either
the empty set or one class modulo $p^{2R+1}$. A nonzero integer
parameter satisfying all comparisons at every prime $p\ge5$
has absolute value greater than $10^{33}$ at quadratic precision
and $10^{38758}$ at cubic precision. For fixed finite prime support
the lower bound grows at least doubly exponentially in $d$.
In dimension five the number
of cubic candidates in any interval of length $H\ge3$ is
$O((\log H)^{14/9}(\log(2\log H))^{2/9})$.
We extend the interval estimates to sets of primes of positive
dyadic logarithmic weight. The existence of a nonzero global parameter at either precision
remains open.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{sec:variable-intro19}

For $d\ge5$ put $D=d-1$, $S=\sum_{i=1}^d x_i$ and
$M=\prod_{i=1}^d x_i$. We study the coefficient array
\[
 Z_\lambda(\nnV)=[\xx^{\nnV}](1-S+\lambda M)^{-1},
 \qquad \nnV\in\N^d,\qquad \N=\{0,1,2,\ldots\}.
\]
Straub~\cite[Remark~3.11]{Straub} asks about higher-dimensional
extensions of congruences for related arrays in three and four
variables. The natural choice $\lambda=D^D$ fails even a quadratic
diagonal comparison in every such dimension by
Theorem~11.4\,\cite{P04}. Can any other nonzero integer work
unchanged in every direction, at every height and at every prime
$p\ge5$? For $\lambda=0$ the coefficients are multinomial
coefficients and the congruence follows from the one-row case
of Theorem~B\,\cite{P04}.

We study this question at quadratic and cubic precision separately.
The conjectures in Section~\ref{sec:fixed-open19} predict that
zero is the only integer in each case. We first state necessary
bounds. The bounds are uniform in $d$ and the prime witnessing a
failure need not be the same for different parameters.

\begin{introtheorem}[Uniform exclusions for Straub's parameter]\label{intro:exclusions}
Let $d\ge5$ and let $Z_\lambda(\nnV)$ denote the coefficients of
$(1-\sum_i x_i+\lambda\prod_i x_i)^{-1}$.
Suppose $\lambda$ is a nonzero integer and, for a fixed
$k\in\{2,3\}$, every prime $p\ge5$, $r\ge1$ and $\nnV\in\N^d$
satisfy
\[
 Z_\lambda(p^r\nnV)\equiv Z_\lambda(p^{r-1}\nnV)\pmod{p^{kr}}.
\]
Then $\lambda\ne(d-1)^{d-1}$. Moreover,
\[
 |\lambda|>\begin{cases}
  10^{33} & k=2,\\
  10^{38758} & k=3 .
 \end{cases}
\]
\end{introtheorem}
\begin{proof}
Theorem~11.4\,\cite{P04} excludes $(d-1)^{d-1}$ on the diagonal
already at $k=2$. The two bounds follow respectively from
Theorems~\ref{th:mixquad14} and~\ref{th:cubic16}. The second
bound uses divisibility by the cube of every prime from $5$
through $30000$.
\end{proof}

\subsection{Local and global questions}
Write $u=-\lambda$ and $Q_u=1-S-uM$.
The local problem allows a parameter $v$ at the lower scale,
while the unchanged congruence requires $v=u$.
We use the normalized valuation $v_p(p)=1$, $v_p(0)=+\infty$.
A residue $a$ of $u$ at an odd prime is ordinary when
\[
 H_{p,D}(a)=
 \sum_{j=0}^{\lfloor(p-1)/D\rfloor}
 (-1)^j\frac{(Dj)!}{j!^D}a^{p-1-j}\ne0\quad\text{in }\mathbb F_p .
\]
For $D\ge p$ this condition is simply $a\ne0$.
The choice of sign matters when the parameter is returned to
Straub's convention in Section~\ref{sec:variable18}.

For the denominator $1-\sum_i x_i-u\prod_i x_i$, fix an odd prime
$p$. In Section~\ref{sec:transition} we construct a transition
$u\mapsto\sigma(u)$ sending the parameter at the upper scale to
the one at the lower scale for the congruence modulo $p^{2r}$.
One coefficient for each height determines a single digit of
$\sigma(u)$ under an explicit nonvanishing condition.
The map contracts each ordinary residue disc by exactly $1/p$.
The fixed parameter is the unique one there for which the same
weights work at both scales. In Section~\ref{sec:cubic-local}
a second coefficient comparison determines the obstruction to
a third power of $p^r$ when $5\le p\le d-1$. At these primes
the unchanged parameter must be divisible by $p^3$, and that
condition suffices. Theorem~\ref{th:large-first} gives a
two-polynomial test at height one for the remaining primes.
Theorems~\ref{th:global-sieve} and~\ref{th:global-cubic} combine
the local constraints to exclude bounded nonzero integer parameters
uniformly in the dimension. The unrestricted question for arbitrary
nonzero integers in a fixed dimension remains open here.

Section~\ref{sec:singular-discs} gives a trichotomy for the
remaining quadratic discs. In dimension five all singular discs
are decided by the first two heights. In general a unique pair
of $p$-adic parameters may be specified by alternating lifts,
and equality of its coordinates remains a separate question.
Section~\ref{sec:cubic-graph} gives two obstruction coordinates
for the ordinary cubic case. Section~\ref{sec:affine-discs}
uses instead an affine lift that applies to the nonordinary
residues as well. For $5\le p\le503$, Theorem~\ref{th:all503}
shows that the only cubic pairs have $p\mid u$ and $p^3\mid v$.
For the quadratic problem Section~\ref{sec:powgrowth} gives
lower bounds that are uniform as the base and exponent vary.
For $d=p$, Corollary~\ref{cor:prime-converse} gives an
exact criterion for a unit pair through height two in terms of
the Fermat quotient of $2$. Section~\ref{sec:avoid} uses a
cyclotomic argument to exclude entire families of factorial
exponents and to find infinitely many prime dimensions where
the cubic problem has only the zero residue.
Theorem~\ref{th:p3test} identifies the next obstruction
and the additional Wilson quotient condition for unchanged
unit pairs at the second height.
Theorem~\ref{th:sparsedim} and Corollary~\ref{cor:growingdim}
give an estimate over dimensions by eliminating the parameter
and studying consecutive shifts. We use the density estimates of the companion
manuscript~\cite{P07} in Section~\ref{sec:movingapplications}
and in the base-two refinements of Corollary~\ref{cor:twofactorial}
and Theorem~\ref{th:r12opposite}.
These results deliberately distinguish a fixed prime and a
fixed dimension from the simultaneous problem over all primes.

\subsection{Restrictions in a fixed dimension and across dimensions}
Theorems~\ref{th:qcount}, \ref{th:geomshift} and~\ref{th:rankgain}
give two restrictions on the parameter in Straub's Remark~3.11.
The counting bounds hold in every fixed dimension, uniformly over
translates of the interval. Theorem~\ref{th:geomshift} gives a
stronger growth condition at cubic precision outside a sparse
set of dimensions. Theorem~\ref{th:dimensionrigid} restricts
the occurrence of the same integer in two different dimensions.
Theorem~\ref{th:manydimensions} gives a sublinear upper bound in the size of the prime support for the number of dimensions sharing one nonzero integer. Theorem~\ref{th:powercert} excludes all signed powers of five specified bases over explicit ranges of dimensions, with no upper bound on their exponents. Proposition~\ref{prop:cyclosupport} strengthens the growth bound in Theorem~\ref{th:powgrowth} by keeping the cyclotomic factor detected at each prime. We state the remaining global questions as Conjectures~\ref{conj:fixedquadratic} and~\ref{conj:fixedcubic}.

Sections~\ref{sec:offset-cubic} and~\ref{sec:quad-relations} add two
restrictions on these conjectures. For each fixed $t\ge2$ the cubic
unit test at $D=p-t$, $p>3t$, reduces to prime divisors of one
positive integer depending only on $t$. For $2\le t\le16$ the
all-height local classification is exact for every prime. At
quadratic precision we compute a block of $v_p(D!)$ digits of
the scalar obstruction and derive restrictions on multiplicative
relations and geometric progressions of possible parameters.

Sections~\ref{sec:r12support} and~\ref{sec:multidim12} address
the size and number of possible global parameters. For fixed
integers $A\ne0$ and $T\ge2$, at most one exponent $m\ge0$ can
give a quadratic candidate $AT^m$ in each sufficiently large
dimension. For $A=\pm1$ and $T\in\{2,3,5,7,17\}$ this holds
for every $d\ge5$. At cubic precision, Theorem~\ref{th:multicount12}
and Corollary~\ref{cor:multifour12} give bounds in intervals that
depend only on their length and the dimension. The proof counts
the classes containing at least one solution and estimates separately
how many of these can contain two distinct solutions.

For $D=d-1$ we also obtain the following quantitative results.
Section~\ref{sec:r13arbitrary} combines a determinant for arbitrary distinct shifts with the arithmetic Nullstellensatz. Outside a density-zero set of dimensions, every nonzero cubic parameter satisfies $\log|\lambda|\ge(\tfrac12-o(1))D\log D/\log\log D$. Theorem~\ref{th:r13arbitrary} also gives a uniform estimate on short intervals.
Theorems~\ref{th:fiveK13} and~\ref{th:through14} classify both
parameters through the prime $16001$ in every dimension at cubic
precision. Theorem~\ref{th:mixquad14} extends the quadratic
exclusion to $10^{33}$ by allowing heights through six and,
apart from the two signs, using only primes up to $61$.

Section~\ref{sec:sieve16} strengthens the finite calculations.
Theorem~\ref{th:cubic16} raises the cubic lower bound to $10^{38758}$.
Proposition~\ref{prop:support16} counts possible quadratic parameters
even when their sets of prime divisors vary from one parameter to the next.

Theorem~\ref{th:charts17} and Corollary~\ref{cor:variable17}
give bounds in arbitrary translated intervals by choosing rational
coordinates on the varieties of jets.

Section~\ref{sec:variable18} gives a second route to the local
tests. Its variable last index is a polynomial argument. At
quadratic precision one logarithmic coefficient at every scale
suffices. In an ordinary residue class the last shortened test
decides all earlier quadratic comparisons by
Theorem~\ref{th:individual18}. The cubic criterion requires three
comparisons at every height. Corollary~\ref{cor:disc18} gives the
precise alternatives on each ordinary disc. These tests address
an individual prime. For any finite set of primes at least five,
the cube of their product is a nonzero integer passing all the
cubic tests at those primes by Lemma~\ref{lem:zero-class}.

\subsection*{Proof strategy and dependencies}
We separate the calculation of local tests from the counting
of integers compatible with them. The first part supplies
necessary conditions for the second.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
 n/.style={draw=black!60,align=center,font=\small,inner sep=3pt,
           text width=4.05cm,minimum height=1.3cm},
 e/.style={n,draw=citeblue,dashed},m/.style={n,fill=black!7},
 arr/.style={-{Stealth[length=1.7mm]},thin}]
\node[e] (classes) at (0,0) {Cartier filtration\\and multinomials};
\node[n] (quad) at (4.95,0) {One quadratic test\\
                            Proposition~\ref{prop:one-test}};
\node[m] (sigma) at (9.9,0) {Ordinary transition\\
                             Theorem~\ref{th:transition}};
\node[n] (cubes) at (0,-2.1) {Three cubic tests\\and local lifts};
\node[n] (primes) at (4.95,-2.1) {Restrictions at\\individual primes};
\node[m] (bounds) at (9.9,-2.1) {Uniform exclusions\\
                              Theorem~\ref{intro:exclusions}};
\node[n] (jets) at (4.95,-4.2) {Contact estimates\\and counting};
\node[m] (count) at (9.9,-4.2) {Translated intervals\\
                               Theorem~\ref{th:charts17}};
\draw[arr] (classes) -- (quad);
\draw[arr] (quad) -- (sigma);
\draw[arr] (classes) -- (cubes);
\draw[arr] (cubes) -- (primes);
\draw[arr] (quad) -- (primes);
\draw[arr] (primes) -- (bounds);
\draw[arr] (primes) -- (jets);
\draw[arr] (jets) -- (count);
\end{tikzpicture}
\caption{The local tests and their applications. The dashed box
collects coefficient results used from the companion paper.
The exclusions apply to bounded integers, while the estimates
in translated intervals are uniform in the location of the interval.}
\end{figure}

\subsection{Coefficient results used from the companion paper}
The signed row and column margin argument, the Cartier filtration
and the natural-parameter exclusion are proved in the companion
paper on products of linear forms. We record the conventions here.
The scalar digit and logarithmic columns studied in~\cite{PMGL}
concern fixed sporadic sequences. Our logarithmic coefficients in
Section~\ref{sec:variable18} arise by varying an index of the full
array. We use no result about those scalar columns.

Put $\mathbf1=(1,\ldots,1)$ and let $\mathbf e_1$ be the first
coordinate vector. For the diagonal set
\[
 \mathcal D_r= Z_\lambda(p^r\mathbf1)-Z_\lambda(p^{r-1}\mathbf1).
\]
Choosing $k$ single-variable factors for each of the $d$ variables
and $n-k$ factors of $-\lambda M$ gives $dk+n-k=n+Dk$ factors.
Thus the coefficient formula in~(11.2)\,\cite{P04} reads
\[
 Z_\lambda(n\mathbf1)=\sum_{k=0}^n(-\lambda)^{n-k}A(n,k),
 \qquad A(n,k)=\frac{(n+Dk)!}{(n-k)!\,k!^d}.
\]
At $n=1$ this is $d!-\lambda$. We also use the binomial quotient
estimate in Lemma~5.1\,\cite{P04}. In particular, if $p\ge5$ and
all parts of a multinomial are divisible by $p^s$, $s\ge1$,
dividing the parts and their total by $p$ changes its value by a
multiplicative factor in $1+p^{3s}\Zp$. Indeed, choosing the parts
successively expresses the multinomial as a product of binomials
to which that lemma applies. Trivial factors equal to one can be
omitted.

For a series $B=\sum_{\mathbf i} b_{\mathbf i}\xx^{\mathbf i}$
set $\mathcal C B=\sum_{\mathbf i}b_{p\mathbf i}\xx^{\mathbf i}$.
The weight for $Q_u$ is
\[
 w(\mathbf i)=\sum_\nu i_\nu-(d-1)\min_\nu i_\nu.
\]
It is the maximum of finitely many linear forms, and it is at least
$\max_\nu i_\nu$. It equals one on each nonconstant monomial of
$Q_u$. Write $V_m$ for the polynomials over $\Zp$ supported on
$w<m$ and use the classes
\[
 \mathcal H_a=\left\{\sum_{i\ge0}p^iP_i/Q_u^{a+i}:
                       P_i\in V_{a+i}\right\},\qquad a\ge1 .
\]
All series congruences are coefficientwise.
By Lemma~10.2\,\cite{P04}, extraction maps $\mathcal H_a$
to $\mathcal H_1$ when $a\le p$, and division by $p$ of a
coefficientwise divisible element maps $\mathcal H_a$ to
$\mathcal H_{a+1}$. Proposition~10.3\,\cite{P04} uses
these two facts to isolate a numerator supported on $w<k$ for
precision $p^{kr}$, $1\le k<p$, after the earlier heights have
passed. At cubic precision, the coordinate faces reduce to
multinomial coefficients. Among indices with all coordinates
positive, $w<3$ leaves only the permutations of
$\mathbf1$, $\mathbf1+\mathbf e_1$ and $2\mathbf1$.
These are the tests of Theorem~10.4\,\cite{P04}.

\section{A necessary digit for a nonzero parameter}\label{sec:parameter-digit19}

The digit estimates give more information for a general integer
$\lambda$. They locate the first term capable of cancelling the
defect of the scalar $-\lambda$.

\begin{proposition}\label{prop:other-parameters}
Let $D=d-1$, $5\le p\le D$ be prime and $p\nmid\lambda$. Put
$b=v_p(D!)\ge1$ and $h=v_p(\lambda^{p-1}-1)$.
If $h\ne b+1$ then for every $r$ with $p^r>D$,
\begin{equation}\label{eq:height-obstruction}
 v_p(\mathcal D_r)=r+\min\{b,h-1\}.
\end{equation}
For the congruences modulo $p^{2r}$ to hold at all heights it is
therefore necessary that $h=b+1$. In fact one must have
\begin{equation}\label{eq:parameter-digit}
 \lambda^p-\lambda\equiv pD!\pmod{p^{b+2}} .
\end{equation}
\end{proposition}
\begin{proof}
Let $N=p^r$, $u=-\lambda$. The term $k=0$ in
(11.2)\,\cite{P04} contributes $u^N-u^{N/p}$ to the difference,
of valuation $r-1+h$, with $+\infty$ allowed. For $1\le k\le N$
and $s=v_p(k)$, write
\[
 A(N,k)=\binom Nk\binom{N+Dk}{Dk}\frac{(Dk)!}{k!^D}.
\]
The first binomial has valuation $r-s$, since
$\binom{N-1}{k-1}$ is a unit. If $s_p$ denotes the sum of the
base-$p$ digits, Legendre's formula gives
\[
 v_p\left(\frac{(Dk)!}{k!^D}\right)
 =\frac{D s_p(k)-s_p(Dk)}{p-1}\ge b\,s_p(k).
\]
Indeed $s_p(Dk)\le s_p(D)s_p(k)$ by multiplying the two digit
expansions and observing that carries decrease the digit sum.
Thus among the terms with $p\nmid k$ only $k=1$ can reach
valuation $r+b$. For all $r$ with $N>D$, that term has exactly
this valuation, since
\[
 A(N,1)=N\prod_{j=1}^{D}(N+j),\qquad
 p^{-r-b}A(N,1)\equiv D!/p^b\pmod p .
\]
In particular $p^r>D$ whenever $r>b$, since
$p^{b+1}\ge p(b+1)>D$ by $b\ge\lfloor D/p\rfloor$.

For $s\ge1$ pair $k$ with $k/p$. Apply
Lemma~5.1\,\cite{P04} to the row of parts $N-k,k,\ldots,k$ in
(11.2)\,\cite{P04}, omitting a zero part. The quotient of the two
multinomials is $1$ modulo $p^{3s}$, so their difference has valuation
at least $r+2s+b$. The weights $u^{N-k}$ and $u^{(N-k)/p}$ agree
modulo $p^{h+s-1}$ by the same binomial argument, with equality of
the two weights if $N=k$ or $h=+\infty$. Thus the weighted paired
difference has valuation at least
\[
 \min\{r+2s+b,\ r+b+h-1\}.
\]
Both bounds exceed $r+\min(b,h-1)$.
For $p^r>D$, comparing the two remaining terms gives
\eqref{eq:height-obstruction} unless $h=b+1$.
If $h=b+1$, then modulo $p$ the scalar contribution divided by
$p^{r+b}$ is $-\lambda(\lambda^{p-1}-1)/p^{b+1}$.
Here we used $(1+p^h w)^{p^{r-1}}\equiv
1+p^{h+r-1}w\bmod p^{h+r}$, by induction.
The term $k=1$ contributes $D!/p^b$ since $u^{N-1}\equiv1\bmod p$.
For $r>b$ the two contributions must cancel if $p^{2r}\mid\mathcal D_r$.
This is~\eqref{eq:parameter-digit}.
\end{proof}

\begin{corollary}\label{cor:other-parameters}
The choices $\lambda=\pm1$ fail the diagonal congruences modulo
$p^{2r}$ in every dimension $d\ge5$ for some $p\ge5$ and $r\ge1$.
For $d\ge10^7$, suppose a nonzero integer $\lambda=a^m$,
$|a|\ge2$, $m\ge1$, satisfies those congruences for all $p\ge5$
and all heights. Then
\[
 \max(|a|,m)>\exp\left(((d-1)/289)^{1/3}\right).
\]
\end{corollary}
\begin{proof}
For $d\ge6$ use $p=5$ and $h=+\infty$ in
Proposition~\ref{prop:other-parameters}. For $d=5$, both signs give
$\mathcal D_1\equiv20\bmod25$ at $p=5$ by~(11.1)\,\cite{P04}.
For the second assertion take $B=\max(d,|a|,m)$ and $T=|a|m$ in
Lemma~11.3\,\cite{P04}. If the chosen $p$ exceeds $D=d-1$,
then $D<17\log B$. Otherwise the proposition forces
\[
 \frac Dp\le b+1=v_p(a^{p-1}-1)<p\log B,
\]
using $p\nmid am$ and $|a|^{p-1}-1<B^p$.
In either case $D<289(\log B)^3$. Since
$d-1>289(\log d)^3$ for $d\ge10^7$, the maximum must come
from $|a|$ or $m$, proving the assertion.
\end{proof}

Under the hypotheses of Proposition~11.1\,\cite{P04}, requiring
all heights gives a stronger conclusion than natural density zero.
For the two fixed polynomials in that proposition put
$L=\max(1,\sum|P_i|,\sum|Q_i|)$, where $P_i,Q_i$ are their
coefficients. Write $t=\max(\deg P,\deg Q)$. For every sufficiently
large dimension, $|P(d)|\ge2$ and $Q(d)\ge1$, so the preceding
corollary with $a=P(d)$, $m=Q(d)$ forces
\[
 d-1<289\big(\log L+t\log d\big)^3 .
\]
Only finitely many dimensions can satisfy this last inequality.
To obtain an explicit cutoff, first bound all real roots of
$P-1,P+1,Q$ by the coefficient bound
$1+\max_{i<n}|a_i/a_n|$ for each nonconstant polynomial of
degree $n$ with coefficients $a_i$. Indeed, outside this radius
the sum of the lower terms is strictly smaller in absolute value
than the leading term, by summing the geometric series.
The signs beyond this radius agree with those of the leading
coefficients. A constant $Q$ is already positive.
Starting above the maximum of these bounds and $10^7$, double
the dimension until $d-1>289(\log L+t\log d)^3$ and
$\log L+t\log d>3t$. This terminates by comparison of exponential
and polynomial growth in $\log d$. The ratio
$(d-1)/(\log L+t\log d)^3$ is then increasing, since the sign
of its derivative is that of
$\log L+t\log d-3t(d-1)/d$. Thus no dimension beyond the cutoff
satisfies the unchanged quadratic congruences at all primes
$p\ge5$ and all heights. This conclusion concerns a prescribed
pair of polynomials, leaving arbitrary integers in each fixed
dimension unrestricted.

These diagonal restrictions lead to a local question. We next
keep the prime fixed and allow the parameter to change at the
lower scale. This gives a classification on ordinary residue discs
at quadratic precision and a stronger obstruction for small primes
at cubic precision.

\section{A local transition in the parameter and its linearization}\label{sec:transition}

We now vary the parameter between consecutive coefficient extractions.
This separates the obstruction already visible at quadratic precision
from a further obstruction specific to cubic precision. Fix $d\ge2$,
put $D=d-1$, and change the sign of the parameter by writing
\[
 u=-\lambda,\qquad Q_u=1-S-uM,\qquad F_u=Q_u^{-1},
 \qquad A_n(u)=[\xx^{n\mathbf1}]F_u .
\]
We retain the notation $A(n,k)$ of~(11.2)\,\cite{P04}, so that
$A_n(u)=\sum_{k=0}^n A(n,k)u^{n-k}$. The subscript $n$ here
always denotes a diagonal index. We use the Cartier operator
$\mathcal C$ of Section~10\,\cite{P04}. Our question is to determine
the pairs $u,v\in\Zp$ satisfying, for all $r\ge1$,
\begin{equation}\label{eq:transition}
 \mathcal C^r F_u\equiv\mathcal C^{r-1}F_v\pmod{p^{2r}} .
\end{equation}
The construction is related in motivation to excellent Frobenius
lifts in the work of Beukers and Vlasenko~\cite{BV}. Here the
transition is characterized directly by coefficient extraction.
In particular we do not presuppose a geometric lift for $Q_u$.

\subsection{One direction suffices, and one digit is automatic}
\begin{proposition}\label{prop:one-test}
Let $p$ be odd. For any fixed $R\ge1$, the congruences
\eqref{eq:transition} for $1\le r\le R$ are equivalent to
\[
 A_{p^r}(u)\equiv A_{p^{r-1}}(v)\pmod{p^{2r}}
                         \qquad(1\le r\le R).
\]
Both conditions force $v\equiv u\bmod p$. Assume this last
congruence and suppose the tests hold for $1\le j<r$.
Then~\eqref{eq:transition} holds at $r$ with exponent $2r-1$.
\end{proposition}
\begin{proof}
For $F_u$ the strict weight in Theorem~10.4\,\cite{P04} has
$V_1$ equal to the constants. Consequently $\mathcal C F_u$
modulo $p$ is a constant times $F_u$ by
Lemma~10.2\,\cite{P04}. The constant term is one. Since
$A_1(u)=d!+u$, the first test modulo $p$ forces $v\equiv u\bmod p$.

Fix this residue and take the denominator in $\mathcal H_a$ to be
$Q_u$. Then
\[
 F_v=\sum_{j\ge0}(v-u)^j\frac{M^j}{Q_u^{j+1}}\in\mathcal H_1
\]
because $w(j\mathbf1)=j$. Thus $T_1=\mathcal C F_u-F_v$ lies in
$\mathcal H_1$. For $T_j=\mathcal C^{j-1}T_1$, induction as in
Proposition~10.3\,\cite{P04} gives
$G_r=T_r/p^{2(r-1)}\in\mathcal H_1$ once the preceding full
congruences are known. Indeed division twice and extraction send
$\mathcal H_1$ through $\mathcal H_3$ back to $\mathcal H_1$
since $3\le p$. Modulo $p$, $G_r$ is a constant times $F_u$.
Its constant term is zero, proving the automatic digit.

Modulo $p^2$, $Q_u^2G_r$ is supported on $w<2$. Setting any variable
to zero gives a face of the multinomial expansion, independent of $u,v$.
Theorem~B\,\cite{P04} on that face gives the required exponent,
since $3r-1\ge2r$ even at $p=3$. This leaves only the monomial $M$.
Its coefficient is exactly $[\xx^{\mathbf1}]G_r$ modulo $p^2$.
The diagonal test removes it and gives the full congruence, completing
the induction. More explicitly, the monomials of weight below
two are $1$, the $x_i$, and $M$. The first two types lie on faces.
After their removal, $Q_u^2 G_r\equiv cM\bmod p^2$ and
$[\xx^{\mathbf1}]M Q_u^{-2}=1$. Thus the only remaining coefficient
is $c=[\xx^{\mathbf1}]G_r\bmod p^2$, including when $d=2$.
The other implication is immediate by extraction.
\end{proof}

In particular, for $v=u$ the quadratic question about the entire array
is equivalent to one ray with base index $\mathbf1$, with no upper
bound on the height. The following arguments also hold with $u,v$
in the ring $R_0=\Zp\langle T\rangle$ of restricted power series,
provided both reduce to the same \emph{constant} modulo $p$.
Here a restricted series has coefficients tending to zero $p$-adically.
The ring is complete for coefficientwise uniform divisibility by powers
of $p$. In Lemma~10.2\,\cite{P04}, the only use of the coefficient
field in the numerator expansion is divisibility of
$Q_u(\xx^p)-Q_u(\xx)^p$ by $p$. Constant reduction guarantees it.

\subsection{The derivative on a residue disc}
Define the integer polynomial
\[
 H_{p,D}(X)=
 \sum_{j=0}^{\lfloor(p-1)/D\rfloor}
    (-1)^j\frac{(Dj)!}{j!^D}X^{p-1-j}.
\]
We call a residue $a\bmod p$ \emph{ordinary} in this section if
$H_{p,D}(a)\not\equiv0\bmod p$. For $D\ge p$ this holds at every
nonzero residue since $H_{p,D}(X)=X^{p-1}$.

\begin{lemma}\label{lem:normalized-derivative}
Let $p$ be odd and $j\ge0$. Write $L_j(X)=p^{-j}A'_{p^j}(X)$.
Then $L_j$ has integral coefficients, and for $x\equiv a\bmod p$
with constant residue,
\[
 L_j(x)\equiv H_{p,D}(a)^j\pmod p .
\]
For $z\in p^hR_0$ with $h\ge1$,
\begin{equation}\label{eq:transition-taylor}
 A_{p^j}(x+z)-A_{p^j}(x)
 \equiv p^j z L_j(x)\pmod {p^{j+h+1}} .
\end{equation}
\end{lemma}
\begin{proof}
Put $n=p^j$ and $U(k)=(Dk)!/k!^D$. Differentiating and using
$(n-k)\binom nk=n\binom{n-1}k$ gives
\[
 L_j(X)=\sum_{k=0}^{n-1}\binom{n-1}k
                         \binom{n+Dk}{Dk} U(k) X^{n-1-k}.
\]
For $j=0$ this is one. Otherwise write $k=\sum_{\ell<j} k_\ell p^\ell$.
The multinomial $U(k)$ vanishes modulo $p$ if adding $D$ copies of
$k$ causes a carry. This follows from the digit sum formula for the
factorials. If there is no carry, then $Dk_\ell<p$ for each $\ell$,
$Dk<n$, and
\[
 U(k)\equiv\prod_{\ell<j}U(k_\ell),\qquad
 \binom{n+Dk}{Dk}\equiv1,\qquad
 \binom{n-1}k\equiv\prod_{\ell<j}(-1)^{k_\ell}\pmod p .
\]
The first identity follows by extracting the corresponding monomial
from $(y_1+\cdots+y_D)^{Dk}$ digit by digit in characteristic $p$.
The other two follow in the same way from the binomial theorem.
Since $a^{p^\ell}=a$ in the residue field,
$a^{n-1-k}=\prod_{\ell<j}a^{p-1-k_\ell}$, including $a=0$ with
the usual convention for exponent zero. Summing independently over
the digits gives the asserted power of $H_{p,D}(a)$.

For the Taylor formula let $c_m=[X^m]A_n(X)$. The first assertion
gives $p^j\mid m c_m$. For $\ell\ge2$ the term of order $\ell$ in
$z$ has valuation at least
\[
 j-\vp(\ell)+h\ell\ge j+h+1
\]
by $c_m\binom m\ell=(m c_m/\ell)\binom{m-1}{\ell-1}$
and $\vp(\ell)\le\ell-2$ for odd $p$. This proves
\eqref{eq:transition-taylor}.
\end{proof}

\subsection{The transition, its fixed point and a local coordinate}
\begin{theorem}\label{th:transition}
Suppose $p$ is odd and $a$ is ordinary. On $a+p\Zp$ there is a
unique function $\sigma$ with $v=\sigma(u)$ satisfying
\eqref{eq:transition} at every height. It is analytic on the entire
disc in the parameter $(u-a)/p$. At distinct $x,y$ in the disc,
\begin{equation}\label{eq:exact-slope}
 \frac{\sigma(x)-\sigma(y)}{p(x-y)}
                 \equiv H_{p,D}(a)\pmod p .
\end{equation}
There is a unique $c$ in this disc for which the quadratic congruences
hold with unchanged parameter. For $u\ne c$ in the disc the first
failing height is $h=\vp(u-c)$, and
\[
 \vp(A_{p^h}(u)-A_{p^{h-1}}(u))=2h-1 .
\]
\end{theorem}
\begin{proof}
Take an integer representative of $a$ and set $u=a+pT$. Write
$H=H_{p,D}(a)$. Start with $v_0=a$. Suppose $v_{r-1}\in R_0$ has
passed the first $r-1$ tests. Proposition~\ref{prop:one-test} makes
\[
 E_r=\frac{A_{p^r}(u)-A_{p^{r-1}}(v_{r-1})}{p^{2r-1}}
\]
integral. For $v_r=v_{r-1}+p^r t$, the corresponding numerator
divided by $p^{2r-1}$ becomes $E_r-H^{r-1}t$ modulo $p$, by
Lemma~\ref{lem:normalized-derivative}. Choose any lift $t$ of the
unique solution $t\equiv E_r H^{1-r}\bmod p$. At an earlier height
$j<r$ the change has valuation at least $j-1+r\ge2j$. All earlier
tests are preserved. The sequence $v_r$ converges in $R_0$ and
its limit $\sigma(u)$ satisfies every congruence. At each step
the solution is unique modulo $p^{r+1}$ by the same calculation.
Indeed, if $v$ and $\tilde v$ solve through height $r$, induction
through height $r-1$ gives $\tilde v-v=p^rt$. Their height $r$
congruences differ by $p^{2r-1}H^{r-1}t$ modulo $p^{2r}$, so $p$
divides $t$ by ordinarity. The argument works also for constants,
so specializing $T$ gives the unique solution on the disc.

For $x-y$ of valuation $h\ge1$, specialize the two congruences at
a height $r>h$. The upper difference has valuation $r+h$ by
\eqref{eq:transition-taylor}, strictly below $2r$. Hence the lower
difference has the same valuation. If $\sigma(x)=\sigma(y)$ this
is impossible. Otherwise its valuation is
$r-1+\vp(\sigma(x)-\sigma(y))$. Equality gives $h+1$ for the latter
valuation of the parameter difference. Comparing the leading digits
gives
\[
 H^r\frac{x-y}{p^h}\equiv
 H^{r-1}\frac{\sigma(x)-\sigma(y)}{p^{h+1}}\pmod p ,
\]
which proves~\eqref{eq:exact-slope}.

Iteration converges to one fixed point $c$ by strict contraction
on the complete disc. Uniqueness of the parameter transition
identifies the fixed points with the desired unchanged parameters.
For $u\ne c$, the two differences $\sigma(u)-c$ and $u-c$ have
valuations $h+1$ and $h$. Thus $\vp(\sigma(u)-u)=h$. At height
$j$ replacing $\sigma(u)$ by $u$ on the lower side changes that
coefficient by a quantity of exact valuation $j-1+h$. This is
at least $2j$ if $j<h$ and equals $2h-1$ at $j=h$, as claimed.
\end{proof}

\begin{corollary}\label{cor:linearized}
In the notation of Theorem~\ref{th:transition} put
\[
 f(T)=\frac{\sigma(c+pT)-c}{p},\qquad
 \gamma=\sigma'(c).
\]
There is an analytic isometry $\Psi$ of $\Zp$ onto itself with
$\Psi(0)=0$, $\Psi'(0)=1$ and
\[
 \Psi(f(T))=\gamma\Psi(T),\qquad
 \gamma=p\lim_{j\to\infty}\frac{L_j(c)}{L_{j-1}(c)} .
\]
\end{corollary}
\begin{proof}
The congruences hold in $R_0$ after translation of the disc. The
coefficient of $T$ in the height $j$ congruence gives
\[
 p^{j+1}L_j(c)\equiv p^j\gamma L_{j-1}(c)\pmod{p^{2j}} .
\]
As $L_{j-1}(c)$ is a unit, this gives the limit. For $j\ge2$ the
same calculation gives $\gamma/p\equiv H\bmod p$, where
$H=H_{p,D}(a)$.

We need a coefficientwise estimate on the nonlinear terms. Write
$z=\sigma(c+pT)-c\in pR_0$. The first height and
$A_1(X)=d!+X$ imply $z\in p^2R_0$ by
\eqref{eq:transition-taylor}. At the second height that formula gives
\[
 p^3T L_2(c)\equiv pz L_1(c)\pmod{p^4}.
\]
Hence $f(T)\equiv pHT\bmod p^2$, with constant term zero. We may
write $f(T)=\gamma T+p^2T^2 B(T)$ with $B\in R_0$.
For the $j$th iterate $f^{\circ j}$, starting with the identity,
induction gives $f^{\circ j}(T)\in p^j T R_0$. Consequently
\[
 \frac{f^{\circ(j+1)}(T)}{\gamma^{j+1}}
 -\frac{f^{\circ j}(T)}{\gamma^j}
 =\frac{p^2 f^{\circ j}(T)^2}{\gamma^{j+1}}
       B(f^{\circ j}(T))\in p^{j+1}T^2R_0 .
\]
The normalized iterates converge to $\Psi(T)\in T+pT^2R_0$ and
shifting the index gives the functional equation. The difference
quotient of $\Psi$ at any two distinct arguments is one modulo $p$,
since an integral restricted series is $1$-Lipschitz. For each target
$y\in\Zp$ the map $x\mapsto y-(\Psi(x)-x)$ is a strict contraction,
so $\Psi$ is onto. The same iteration with $y$ an indeterminate gives
a restricted power series for the inverse.
\end{proof}

\begin{example}
For $d=2$ set $w=1+u$. Factoring out $(1-x_1)(1-x_2)$ and using
the geometric expansion gives
\[
 [x_1^m x_2^n]F_u=\sum_k\binom mk\binom nk w^k .
\]
In this case $H_{p,1}(u)\equiv(1+u)^{p-1}\bmod p$. The transition
on the ordinary discs is $\sigma(u)=(1+u)^p-1$. Indeed apply
Theorem~8.1\,\cite{P04} to the matrix
$\left(\begin{smallmatrix}1&w\\1&1\end{smallmatrix}\right)$
with both margins $(m,n)$. Its coefficient is the displayed sum
since the two off-diagonal entries of the table equal $k$.
The lower matrix has $w^p$ in the same position and the theorem
supplies at least $2r$ powers of $p$ for every odd prime.
Uniqueness gives the formula.
\end{example}

\section{The local cubic obstruction and the small primes}\label{sec:cubic-local}

Keep the notation of Section~\ref{sec:transition}. Let $d\ge5$ and
$p\ge5$ throughout this section. We call the congruences with
exponent $3r$ in~\eqref{eq:transition} the \emph{cubic congruences}
for $(u,v)$. We show that a change of parameter cannot in general
supply this extra precision. In the range $5\le p\le d-1$ the answer
is exact.

\begin{theorem}\label{th:small-class}
Suppose $5\le p\le D=d-1$ and put $b=\vp(D!)$. For $u,v\in\Zp$
the following are equivalent.
\begin{enumerate}
\item The cubic congruences hold at all heights and in all directions.
\item They hold on $\mathbf1$, $\mathbf1+\mathbf e_1$ and
$2\mathbf1$ at heights $1$ and $b+1$.
\item $u\in p\Zp$ and $v\in p^3\Zp$.
\end{enumerate}
If $b=1$ the tests at height one alone suffice. In particular,
at these primes every nonzero residue has exactly one fixed
parameter giving the quadratic congruences, and none giving the
cubic congruences.
\end{theorem}

\subsection{The zero residue in dimensions five and above}
\begin{lemma}\label{lem:zero-class}
Let $p\ge5$, with no restriction relative to $D$. Suppose $p\mid u$.
For $e=2$ or $3$ the congruences with exponent $er$ for the pair
$(u,v)$ hold in all directions at every height if and only if
$p^e\mid v$.
\end{lemma}
\begin{proof}
Consider $[\xx^{p^a\nnV}]F_z$. In the geometric expansion the
term using $j\ge1$ copies of $zM$ equals $z^j$ times the
multinomial on the parts
\[
 j,\quad p^a n_1-j,\quad\ldots,\quad p^a n_d-j.
\]
Only nonnegative parts occur. For each $1\le h\le a$ let $j_h$
be the residue in $[0,p^h)$. The contribution of $p^h$ in
Legendre's formula is zero if $j_h=0$. Otherwise it is
\[
 \left\lfloor\frac{d(p^h-j_h)+j_h}{p^h}\right\rfloor
 \ \ge\ \left\lfloor5-\frac{4j_h}{p^h}\right\rfloor .
\]
For $p^h>4j$ this is at least four. With
$L=\lfloor\log_p(4j)\rfloor$ the multinomial therefore contributes
at least $4\max(a-L,0)$ powers of $p$.

For the lower scale $a=r-1$ assume $p^e\mid z$. Since $5^j>4j$
for $j\ge1$, we have $j\ge L+1$. Thus
\[
 ej+4\max(a-L,0)\ge e(a+1)=er.
\]
For the upper scale $a=r$ suppose only that $p\mid z$. We claim
$j+4\max(a-L,0)\ge3a$ except possibly at $j=2$, $L=1$.
In fact it suffices that $j\ge3L$. For $L\ge2$ this follows from
$j\ge5^L/4\ge3L$, and for $L=1$ the only exception is $j=2$.
There $p=5$ or $7$, so the level $h=1$ itself contributes at
least $\lfloor5-8/p\rfloor\ge3$. Every higher level contributes
at least four. The upper terms with $j\ge1$ consequently vanish
modulo $p^{3r}$. Those with $j=0$ compare by the one-row case
of Theorem~B\,\cite{P04}. This proves sufficiency. At height one
in direction $\mathbf1$ the upper coefficient is congruent to
$d!$ modulo $p^3$, whereas the lower one is $d!+v$. This also
proves necessity.
\end{proof}

\subsection{Three coefficients in compatible normalizations}
Take $N=p^r$ and write $\beta_N=\binom{2N}N$. Put
\[
 X_N(z)=A_N(z),\qquad
 Y_N(z)=\frac{[\xx^{N(\mathbf1+\mathbf e_1)}]F_z}{\beta_N},
 \qquad W_N(z)=\frac12 A_{2N}(z).
\]
We use $\Delta X=X_N(u)-X_{N/p}(v)$ and the same convention for
$Y,W$. The number $\beta_N$ is a unit, and
$\beta_N\equiv\beta_{N/p}\bmod p^{3r}$ by
Lemma~5.1\,\cite{P04}. The normalization therefore does not affect
the three tests modulo $p^{3r}$. The expansions we need are
\begin{align}
 X_N(z)&=\sum_{k=0}^{N} z^{N-k} A(N,k),\notag\\
 Y_N(z)&=\sum_{k=0}^{N} z^{N-k} B(N,k),&
 B(N,k)&=\frac{(2N+Dk)!}{\beta_N(N-k)!(N+k)!\,k!^D},\notag\\
 W_N(z)&=\frac{z^{2N}}2+
              \sum_{k=1}^{2N} z^{2N-k}\frac{A(2N,k)}2 .
 \label{eq:three-expansions}
\end{align}
Indeed choosing $N-k$ copies of $zM$ in the mixed coefficient leaves
$N+k$ copies of the first variable and $k$ copies of each of the
others. The total number of factors is $2N+Dk$.

For $1\le k\le N$ define
\begin{align}
 R(N,k)&=\frac{B(N,k)}{A(N,k)}
 =\frac{\binom{2N+Dk}N}{\beta_N\binom{N+k}N}
 =\frac{\prod_{i=1}^{Dk}(1+N/(N+i))}
         {\prod_{i=1}^{k}(1+N/i)},\label{eq:Rkernel}\\
 T(N,k)&=\frac{A(2N,k)}{2B(N,k)}
 =\frac{\binom{2N-1}{k-1}}{\binom{N-1}{k-1}}\binom{N+k}k
 \notag\\
 &=\left(1+\frac Nk\right)
          \prod_{i=1}^{k-1}\left(1-\frac{2N^2}{i(i-N)}\right).
 \label{eq:Tkernel}
\end{align}
For the first ratio cancel the factorials and then expand
$\binom{2N+Dk}N/\beta_N$. For the second use
$\binom{2N}k/(2\binom Nk)=\binom{2N-1}{k-1}/\binom{N-1}{k-1}$.
Pairing the $i$th factor of this quotient with $1+N/i$ gives
$(2N-i)(N+i)/((N-i)i)=1-2N^2/(i(i-N))$. The factor $1+N/k$
is left over. In particular $T$ is independent of the dimension.
Both ratios are integral at $p$, since $\binom{N+k}N$ is a unit
for $0\le k\le N$ and the last product in~\eqref{eq:Tkernel}
has integral factors. Also $T$ is a unit since $p$ is odd.

\begin{lemma}\label{lem:local-estimates}
Write $s=\vp(k)$ for $1\le k\le2N$. Each of
$A(N,k),B(N,k),A(2N,k)/2$ in its range has valuation at least
\begin{equation}\label{eq:cost-general}
 r-s+b\,s_p(k).
\end{equation}
If $p\mid k$, use a prime on each symbol to denote evaluation at
$(N/p,k/p)$ in place of $(N,k)$. Then
\[
 \frac{A(N,k)}{A'}\equiv\frac{B(N,k)}{B'}
 \equiv\frac{A(2N,k)}{A(2N/p,k/p)}
                 \equiv1\pmod{p^{3s}}
\]
whenever defined. In addition
\begin{equation}\label{eq:T-shift}
 T(N,k)\equiv T'\pmod{p^{r+2s}},\qquad
 T(N,p^s)\equiv1+p^{r-s}\pmod {p^{2(r-s+1)}} .
\end{equation}
The second estimate holds for $0\le s\le r$.
\end{lemma}
\begin{proof}
For $m=N,2N$ factor $A(m,k)$ as
$\binom mk\binom{m+Dk}{Dk}U(k)$ as in
Proposition~\ref{prop:other-parameters}. The first factor has
valuation at least $r-s$ since $\binom mk=(m/k)\binom{m-1}{k-1}$.
The digit bound on $U(k)$ in that proposition yields
\eqref{eq:cost-general}. The same bound for $B$ follows from
\eqref{eq:Rkernel}. For the scale quotients every part of the
multinomial is divisible by $p^s$. Splitting successively into
binomials and using Lemma~5.1\,\cite{P04} proves the first
congruences, since the extra normalization $\beta_N$ costs
nothing modulo $p^{3r}$.

For the first bound in~\eqref{eq:T-shift} express $T$ as
$\binom{2N}k\binom{N+k}k/(2\binom Nk)$. Each of the three binomials
has one of its three arguments divisible by $p^r$, and the other
two divisible by $p^s$. The case of a zero complementary argument
is an identity. Applying Lemma~5.1\,\cite{P04} separately gives
the claimed precision. For $k=p^s$ each index $i$ in the product
of~\eqref{eq:Tkernel} satisfies
$\vp(i-N)=\vp(i)\le s-1$, so each factor is one modulo
$p^{2(r-s+1)}$. The empty product gives the formula at $s=0$.
\end{proof}

\subsection{Removing the leading scalar difference}
For the rest of the proof suppose $p\le D$ and $u,v$ are units
congruent modulo $p$. Put $\xi=u^p/v$ and $h=\vp(\xi-1)$, so
$h\ge1$ and $h=+\infty$ is allowed. For $p\mid k$, $s=\vp(k)$,
and $m=N$ or $2N$, the two weights satisfy
\begin{equation}\label{eq:paired-weights}
 u^{m-k}-v^{(m-k)/p}
 =v^{(m-k)/p}\left(\xi^{(m-k)/p}-1\right)
 \equiv0\pmod{p^{h+s-1}}.
\end{equation}
If $\xi=1$ this means equality. Otherwise the bound follows by
raising a unit congruent to one to a power divisible by $p^{s-1}$.
For $k=0$, $m=N$, the valuation is exactly $r+h-1$.

\begin{lemma}\label{lem:scalar-cancel}
Let $b\ge2$, $r=b+1$, $N=p^r$. If $\Delta X$ vanishes modulo
$p^{2r+1}$, then $h=b+1$ and
\begin{equation}\label{eq:scalar-balance}
 (u^N-v^{N/p})+u^{N-1}ND!\equiv0\pmod{p^{r+b+2}} .
\end{equation}
\end{lemma}
\begin{proof}
Write $L=\lfloor\log_p D\rfloor$. We have $r-L\ge2$. Indeed if
$L=1$ this follows from $b\ge2$, and for $L\ge2$ we have
$b\ge\lfloor D/p\rfloor\ge p^{L-1}\ge L+1$.
The term $k=1$ in $X_N$ has coefficient
\[
 A(N,1)=ND!\prod_{i=1}^D(1+N/i)
       \equiv ND!\pmod{p^{r+b+2}} .
\]
All terms with $p\nmid k$, $k>1$, have valuation at least $r+2b$
by~\eqref{eq:cost-general}. For $p\mid k$, $k>0$, the paired
difference has valuation at least
\[
 r-s+b+\min(3s,h+s-1)=r+b+\min(2s,h-1)
\]
by Lemma~\ref{lem:local-estimates} and~\eqref{eq:paired-weights}.
If $h-1<b$, all these contributions and $k=1$ have strictly higher
valuation than $r+h-1$ from $k=0$. If $h-1>b$, the valuation
$r+b$ at $k=1$ is strictly smallest. Both contradict the assumption.
Thus $h-1=b$, and the paired bound is now at least $r+b+2$.
Since $r+b+2=2r+1$, the assumption gives~\eqref{eq:scalar-balance}.
\end{proof}

\subsection{A dimension-independent residual digit}
\begin{proposition}\label{prop:cubic-obstruction}
Let $u,v$ be units with $u\equiv v\bmod p$, $5\le p\le D$.
If $b=1$, at height $r=1$ one has
\begin{equation}\label{eq:local-b1}
 \Delta Y-\Delta X\equiv u^{p-1}pD!\pmod{p^3}.
\end{equation}
If $b\ge2$, at height $r=b+1$ the condition
$\Delta X\equiv0\bmod p^{2r+1}$ implies
\begin{equation}\label{eq:cubic-digit}
 \Delta W-u^N\Delta Y\equiv u^{2N-1}N^2D!\pmod{p^{3r}}.
\end{equation}
In both cases the right hand side has valuation $3r-1$.
\end{proposition}
\begin{proof}
For $b=1$ one has $p\le D<2p$. In the difference $Y-X$ the scalar
terms disappear. The terms $2\le k<p$ have valuation at least
three, and the terms $k=p$ agree with their lower partners modulo
$p^3$ by Lemma~\ref{lem:local-estimates} since their weights are
one. At $k=1$ the product $\prod_{i=1}^D(1+p/i)$ is two modulo $p$,
with the factor $i=p$ responsible for the two. In~\eqref{eq:Rkernel}
that same factor gives $R(p,1)\equiv3/2\bmod p$. Thus
$A(p,1)(R(p,1)-1)\equiv pD!\bmod p^3$, proving~\eqref{eq:local-b1}.

Let $b\ge2$, $r=b+1$. By Lemma~\ref{lem:scalar-cancel} we may use
$h=b+1$. Work modulo
\[
 p^{3r}=p^{2r+b+1}=p^{r+2b+2}.
\]
Expand $\Delta W-u^N\Delta Y$ using~\eqref{eq:three-expansions},
matching the upper index $k$ with $k/p$ at the lower scale whenever
$p\mid k$. We describe all contributions.

\smallskip\noindent\emph{The scalar term.}
At $k=0$ we obtain
\[
 (u^{2N}-v^{2N/p})/2-u^N(u^N-v^{N/p})
   =-(u^N-v^{N/p})^2/2 .
\]
Its valuation is $2(r+b)\ge3r$.

\smallskip\noindent\emph{Indices $1\le k<N$ prime to $p$.}
There is no lower contribution. The upper one is
\[
 u^{2N-k}B(N,k)(T(N,k)-1).
\]
For $k=1$, $T(N,1)-1=N$ exactly,
$R(N,1)\equiv1\bmod p$ since $D<N$, and
$A(N,1)/(ND!)\equiv1\bmod p$. This gives precisely the right
hand side of~\eqref{eq:cubic-digit}. If $k>1$, the digit sum is
at least two and the coefficient $B$ has valuation at least $r+2b$.
Every factor in the product in~\eqref{eq:Tkernel} equals one modulo
$p^2$ since $\vp(i)=\vp(i-N)\le r-1$. The prefactor differs from
one by a multiple of $p^r$. The two additional powers suffice.

\smallskip\noindent\emph{Paired indices with digit sum at least two.}
For $1\le k<2N$, $p\mid k$, $s_p(k)\ge2$, apply the scale
comparison to each of $Y$ and $W$ separately whenever it occurs.
By~\eqref{eq:paired-weights} the valuation of each difference is
at least
\[
 r-s+2b+\min(3s,b+s)=r+2b+\min(2s,b)\ge3r.
\]
The endpoint $k=2N$ also vanishes by the scale comparison alone,
since its weight is one.

\smallskip\noindent\emph{Interior powers $k=p^s$, $1\le s<r$.}
Write $B=B(N,k)$ and $T=T(N,k)$, using primes for the lower
values. First compare the two coefficients keeping both weights
at the upper scale. This gives
\[
 u^{2N-k}\big((B-B')(T-1)+B'(T-T')\big).
\]
The first term has valuation at least
$r-s+b+3s+(r-s)=2r+b+s$, by~\eqref{eq:T-shift}. The second has
valuation at least $r-s+b+r+2s=2r+b+s$. Both suffice.

It remains to compare the weights with the lower coefficients
held fixed. Put $t=N/k$ and $\delta=\xi^{k/p}-1$, of valuation
$b+s$. After taking out $v^{(2N-k)/p}B'$ the remaining expression
is
\[
 \big((1+\delta)^{2t-1}-1\big)T'
       -(1+\delta)^t\big((1+\delta)^{t-1}-1\big).
\]
Its constant term is zero. Its linear coefficient is
$(2t-1)T'-(t-1)$. By~\eqref{eq:T-shift} at the lower scale
$T'\equiv1+t\bmod p^{2(r-s+1)}$. Substitution gives
$(2t-1)(1+t)-(t-1)=2t^2$. The linear coefficient therefore
has valuation at least $2(r-s)$. Every higher term contains
$\delta^2$ and has integral coefficient. Reinstating $B'$ gives
a lower bound
\[
 r-s+b+(b+s)+\min(2(r-s),b+s)\ge r+2b+2 .
\]

\smallskip\noindent\emph{The meeting of the two ranges.}
At $k=N$ the weight of $Y$ is one and its scale difference
vanishes modulo $p^{3r}$. The unweighted scale difference of $W$
also vanishes by Lemma~\ref{lem:local-estimates}. Its remaining
term is
\[
 \frac{A(2N,N)}2(u^N-v^{N/p}).
\]
The unpaired term $k=N+1$ belongs to $W$ alone. Its coefficient
satisfies
\[
 \frac{A(2N,N+1)}{A(2N,N)}
 =\frac{N\prod_{i=1}^D((D+2)N+i)}{(N+1)^{D+1}}
 \equiv ND!\pmod{p^{r+b+2}}.
\]
This follows by factoring out $D!$ and using $r-L\ge2$ as in
Lemma~\ref{lem:scalar-cancel}. Adding the two terms gives
$A(2N,N)/2$ times the left side of~\eqref{eq:scalar-balance},
up to an error of the same precision in the parentheses.
Since $\vp(A(2N,N))\ge b$ this has valuation at least $r+2b+2$.

\smallskip\noindent\emph{Remaining unpaired indices.}
For $N+1<k<2N$, $p\nmid k$, the leading digit is one and the
remaining digits have sum at least two. The coefficient has valuation
at least $r+3b\ge3r$ by~\eqref{eq:cost-general}. This accounts for
all terms and proves~\eqref{eq:cubic-digit}. Its right side has
valuation $2r+b=3r-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:small-class}]
The first condition implies the second. Under the second condition,
the height-one test on $\mathbf1$ forces $u\equiv v\bmod p$.
If both were units, Proposition~\ref{prop:cubic-obstruction}
would contradict the tests. In the second case of that proposition
$3r\ge2r+1$, as required. Thus $p\mid u$, and the necessity part
of Lemma~\ref{lem:zero-class} gives $p^3\mid v$. Its sufficiency
part proves the converse. The last assertion follows from
Theorem~\ref{th:transition}.
\end{proof}

\begin{corollary}\label{cor:primorial}
If $d\ge5$ and a nonzero integer $\lambda$ gives cubic
congruences in all directions at every prime $p\ge5$, then
\[
 \left(\prod_{5\le p\le d-1,\ p\ {\rm prime}}p\right)^3
                         \ \bigm|\ \lambda .
\]
Moreover every prime $p\ge5$ dividing $\lambda$ divides it to
order at least three. In particular for $d-1\ge256$,
$|\lambda|>\exp(3(d-1)/4)/216$.
\end{corollary}
\begin{proof}
Take $u=v=-\lambda$ in Theorem~\ref{th:small-class} at the primes
in the product, and in Lemma~\ref{lem:zero-class} at any other prime
divisor at least five. The elementary lower bound in the proof of
Lemma~11.3\,\cite{P04} at $m=d-1$ gives the last assertion
after removing the primes two and three and cubing.
\end{proof}

\section{The first height above the dimension and global bounds}
\label{sec:first-global}

We complement Theorem~\ref{th:small-class} with a criterion for
the other primes at the first height. The criterion involves only
two polynomials in the reciprocal of the residue of the parameter.
It gives an effective obstruction even when the parameter may be
changed at the lower scale.

\subsection{Two residual polynomials}
Assume $D=d-1\ge4$ and $p>D$. Put $a=\lfloor(p-1)/D\rfloor$,
$e=\lfloor(2p-1)/D\rfloor$, and write $H_m=\sum_{i=1}^m1/i$
for the harmonic numbers. For $u$ a unit put
\[
 c_j=(-1)^{j-1}\frac{U(j)}{j}u^{1-j},\qquad U(j)=\frac{(Dj)!}{j!^D}
                  \qquad(1\le j\le e).
\]
Define the following quantities in $\mathbb F_p$ by reduction modulo $p$.
\begin{equation}\label{eq:first-polys}
 \begin{aligned}
 P&=\sum_{j=1}^{a}c_j,&
 Q&=\sum_{j=1}^{a}\frac{c_j}{j},\\
 B_*&=\sum_{j=1}^{a} c_j(H_{Dj}-H_j)
              +\sum_{a<j\le e}\frac{c_j}{p},&
 E_*&=uQ-\tfrac12 P^2 .
 \end{aligned}
\end{equation}
In the second sum $p\mid U(j)$ since $p\le Dj<2p$ and $j<p$.
The expression $E_*/u$ is polynomial in $1/u$.

\begin{theorem}\label{th:large-first}
For every unit $u$ choose $v$ by
\[
 v\equiv A_p(u)-d!\pmod{p^3}.
\]
The cubic congruence at height one holds in all directions for
$(u,v)$ if and only if $B_*=E_*=0$. More precisely, with the notation
of~\eqref{eq:three-expansions} and $C=(D+2)!/2$,
\begin{align}
 v&\equiv u^p+pP\pmod{p^2},\label{eq:first-v}\\
 \Delta Y&\equiv p^2 B_*\pmod{p^3},\notag\\
 \Delta W-u^p\Delta Y-C(D+1)\Delta Y
       &\equiv p^2 E_*\pmod{p^3}.\label{eq:first-w}
\end{align}
If $D<p<2D$, the only possible unit residue for the cubic
congruence is $u\equiv D!/2\bmod p$.
\end{theorem}
\begin{proof}
The choice of $v$ is necessary and sufficient to make $\Delta X$
zero modulo $p^3$. It gives $v\equiv u\bmod p$. The argument of
Theorem~10.4\,\cite{P04} applies at the first height to
$\mathcal C F_u-F_v$ since $F_v\in\mathcal H_1$ for the denominator
$Q_u$. The faces are unchanged. Thus it suffices to compute
$\Delta Y$ and $\Delta W$.

Write $A_j=A(p,j)$, $R_j=R(p,j)$ and $T_j=T(p,j)$. The scale
quotients at $k=p$ in $X,Y$ agree with their lower partners
modulo $p^3$. The $k=0$ terms give $u^p-v$ in both cases. Hence
\begin{align}
 v-u^p&\equiv\sum_{j=1}^{p-1}u^{p-j}A_j\pmod{p^3},
 \label{eq:replace-v}\\
 \Delta Y&\equiv\sum_{j=1}^{p-1}u^{p-j}A_j(R_j-1)\pmod{p^3}.
 \label{eq:replace-y}
\end{align}
For $1\le j<p$, the decomposition
$A_j=\binom pj\binom{p+Dj}{Dj}U(j)$ shows that its valuation
is at least $1+\lfloor Dj/p\rfloor$. In the range $Dj<p$ we have
\[
 \binom pj/p\equiv(-1)^{j-1}/j\pmod p,\qquad
 \binom{p+Dj}{Dj}\equiv1\pmod p,
\]
and
\[
 R_j\equiv1+p(H_{Dj}-H_j)\pmod {p^2}
\]
where the last display uses the harmonic sums defined above.
Indeed, the first comes from $\binom{p-1}{j-1}$, the second
from the product $\prod_{i=1}^{Dj}(1+p/i)$, and the third by
expanding~\eqref{eq:Rkernel} to first order. Consequently
$u^{p-j}A_j/p\equiv c_j\bmod p$ in this range. If $p\le Dj<2p$,
the factor $i=p$ in the last two products instead gives
$\binom{p+Dj}{Dj}\equiv2$ and $R_j\equiv3/2\bmod p$.
Now $u^{p-j}A_j/p^2\equiv2c_j/p\bmod p$. These calculations
give~\eqref{eq:first-v} and the stated formula for $\Delta Y$.

We next group $\Delta W-u^p\Delta Y$ by the upper index $k$ as in
Proposition~\ref{prop:cubic-obstruction}. The scalar term is
$-(u^p-v)^2/2\equiv-p^2P^2/2\bmod p^3$. The terms $1\le k=j<p$
give
\[
 \sum_{j=1}^{p-1}u^{2p-j} A_jR_j(T_j-1)
                         \equiv p^2uQ\pmod{p^3}.
\]
Indeed $T_j-1\equiv p/j\bmod p^2$ by~\eqref{eq:Tkernel}, so
only $Dj<p$ contributes, and in this range $R_j\equiv1\bmod p$.

The endpoint $k=2p$ cancels by Lemma~\ref{lem:local-estimates}.
At $k=p$ the contribution is $C(u^p-v)$ since
$A(2p,p)/2\equiv A(2,1)/2=C\bmod p^3$. To combine this
with $p<k=p+j<2p$, factor out $A(2p,p)/2$ and compute
\begin{align*}
 \frac{A(2p,p+j)}{A(2p,p)}&=A_j L_j^*,\\
 L_j^*&=\prod_{i=1}^{Dj}\frac{(D+2)p+i}{p+i}
                  \prod_{i=1}^{j}\left(\frac{i}{p+i}\right)^{D+1}.
\end{align*}
This follows by cancellation of the ratios of factorials. Since
$Dj\le(p-1)^2$, every denominator $p+i$ with $p\mid i$ in the
first product has valuation one and the corresponding numerator is
divisible by $p$. Thus $L_j^*$ is integral. For $Dj<p$,
\[
 L_j^*-1\equiv p(D+1)(H_{Dj}-H_j)\pmod {p^2}.
\]
For $p\le Dj<2p$, only the factor $i=p$ remains modulo $p$,
so $L_j^*-1\equiv(D+3)/2-1=(D+1)/2\bmod p$.
Including the range $Dj\ge2p$ by the valuation of $A_j$ gives
\[
 A_j(L_j^*-1)\equiv(D+1)A_j(R_j-1)\pmod {p^3}.
\]
By~\eqref{eq:replace-v} the indices $p\le k<2p$ therefore contribute
$C\sum_j u^{p-j}A_j(L_j^*-1)$ modulo $p^3$, which equals
$C(D+1)\Delta Y$ by~\eqref{eq:replace-y}. This proves
\eqref{eq:first-w}. Finally, $D<p<2D$ gives $a=1$, so
$P=Q=D!$ in the residue field. The required zero of $E_*$ is
$u=D!/2$.
\end{proof}

\begin{corollary}\label{cor:first-sign}
For every $d\ge5$ and $D<p<2D$ prime, the first diagonal
congruence modulo $p^2$ fails for $\lambda=1$ and $\lambda=-1$.
\end{corollary}
\begin{proof}
For unchanged parameter,~\eqref{eq:replace-v} modulo $p^2$
requires $u-u^p\equiv pD!\bmod p^2$ in this interval.
The left hand side is zero at either sign and the right hand side
has valuation one. Bertrand's postulate supplies such a prime
for each $D\ge4$.
\end{proof}

\subsection{A uniform finite exclusion for the quadratic question}
Straub~\cite[Remark~3.11]{Straub} reports a search for
$0<|\lambda|<100\,000$ through dimension $25$. We give an
exclusion uniform in the dimension, using the first diagonal
alone at height one.

\begin{theorem}\label{th:global-sieve}
For every $d\ge5$ and every integer $0<|\lambda|\le10^{18}$
there exists a prime $p\ge5$ for which
\[
 Z_\lambda(p\mathbf1)\not\equiv Z_\lambda(\mathbf1)\pmod{p^2}.
\]
\end{theorem}
\begin{proof}
For each prime $p\ge5$ and fixed $d$, exactly $p$ residues
of $u=-\lambda$ modulo $p^2$ pass the test. For the residue
$a\bmod p$ the unique lift is
\begin{equation}\label{eq:first-lifts}
 u\equiv a^p+\sum_{\substack{1\le j<p\\Dj<p}}
     a^{p-j}\frac{(p+Dj)!}{(p-j)!\,j!^d}\pmod{p^2}.
\end{equation}
Indeed the $k=p$ term in $A_p$ cancels $d!$ modulo $p^3$.
For $1\le j<p$ the denominator is a unit, the numerator is
divisible by $p$, and it is divisible by $p^2$ when $Dj\ge p$.
All surviving terms depend only on $a$ modulo $p$, giving the
formula, including $u\equiv0\bmod p$. For $d>p$ the list is
independent of $d$.

We give the full finite procedure in \texttt{quadratic.cpp}
inside \texttt{new\_checks}. Split the primes from $5$ through
$37$ into groups
\[
 \{5,13,19,29,31\},\qquad\{7,11,17,23,37\},
\]
with products $A=1\,110\,265$ and $B=1\,113\,959$.
Write $M_0=A^2$, $N_0=B^2$, $w=M_0^{-1}\bmod N_0$.
Using Chinese remaindering, form the lists of permitted residues
$x\bmod M_0$ and $y\bmod N_0$ independently, in the standard
nonnegative intervals. Their lengths are exactly $A,B$.
Sort the second list after replacing each $y$ by
$wy\bmod N_0$. For a fixed $x$ write
\[
 u=x+M_0t,\qquad
 |t|\le H=\lfloor10^{18}/M_0\rfloor+1=811\,236 .
\]
The bound follows from $0\le x<M_0$. The condition on $t$ is
$wx+t\equiv wy\bmod N_0$. Let $s=wx\bmod N_0$.
Binary search in the sorted list for entries within distance $H$
of $s$, $s+N_0$ or $s-N_0$. These intervals cover all possibilities
and cannot duplicate any entry since $2H<N_0$. For an entry $z$
and its center $c$, set $t=z-c$ and keep $u$ only if
$0<|u|\le10^{18}$. This lists exactly the candidates for the
first ten primes without examining a product of $AB$ pairs.

The program then compares each candidate to~\eqref{eq:first-lifts}
at the remaining primes through $79$. For $d\ge38$ the first
list of candidates is common, and for $d\ge80$ the remaining tests
are common too. Thus the only dimensions needed are $5$ through $80$.
The reproducible counts are
\[
\begin{array}{lrr}
\toprule
 \text{Dimensions}&\text{Candidates through 37}&
                      \text{Survivors through 79}\\
\midrule
 5\text{ through }37\text{, total}&53\,374\,177&0\\
 38\text{ through }79\text{, shared list}&1\,615\,424&0\\
 80\text{ and above, shared list}&1\,615\,424&\{-1,1\}\\
\bottomrule
\end{array}
\]
All modular products that can exceed a signed 64-bit integer
use signed 128-bit arithmetic. The bound
$(H+1)M_0<2^{63}-1$ covers reconstruction of $u$.
The two remaining signs are excluded by Corollary~\ref{cor:first-sign}.
\end{proof}

\subsection{A uniform finite exclusion for the cubic question}
\begin{theorem}\label{th:global-cubic}
For every $d\ge5$ and every integer $0<|\lambda|\le10^{599}$
there is a prime $5\le p\le503$ at which the cubic congruence
fails. One of the three base directions of
Theorem~10.4\,\cite{P04} suffices. The height can be taken to be
one or $1+\vp((d-1)!)$.
\end{theorem}
\begin{proof}
For each $D\ge4$, form a set $\mathcal P_D$ of primes $5\le p\le503$
by including every $p\le D$ and also every $p>D$ for which
no nonzero residue of $u$ satisfies both equations in
Theorem~\ref{th:large-first}. If the specified tests hold, the primes
$p\le D$ in the set force $p^3\mid\lambda$ by
Theorem~\ref{th:small-class}. For each other member of the set the
unit case fails already at height one by
Theorem~\ref{th:large-first}, while the nonunit case forces
$p^3\mid\lambda$ at height one by Lemma~\ref{lem:zero-class}.
Thus the cube of $\prod_{p\in\mathcal P_D}p$ divides $\lambda$.

For clarity we give the finite calculation underlying this bound.
For $D=4,\ldots,503$ loop through all primes from $5$ to $503$.
When $p>D$ tabulate factorials $f_i=i!\bmod p$ and $H_i\bmod p$
up to $p-1$. To evaluate~\eqref{eq:first-polys} for
$u=1,\ldots,p-1$, run $j$ from $e$ down to $1$ using Horner
evaluation in $u^{-1}$. The multiplier of $u^{1-j}$ in $c_j$
for $Dj<p$, or in $c_j/p$ for $p\le Dj<2p$, respectively, is
\[
 \frac{(-1)^{j-1}}{j f_j^D}
 \begin{cases}
 f_{Dj},&Dj<p,\\
 -f_{Dj-p},&p\le Dj<2p.
 \end{cases}
\]
The second line follows from $(p-1)!\equiv-1\bmod p$ after
division by the unique factor $p$. The program \texttt{first.py}
in \texttt{new\_checks} finds the smallest cubed product at
$D=16$, with $89$ required primes and $600$ decimal digits.
It begins with $123400032467$. Every larger $D$ beyond the loop
uses the same full set of primes as $D=503$. The minimum therefore
exceeds $10^{599}$ in every dimension, giving the contradiction.
\end{proof}

For example at $D=4$ and $p=5$ one has $a=1$, $e=2$,
$P=Q=24\equiv4$. Thus $E_*=0$ forces $u\equiv2$.
The residual sum in $B_*$ at that candidate is
\[
 24(H_4-H_1)-\frac{8!}{5\cdot 2\cdot(2!)^4 u}
      \equiv -24-\frac{252}{2}\equiv0\pmod5 .
\]
Here $H_4\equiv0$ by reflection. This prime permits a unit at
height one with the appropriate lower parameter. Failure to
exclude such a unit does not give a single integer satisfying all
tests. Conversely a prime for which the two equations have no
common unit root forces divisibility by its cube, independently
of the higher digits of $u$.

The two exclusions have different inputs. Theorem~\ref{th:global-sieve}
uses one first-height diagonal and works modulo $p^2$.
Theorem~\ref{th:global-cubic} uses two further directions and
sometimes a higher scale. Neither proves exclusion of every nonzero
integer for a fixed dimension. In fact a finite set of primes alone
cannot exclude all integers. Lemma~\ref{lem:zero-class} supplies
a simultaneous solution at all heights by taking a multiple of
the cube of their product, for primes at least five.

\section{Quadratic transitions on the remaining residue discs}
\label{sec:singular-discs}

We now solve the local transition problem~\eqref{eq:transition} on
the nonzero discs omitted by Theorem~\ref{th:transition}. The two
parameters are allowed to vary independently. On certain discs every
lift of the first test works. On others the first two tests lead to
a unique pair of parameters. In this last case the two parameters
need not be equal.

Take $d\ge5$, $D=d-1$, $p\ge5$ and write
$H=H_{p,D}$ from Section~\ref{sec:transition}. Fix a nonzero
$a\in\mathbb F_p$ with $H(a)=0$. Necessarily $p>D$ since for
$p\le D$ the polynomial is $X^{p-1}$. Use the disc
$\mathcal B_a=a+p\Zp$, with any lift of $a$ understood.
With $B_*,E_*$ evaluated at $u\equiv a$ in~\eqref{eq:first-polys},
put
\begin{equation}\label{eq:sing-two-digits}
 \delta=H'(a)(E_*-DaB_*),\qquad
 \eta=\frac{L_2(x)}p\bmod p,\qquad x\in\mathcal B_a .
\end{equation}
Here $L_j=p^{-j}A'_{p^j}$ as in
Lemma~\ref{lem:normalized-derivative}. We prove below that
$\eta$ is integral and independent of $x$. The prime on $H$ is the
formal derivative of the given polynomial, before any simplification
using $a^{p-1}=1$. Set
\[
 b_a=A_p(x)-d!\pmod {p^2}.
\]
This too is independent of $x$ by~\eqref{eq:transition-taylor}, and
$b_a\equiv a\bmod p$.

\begin{theorem}\label{th:singclass}
The set of pairs $(u,v)\in\mathcal B_a^2$ satisfying
\eqref{eq:transition} at all heights has the following description.
\begin{enumerate}
\item If $\delta\ne0$, the set is empty. Failure occurs by height two.
\item If $\delta=\eta=0$, the set is
$\mathcal B_a\times(b_a+p^2\Zp)$. In particular the unchanged
parameters form exactly $b_a+p^2\Zp$. This case always holds
when $H'(a)=0$.
\item If $\delta=0$ and $\eta\ne0$, there is exactly one pair
$(u_*,v_*)$. For $m\ge1$ the pairs passing all tests through
height $2m$ are exactly
\[
 u\equiv u_*\pmod{p^m},\qquad
 v\equiv v_*\pmod{p^{m+1}}.
\]
At height $2m+1$ the exponent for $v$ increases to $m+2$, with
the exponent for $u$ unchanged. The unchanged-parameter problem
has a solution on this disc precisely when $u_*=v_*$.
\end{enumerate}
\end{theorem}

Together with Theorem~\ref{th:transition} and
Lemma~\ref{lem:zero-class}, this describes the quadratic transition
relation on all residue discs for $p\ge5$, $d\ge5$. In the third
case a mismatch of any digit of $u_*$ and $v_*$ proves nonexistence
of a fixed parameter. The construction by itself does not decide
equality of the two infinite expansions in a bounded number of steps.

\subsection{A linear functional at the next height}

Use the spaces $\mathcal H_j$ of Section~10\,\cite{P04} with
denominator $Q=Q_u=1-S-uM$, the strict weight used in
Theorem~10.4\,\cite{P04}, and the notation
\[
 K=\frac M{Q^2},\qquad J=\frac{M^2}{Q^3},\qquad
 \Theta=\sum_{i=1}^d x_i\frac{\partial}{\partial x_i},
 \qquad h(Y)=[\xx^{\mathbf1}]Y,\qquad V=\mathcal C/p .
\]
For a series with zero constant term in $\mathcal H_j$, $j\le p$,
the operator $V$ takes values in $\mathcal H_2$. Indeed,
$\mathcal C Y\in\mathcal H_1$ by Lemma~10.2\,\cite{P04},
so modulo $p$ it is a constant times $1/Q$. The constant vanishes
and the same lemma permits division by $p$.

For the next computation suppose $Y\in\mathcal H_3$ is symmetric,
has zero constant term and vanishes on each coordinate face modulo $p$.
As in~(10.4)\,\cite{P04} we can write
\[
 Y\equiv \frac{M(A+BS+CM)}{Q^3}\pmod p .
\]
We use lower-case $h$ only for the coefficient functional in this
section. Define
\[
 \alpha=A-\frac d2(A+B),\qquad
 \rho=\frac{A+B}{2},\qquad
 \ell=C+uA-du(A+B).
\]
Then, with arbitrary integral lifts of the three numerator coefficients,
\begin{equation}\label{eq:sing-decomp}
 Y=\alpha K+\rho\Theta K+\ell J+pZ,\qquad
 Z\in\mathcal H_4,\quad [\xx^{\mathbf 0}]Z=0 .
\end{equation}
In fact
\[
 \Theta K=dK+\frac{2M(S+duM)}{Q^3},\qquad
 \frac M{Q^3}=K+\frac{MS}{Q^3}+uJ.
\]
Substitution gives the three coefficients displayed above.
All terms preceding $pZ$ lie in $\mathcal H_3$. Division of the
remainder by $p$ therefore places $Z$ in $\mathcal H_4$.

The identities $K=\partial F_u/\partial u$ and
$2J=\partial^2 F_u/\partial u^2$ give
\[
 h(VK)=L_1(u),\qquad h(VJ)=L'_1(u)/2.
\]
The polynomial congruence $L_1(X)\equiv H(X)\bmod p$ follows
term by term from Lemma~\ref{lem:normalized-derivative}. Moreover
$V\Theta=p\Theta V$, and $VZ$ is integral since $4\le p$.
Applying $hV$ to~\eqref{eq:sing-decomp} yields
\begin{equation}\label{eq:sing-functional}
 h(VY)\equiv \alpha H(a)+\tfrac12\ell H'(a)
          =\tfrac12\ell H'(a)\pmod p .
\end{equation}
If $VY$ vanishes on all faces modulo $p$, its reduction is
$h(VY)K$ because its numerator in $\mathcal H_2$ can contain
only $M$ after the face conditions.

\subsection{The second test and the case of automatic continuation}

Write $T_r=\mathcal C^rF_u-\mathcal C^{r-1}F_v$.
If all the tests up to height $r$ hold, then
\[
 Y_r=T_r/p^{2r}\in\mathcal H_3,\qquad
 T_{r+1}=p^{2r+1}VY_r .
\]
The assertion about $\mathcal H_3$ follows from the induction in
Proposition~\ref{prop:one-test} by two further divisions.
The faces of $T_j$ are divisible by $p^{3j}$ independently of the
parameters, by the one-row theorem. In particular both $Y_r$ and
$VY_r$ vanish on those faces modulo $p$. Thus the next test is
equivalent to $h(VY_r)=0\bmod p$. It is automatically satisfied
if $H'(a)=0$.

Suppose the first test holds. To compute $h(VY_1)\bmod p$, we may
replace $v$ by $v_0=A_p(u)-d!$. Indeed $v-v_0$ is divisible by
$p^2$, and
\[
 \frac{F_v-F_{v_0}}{p^2}=\frac{v-v_0}{p^2}\frac M{Q_v Q_{v_0}}
 \equiv \frac{v-v_0}{p^2}K\pmod p .
\]
This correction contributes zero in~\eqref{eq:sing-functional}.
With $v_0$ in place of $v$ the coefficient $A$ of $Y_1$ is zero.
The mixed coefficient in Theorem~\ref{th:large-first} gives
$B=2B_*$ since $\binom{2p}p\equiv2\bmod p^3$. The normalization
at $2\mathbf 1$ gives
\[
 \frac12\left(C+\frac{d(d+1)!}{2}B\right)
   =(a+d(d+1)!/2)B_*+E_*\quad\text{in }\mathbb F_p .
\]
Indeed $[\xx^{\mathbf1}]S/Q^3=d(d+1)!/2$ by choosing the
variable in $S$ and then extracting the other $d-1$ variables.
It follows that $C=2(aB_*+E_*)$, hence
$\ell=2(E_*-DaB_*)$. This proves the explicit second digit
\begin{equation}\label{eq:sing-second-test}
 \frac{A_{p^2}(u)-A_p(v)}{p^3}\equiv\delta\pmod p
 \quad\text{whenever }v\equiv b_a\pmod{p^2}.
\end{equation}

Now $VK\in\mathcal H_2$ has identically zero faces and
$h(VK)\equiv H(a)=0$. Thus $VK\in p\mathcal H_3$ and
\[
 h\big(V(VK/p)\big)=L_2(u)/p.
\]
In particular this is integral, and vanishes modulo $p$ if
$H'(a)=0$ by~\eqref{eq:sing-functional}. To see the independence
of $u$, apply the digit calculation in
Lemma~\ref{lem:normalized-derivative} before specializing $X$.
For the two digits $k_0,k_1$ of $k$, the monomial is
$X^{p-1-k_0}(X^p)^{p-1-k_1}$, so
\[
 L_2(X)\equiv H(X)H(X^p)=H(X)^{p+1}\pmod p .
\]
Consequently $L_2'(a)=0\bmod p$. Expansion at any representative
$x$ shows that $L_2(x+pT)/p\equiv\eta\bmod p$ coefficientwise.

For $H'(a)\ne0$, suppose the tower holds through height $r+1$.
Equation~\eqref{eq:sing-functional} gives $\ell=0\bmod p$
for $Y_r$, so we may absorb $\ell J$ into $pZ$ in
\eqref{eq:sing-decomp}. It follows that
\[
 Y_{r+1}=VY_r/p=\alpha VK/p+\rho\Theta VK+VZ .
\]
The middle term is zero modulo $p$, since $VK\equiv0\bmod p$.
Both $VK$ and $\Theta VK$ have zero faces, so the faces of $VZ$
vanish modulo $p$ as well. Since $VZ\in\mathcal H_2$, it reduces
to a multiple of $K$. Applying~\eqref{eq:sing-functional} to
$Y_{r+1}$ now gives
\begin{equation}\label{eq:sing-third}
 h(VY_{r+1})\equiv\alpha\eta\pmod p .
\end{equation}
For this application all three terms belong to $\mathcal H_3$.
Indeed $VK/p\in\mathcal H_3$ and differentiation by $\Theta$
raises the denominator exponent and the numerator weight bound
by at most one. Together with the second test and induction this
proves the first two cases of Theorem~\ref{th:singclass}.

\subsection{The two-step derivative and alternating lifts}

Continue to assume $H(a)=0$. In this subsection take either scalars
in $\Zp$ or coefficients in $R_0=\Zp\langle T\rangle$ as in
Section~\ref{sec:transition}, with $u$ reducing to the constant $a$.
Let $\mathcal L_j$ be the symmetric part of $\mathcal H_j$
consisting of series with all faces identically zero. We have
$V\mathcal L_j\subseteq\mathcal L_2$ for $2\le j\le p$.
For $Y\in\mathcal L_2$ one can write
\[
 Y=h(Y)K+pY_1,\qquad Y_1\in\mathcal L_3,
\]
since $Y-h(Y)K$ vanishes modulo $p$ by the numerator support
in weight below two. Therefore
\[
 VY=h(Y)VK+pVY_1,\qquad h(VY)\equiv0\pmod p .
\]
In particular $VK/p\in\mathcal L_3$ as before. Applying $V$ again
and dividing the full identity by $p$, we obtain
\[
 \frac{V^2Y}{p}=h(Y)V(VK/p)+V^2Y_1\in\mathcal L_2 .
\]
The second term has zero $h$-coefficient modulo $p$ since
$VY_1\in\mathcal L_2$. Thus $V^2/p$ preserves $\mathcal L_2$
and acts on the coefficient $h$ modulo $p$ by multiplication by
$\eta$. Iterating starting at $K$, where $h(K)=1$, gives for
every $j\ge0$
\begin{equation}\label{eq:sing-L}
 L_{2j}(u)\equiv p^j\eta^j\pmod{p^{j+1}},\qquad
 L_{2j+1}(u)\equiv0\pmod{p^{j+1}} .
\end{equation}
Here we used $h(V^iK)=p^{-i}A'_{p^i}(u)=L_i(u)$.
These estimates hold coefficientwise at $u=x+pT$ with
$x\in\mathcal B_a$.

We record the finite differences carefully since integrating a
restricted series can lose powers of $p$. Write $t\ge1$, $z\in\Zp$.
For $i=2j$ or $2j+1$, put $s=\lceil i/2\rceil$ and expand
\[
 L_i(x+pT)=p^s\sum_{n\ge0} c_nT^n .
\]
This is a polynomial with integral $c_n$. For even $i$, we have
$c_0\equiv\eta^j\bmod p$ and $c_n\equiv0\bmod p$ for
$n\ge1$. By integration from $0$ to $p^{t-1}z$ we get
\begin{align*}
 A_{p^i}(x+p^t z)-A_{p^i}(x)
 &=p^{i+s+t}\sum_{n\ge0}
  \frac{c_n p^{(t-1)n}z^{n+1}}{n+1}.
\end{align*}
For $t\ge2$ all terms with $n\ge1$ in the sum are divisible by
$p$ because $\vp(n+1)\le n-1$ for odd $p$. We need the even
case also when $i=4,t=1$, and the odd case when $i=3,t=1$.
For both, $s=2$ and $\vp(c_n)\ge n-2$ since $L_i$ is an
integral polynomial in $x+pT$. For $n\ge4$ and $p\ge5$ one has
$n-2-\vp(n+1)\ge1$, using $5^{n-2}>n+1$. For $1\le n\le3$
the denominators are units. The same conclusions hold when
$i=1,2$ and $t=1$ by the identical argument with $s=1$.
Hence for $t\ge2$, and also for $t=1$ when $1\le i\le4$,
\begin{align}
 A_{p^{2j}}(x+p^t z)-A_{p^{2j}}(x)
 &\equiv p^{3j+t}\eta^j z\pmod{p^{3j+t+1}},
 \label{eq:sing-even}\\
 A_{p^{2j+1}}(x+p^t z)-A_{p^{2j+1}}(x)
 &\equiv0\pmod{p^{3j+2+t}}.\label{eq:sing-odd}
\end{align}

\begin{proof}[Completion of the proof of Theorem~\ref{th:singclass}]
Suppose $\delta=0$ and $\eta\ne0$. At heights one and two all
pairs with $u\equiv a\bmod p$ and $v\equiv b_a\bmod p^2$ pass.
Assume the asserted residue description holds through height
$2m$, where $m\ge1$, and choose representatives $x,y$ of the
two allowed classes. By Proposition~\ref{prop:one-test}
\[
 e=\frac{A_{p^{2m+1}}(x)-A_{p^{2m}}(y)}{p^{4m+1}}
 \in\Zp.
\]
Replace $x,y$ by $x+p^m s,y+p^{m+1}t$. Equation~\eqref{eq:sing-odd}
puts the upper change in $p^{4m+2}\Zp$. By~\eqref{eq:sing-even}
the lower change is $p^{4m+1}\eta^m t$ modulo $p^{4m+2}$.
Thus the next test is exactly
$e-\eta^m t=0\bmod p$, specifying one further digit of $v$.

Take $x,y$ representing the new classes. At height $2m+2$ form
\[
 e'=\frac{A_{p^{2m+2}}(x)-A_{p^{2m+1}}(y)}{p^{4m+3}}
 \in\Zp .
\]
Here we replace $x,y$ by $x+p^m s,y+p^{m+2}t$.
The upper change is $p^{4m+3}\eta^{m+1}s$ modulo $p^{4m+4}$,
whereas the lower one is zero to that precision.
These are~\eqref{eq:sing-even} and~\eqref{eq:sing-odd}
with the stated exponents. Hence $e'+\eta^{m+1}s=0\bmod p$,
specifying one digit of $u$. The cases with $m=1$ are exactly
why the preceding integration estimate treated $i=3,4$ separately.
At every step the full array is equivalent to the diagonal test by
Proposition~\ref{prop:one-test}. The nested residue classes have
radii tending to zero in each coordinate, producing exactly one
pair by completeness.
\end{proof}

\subsection{All singular discs in dimension five}

\begin{corollary}\label{cor:sing-five}
Let $d=5$ and $p\ge5$. For every nonzero $a$ with $H(a)=0$ one has
$\eta=0$. If $a\ne-256\bmod p$, the first test suffices.
If $a=-256\bmod p$, then
\[
 \delta=-\frac{H'(a)}2
    \left(\frac{A_p(-256)-120+256}{p}\right)^2\bmod p .
\]
In particular a simple root at this last residue admits an
all-height quadratic transition exactly when $-256$ itself passes
the first unchanged-parameter test. All the singular discs are
therefore decided at heights one and two.
\end{corollary}
\begin{proof}
Put $z=-256/X$ and work over $\mathbb F_p$. Then
$H(X)=X^{p-1}G(z)$ with
\[
 G(z)=\sum_{j=0}^{\lfloor(p-1)/4\rfloor}
        \frac{(4j)!}{256^j j!^4}z^j,\qquad
 \theta=z\frac{d}{dz}.
\]
Writing $G_j=[z^j]G$, the consecutive coefficient ratio gives
$j^3G_j=(j-3/4)(j-1/2)(j-1/4)G_{j-1}$. The next term would
vanish modulo $p$ because $4\lfloor(p-1)/4\rfloor+1$ or
$4\lfloor(p-1)/4\rfloor+3$ is $p$. Therefore the truncated
polynomial satisfies
\[
 (1-z)\theta^3G
   =z\left(\frac32\theta^2G+\frac{11}{16}\theta G+\frac3{32}G\right).
\]
Consider the polynomial
\[
 W=(1-z)\big(2G\theta^2G-(\theta G)^2\big)
             -zG\theta G-\frac3{16}zG^2.
\]
Differentiating the first bracket gives $2G\theta^3G$.
The two terms in $z(\theta G)^2$ cancel, leaving
\[
 \theta W=2G\left((1-z)\theta^3G
  -\frac32z\theta^2G-\frac{11}{16}z\theta G-\frac3{32}zG\right)=0.
\]
Since $\deg W\le2\lfloor(p-1)/4\rfloor+1<p$ and $W(0)=0$,
we obtain $W=0$. At any nonzero root of $G$ other than one,
this implies $(\theta G)^2=0$. Thus the corresponding root of
$H$ is multiple. Theorem~\ref{th:singclass} applies.

For the remaining residue take the exact lift $u=-256=-4^4$,
so $Q=1-S+256M$ has a singular point
$\boldsymbol\tau=\mathbf1/4$. Indeed $1-5/4+256/4^5=0$
and $-1+256/4^4=0$. For any numerator $M(A+BS+CM)$ the
value there divided by $M(\boldsymbol\tau)^2$ is
\[
 4^5 A+5\cdot4^4 B+C=C+uA-5u(A+B)=\ell .
\]
The proof of Lemma~10.5\,\cite{P04} for $k=3$ gives
\[
 \left.(Q^3\mathcal C Y\bmod p^3)\right|_{\boldsymbol\tau}=0
 \qquad(Y\in\mathcal H_4).
\]
In this display we first reduce to the polynomial of weight below
three and then evaluate. To recall why the same proof applies, write
$Y=\sum_{i\ge0}p^iP_i/Q^{4+i}$. In~(10.2)\,\cite{P04} all
contributions except $i=0,j=2$ contain $Q$ after clearing
denominators or vanish modulo $p^3$. The remaining term contains
$Q^{p-4}E^2$ before extraction. In the truncated ring at
$\boldsymbol\tau$ its minimum total degree modulo $p$ is
$2(p-4)+4p=6p-8>5(p-1)$ for $p\ge5$, as in that lemma.

Apply this identity to $Y=K$, written with numerator $MQ^2$
over $Q^4$. Since $H(a)=0$, we already know
$VK/p=\mathcal C K/p^2\in\mathcal H_3$.
Its numerator modulo $p$ therefore has $\ell=0$. By
\eqref{eq:sing-functional}, $h(V(VK/p))\equiv0\bmod p$,
which is $\eta=0$.

Finally apply the same evaluation to $Y=F_u=Q^3/Q^4$.
Put $v_0=A_p(u)-120$. Modulo $p^3$ the polynomial
for $Q^3F_{v_0}$ is
\[
 Q^2+(v_0-u)MQ+(v_0-u)^2M^2
\]
by expansion in $v_0-u\in p\Zp$. At the singular point only
the last term remains. Subtracting and dividing by $p^2$ shows
that the numerator of $Y_1=(\mathcal C F_u-F_{v_0})/p^2$
has $\ell=-((v_0-u)/p)^2\bmod p$. Formula~\eqref{eq:sing-functional}
gives the asserted $\delta$.
\end{proof}

\subsection{Examples of the three alternatives}

Here are small instances of each case. The entries are obtained by
reducing the factorials in~(11.2)\,\cite{P04} and
\eqref{eq:sing-two-digits}. In evaluating $L_2/p$ one may use the
formal derivative of $A_{p^2}$ modulo $p^4$ and divide by $p^3$.
\[
\begin{array}{rrrrrrr}
\toprule
p&D&a&b_a&H'(a)&\delta&\eta\\
\midrule
5&4&4&19&4&0&0\\
7&4&3&3&5&4&0\\
11&4&1&78&0&0&0\\
11&8&5&82&9&0&8\\
17&5&16&33&2&0&3\\
\bottomrule
\end{array}
\]
For $p=5,D=4$, every $u\equiv19\bmod25$ satisfies the unchanged
quadratic congruences at all heights. For $p=7,D=4$ no choice
of the two lifts of $3$ passes both of the first two heights.

For $p=11,D=8$ the unique pair can already be distinguished from
a fixed point at height four. With $x=5,y=82$ the two residues
$A_{11^3}(5)$ and $A_{11^2}(82)$ modulo $11^6$ are $584634$
and $906736$, respectively. Thus $e\equiv-2\equiv9\bmod11$, giving
$t=8$ from $e-8t=0$. The next representative is
$y=82+8\cdot11^2=1050$. Now $A_{11^4}(5)$ and $A_{11^3}(1050)$
modulo $11^8$ are $198999466$ and $179512295$.
Their difference is $11^7$, so $e'\equiv1\bmod11$. The equation
$1+8^2s=0\bmod11$ gives $s=6$. Hence
\[
 u_*\equiv71\bmod121,\qquad
 v_*\equiv1050\equiv82\bmod121,
\]
and an unchanged parameter is impossible. The program
\texttt{singular\_discs.py} reproduces the table and checks the
two alternating digit equations by direct enumeration. These
examples are independent of the general proof.

\section{The two cubic obstructions on an ordinary disc}\label{sec:cubic-graph}

We give an all-height refinement of Theorem~\ref{th:large-first}.
It distinguishes two issues. One concerns the propagation of a
nonzero obstruction to later heights. The other is the possibility
of removing an obstruction by changing the next digit of the
parameter. Throughout this section $p>D=d-1\ge4$. The letter $a$
now denotes an integer in $[1,p-1]$ and we assume
$H=H_{p,D}(a)\ne0$ in $\mathbb F_p$. All reductions and
derivatives of polynomials in the next display are in $\mathbb F_p$.
In~\eqref{eq:first-polys} replace $u^{1-j}$ by $z^{p-j}$ in each
$c_j$, including the one-carry terms after division by $p$. Denote
the resulting polynomials by $\widehat P,\widehat Q,\widehat B$ and put
\[
 \widehat E=z^p\widehat Q-\widehat P^2/2,\qquad
 B_i=\widehat B^{(i)}(a),\quad H'=H_{p,D}'(a).
\]
This choice of exponents matters when taking derivatives. Indeed
\[
 H_{p,D}(z)=z^{p-1}+\widehat P'(z),\qquad
 z\widehat Q'(z)=-\widehat P(z),\qquad
 \widehat E'=-\widehat P H_{p,D}.
\]
The first two equalities follow by multiplying a coefficient by
$p-j\equiv-j$. Substitution into the derivative of $\widehat E$
gives the third. Define
\begin{equation}\label{eq:cg-matrix}
 \begin{aligned}
 \gamma&=B_2-(H'/H)B_1,\qquad \mu=H-Da\gamma,\qquad
 T=\begin{pmatrix} H&\gamma\\0&\mu\end{pmatrix},\\
 y&=\binom{\widehat B(a)}{\widehat E(a)-Da\widehat B(a)},
 &s&=\binom{B_1}{-\widehat P(a)H-DaB_1}.
 \end{aligned}
\end{equation}
Let $\sigma$ be the quadratic transition of Theorem~\ref{th:transition}.
For $u\in a+p\Zp$ write
\[
 G_r(u)=p^{-2r}\big(\mathcal C^rF_u-\mathcal C^{r-1}F_{\sigma(u)}\big),
 \qquad r\ge1.
\]
Define three linear functionals on symmetric series $W$ by
\begin{align*}
 \ell(W)&=[M]W,\qquad b(W)=\tfrac12[Mx_1]W-\ell(W),\\
 e(W)&=\tfrac12[M^2]W-(a+C)(\ell(W)+d\,b(W)),\qquad
 C=(d+1)!/2,\qquad \pi(W)=\binom{b(W)}{e(W)} .
\end{align*}
We use coefficientwise valuation on series and minimum valuation
on vectors, with value $+\infty$ at zero.

\begin{theorem}\label{th:cg-digits}
On the ordinary disc above the following assertions hold.
\begin{enumerate}
\item Each $G_r$ is coefficientwise $1$-Lipschitz. For distinct
$u,w$ in the disc,
\[
 \pi G_r(u)\equiv T^{r-1}y,\qquad
 \frac{\pi G_r(w)-\pi G_r(u)}{w-u}\equiv T^{r-1}s\pmod p.
\]
\item The pair $(u,\sigma(u))$ satisfies the cubic congruences
through height $R$ if and only if $\pi G_r(u)\equiv0\bmod p^r$
for $1\le r\le R$. If the tests through $r-1$ hold and $r\ge2$,
the next digit $t\in\mathbb F_p$ of $u+p^{r-1}t$ must satisfy
\begin{equation}\label{eq:cg-digit}
 p^{1-r}\pi G_r(u)+tT^{r-1}s=0\qquad\text{in }\mathbb F_p^2.
\end{equation}
This equation is sufficient for that step. If $Ts\ne0$ there is
at most one cubic pair on the disc, and every step either forces
one digit or terminates the search.
\item Suppose $\mu\ne0$. There is an analytic vector function
$\mathcal O$ on the disc, given by a convergent construction
below, such that for $h=\vp(\mathcal O(u))$ the cubic
congruences hold exactly through height $h$. If $h<\infty$ then
\[
 \vp\big(\mathcal C^rF_u-\mathcal C^{r-1}F_{\sigma(u)}\big)
       =2r+h\qquad(r>h).
\]
The vector $\mathcal O(u)$ reduces to $y$ and its divided differences
reduce to $s$. For an unchanged parameter it suffices to evaluate it
at the unique quadratic fixed point of the disc.
\end{enumerate}
\end{theorem}

\subsection{The quadratic filtration and its two coordinates}
In the classes $\mathcal H_j$ of Section~10\,\cite{P04} we always
use the fixed denominator $Q_a$. Put
\[
 A=\frac{M}{Q_a^2},\qquad J=\frac{2M^2}{Q_a^3},\qquad
 K=\Big(\sum_i x_i\partial_{x_i}\Big)A
   =dA+\frac{2MS}{Q_a^3}+daJ .
\]
Thus $A,J$ are the first and second derivatives of $F_z$ at $a$.
Their coefficients and the degree operator give
\[
\begin{array}{c|ccc}
 & A&K&J\\ \hline
 \ell&1&d&0\\
 b&0&1&0\\
 e&0&0&1
\end{array}
\]
since $[Mx_1]A=2$, $[M^2]A=2(a+C)$ and the degree operator
multiplies the three selected coefficients by $d,d+1,2d$.

Let $\mathcal E$ be the module of symmetric $W\in\mathcal H_3$
with zero constant term such that, for all $j\ge0$,
\[
 \mathcal C^jW\in p^{2j}\Zp[[\xx]],\qquad
 (\mathcal C^jW)|_{x_i=0}\in p^{3j+1}\Zp[[\xx]]
 \quad(1\le i\le d).
\]
The operator $R=p^{-2}\mathcal C$ preserves $\mathcal E$.
Indeed extraction sends $\mathcal H_3$ to $\mathcal H_1$, and
two divisions give $\mathcal H_3$ by Lemma~10.2\,\cite{P04}.
On the faces one has $3(j+1)+1-2=3j+2$.
In particular $G_1(u)\in\mathcal E$. Both $F_u$ and
$F_{\sigma(u)}$ are in $\mathcal H_1$ by expanding in powers
of $u-a$ and $\sigma(u)-a$. The quadratic tests give the
divisibilities, while on faces the multinomial congruence at
height $j+1$ gives the exponent $3(j+1)-2$. Hence
$G_r(u)=R^{r-1}G_1(u)$.

We record carefully the division needed to iterate. A symmetric
$V\in\mathcal H_2$ with zero faces modulo $p$ reduces to a
multiple of $A$, since $M$ is the only monomial of weight below
two off the faces. If $V\equiv cA\bmod p$ and the constant term
of $V$ is zero, then
\begin{equation}\label{eq:cg-line}
 p^{-1}\mathcal CV\equiv cHA\pmod p .
\end{equation}
To see this, $\mathcal CA$ belongs to $\mathcal H_1$ with
zero constant term, hence vanishes modulo $p$. Its quotient by
$p$ belongs to $\mathcal H_2$, has zero faces, and has first
coefficient $A'_p(a)/p\equiv H$ by
Lemma~\ref{lem:normalized-derivative}. Further,
$(V-cA)/p\in\mathcal H_3$ and its Cartier image vanishes modulo
$p$ by the constant term. This proves~\eqref{eq:cg-line}.
The same reasoning for $J\in\mathcal H_3$ gives
$\mathcal CJ/p\equiv H'A\bmod p$ by differentiating the polynomial
identity $A'_p(z)/p\equiv H_{p,D}(z)\bmod p$. That identity
holds coefficientwise by the binomial expansion in
Lemma~\ref{lem:normalized-derivative} at $j=1$.

\begin{lemma}\label{lem:cg-growth}
Let $W\in\mathcal H_m$, $m\le p$, be symmetric with constant
term zero. Suppose the faces of $\mathcal C^jW$ are divisible
by $p^{3j}$ for $j\ge1$ and
$\vp(\mathcal C^jW)\ge2j-c$ for a fixed $c$ and all $j$.
Then $RW\in\mathcal E$.
\end{lemma}
\begin{proof}
The first extraction is divisible by $p$ since $\mathcal H_1$
reduces to constant multiples of $F_a$. The quotient belongs to
$\mathcal H_2$ with vanishing faces modulo $p$. If it reduced to
a nonzero multiple of $A$, iterating~\eqref{eq:cg-line} would
give exact valuation $j$ at every positive height $j$, a
contradiction. Thus $RW\in\mathcal H_3$. Its faces after $j$
extractions have valuation at least $3j+1$ and the same lower
growth estimate with $c$ unchanged holds. Repeating the argument
proves integrality of every $R^n W$ for $n\ge1$, as required.
\end{proof}

For $W\in\mathcal E$, the reduction of $Q_a^3W$ is a symmetric
combination of $M,MS,M^2$ by the weight count of
Theorem~10.4\,\cite{P04}. Write
$W\equiv\alpha A+\beta K+\eta J\bmod p$ with
$(\beta,\eta)^{\rm t}=\pi(W)\bmod p$. The difference divided
by $p$ belongs to $\mathcal H_4$ with zero constant term and
has Cartier image zero modulo $p$. Since
$\mathcal CK=p(\sum x_i\partial_{x_i})\mathcal CA$, we obtain
\[
 0\equiv p^{-1}\mathcal CW\equiv(\alpha H+\eta H')A\pmod p .
\]
Thus $\alpha=-(H'/H)\eta$. In particular
\begin{equation}\label{eq:cg-saturate}
 W\in\mathcal E,\quad \pi(W)\equiv0\bmod p
 \quad\Longrightarrow\quad W\equiv0\bmod p,\quad RW\in p\mathcal E .
\end{equation}
For the last implication apply Lemma~\ref{lem:cg-growth} to
$W/p\in\mathcal H_4$, whose growth constant can be taken to be
one. This extra step avoids assuming division preserves $\mathcal H_3$.

Starting with $G_1$, repeated use of~\eqref{eq:cg-saturate}
shows that passage through height $r-1$ gives
$G_r/p^{r-1}\in\mathcal E$. Its vanishing modulo $p$ is
equivalent to the vanishing of its two projected coordinates.
This proves the equivalence in the second assertion of the theorem.

\subsection{Computing the propagation matrix}
Let $V(z)=A_p(z)-d!$. The proof of
Theorem~\ref{th:large-first}, retaining $z^{p-j}$ and $z^p$
before specializing, gives the coefficientwise polynomial identities
\begin{align}
 V(z)&\equiv z^p+p\widehat P(z)\pmod{p^2},\notag\\
 \pi(\mathcal C F_z-F_{V(z)})
 &\equiv p^2\binom{\widehat B(z)}
 {\widehat E(z)+(z^p-da)\widehat B(z)}\pmod{p^3}.
 \label{eq:cg-polynomial}
\end{align}
Here one uses arbitrary polynomial lifts inside a term already
multiplied by $p$ or $p^2$, respectively. To check the second
line, the first coefficient of the difference vanishes by
definition of $V$. The mixed coefficient divided by two equals
$\Delta Y$ modulo $p^3$ since $\binom{2p}p\equiv2\bmod p^3$.
The last coefficient divided by two is $\Delta W$.
Subtracting $d(a+C)\Delta Y$ from
$p^2\widehat E+(z^p+dC)\Delta Y$ gives the displayed formula.
In that proof the only reductions of powers by Fermat's theorem
were the replacements $z^{p-j}\mapsto z^{1-j}$ and $z^p\mapsto z$
at a unit. The scale comparisons and factorial products are
coefficientwise, so keeping these powers justifies differentiation.

For any scalar $x$, the first mixed coefficient gives $b(F_x)$
independent of $x$. The derivative of $[M^2]F_x/2$ is $x+C$,
and $\ell(F_x)=x+d!$. It follows that
\[
 \pi(F_x-F_w)=\binom{0}{(x-w)((x+w)/2-a)} .
\]
Set $q=(a^p-a)/p\bmod p$. Differentiate~\eqref{eq:cg-polynomial}
at $z=a$ and divide by $p^2$. The second component from $F_{V(z)}$
is $(V(a)-a)V'(a)/p^2\equiv(q+\widehat P(a))H$. In the
second derivative it is
\[
 \frac{V'(a)^2+(V(a)-a)V''(a)}{p^2}
       \equiv H^2+(q+\widehat P(a))H' .
\]
Since $\widehat E'=-\widehat P H_{p,D}$ and
$\widehat P'(a)=H-1$, we obtain
\begin{align*}
 \pi(\mathcal CA)/p^2&\equiv(B_1,\ qH-DaB_1)^{\rm t},\\
 \pi(\mathcal CJ)/p^2&\equiv(B_2,\ H+qH'-DaB_2)^{\rm t},\\
 \pi(\mathcal CK)/p^2&\equiv(H,0)^{\rm t}\pmod p.
\end{align*}
The third equality uses $\mathcal CA/p\equiv HA$ and the degree
operator. In the first two equalities division occurs after
projection. If $W\in\mathcal E$, we can apply these formulas to
its reduction because the error lies in $p\mathcal H_4$ with
constant term zero. For any such error $pU$, the series
$\mathcal CU/p$ lies in $\mathcal H_2$. Its faces vanish modulo
$p$ here since the three basis vectors have zero faces and
$\mathcal CW$ has faces divisible by $p^4$. Its projection
therefore vanishes modulo $p$. Using $\alpha=-(H'/H)\eta$ above
cancels $q$ and gives
\begin{equation}\label{eq:cg-propagate}
                 \pi(RW)\equiv T\pi(W)\pmod p .
\end{equation}

\subsection{Variation of the parameter and lifting}
We prove the divided-difference assertion without assuming that
$G_r$ is integral as a series in the unscaled parameter.
Take $u\ne w$ on the disc and write $m=(\sigma(w)-\sigma(u))/(w-u)$.
By~\eqref{eq:exact-slope}, $m\in p\Zp$. Put
\[
 L=\frac{M}{Q_wQ_u},\qquad L'=\frac{M}{Q_{\sigma(w)}Q_{\sigma(u)}}.
\]
Both lie in $\mathcal H_2$ by geometric expansion in the differences
of parameters from $a$. Also $m L'\in\mathcal H_1$ by shifting
the index of the expansion by one. We have
\[
 \frac{G_1(w)-G_1(u)}{w-u}=\frac{\mathcal CL-mL'}{p^2}.
\]
The numerator belongs to $\mathcal H_1$, has constant term zero
and has zero faces. Its $j$th extraction is divisible by
$p^{2(j+1)-\vp(w-u)}$ because the two original inputs satisfy all
quadratic congruences. If the numerator divided by $p$ were
nonzero modulo $p$, its reduction would be a nonzero multiple
of $A$ and~\eqref{eq:cg-line} would contradict that growth.
Thus the displayed quotient belongs to $\mathcal H_3$ and the
growth lemma puts it in $\mathcal E$, since it has zero faces
and all further normalized iterates are integral.

In particular $(V(u)-\sigma(u))/p^2=\ell(G_1(u))$ is integral
and $1$-Lipschitz. The contribution of $F_{V(u)}-F_{\sigma(u)}$
to $\pi G_1(u)$ consequently equals
\[
 \binom{0}{\ell(G_1(u))((V(u)+\sigma(u))/2-a)}.
\]
It vanishes modulo $p$ together with every divided difference on
the disc, since both $V$ and $\sigma$ have divided differences
in $p\Zp$. Dividing~\eqref{eq:cg-polynomial} by $p^2$ now gives
$\pi G_1\equiv y$. The divided differences reduce to the derivative
at $a$ of the displayed polynomial vector, namely $s$.
The polynomial remainder has coefficients in $p\Zp$ after the
division, so taking divided differences costs no precision.
Applying~\eqref{eq:cg-propagate} proves the first assertion.

For $r\ge2$ changing $u$ by $p^{r-1}t$ leaves all earlier
tests unchanged by the Lipschitz bound. At height $r$ it gives
exactly~\eqref{eq:cg-digit}. If $\mu\ne0$ the matrix is invertible.
If $\mu=0$ its image is the first coordinate line, on which
it acts by $H\ne0$. Hence $Ts\ne0$ ensures that every later slope
is nonzero. A surviving infinite sequence of digits converges to
a solution by continuity. This proves the second assertion, even
in the case $\mu=0$.

\subsection{An exact obstruction vector when both diagonal entries are units}
We first produce a section of $\pi$ on $\mathcal E$.
The vector $K$ belongs to $\mathcal E$, because
$\mathcal C^jK=p^j(\sum x_i\partial_{x_i})\mathcal C^jA$ and
$\mathcal C^j A$ is divisible by $p^j$ by~\eqref{eq:cg-line}.
There is also a unique $\zeta\in\Zp$ with $J-\zeta A\in\mathcal E$.
To see this let $\zeta_0=0$ and take
\[
 \zeta_j=\frac{\ell(\mathcal C^jJ)}{\ell(\mathcal C^jA)}
         =\frac{L_j'(a)}{L_j(a)}\quad(j\ge1).
\]
Suppose the congruences through $j-1$ hold for $J-\zeta_{j-1}A$.
After $j-1$ normalized extractions the result belongs to
$\mathcal H_3$. The next extraction is divisible by $p$ and,
after division, belongs to $\mathcal H_2$ with zero faces.
Before normalization this means divisibility by $p^{2j-1}$
at height $j$. Since $\ell(\mathcal C^jA)$ has valuation $j$,
$\zeta_j-\zeta_{j-1}$ is divisible by $p^{j-1}$. This change
preserves each earlier height $i$ by $j-1+i\ge2i$ for $i<j$.
At height $j$ it kills the first coefficient exactly, so the
remaining multiple of $A$ modulo $p$ vanishes. This proves the
induction. Taking the limit gives $\zeta$. Uniqueness follows
from the same denominator valuation.

Write $Y=\Zp^2$, $N=\ker(\pi|_{\mathcal E})$ and
$\iota(x_1,x_2)=x_1K+x_2(J-\zeta A)$. In the coordinates
$W=\iota x+z$, $x=\pi W\in Y$, $z\in N$, write
\[
 R=\begin{pmatrix}L&U\\ S_0&V_0\end{pmatrix}.
\]
By~\eqref{eq:cg-propagate}, $L\equiv T\bmod p$.
By~\eqref{eq:cg-saturate}, $U(N)\subseteq pY$ and
$V_0(N)\subseteq pN$. When $\mu\ne0$, $L$ is invertible.
We seek a linear map $B:N\to pY$ such that
$\Theta(\iota x+z)=x+Bz$ satisfies
$\Theta R=(L+BS_0)\Theta$. Expanding in $x,z$ gives
\begin{equation}\label{eq:cg-fixed}
             B=(L+BS_0)^{-1}(U+BV_0).
\end{equation}
Starting at zero, the right hand side stays in maps with image
in $pY$, and each inverse exists by reduction modulo $p$. If two
inputs differ by a map into $p^kY$, the right factors differ
by a map into $p^{k+1}Y$. The inverses differ by a matrix in
$p^k$ by the inverse difference identity, and the right factors
take values in $pY$. Thus each iteration gains one digit.
Pointwise completeness of $Y$ gives the unique solution, with
uniform precision on $N$.

Put $\mathcal O(u)=\Theta G_1(u)$. This is analytic in $(u-a)/p$.
Indeed the construction also works over $\Zp\langle t\rangle$
with $u=a+pt$. The quadratic transition holds there by
Theorem~\ref{th:transition}. The extraction and division rules
and the reduction on the line generated by $A$ still hold since
$H$ is a constant unit. Equation~\eqref{eq:cg-fixed} converges
uniformly in the restricted series ring, and its finite iterates
commute with specialization. Thus the two resulting restricted
series specialize to the claimed vector. Its reduction and its
divided differences follow from $B(N)\subseteq pY$ and the
membership of the divided differences of $G_1$ in $\mathcal E$.

Finally put $w_r=\Theta G_r(u)$ and write
$G_r(u)=\iota x_r+z_r$. Then
\[
 w_{r+1}=(L+BS_0)w_r,\quad
 z_{r+1}=S_0w_r+(V_0-S_0B)z_r,\quad x_r=w_r-Bz_r .
\]
The first matrix is invertible and the operator on $z_r$ in the
second equation takes $N$ into $pN$. Induction therefore gives
$\vp(w_r)=h$ and $z_r\in p^{\min(r-1,h)}N$.
For $r\le h$ we have $x_r\in p^rY$, sufficient by the second
assertion. For $r>h$ with $h$ finite, $Bz_r\in p^{h+1}Y$,
so $x_r$ has exact valuation $h$. All coefficients of $G_r$ are
then divisible by $p^h$, and the projection $x_r$ shows that they
cannot all be divisible by $p^{h+1}$. This proves the third assertion
of Theorem~\ref{th:cg-digits}.

\subsection{A family with a first-height solution and an incompatible digit}
Take $d=p$, so $D=p-1$. Then the two cutoffs in
\eqref{eq:first-polys} are one and two. Wilson's theorem gives
$(p-1)!\equiv-1$ and $(2p-2)!/p\equiv-(p-2)!\equiv-1$.
Using $H_{p-1}\equiv0$ for the harmonic number gives
\[
 \widehat P=\widehat Q=-z^{p-1},\quad
 \widehat B=z^{p-2}(z+1/2),\quad
 H_{p,D}(z)=z^{p-1}+z^{p-2}.
\]
The only possible unit is $a=-1/2\bmod p$, and both residuals
vanish there. At this point $H=-1$, $H'=-6$, $B_1=-2$ and
$B_2=-16$. Hence $\gamma=-4$, $\mu=1$, $s=(-2,0)^{\rm t}$
and $Ts=(2,0)^{\rm t}$. There is at most one cubic pair on
the entire unit locus. At height two a nonzero last component of
$p^{-1}\pi G_2(a)\bmod p$ already excludes this pair, independently
of the next digit of the upper parameter.

For instance, take $d=p=5$ and $a=2$. The successive lower
parameters obtained modulo $5^2,5^3,5^4$ by the quadratic tests
are $2,27,277$. The two diagonal values at the corresponding
heights agree at $22,22,8772$ modulo $5^2,5^4,5^6$, respectively.
To compute $\pi G_2(2)$ modulo $25$ one may replace $\sigma(2)$
by $277$. Indeed, for two lower parameters differing by
$\delta\in5^4\Zp$ their series difference is $\delta$ times
an element of $\mathcal H_2$ with zero faces. Its Cartier image
after removal of $\delta$ is divisible by five and reduces after
that division to a multiple of $A$ by~\eqref{eq:cg-line}.
Projection contributes an additional factor five.
The three coefficients from~\eqref{eq:three-expansions} before
normalizing the second and third, taken modulo $5^6$, are
\[
\begin{array}{c|r|rrr}
 n&z&[\xx^{n\mathbf1}]F_z&
 [\xx^{n(\mathbf1+\mathbf e_1)}]F_z&[\xx^{2n\mathbf1}]F_z\\ \hline
 25&2&11272&414&1694\\
 5&277&1897&9789&14194
\end{array}
\]
Subtract and divide by $5^4$ to obtain $(15,-15,-20)$.
Thus $b\equiv-15/2-15\equiv15$ and
$e\equiv-10-362(15+5\cdot15)\equiv10\bmod25$.
Equation~\eqref{eq:cg-digit} becomes
$(3,2)^{\rm t}+t(2,0)^{\rm t}=0\bmod5$, which is impossible.
Consequently in dimension five every cubic pair at five lies
in the zero class of Lemma~\ref{lem:zero-class}. The program
\texttt{cubic\_graph.py} in \texttt{new\_checks} reproduces the
table and independently tests both propagation formulas for
$1286$ disc-height pairs at heights one through three on $634$
ordinary discs, including $39$ discs
on which $\mu=0$.

\subsection{The remaining ordinary discs and a division test}
The change of coordinates $(b,e)\mapsto(Dab+e,e)$ diagonalizes
$T$, since $Da\gamma+\mu=H$. In particular
\[
 Ts\ne0\quad\Longleftrightarrow\quad
 \widehat P(a)\ne0\ \ \text{or}\ \ (\mu\ne0\ \text{and}\ B_1\ne0).
\]
We now allow $\mu=0$ while retaining $H\ne0$. We give a scalar
obstruction and an exact power series division test in this case.

Put $\rho=Da b+e$, $k=K/(Da)$ and $D_0=\ker(\rho|_{\mathcal E})$.
The integer $Da$ is a unit. In the splitting $\mathcal E=\Zp k\oplus D_0$
write
\[
 R=\begin{pmatrix}l&f\\g&V\end{pmatrix}.
\]
Then $l\equiv H\bmod p$ and $f(D_0)\subseteq p\Zp$.
For $z\in D_0$, both coordinates of $Rz$ vanish modulo $p$ by
\eqref{eq:cg-propagate} in the diagonal basis. Hence
$R^2 z\in p\mathcal E$ by~\eqref{eq:cg-saturate}, and
$V^2 z\in pD_0$ on subtracting $g fz$ from its lower component.
This is enough to solve
\[
 B=(l+Bg)^{-1}(f+BV),\qquad B:D_0\longrightarrow p\Zp.
\]
Indeed denote the right side by $\mathscr F(B)$. If $B-B'$
takes values in $p^j\Zp$, then
$\mathscr F(B)-\mathscr F(B')$ equals
$l^{-1}(B-B')V$ modulo $p^{j+1}$ by the inverse difference
identity. After two iterations the leading term vanishes to
that precision because $V^2 D_0\subseteq pD_0$.
Iteration from zero thus converges uniquely as before.

For $G_1(u)=xk+z$ put $\mathcal O_1(u)=x+Bz$.
This analytic scalar evolves by multiplication by the unit $l+Bg$.
If the cubic congruences hold at every height,
$G_r\in p^{r-1}\mathcal E$ by~\eqref{eq:cg-saturate}, so
$\mathcal O_1(u)=0$. Its reduction is $\widehat E(a)$ and its
divided differences reduce to $-\widehat P(a)H$. When it vanishes,
the $D_0$ coordinate evolves by $Q=V-gB$ and the $k$ coordinate
is minus $B$ of the current $D_0$ coordinate.

To describe $Q$, let $j_0=J-\zeta A-k$, so
$\rho(j_0)=0$ and $e(j_0)=1$, and write $z=y_0j_0+n_0$ with
$n_0\in N=\ker(\pi|_{\mathcal E})$. Then
\[
 Q=\begin{pmatrix}p\alpha&p\beta\\ w&pW\end{pmatrix}
       \quad\text{on }\Zp j_0\oplus N .
\]
Here $\beta$ is a linear functional on $N$ and $w\in N$.
Indeed $e(Rz)$ vanishes modulo $p$ for all $z\in D_0$,
$RN\subseteq p\mathcal E$, and $gB$ has image in $pD_0$.
With $Q^i z=y_i j_0+n_i$, all cubic tests are equivalent, once
$\mathcal O_1(u)=0$, to $p^{i+1}\mid y_i$ for all $i\ge0$.
Necessity follows from $e(k)=0$ and the definition of $G_{i+1}$.
For sufficiency, the second row $n_{i+1}=w y_i+pWn_i$
gives $n_i\in p^i N$ inductively. The $k$ coordinate then belongs
to $p^{i+1}\Zp$. Both projections pass at every height.

This recursion gives a single divisibility test. Use a formal
variable $t$ and put
\[
 \begin{aligned}
 \mathfrak d(t)&=p(1-\alpha t)-t^2\beta(I-tW)^{-1}w,\\
 \mathfrak n_u(t)&=y_0+t\beta(I-tW)^{-1}n_0 .
 \end{aligned}
\]
The inverse here means the series $\sum_{i\ge0}t^iW^i$.
Writing $Y=\sum_{i\ge0}p^{-i}y_i t^i$ and
$Z=\sum_{i\ge0}p^{-i}n_i t^i$ over $\mathbb Q_p$, the two rows give
\[
 (1-\alpha t)Y=y_0+t\beta Z,\qquad
 (I-tW)Z=n_0+(t/p)wY.
\]
Eliminating $Z$ yields $\mathfrak d\,Y=p\mathfrak n_u$.
Since $\mathfrak d(0)=p$, the condition $Y\in p\Zp[[t]]$
is precisely $\mathfrak d\mid\mathfrak n_u$ in $\Zp[[t]]$.

If $\mathfrak d$ has first unit coefficient at index $m$, this
amounts to $m$ analytic equations on the disc. For completeness
write $\mathfrak d=t^m U+pL$ with $U(0)$ a unit and $\deg L<m$.
Multiply by $U^{-1}$ and divide by $t^m+pL/U$ as follows.
For a series $f$ put $P_m f=\sum_{j\ge m}f_j t^{j-m}$.
The quotient $q$ is the unique fixed point
\[
 q=P_m(\mathfrak n_u/U)-pP_m((L/U)q).
\]
Each iteration gains one digit uniformly in the coefficients.
The remainder $\mathfrak n_u/U-(t^m+pL/U)q$ has degree below
$m$, and vanishes exactly when the required division is possible.
This construction works over the restricted parameter ring, so
its $m$ coefficients are analytic. In particular $m=2$ if
$\beta w$ is a unit. If all coefficients of $\mathfrak d$ are
divisible by $p$, then $\mathfrak d/p$ is a unit and only
$\mathfrak n_u\equiv0\bmod p$ remains. This last series test is
independent of $u$ on the disc, because the divided differences
of $G_1$ belong to $\mathcal E$. The next argument makes both series tests finite in the auxiliary variable.

\subsection{A uniform bound on the auxiliary division}
We now show that the division above always reduces to boundedly
many scalar conditions. In the first case $2\le m\le5$. In the
second case only the first five moments $\beta W^i n_0$,
$0\le i<5$, need be checked modulo $p$, in addition to
$y_0\equiv0$. This is a bound on the number of equations.
It does not bound the precision required to prove the vanishing
of their $p$-adic values.

First consider a face of $G_1(u)$. For $r\ge1$, put $q=p^r$ and
$A_r^*=\sum_{1\le i<q,\ p\nmid i}i^{-2}$. The sum of inverse
cubes over this range is zero modulo $p$ by reflection.
Splitting the next range into $p$ blocks of length $q$ shows
\[
 A_{r+1}^*\equiv p A_r^*\pmod{p^{r+2}} .
\]
Indeed the linear correction contains $q\sum_{b=0}^{p-1}b$
times the inverse cube sum. The quadratic term contains
$q^2\sum_{b=0}^{p-1}b^2$, divisible by $p^{2r+1}$ for
$p\ge5$. Higher terms contain $q^3$. Since $A_1^*\equiv0\bmod p$
by summing the squares in $\mathbb F_p^\times$, induction gives
$A_r^*\equiv p^{r-1}A_1^*\bmod p^{r+1}$.
Reflection $i\mapsto q-i$ in the inverse first powers gives
$\sum i^{-1}\equiv-qA_r^*/2\bmod p^{2r+1}$, with the same
unit range. Consequently
\[
 \prod_{1\le i<q,\ p\nmid i}(1+cq/i)
  \equiv1-\tfrac12 q^2 c(c+1)A_r^*\pmod{p^{3r+1}} .
\]
Indeed the second elementary sum is
$((\sum i^{-1})^2-A_r^*)/2$, the third vanishes modulo $p$
by Newton's identity, and $4r\ge3r+1$.
For $s,t\ge0$, in the ratio
$\binom{q(s+t)}{qt}/\binom{(q/p)(s+t)}{(q/p)t}$
the nonunit indices cancel. The remaining factors are quotients
of these products at $c=s+b$ and $c=b$ for $0\le b<t$.
The sum of the differences of $c(c+1)$ equals
$st(s+t)$. Thus the ratio minus one divided by $p^{3r}$
reduces to $-st(s+t)A_1^*/(2p)$ independently of $r$.
Factoring a multinomial into binomials gives the same independence
for its normalized difference. The lower multinomial modulo $p$
is independent of $r$ by the Frobenius identity.

For $n\in N$ define its face data at index $j\ge0$ as the
restrictions of $p^{-3j-1}\mathcal C^j n$ to the faces, reduced
modulo $p$. By the preceding calculation the face data of $n_0$
are constant in $j$ and independent of $u$. Indeed the removed
vectors $k,j_0$ have zero faces. The vector $w$ has zero faces
as well, since it comes from $j_0$ by extraction and subtraction
of vectors with zero faces. More explicitly, $g$ is obtained
from $Rk$ by subtracting a multiple of $k$, and the same operations
plus subtraction of $gB$ and a multiple of $j_0$ give $w$.
For $n\in N$, $Wn$ has the same faces as $p^{-3}\mathcal C n$,
so $W$ shifts the face data by one index.

Restrict $N$ to the submodule generated by $W^i n_0,W^i w$ for
$i\ge0$. Its face data have dimension at most one over
$\mathbb F_p$. Map each $n$ to its face data together with
$n/p\bmod p$, which is integral by~\eqref{eq:cg-saturate}.
This image is an $\mathbb F_p$-space. Its kernel is stable under
$W$ and killed by $\beta\bmod p$. In fact a kernel element has
$n/p^2\in\mathcal H_5$ with extracted faces divisible by $p^{3j}$
at height $j$. Lemma~\ref{lem:cg-growth} applies since $5\le p$,
giving $Rn\in p^2\mathcal E$. Hence $f n\in p^2\Zp$ and
$Vn\in p^2 D_0$, so the equation for $B$ gives $Bn\in p^2\Zp$.
It follows that $Q n\in p^2 D_0$. In the second column of its
matrix this gives $\beta n\equiv0\bmod p$ and $Wn\in pN$,
which belongs to the kernel.

For the dimension bound, consider the part of the image with
zero face data. The reduction of $n/p\in\mathcal H_4$ has
denominator $Q_a^4$ and a symmetric numerator of weight below
four, vanishing on all faces. Its seven possible orbit sums are
\[
 M,\quad MS,\quad M\sum_i x_i^2,\quad
 M\sum_{i<j}x_ix_j,\quad M^2,\quad M^2S,\quad M^3.
\]
Three independent conditions are $b(n/p)=e(n/p)=0$ and
$\ell(\mathcal C(n/p))/p\equiv0\bmod p$. The last follows
from $Rn\in p\mathcal E$ by~\eqref{eq:cg-saturate}.
It defines a functional on these reductions because changing
a lift by $p$ times a member of $\mathcal H_5$ of zero constant
term has no effect. Independence follows by evaluating on
$K,J,A$ and using $\ell(\mathcal CA)/p\equiv H\ne0$.
This gives dimension at most four for the part with zero face
data, hence at most five in total.

On the cyclic subspace generated by $w$, dimension at most four,
Cayley--Hamilton shows that the first four moments modulo $p$
determine whether all vanish. The first unit coefficient of
$\mathfrak d$, if one exists, thus has index at most $2+3=5$.
Applying the same argument on the full image gives the asserted
five-moment test for $n_0$. This completes the reduction on
ordinary discs, including the case of a singular secondary matrix.

\section{Lifting the cubic test through two further heights}
\label{sec:affine-discs}

We give a finite calculation in arbitrary dimension which also applies
to nonordinary residues. The key step replaces a search through the
higher digits of two parameters by affine equations over the residue
field. Fix $D=d-1\ge4$ and $p>D$ throughout the lifting argument.
Write $C_0=(D+2)!/2$, $V(u)=A_p(u)-d!$ and $H=H_{p,D}(a)$
for a nonzero residue $a$, represented by an integer. Take $a$ to
satisfy the two equations of Theorem~\ref{th:large-first}. All pairs
passing height one on this disc are
\begin{equation}\label{eq:aff-param}
 u=a+pt,\qquad v=V(u)+p^3s,\qquad t,s\in\Zp .
\end{equation}
For a pair passing through height $j$ put
\[
 R_j=p^{-3j}\big(\mathcal C^jF_u-\mathcal C^{j-1}F_v\big).
\]
Let $\ell(L),y(L),w(L)$ be the coefficients of $L$ at $\mathbf1$,
$\mathbf1+\mathbf e_1$, $2\mathbf1$, respectively, dividing the last
two by two. Put
\begin{equation}\label{eq:aff-digits}
 \mathcal D(L)=\left(
 \frac{\ell(\mathcal CL)}p,\
 \frac{(y-\ell)(\mathcal CL)}{p^2},\
 \frac{(w-(a+C_0)\ell)(\mathcal CL)}{p^2}
 \right)\bmod p
\end{equation}
whenever these quotients are integral.

\begin{proposition}\label{prop:aff-second}
The vector $\mathcal D(R_1)$ is defined for every pair
\eqref{eq:aff-param} and is affine in $(t,s)\bmod p$, even when
$H=0$. Its vanishing is necessary for height two. If $H$ is a unit,
each solution $(t,s)\bmod p$ admits a lift passing height two. For
each prescribed lift of $t$, exactly one further digit of $s$ is
required and determined.
\end{proposition}

\begin{proof}
\emph{Step 1. The integral space.}
Use the weight of Theorem~10.4\,\cite{P04} with fixed denominator
$Q_a$. All the spaces $\mathcal H_k$ are unchanged on replacing
$a$ by another point of its disc. In fact, the additional term of
order $i$ in the negative binomial expansion introduces $M^i$,
a factor divisible by $p^i$, and $i$ extra powers of the
denominator. The strict support bound is preserved since $w(M)=1$
in the weight notation. Exchanging the two parameters gives the
reverse inclusion.

By repeated division and extraction as in
Proposition~10.3\,\cite{P04}, $R_j\in\mathcal H_4$ and
$\mathcal C R_j\in\mathcal H_1$. The constant term vanishes and
the restrictions of $\mathcal C R_j$ to coordinate faces are zero
modulo $p^3$ by the multinomial congruence. Put
\[
 G_z=M/Q_z^2,\qquad J_z=M^2/Q_z^3 .
\]
Let $\mathcal E$ be the submodule of symmetric elements of
$\mathcal H_4$ vanishing on all coordinate faces. For $L=R_j$ or
$L\in\mathcal E$ we claim
\begin{equation}\label{eq:aff-rank-one}
 \ell(\mathcal CL)\in p\Zp,\qquad
 \mathcal CL-\ell(\mathcal CL)G_v\in p^2\mathcal H_4.
\end{equation}
Indeed modulo $p$ the numerator over $Q_v$ is constant and hence
zero. Modulo $p^2$ the numerator over $Q_v^2$ has weight below two.
Only $M$ remains after restricting to the faces, so the asserted
difference is coefficientwise divisible by $p^2$. It belongs to
$\mathcal H_1$ since $pG_v\in\mathcal H_1$. Two applications of
Lemma~10.2\,\cite{P04} put its quotient by $p^2$ in
$\mathcal H_3\subseteq\mathcal H_4$. For $L\in\mathcal E$ this
quotient belongs to $\mathcal E$. Since
\[
 \ell(G_v)=y(G_v)=1,\qquad w(G_v)=v+C_0 ,
\]
all three digits in~\eqref{eq:aff-digits} exist.
For the last equality, the coefficient of $M$ in $Q_v^{-2}$ is
$2v+(d+1)d!$. The map $\mathcal D$ on $\mathcal E$ factors through
$\mathcal E/p\mathcal E$ by linearity.

\emph{Step 2. Variation of the two parameters.}
Consider more generally a change $u'=u+p^h i$,
$s'=s+p^{h-1}j$, $v'=V(u')+p^3s'$ with $h\ge1$.
Set $b=\ell(\mathcal C G_u)=V'(u)$ and
\[
 L_{u,v}=p^{-2}(\mathcal CG_u-bG_v)\in\mathcal E .
\]
We will use the precise estimate
\begin{equation}\label{eq:aff-shift}
 R'_1-R_1\equiv p^{h-1}(i L_{u,v}-jG_v)
                          \pmod {p^h\mathcal E}.
\end{equation}
To see this put $\delta=p^hi$. The identity
\[
 F_{u'}-F_u=\delta G_u+\delta^2 J_u+
                \delta^3 M^3/(Q_u^3 Q_{u'})
\]
is exact and the last rational factor lies in $\mathcal E$
by geometric expansion. Apply $\mathcal C$, then subtract
$\ell$ of the result times $G_v$. By~\eqref{eq:aff-rank-one} the
last two terms together now belong to $p^{2h+2}\mathcal E$.
Their unadjusted sum together with the linear term has first
coefficient $V(u')-V(u)\in p^{h+1}\Zp$. Thus
$\epsilon=v'-v=V(u')-V(u)+p^{h+2}j$ is in $p^{h+1}\Zp$.
Expanding $F_{v'}-F_v$ in the same way gives $\epsilon G_v$
modulo $p^{2h+2}\mathcal E$. Subtract and divide by $p^3$.
Since $2h+2\ge h+3$, this gives~\eqref{eq:aff-shift}.

\emph{Step 3. The last digit at height two.}
Take $h=1$ and a fixed starting pair. Applying $\mathcal D$
to~\eqref{eq:aff-shift} proves affinity. Height two is equivalent
to $\mathcal CR_1\equiv0\bmod p^3$, so all three digits must
vanish. Once they vanish it remains to impose
$\ell(\mathcal CR_1)\equiv0\bmod p^3$, since the two other
coefficient tests then follow directly from the definition of
$\mathcal D$. Replacing $s$ by $s+pj$ changes this first
coefficient by $-p^2 H j\bmod p^3$ by
\eqref{eq:aff-shift} and
$\ell(\mathcal C G_v)=A'_p(v)\equiv pH\bmod p^2$.
This proves the assertion when $H$ is a unit.
\end{proof}

\begin{proposition}\label{prop:aff-third}
Suppose $H$ is a unit and fix a solution $(t,s)\bmod p$ of
Proposition~\ref{prop:aff-second}. Choose $u_0=a+pt$ and $v_0$
as in that proposition passing height two. Choose a second pair with
$u_1=u_0+p^2$ by the same prescription and a third pair
$(u_0,v_0+p^5)$. Let $Z,Z+T,Z+S$ be their three values of
$\mathcal D(R_2)$, respectively. A necessary condition for a lift
passing height three is
\[
                 0\in Z+\mathbb F_p T+\mathbb F_p S .
\]
\end{proposition}
\begin{proof}
In~\eqref{eq:aff-shift} start at $(u_0,v_0)$ and take $h=2$.
Any pair in the given class has
$u'=u_0+p^2 i$ and $s'=s_0+pj$, where $v_0=V(u_0)+p^3s_0$.
To pass height two we need
\[
 0\equiv p^{-2}\ell\big(\mathcal C(R'_1-R_1)\big)
 \equiv i\,\ell(\mathcal C L_{u_0,v_0})/p-jH\pmod p .
\]
The error term is integral and zero modulo $p$ by
\eqref{eq:aff-rank-one}. Thus $j$ modulo $p$ is a fixed multiple
of $i$. With superscript $(1)$ for the second sample, subtraction
of~\eqref{eq:aff-shift} gives
\[
 R'_1-R_1-i(R_1^{(1)}-R_1)\in p^2\mathcal E .
\]
Applying $\mathcal C/p^3$ and using~\eqref{eq:aff-rank-one}
places the corresponding difference of second states in
$\Zp G_{v_0}+p\mathcal E$. The third sample realizes a generator
of this line modulo $p\mathcal E$. Indeed changing $v_0$ by $p^5$
changes the first state by $-p^2G_{v_0}$ modulo $p^7\mathcal E$,
so the second state changes by $-H G_{v_0}$ modulo $p\mathcal E$.
This also verifies that the third sample passes height two.
Applying $\mathcal D$ now gives the claimed affine containment.
\end{proof}

\subsection{Uniform local classification through the prime 503}

\begin{theorem}\label{th:all503}
For every $d\ge5$ and every prime $5\le p\le503$, the cubic
congruences at all heights in all directions for $(u,v)\in\Zp^2$
hold if and only if
\[
                     u\in p\Zp,\qquad v\in p^3\Zp .
\]
When $p>D$, the three base directions through height three suffice.
For $u=v$ in that range, heights one and two suffice.
Consequently every nonzero integer $\lambda$ satisfying the cubic
congruences with unchanged parameter at all primes $p\ge5$ satisfies
\[
    \left(\prod_{\substack{5\le p\le503\\p\ {\rm prime}}}p\right)^3
                 \mid\lambda,\qquad |\lambda|>10^{624}.
\]
\end{theorem}

\begin{proof}
Theorem~\ref{th:small-class} covers $p\le D$.
Lemma~\ref{lem:zero-class} settles the nonunit discs in every
dimension. We give the finite certificate for the remaining unit
discs. It uses the programs \texttt{cubic\_discs.py} and
\texttt{cubic\_sieve.cpp}. Only integer arithmetic is used.

For each prime $5\le p\le503$ and $4\le D<p$, form the list
of simultaneous roots from Theorem~\ref{th:large-first} using
the coefficient rule in the proof of Theorem~\ref{th:global-cubic}.
There are $21\,658$ pairs $(D,p)$ and $192$ triples $(D,p,a)$,
of which three have $H=0$. For each triple, evaluate
$\mathcal D(R_1)$ at $(t,s)=(0,0),(1,0),(0,1)$.
Subtract the first vector from each of the last two, and
test the resulting affine system at every $(t,s)\in\mathbb F_p^2$.
Only three triples survive, each with one solution.

For precision, let $x,y_0,w_0$ denote $\Delta X,\Delta Y,\Delta W$
of~\eqref{eq:three-expansions} at height $r=j+1$, for a pair
passing through height $j$. The three digits used in the programs are
\begin{equation}\label{eq:aff-eval}
 \left(\frac{x}{p^{3j+1}},\
 \frac{y_0-x}{p^{3j+2}},\
 \frac{w_0-(a+C_0)x}{p^{3j+2}}\right)\bmod p .
\end{equation}
These agree with~\eqref{eq:aff-digits}. Indeed the raw mixed
coefficient divided by two is
\[
 \frac{\beta_{p^{j+1}}}2 y_0+
 \frac{\beta_{p^{j+1}}-\beta_{p^j}}2 Y_{p^j}(v).
\]
The second term is zero modulo $p^{3j+3}$ by
Lemma~5.1\,\cite{P04}, and the multiplier of $y_0$ is one modulo
$p^3$. The raw difference is divisible by $p^{3j}$, hence so
is $y_0$, proving the replacement.

In the following table $s$ includes the next digit required in
Proposition~\ref{prop:aff-second} for $u=a+pt$. All three rows
have $D=p-1$ and $H=-1$ in $\mathbb F_p$. The last column
is the digit required of $t$ by $v=u$.
\[
\begin{array}{rrrrr}
\toprule
 p&a&t&s\bmod p^2&(V(a)-a)/p\bmod p\\
\midrule
 7&3&4&0&3\\
 71&35&39&2911&35\\
 379&189&223&100435&189\\
\bottomrule
\end{array}
\]
Indeed $V(a+pt)\equiv V(a)\bmod p^2$ by the normalized derivative
lemma. For these rows $V(a)\equiv a^p-p\bmod p^2$ by
\eqref{eq:first-v} and Wilson's theorem. None of the three
allowed digits $t$ equals the last entry of its row.

For changing parameters take the first sample in
Proposition~\ref{prop:aff-third} from the table. For the second,
increase $u$ by $p^2$, start at $v=V(u)+p^3s$ with the tabulated
$s$, and subtract $p^4$ times the height-two digit
$\Delta X/p^5\bmod p$ from $v$. The sign uses $H=-1$.
The third sample adds $p^5$ to the first lower parameter.
Formula~\eqref{eq:aff-eval} at $j=2$ gives
\[
\begin{array}{rccc}
\toprule
p&Z&T&S\\
\midrule
7&(4,2,3)&(3,4,2)&(6,5,4)\\
71&(60,52,51)&(67,61,2)&(70,69,36)\\
379&(356,372,48)&(375,369,2)&(378,377,190)\\
\bottomrule
\end{array}
\]
In each row $Z+iT+jS=0$ has no solution over $\mathbb F_p$
by elimination. This excludes all remaining pairs. The cubed
product of the $94$ primes has $625$ digits starting with
$1146514577951722$, proving the last assertion.
\end{proof}

\subsection{Integer algorithms for the certificate}

For reproducibility we detail the finite sums behind both tables.
At diagonal index $n$ with an extra $m=0$ or $m=n$ in the first
variable, the coefficient multiplying $u^{n-k}$ is
\[
       \frac{(n+m+Dk)!}{(n-k)!(m+k)!\,k!^D}.
\]
This follows by choosing $n-k$ copies of $uM$. The program subtracts
the Legendre valuations in this expression, discards any term
whose valuation reaches the precision and uses only unit inverses
for all other terms. At height two the precision is $p^6$.
Set $N=p^2$ and write $f(n)=n!/p^{\vp(n!)}$.
Strip the $p$ factors of every integer through $2N$ to tabulate
$f$ and its inverse. For a larger numerator $n=bN+r$, $0\le r<N$,
the multiples of $p$ contribute $f(\lfloor n/p\rfloor)$, in the
table since $n\le 2(D+1)N\le 2pN$.
For the other factors define
\[
 B(r)=\prod_{\substack{1\le i\le r\\p\nmid i}}i,\qquad
 e_\nu(r)=[z^\nu]\prod_{\substack{1\le i\le r\\p\nmid i}}(1+z/i).
\]
The block of length $r$ starting after $bN$ contributes
$B(r)(1+bN e_1(r)+(bN)^2e_2(r))$ modulo $p^6$ because
$N^3=p^6$. Precompute the products for complete blocks by
successively setting $r=N$. At $p\le503$ all residues modulo
$p^6$ fit in a signed $64$-bit integer. Products are reduced using
signed $128$-bit arithmetic.

At height three the Python program works modulo $p^9$.
Only $D=p-1$ occurs. Write $k=\sum_{i=0}^3 k_i p^i$.
The valuation of $(Dk)!/k!^D$ is at least
$\sum_{i=0}^3\lfloor D k_i/p\rfloor$ by keeping only the lowest
new digit in each of the four corresponding floor differences
in Legendre's formula. Each summand is $\max(0,k_i-1)$.
The multinomial contains this factor with integral quotient.
Thus $k_i\le9$ suffices, and $k_3\le2$ since $k\le2p^3$.
For a factorial argument $n=bp+r$, $0\le r<p$, put
\[
 U_r(x)=\prod_{i=1}^{r}(1+px/i)\bmod p^9,\qquad
 W(b)=\prod_{j=0}^{b-1}U_{p-1}(j).
\]
Splitting off the multiples of $p$ gives
\[
 f(n)\equiv f(b)\,((p-1)!)^b W(b)\, r!\,U_r(b)\pmod {p^9}.
\]
We explain why the initial $17$ values suffice to evaluate $W$.
Replace $p$ in the numerators of $U$ by a formal variable $z$,
and retain terms through degree eight. The coefficient of $z^q$
in $W(b)$ is a polynomial in $b$ of degree at most $2q$ over
$\mathbb Q$. For $q=0$ this is one. For $q>0$, the forward
difference at $b$ is the sum, for $1\le i\le q$, of the
coefficient of $z^{q-i}$ in $W(b)$ times a constant times $b^i$.
Induction gives degree at most $2(q-i)+i\le2q-1$ for this
difference. Summation raises the bound by one. Substituting
$z=p$, the discarded terms vanish modulo $p^9$, and Newton
interpolation uses just the integer binomials $\binom b i$ and
the initial forward differences for $0\le i\le16$. There is no
division by $i!$ in the residue ring, including at $p=7$.
These steps prove the validity of the finite certificate. Beyond
the tested primes the affine tests still apply, but the calculation
does not imply exclusion of every nonzero integer.

\subsection{A Fermat quotient obstruction in prime dimension}
\label{sec:prime-dimension}

The repeated appearance of $d=p$ in the second-height table has
an explanation valid without a bound on $p$.

\begin{theorem}\label{th:prime-dimension}
Let $p\ge5$ be prime and $d=p$. If the cubic congruences for a
unit pair $(u,v)$ hold through height two, then
\[
             u\equiv-\tfrac12\pmod p,\qquad
             q_p(2):=\frac{2^{p-1}-1}{p}\equiv2\pmod p .
\]
At height two only the two diagonal tests are needed in addition
to the first-height conditions.
\end{theorem}

\begin{proof}
Write $f=q_p(2)$, $D=p-1$, and $a=(p-1)/2$.
Theorem~\ref{th:large-first} and Wilson's theorem give
$u\equiv D!/2\equiv a\bmod p$. Put $Y=u^p$, $V=A_p(u)-p!$
and $g=2(2-f)$. Then $v=V+p^3s$ for some $s\in\Zp$.
We first treat $V$ itself. Our two differences are
\[
       D_m=A_{mp^2}(u)-A_{mp}(V),\qquad m=1,2.
\]

\emph{Step 1. Uniform comparison of complete blocks.}
Set $c=(p-1)!$ and
\[
 E(b)=\prod_{i=1}^{p-1}(1+pb/i),\qquad R(x)=\prod_{0\le b<x}E(b).
\]
The coefficients of $b^j$ in $E$ are divisible by $p^j$.
For $1\le j<p-1$ there is one more factor of $p$, since
$\prod_i(1+b/i)=1-b^{p-1}$ over $\mathbb F_p$.
In addition $E(-1)=1$ by reflection, so its linear coefficient
is divisible by $p^3$. It follows that for some $\rho\in\Zp$,
\[
 E(b)\equiv1+p^3\rho b(b+1)\pmod{p^4},\qquad
 R(x)\equiv1+p^3\rho(x^3-x)/3\pmod{p^4}.
\]
Here the first congruence holds coefficientwise and the second
uses $\sum_{b=0}^{x-1}b(b+1)=(x^3-x)/3$.
Stripping the multiples of $p$ in $(px)!$ leaves $c^xR(x)$.
Consequently
\[
 \Omega_{m,t}:=\frac{A(mp^2,pt)}{A(mp,t)}
  =\frac{R(mp+Dt)}{R(mp-t)R(t)^p}\equiv1\pmod{p^4}
        \qquad(0\le t\le mp).
\]
Indeed $mp+Dt$ and $mp-t$ differ by $pt$.
The same calculation at the lower scale gives
$A(p,p)/p!=R(p)/R(1)^p\equiv1\bmod p^4$.
We also need $\Omega_{2,1}\equiv\Omega_{1,1}\bmod p^5$.
For $t=1$ the quotient is the product of the $p$ blocks starting
at $mp-1$, since $R(1)=1$. In the shift by $p$,
$E(b+p)-E(b)\equiv p^4\rho(2b+1)\bmod p^5$ by the coefficientwise
congruence. The sum of $2b+1$ over $p$ consecutive indices vanishes
modulo $p$, proving the assertion. Finally for $p\mid t$ the full
multinomial comparison gives $\Omega_{m,t}\equiv1\bmod p^6$
by Lemma~5.1\,\cite{P04}.

\emph{Step 2. A partial block with small last digit.}
Set $n=mp-t$ and $b=mp+Dt=n+pt$. Relative to the term at $pt$,
the upper term at $pt+j$, $1\le j<p$, including its weight,
has ratio
\[
 L_j(n,t)=u^{-j}
 \frac{\prod_{i=0}^{j-1}(pn-i)\prod_{i=1}^{Dj}(pb+i)}
      {\prod_{i=1}^{j}(pt+i)^p}.
\]
If $n=0$ these ratios are zero, as required at the endpoint.
Each $L_j$ is $p^j n$ times an integral restricted series, since $1,\ldots,Dj$
contains $j-1$ multiples of $p$. Write $h=c/u$, so $h\equiv2\bmod p$.
The first three ratios, modulo $p^4n$ coefficientwise, are
\begin{align*}
 L_1&\equiv pnh(1-p^2t),\\
 L_2&\equiv\tfrac12 p^2 h^2 n\big(n+1+p(t+(n+1)(2-f))\big),\\
 L_3&\equiv\tfrac16 p^3 h^3 n(n+1)(n+2).
\end{align*}
To read the coefficientwise congruences, expand the unit
denominators as convergent series in $pt$.
For the first formula use $E(b)\equiv1\bmod p^3$ and
$(1+pt)^{-p}\equiv1-p^2t\bmod p^3$.
For the second, the numerator block ending at $2p-2$ has
one multiple $p(b+1)$, a full block of units and a block
ending at $p-2$. Their constant unit product is $c^2/(p-1)$.
The short block has relative factor
$1+p(b+1)$ modulo $p^2$ because $H_{p-2}\equiv1\bmod p$.
The remaining first-order factors after extracting
$p^2 h^2 n(b+1)/2$ are
\[
 (1-pn)(1+p)(1+p(b+1))(1-pf)
                      \equiv 1+p(2-f)\pmod{p^2}.
\]
Here $1+p$ comes from $(1-p)^{-1}$ and $1-pf$ from
$2^{1-p}$. The terms involving $pt$ in the denominator contribute
only at order two. For $j=3$ the two multiples are $p(b+1)$
and $p(b+2)$. The unit product is $c^3/((p-1)(p-2))$ modulo $p$,
the falling product divided by $pn$ reduces to $2$ and
$(3!)^p\equiv6\bmod p$. These give the third formula.

\emph{Step 3. Cancellation of the first two orders.}
Put $r=V/Y-1$. The same expansion at $n=1,t=0$ accounts for
the indices $1,\ldots,p-1$ in $A_p(u)$, and Step 1 makes the
remaining endpoint error a multiple of $p^5$. Therefore
\[
 r\equiv ph+p^2 h^2+p^3\big(h^2(2-f)+h^3\big)\pmod{p^4}.
\]
In $1+\sum_j L_j-(1+r)^n$ the terms of orders one and two
cancel. The cubic terms involving $h^3$ cancel as well, because
$n+2\binom n2+\binom n3=n(n+1)(n+2)/6$.
After extracting $p^3 n$ the remaining expression is
\[
   (h^2/2-h)t+(h^2/2)(2-f)(n-1)\equiv g(n-1)\pmod p.
\]
Thus for a polynomial $J$ over $\Zp$ independent of $m$,
\begin{equation}\label{eq:aff-small-block}
 1+\sum_{j=1}^{p-1}L_j(n,t)-(1+r)^n
 \equiv p^3g n(n-1)+p^4nJ(n,t)\pmod{p^5n}.
\end{equation}
This means an identity after division by $n$ for nonzero $n$,
and both sides are zero at $n=0$. To justify the polynomial
remainder, expand the unit denominators one order further.
For $(1+r)^n$ the coefficient of
$n(n-1)\cdots(n-j+1)$ is $r^j/j!$. Its valuation is at least
$j-\vp(j!)$, which is at least five for $j\ge6$ and at least
four for $j=5$. This also covers $p=5$ without discarding its
fifth term prematurely.

\emph{Step 4. The two diagonal differences.}
For $m=1,2$ we claim that with a common $K\in\Zp$,
\begin{equation}\label{eq:aff-prime-diff}
 \frac{D_m}{p^4mY^{mp}}\equiv 3g+p(K+10gm)\pmod {p^2}.
\end{equation}
Indeed after removing $Y^{mp}$ the block at $t$ contributes
\[
 A(mp,t)Y^{-t}\left(
    1+\sum_j L_j(n,t)-(1+r)^n+
                   (\Omega_{m,t}-1)(1+\sum_j L_j(n,t))\right).
\]
For $p\nmid t$, writing $t=ip+j$ with $1\le j<p$ gives
$\vp(A(mp,t))\ge 1+j-1=j$ from the first binomial and the
first carry in $U(t)$. For $t=p+2$ there is a second carry
since $(p-1)+1=p$. The only indices to retain modulo $p^6$
are consequently $0,1,2,p,p+1$ in their ranges. The endpoint
$t=mp$ contributes zero to this precision. The needed lower
coefficients are
\begin{align*}
 A(mp,1)&\equiv mpc\pmod{p^4},&
 A(mp,2)&\equiv p^2m(m+1)/2\pmod{p^3},\\
 A(2p,p)&\equiv-p\pmod{p^2},&
 A(2p,p+1)&\equiv p^2\pmod{p^3}.
\end{align*}
The first is $mpcE(m)$. The second follows from
$\binom{mp}2/p\equiv-m/2$, $U(2)/p\equiv-1$ and
$\binom{mp+2D}{2D}\equiv m+1\bmod p$.
The third reduces by scale comparison to $A(2,1)=(p+1)!$.
The last follows by multiplying the third by
$p\prod_{j=1}^{D}((D+2)p+j)/(p+1)^{D+1}\equiv-p\bmod p^2$.

For clarity, the following list gives the contributions after
division by $p^4m$. The symbols $K_0,K_1$ are independent of $m$.
\[
\begin{array}{cl}
\toprule
t&\text{contribution modulo }p^2\\
\midrule
0&-g+p(K_0+mg)\\
1&4g+p(K_1-6mg)\\
2&12pg(m+1)\\
p&-pg(m-1)\\
p+1&4pg(m-1)\\
\bottomrule
\end{array}
\]
For $t=0$, substitute $n=mp$ in~\eqref{eq:aff-small-block},
giving $K_0=J(0,0)$ modulo $p$.
For $t=1$ use $n(n-1)\equiv2-3mp\bmod p^2$ and $c/Y\equiv2\bmod p$.
The first correction of $c/Y$, the value $J(-1,1)$, and the
correction from $\Omega_{m,1}$ are independent of $m$ to the
precision used, by Step 1. At $t=2$ the factors are
$(m+1)/2$, $Y^{-2}\equiv4$ and $n(n-1)\equiv6$.
For the last two rows only $m=2$ contributes. Here
$Y^{-p}\equiv-2$, $Y^{-p-1}\equiv4$, and the two blocks in
\eqref{eq:aff-small-block} start with $-p^4g$ and $2p^3g$
respectively. Adding the rows proves~\eqref{eq:aff-prime-diff}.

\emph{Step 5. Eliminating the adjustable digit.}
Write $C_0=(p+1)!/2$. Since
$Y^p\equiv(-1/2)^p\equiv-1/2+pf/2\bmod p^2$ and
$C_0\equiv-p/2\bmod p^2$, we obtain
\[
 x=D_1/p^4\equiv-3g/2,\qquad
 z=\frac{D_2/2-(a+C_0)D_1}{p^5}
       \equiv(f/2)x+10g/4\pmod p .
\]
To change $V$ to $V+p^3s$ let
$L_m=V^{1-mp}A'_{mp}(V)/(mp)$. The same lower coefficients give
\[
 L_m\equiv 1-c/V+
 p\left(mc/V-(m+1)V^{-2}
             -\frac{m-1}{2}(V^{-p}+V^{-p-1})\right)\pmod{p^2}.
\]
Indeed differentiation multiplies the term at $t$ by
$(mp-t)/(mp)$ after the indicated normalization.
The term at $t=1$ gives $(mp-1)c/V$, that at $2$ gives
$-p(m+1)V^{-2}$, and those at $p,p+1$ give the last two terms.
The omitted coefficients have valuation at least three before
division by $p$. Thus $L_1\equiv-1\bmod p$ and
$L_2-L_1\equiv p(2-4-1)=-3p\bmod p^2$.
The quadratic and higher terms in the change of $V$ vanish
modulo $p^6$. The digit $x$ becomes $x+s$, and the digit $z$
becomes
\[
 z-s V^{p-1}
 \frac{V^p(L_2-L_1)+(V^p-a-C_0)L_1}{p}
             \equiv z+s(f-3)/2\pmod p ,
\]
using $V^p\equiv Y^p\bmod p^2$. Height two forces both digits
to vanish. Eliminating $s$ gives
\[
 0\equiv z-(f-3)x/2=3x/2+10g/4
        \equiv g/4=(2-f)/2\pmod p .
\]
This proves the necessary condition.
\end{proof}

\begin{corollary}\label{cor:prime-converse}
For $d=p\ge5$ prime, there exists a unit pair $(u,v)$ passing
the cubic tests through height two in all directions if and only if
$q_p(2)\equiv2\bmod p$. This equivalence allows the lower parameter
to change. It does not impose $v=u$ or assert a third-height lift.
\end{corollary}
\begin{proof}
Only sufficiency remains. Take $a=(p-1)/2$. In the computation
of Theorem~\ref{th:large-first} keep the parameter as an indeterminate
$X$ before reducing its powers at the point $a$. The corresponding
polynomials in $\mathbb F_p[X]$ for $P,Q,B_*,E_*$ are
\[
 P_0=Q_0=-X^{p-1},\qquad
 B_0=X^{p-1}+\tfrac12X^{p-2},\qquad
 E_0=X^p Q_0-P_0^2/2 .
\]
Indeed only the first index contributes to $P_0,Q_0$ and
$H_{p-1}-H_1\equiv-1$. The second coefficient in $B_0$ is
$-U(2)/(2p)\equiv1/2$. Both $B_0$ and $E_0$ vanish at $a$.
Thus $u=a+pt$, $v=V(u)$ passes height one for every $t$.
By the preceding theorem's calculation, the first and third
coordinates of $\mathcal D(R_1)$ vanish for all these choices.

We compute the slope of the second coordinate. Put
$Z(X)=\mathcal C F_X-F_{V(X)}$. Coefficientwise in $X$ we have
\[
 y(Z(X))\equiv p^2B_0(X),\qquad
 w(Z(X))\equiv p^2(X^pB_0(X)+E_0(X))\pmod{p^3}.
\]
Indeed in~\eqref{eq:replace-y} the weights are $X^{p-j}$.
In the calculation of $\Delta W$ they are $X^{2p-j}$ for
$1\le j<p$, and the scalar difference is
$-(X^p-V(X))^2/2$. The coefficient $C_0(D+1)$ vanishes modulo
$p$, and $\beta_p/2\equiv1\bmod p^3$. These polynomial
congruences may therefore be differentiated. We get
\[
 B_0'(a)=-2,\qquad E_0'(a)=-1,\qquad
 a^p B_0'(a)+E_0'(a)=0
 \quad\text{in }\mathbb F_p.
\]
The element $L_{a,V(a)}=Z'(a)/p^2$ of~\eqref{eq:aff-shift}
lies in $\mathcal H_3$ by the two divisions in
\eqref{eq:aff-rank-one}. Its first coefficient is zero. In the
numerator over $Q_{V(a)}^3$ modulo $p$ this leaves only $MS$
and $M^2$ by symmetry and vanishing on faces. The former gives
$y=1/2$ and $w=dC_0/2\equiv0\bmod p$, and the latter gives
$y=0$, $w=1/2$. Consequently, writing $v_0=V(a)$,
\[
 L_{a,v_0}\equiv-4 MS/Q_{v_0}^3\pmod{p\mathcal E}.
\]
The modulus here follows by dividing the difference once from
$\mathcal H_3$ into $\mathcal H_4$.

Finally let $\theta=\sum_i x_i\partial_{x_i}$. We have
\[
 MS/Q_{v_0}^3=(\theta G_{v_0}-dG_{v_0})/2-dv_0J_{v_0},
 \qquad \mathcal C\theta=p\theta\mathcal C .
\]
The terms multiplied by $d$ contribute zero to the second
digit since $d=p$. Also
$\mathcal C G_{v_0}\equiv pH G_{v_0}\bmod p^2$ by
\eqref{eq:aff-rank-one}, where $H=-1$ by direct substitution.
Since $(y-\ell)(\theta G_{v_0})=(d+1)-d=1$, the second
coordinate of $\mathcal D(L_{a,v_0})$ is $-4H/2=2$.
By~\eqref{eq:aff-shift} exactly one $t\bmod p$ kills that
coordinate. Proposition~\ref{prop:aff-second} supplies the final
digit of the lower parameter, completing the lift.
\end{proof}

\subsection{A Wilson quotient and the third height in prime dimension}
\label{sec:prime3}

The exceptional prime dimensions in the preceding table can be
tested without carrying out a lift. We use integer Fermat quotients
before reduction, since a second digit of one of them enters.
Throughout this subsection $d=p\ge7$. Define
\[
 c=(p-1)!,\quad W_p=\frac{c+1}{p},\quad
 f=\frac{2^{p-1}-1}{p},\quad f_3=\frac{3^{p-1}-1}{p},\quad
 \rho=\frac{\binom{2p}{p}/2-1}{2p^3}.
\]
The block computation in Theorem~\ref{th:prime-dimension} shows
$\rho\in\Zp$, since $E(1)=\binom{2p}p/2$. Whenever $f\equiv2\bmod p$
put
\begin{equation}\label{eq:p3test}
 F=\frac{f-2}{p},\qquad
 \Xi_p=f_3-\frac{F}{2}-\frac{3\rho}{2}-\frac{13}{3}\pmod p .
\end{equation}

\begin{theorem}\label{th:p3test}
The following statements concern all directions.
\begin{enumerate}
\item If a unit pair passes the cubic congruences through height
two, then $f\equiv2\bmod p$ and
\[
 u\equiv-\frac12+p\left(\frac{W_p}{2}-\frac{11}{12}\right),
 \qquad v\equiv-\frac12\pmod {p^2}.
\]
For $f\equiv2\bmod p$, every $u$ in the indicated class has a
partner passing through height two.
\item An unchanged unit pair $(u,u)$ exists through height two if
and only if $f\equiv2$ and $6W_p\equiv11\bmod p$.
\item A unit pair, allowing $v$ to change, exists through height
three if and only if $f\equiv2$ and $\Xi_p\equiv0\bmod p$.
\end{enumerate}
\end{theorem}

We prove the theorem by grouping the diagonal sum into blocks
twice. At each grouping only a small number of derivatives of the
preceding error are required. All power series used below are
restricted over $\Zp$, meaning that their coefficients tend to
zero $p$-adically as total degree tends to infinity. Congruences
of such series are coefficientwise.

\begin{proof}
\emph{Step 1. Choice of the lower parameter.}
By Theorem~\ref{th:prime-dimension} we may assume
$f\equiv2\bmod p$ and $u\equiv a=(p-1)/2\bmod p$.
Put $Y=u^p$, $V=A_p(u)-p!$, $h=c/u$ and $h_1=(h-2)/p$.
For every pair passing through height two we have
\begin{equation}\label{eq:p3partner}
             v\equiv V\pmod {p^4}.
\end{equation}
Indeed write $v=V+p^3s$ as above. In Step 5 of the proof of
Theorem~\ref{th:prime-dimension}, $g\equiv0\bmod p$ makes the
first digit $x$ zero at $V$, so $x+s=0$ forces $p\mid s$.

The same congruence \eqref{eq:p3partner} holds for $v=\sigma(u)$
for every $u$ on this disc. In the notation of
\eqref{eq:cg-matrix} we have $H=-1$, $y=0$ and $s=(-2,0)^{\rm t}$
over $\mathbb F_p$. The last equality follows from
$B_1=-2$, $\widehat P(a)=-1$ and $Da=1/2$.
Theorem~\ref{th:cg-digits} gives height one.
Then \eqref{eq:cg-saturate} gives $G_2\in p\mathcal E$,
so the first digit $x$ at height two is zero, as required.
Also
\[
 Y\equiv(-1/2)^p\equiv-1/2+p\pmod{p^2},\qquad
 V\equiv Y-p\equiv-1/2\pmod{p^2}.
\]

\emph{Step 2. The transfer between successive scales.}
For any unit $z$ set $h_z=c/z$. For nonnegative $n,t$ put
$b=n+pt$, and write
\[
 \Omega(n,t)=\frac{R(n+pt)}{R(n)R(t)^p}.
\]
Here $R$ denotes the product of the blocks $E$ of
Theorem~\ref{th:prime-dimension}. Define $L_0^z=1$ and
\begin{align}
 L_j^z(n,t)
  &=\frac{p^j h_z^j n}{j!}\prod_{i=1}^{j-1}(b+i)\,U_j(n,t),
       \qquad 1\le j<p,\label{eq:p3L}\\
 U_j(n,t)
  &=(j!)^{1-p}
   \prod_{i=1}^{j-1}\frac{1-pn/i}{1-p(b+j)/i}
   \prod_{i=0}^{j-1}E(b+i)
   \prod_{i=1}^j(1+pt/i)^{-p}.\notag
\end{align}
To see this directly, the denominator of the ratio at $pt+j$
relative to $pt$ contains $\prod_{i=1}^j(pt+i)^p$.
The rising product from $pb+1$ through $pb+(p-1)j$ is the
product of $j$ blocks of units and $j-1$ multiples of $p$, with
the last $j-1$ units $p(b+j)-i$ omitted. The signs and factors
$i$ in these omitted units cancel those from the falling product
$\prod_{i=0}^{j-1}(pn-i)$. This gives \eqref{eq:p3L}.

For a restricted series $J$ in two variables write
\[
 (\mathcal U_zJ)(n,t)=
 \Omega(n,t)\sum_{j=0}^{p-1}L_j^z(n,t)\,J(pn-j,pt+j).
\]
For a nonnegative integer $x$ put
\[
 \mathcal B_z(J;x)=\sum_{t=0}^x A(x,t)z^{x-t}J(x-t,t).
\]
Splitting the index in the sum on the left as $pt+j$ gives
\begin{equation}\label{eq:p3transfer}
 \mathcal B_z(J;px)=\mathcal B_{z^p}(\mathcal U_zJ;x).
\end{equation}
Indeed the full-block quotient is exactly $\Omega(x-t,t)$.
At $t=x$ the factors $L_j^z$ vanish for $j>0$.

For later coefficientwise expansions let $\Lambda(x)=\log R(x)$.
It extends to an odd restricted series and satisfies
\[
 \Lambda(x)\equiv p^3\rho(x^3-x)/3\pmod{p^4},
 \qquad
 \Omega(n,t)\equiv1+p^4\rho(n^2t-t^3/3)\pmod{p^5}.
\]
For the first assertion sum the expansion
\[
 \log E(b)=\sum_{k\ge1}\frac{(-1)^{k-1}p^k}{k}
                        \left(\sum_{i=1}^{p-1}i^{-k}\right)b^k
\]
using the polynomial $\sum_{b=0}^{x-1} b^k$ of denominator
dividing $(k+1)!$. This denominator bound follows by expressing
$b^k$ in the basis of falling factorials and summing binomials.
The resulting coefficient valuations are at least
$k-\vp(k)-\vp((k+1)!)$, tending to infinity and at least four
for $k\ge4$ when $p\ge7$. For $4\le k\le7$ this last bound
follows directly, and for $k\ge8$ use
$\vp(k)\le(k-1)/6$ and $\vp((k+1)!)\le(k+1)/6$.
For $k\le3$ use the block congruence in Step 1 of
Theorem~\ref{th:prime-dimension}. The identity $E(-b-1)=E(b)$
gives oddness by summing at negative integers and then using
continuity. Now
\[
 \log\Omega(n,t)=\Lambda(n+pt)-\Lambda(n)-p\Lambda(t).
\]
Substitution proves the claimed congruence. In particular
$\Omega(0,t)-1$ has no term of degree below three, since the
linear terms of $\Lambda(pt)-p\Lambda(t)$ cancel.

\emph{Step 3. The fourth-order initial error.}
For any $v$ satisfying \eqref{eq:p3partner} define
\[
 p^4 J(n,t)=\Omega(n,t)\sum_{j=0}^{p-1} L_j^u(n,t)-(v/Y)^n .
\]
We show that $J$ is integral and determine all of its coefficients
modulo $p$ except the linear coefficient of $n$. Put
$R_3=5/2-f_3$. Then
\begin{equation}\label{eq:p3form}
 \begin{aligned}
 J(n,t)&\equiv \alpha n^3+\beta n^2+\xi n+\delta n^2t
          +\eta nt+nt^2-\rho t^3/3\pmod p,\\
 \alpha&=2\rho+4+4R_3/3,\qquad
 \beta=2\rho+12-2F+4R_3,\\
 \delta&=\rho+5/3,\qquad \eta=h_1+3 .
 \end{aligned}
\end{equation}
In particular $J(0,t)$ is divisible by $t^3$ over $\Zp$.
To verify the expansion, set $P_j=(ph)^j\binom{n+j-1}j$.
The congruence $v/Y\equiv(1-ph)^{-1}\bmod p^4$ follows from
Step 3 of Theorem~\ref{th:prime-dimension} and $f\equiv2\bmod p$.
Thus $(v/Y)^n$ differs from $\sum_{j=0}^4 P_j$ modulo $p^5$
by $p^4$ times a multiple of $n$. Indeed exponentiating the
ratio adds only a linear correction to this order, and terms
$j\ge5$ in the negative binomial expansion have valuation at
least $j-\vp(j!)\ge5$.

For $j=1,\ldots,4$ formula \eqref{eq:p3L} gives, modulo $p^5$,
\begin{align*}
 L_1^u-P_1&\equiv-p^3 hnt+
     p^4\big(nt^2+2\rho n^2(n+1)\big),\\
 L_2^u-P_2&\equiv p^3 h^2nt/2+
     2p^4 n(n+1)(2n+4-F-t/2),\\
 L_3^u-P_3&\equiv \tfrac43 p^4 n
       \big(t(2n+3)+R_3(n+1)(n+2)\big),\\
 L_4^u-P_4&\equiv0 .
\end{align*}
For the first line expand $(1+pt)^{-p}$ through degree three in
$p$. For the second line the unit product is
\[
 U_2\equiv
 \frac{1+2p+p^2(t+2n+4)}{1+2p+p^2F}
                (1-3p^2t/2)
 \equiv 1+p^2(2n+4-F-t/2)\pmod{p^3}.
\]
Here the numerator comes from $(1-pn)/(1-p(b+2))$.
In the third line the two short fractions have product
$1+9p/2\bmod p^2$, and $(3!)^{1-p}$ contributes
$1-p(2+f_3)\bmod p^2$. The fourth uses $U_4\equiv1\bmod p$.
All higher $L_j^u$ vanish to this precision.
Finally $p^3(h^2/2-h)\equiv p^4 h_1\bmod p^5$.
Adding the correction from $\Omega$ gives \eqref{eq:p3form}.

\emph{Step 4. The mixed coefficient at height two.}
We compute $\Delta Y-\Delta X$ with the normalizations of
\eqref{eq:three-expansions} and $N=p^2$. Set $x=p$ and $n=x-t$
for $0\le t\le x$. Relative to the diagonal comparison, the mixed
coefficient changes the complete-block quotient by
\[
 \frac{\Omega^*}{\Omega}=
 \frac{R(b+x)R(t)}{R(b)R(t+x)}\,\frac{R(x)^2}{R(2x)}.
\]
Indeed in $B(px,pt)$ the factorial arguments for the total and
one part increase from $pb,pt$ to $p(b+x),p(t+x)$, and the
last ratio is the normalization for the central binomial.
For the partial blocks let $L_j^*$ be \eqref{eq:p3L} with
$b$ replaced by $b+x$ and multiplied by
$\prod_{i=1}^j(1+px/(pt+i))^{-1}$. These are precisely the
changes to the rising product and the one shifted part.

For all $t$ the ratio $\Omega^*/\Omega$ is $1$ modulo $p^5$.
In fact the terms of order four in its logarithm are
$p^3 x\rho(b^2-t^2)$, which vanish since $b\equiv-t\bmod p$.
For $t=0$ the ratio is exactly one. Using $x=p$, the partial
block changes satisfy
\begin{align*}
 \frac{L_1^*-L_1^u}{p^2xn}
   &\equiv-h(1-pt),\\
 \frac{L_2^*-L_2^u}{p^2xn}
   &\equiv\frac{h^2}{2}\big(1-p(n+1)/2\big),\\
 \frac{L_3^*-L_3^u}{p^2xn}
   &\equiv\frac{4p}{3}(2n+3)\pmod{p^2}.
\end{align*}
The quotients are formed before substitution for $n$. In the
first line the full block $E$ changes by a multiple of $p^3x$,
and the shifted denominator gives $-px/(1+pt+px)$. In the
second line $b+1$ increases by $x$ and the unit factor changes
by the relative amount $px(1-1-1/2)=-px/2$ modulo $p^2x$.
The $1$ comes from the new denominator $1-p(b+x+2)$ and
$-1-1/2$ from the shifted part. In the third line only the change
of $(b+1)(b+2)$ matters. For $j\ge4$ each change belongs to
$p^jxn\Zp$. Hence
\[
 \sum_{j=1}^{p-1}(L_j^*-L_j^u)
  \equiv p^3xn(h_1+2t+3+5n/3)
  \equiv p^4n(h_1+3+t/3)\pmod{p^5n}.
\]

The difference of the two block sums, divided by $Y^p$, has
one term from replacing $A(p,t)$ by $B(p,t)$ in the product
with $p^4J(n,t)$, and one from changing the blocks themselves.
The former vanishes modulo $p^6$. At $t=0$ the coefficients
agree. At $t=1$, $B(p,1)/A(p,1)\equiv1\bmod p$ by
\eqref{eq:Rkernel}. At $2\le t<p$ both coefficients have
valuation at least $t$ by the first carry in $U(t)$ and the
factor $\binom pt$. At $t=p$ use $J(0,p)\in p^3\Zp$.
In the latter sum the change of the complete blocks is negligible
since $p\mid B(p,t)$ for $1\le t\le p$, including
$A(p,p)\equiv p!\bmod p^2$. The partial changes leave just
$t=0,1$, with $B(p,1)/(pY)\equiv2\bmod p$. This gives
\begin{equation}\label{eq:p3mixed}
 \frac{\Delta Y-\Delta X}{p^5Y^p}
 \equiv(h_1+3)-2(h_1+3+1/3)=-h_1-11/3\pmod p .
\end{equation}

Necessity follows. For sufficiency use $v=\sigma(u)$.
The first digit in \eqref{eq:aff-digits} is zero by Step 1,
and the third is zero by Step 5 of
Theorem~\ref{th:prime-dimension}, since $g\equiv s\equiv0\bmod p$
there. If $h_1=-11/3\bmod p$ the second digit also vanishes by
\eqref{eq:p3mixed}. The raw mixed coefficient and the normalized
one agree for this test by \eqref{eq:aff-eval}. Thus
$\pi G_2(u)\equiv0\bmod p^2$ and Theorem~\ref{th:cg-digits}
gives height two. Writing $u=-1/2+pL$ gives
\[
 h=\frac{-1+pW_p}{-1/2+pL}
    \equiv 2+p(4L-2W_p)\pmod{p^2},
\]
proving the first assertion. For an unchanged pair $L\equiv0$
is necessary by Step 1, giving $6W_p\equiv11$. Conversely the
fixed point of $\sigma$ exists by Theorem~\ref{th:transition}
and has $L\equiv0$ by Step 1. This proves the second assertion.

\emph{Step 5. Two iterations on the diagonal.}
For any restricted series $J_0$ with $J_0(0,t)$ divisible by
$t^3$ and $h_z\equiv2\bmod p$, define its coefficients
$J_{ij}=[n^it^j]J_0$ and put $P=(-1,1)$, $Q=(-2,2)$.
Expanding \eqref{eq:p3L} gives
\begin{align}
 \mathcal U_zJ_0
  &\equiv p n K_z(J_0)+p^2(n^2 \mathscr A(J_0)+nt \mathscr B(J_0))
                      \pmod{p^3},\label{eq:p3iter}\\
 K_z(J_0)&=J_{10}+h_zJ_0(P)+p h_z^2 J_0(Q)/2,\notag\\
 \mathscr A(J_0)&=J_{20}+2\partial_n J_0(P)+2J_0(Q),\notag\\
 \mathscr B(J_0)&=J_{11}+2\partial_t J_0(P).\notag
\end{align}
Indeed $j=0$ gives the Taylor expansion at the origin.
At $j=1$ the multiplier is $pnh_z\bmod p^3$ and the argument
is $P+p(n,t)$. At $j=2$ only the value at $Q$ is needed,
with multiplier $p^2 h_z^2 n(n+1)/2$. The higher terms
vanish. Also $(\mathcal U_zJ_0)(0,t)=\Omega(0,t)J_0(0,pt)$.

Assume now that the pair passes height two.
Write $D_{r,m}=A_{mp^r}(u)-A_{mp^{r-1}}(v)$.
By \eqref{eq:p3transfer},
\[
 D_{2,1}=p^4\mathcal B_{Y^p}(\mathcal U_Y J;1).
\]
The endpoint gives zero modulo $p^6$ since
$(\mathcal U_YJ)(0,1)\in p^3\Zp$.
Consequently $K_Y(J)\equiv0\bmod p$. Set
\[
 J_2=p^{-2}\mathcal U_YJ,\quad
 A_*=\mathscr A(J),\quad B_*=\mathscr B(J),\quad L_*=K_Y(J)/p.
\]
Then $J_2$ is integral by \eqref{eq:p3iter},
$J_2(0,t)$ is divisible by $t^3$, and
$J_2\equiv A_* n^2+B_*nt+L_*n\bmod p$.

Apply \eqref{eq:p3iter} to $J_2$ with $z=Y^p$.
Write $K'=K_{Y^p}(J_2)$, $A'=\mathscr A(J_2)$, $B'=\mathscr B(J_2)$,
using the functionals in that equation. Substitution gives
\[
 K'\equiv2A_*-2B_*-L_*,\qquad
 A'\equiv5A_*-6B_*-2L_*\pmod p .
\]
For example $J_2(Q)\equiv4A_*-4B_*-2L_*$ and
$\partial_n J_2(P)\equiv-2A_*+B_*+L_*$.
Put $Z=Y^{p^2}$. Then $D_{3,m}=p^6\mathcal B_Z(\mathcal U_{Y^p}J_2;m)$
for $m=1,2$. The endpoint vanishes modulo $p^9$, and the only
interior term occurs at $m=2$, $t=1$, with
$A(2,1)=(p+1)!\equiv-p\bmod p^2$. Hence
\[
 \frac{D_{3,1}}{p^7}\equiv Z(K'+pA'),\qquad
 \frac{D_{3,2}}{2p^7}\equiv Z^2(K'+2pA')-\frac p2 ZK'
                       \pmod{p^2}.
\]
Since $Z\equiv-1/2+p$ and $a+C_0\equiv-1/2\bmod p^2$,
we obtain
\begin{equation}\label{eq:p3last}
 \frac{D_{3,2}/2-(a+C_0)D_{3,1}}{p^8}
       +\frac{D_{3,1}}{2p^7}
   \equiv \frac{A'-2K'}4
   \equiv \frac{A_*-2B_*}4\pmod p .
\end{equation}

\emph{Step 6. Removal of the undetermined coefficients.}
From \eqref{eq:p3form} and \eqref{eq:p3iter} one gets
\begin{align*}
 K_Y(J)&\equiv-2\alpha+2\beta-\xi+2\delta-2\eta-2\rho/3-2,\\
 A_*&\equiv-10\alpha+5\beta-2\xi+12\delta-6\eta-16\rho/3-14,\\
 B_*&\equiv2\delta-\eta-2\rho-4\pmod p.
\end{align*}
Subtract twice the first row, which is zero, from the second
minus twice the third. This removes $\xi,\eta$ and gives
\begin{align*}
 A_*-2B_*&\equiv-6\alpha+\beta+4\delta-2\\
          &\equiv-2F-4R_3-6\rho-22/3
           \equiv4\Xi_p\pmod p .
\end{align*}
Both differences in \eqref{eq:p3last} vanish modulo $p^9$
for a pair passing height three. This proves necessity.

Conversely take $u$ from the first assertion and $v=\sigma(u)$.
We have $G_3(u)\in p^2\mathcal E$ by the saturation argument
of Theorem~\ref{th:cg-digits}, hence $D_{3,1}\in p^8\Zp$.
As $d=p$, the second coordinate of $p^{-2}\pi G_3(u)$ reduces
to the first term of \eqref{eq:p3last}, the correction involving
$d$ being zero modulo $p$. This coordinate is therefore $\Xi_p$.
Finally the slope of the next digit in \eqref{eq:cg-digit} is
$T^2s=(-2,0)^{\rm t}$, since $H=-1$ and $s=(-2,0)^{\rm t}$.
If $\Xi_p=0$, exactly one digit of $u+p^2 i$ kills the first
coordinate while leaving the second unchanged. Taking the lower
parameter to be $\sigma(u+p^2i)$ completes the proof.
\end{proof}

\begin{corollary}\label{cor:prime100m}
For $d=p$ and $5\le p<2^{32}$ prime the cubic pairs through
height three are exactly $p\Zp\times p^3\Zp$.
\end{corollary}
\begin{proof}
The case $p=5$ was treated in Section~\ref{sec:cubic-graph}.
We give the two ways of verifying the enlarged range.
The first program sieves the odd numbers in intervals of length
$2^{20}$. For each odd prime $q<2^{16}$ it crosses out the odd
multiples in the interval beginning at or above $q^2$.
Every odd composite below $2^{32}$ has a least factor in this
list. The resulting $203\,280\,218$ primes from seven onwards
are each tested by binary exponentiation modulo $p^2$ with
unsigned $128$-bit products. This precision suffices since
$(p^2-1)^2<2^{128}$.

The second program on the GPU tests every odd integer $n$
with $7\le n<2^{32}$, including the composites. Set $R=2^{64}$
and $M=n^2$. Because $M$ is odd, $w=-M^{-1}\bmod R$ exists.
Starting with $a=1$, the step $a\gets a(2-Ma)$ squares
$1-Ma$. Six steps modulo $R$ give the inverse, which is then
negated. Represent $x$ by $xR\bmod M$. To multiply two
representatives $u,v$ put
\[
             j=uvw\bmod R,\qquad b=(uv+jM)/R .
\]
The numerator is divisible by $R$, $b\equiv uv/R\bmod M$
and $0\le b<2M$ since $uv<M^2<RM$. In forming $b$, the two
low words of $uv$ and $jM$ sum to zero or $R$. The carry is
one exactly when the low word of $uv$ is nonzero. If the two
high words including this carry would sum to at least $M$,
subtract the complement of the second summand from the first.
This performs the final correction even if the uncorrected
sum would exceed the word size. Start at $R\bmod M$ and read
the bits of $n-1$ from left to right. Square at every bit and
double at a set bit. A last multiplication by the ordinary
integer one returns $2^{n-1}\bmod M$.

Among $2\,147\,483\,645$ odd inputs exactly the four primes in
the table satisfy $2^{n-1}\equiv1+2n\bmod n^2$. The independent
prime sieve gives the same list. The files \texttt{third\_cpu.cpp}
and \texttt{third\_cuda.py} reproduce these steps.
\[
\begin{array}{c|rrrrrr}
 p & W_p & F & f_3 &\rho&\Xi_p&6W_p-11\\ \hline
7&5&1&6&6&5&5\\
71&69&42&32&53&10&48\\
379&133&202&52&277&226&29\\
2659&2115&666&318&1748&904&2043
\end{array}
\]
All entries are reduced modulo $p$. The first three third-height values
also equal $Z_3+Z_1/2$ for the vectors in the earlier table.
The script \texttt{prime\_third.py} constructs the table in the
initial range through $10^8$ and compares both obstructions with
the block computations. Thus no unit pair survives. On the zero
disc Lemma~\ref{lem:zero-class} gives both necessity at the first
height and sufficiency at every height.
\end{proof}

The general equivalence does not assert
that the two conditions on $f$ and $\Xi_p$ are incompatible for
all primes.

\subsection{A power saving for exceptional dimensions}
\label{sec:sparsedim}

We now let the dimension run over a full interval, with no fixed
difference between the dimension and the prime. The main idea
is to eliminate the parameter from the first two residual
polynomials and then to study shifts of the dimension in the
resulting identity.

\begin{theorem}\label{th:sparsedim}
For every fixed $L>1$ there is a $\delta_L>0$ with the following
property. For a prime $p$, among the integers $D=d-1\ge4$ with
$p/L\le D<p$, at most $O_L(p^{1-\delta_L})$ admit any unit
pair passing the first cubic height in every direction.
The estimate allows both parameters to depend on $p,D$.
\end{theorem}

We require a short argument about rational recurrences over the
prime field. All bounds in the proof below are uniform in $p$
once the indicated numbers of variables and degrees are fixed.

\begin{lemma}\label{lem:sparseorbit}
Let $1\le a<e$ be fixed, put $R_1=1$, and on an interval of
at most $p$ successive integers $x$ let
$R_j(x)\in\mathbb F_p^\times$ for $2\le j\le e$ and
$T_j(x)\in\mathbb F_p$ for $1\le j\le a$ obey
\begin{align*}
 R_j(x+1)&=q_j(x)R_j(x),&
 q_j(x)&=\frac{j!\,x^j}{\prod_{s=0}^{j-1}(jx+s)},\\
 T_j(x+1)&=T_j(x)+b_j(x),&
 b_j(x)&=\sum_{s=0}^{j-1}\frac1{jx+s}.
\end{align*}
Assume all displayed denominators and multipliers are nonzero
on each required step. For a nonzero polynomial $P$ in the
$R_j$ ($j\ge2$) and $T_j$ of total degree at most $M$, with
coefficients in $\mathbb F_p$, the number of zeros on this
interval is $O_{a,e,M}(p^{1-\delta})$, where one may take
\[
 N=\binom{M+e-1+a}{e-1+a},\qquad
 \delta=\frac{2}{3}\,2^{-(N-1)} .
\]
\end{lemma}

\begin{proof}
Write $H=\lfloor p^{1/3}\rfloor$. For $1\le h\le H$ denote by
$Q_{j,h}$ the product of the $q_j(x+i)$ and by $B_{j,h}$ the
sum of the $b_j(x+i)$ for $0\le i<h$. These are rational
functions in the indeterminate $x$ with numerator and denominator
degrees $O_e(H)$. In particular they can be evaluated whenever
$x$ and $x+h$ belong to the interval.

\emph{Step 1. Two short shifts cannot be rational differences.}
For any fixed $C$, consider rational functions $r(x)$ of numerator
and denominator degrees $\le CH$. For all sufficiently large $p$,
uniformly for $h\le H$, neither of the identities
\begin{equation}\label{eq:sparsecob}
 \frac{r(x+h)}{r(x)}=\prod_{j=2}^e Q_{j,h}^{m_j},\qquad
 r(x+h)-r(x)=\sum_{j=1}^a c_jB_{j,h}
\end{equation}
is possible when the right-hand side has a nontrivial exponent
vector $(m_j)\in\Z^{e-1}$ or coefficient vector
$(c_j)\in\mathbb F_p^a$, respectively. In the first identity
$r$ is required to be nonzero.

For either identity choose the largest index $j$ used with a
nonzero exponent or coefficient. Put $\zeta=-1/j$ for $j>1$
and $\zeta=0$ for $j=1$. At $\zeta$ the multiplicative expression
has order $-m_j$, or the additive expression has simple-pole
coefficient $c_j/j$. In fact a pole $-s/i$ with $i<j$ cannot
equal $-1/j$ modulo integers. Nor can a different numerator
$s$ at the same denominator give that class modulo integers.
In the multiplicative case the possible zeros at integers also
lie in a different class.

The same isolation holds in $\mathbb F_p$ throughout the short
segment $\zeta+kh$, $|k|\le T$, where $T=\lceil 3CH+5\rceil$.
Indeed the other factors can have zeros or poles only at
$-s/i-l$, $0\le s<i\le e$, $0\le l<h$. A congruence
$\zeta+kh=-s/i-l$ becomes an equality of rational numbers, since
clearing denominators gives an integer of absolute value
at most $e^2(2+Th+h)<p$ for large $p$. In the distinguished
class it forces $kh=-l$, hence $k=l=0$. The segment consists
of distinct points by the same bound.

In the multiplicative case sum orders at the points
$\zeta+kh$ from $k=k_-$ to $k=k_+-1$, where $-T\le k_-<0<k_+\le T$
are chosen so that neither endpoint is a zero or a pole of $r$.
They exist since $r$ has at most $2CH$ zeros and poles in total.
On the left the sum telescopes to zero, on the right it is
$-m_j\ne0$ as an integer. In the additive case sum the coefficients
of the simple-pole terms in the Laurent expansions using endpoints
that are regular for $r$. Translation preserves those coefficients.
Again the left side telescopes to zero and the right side is
$c_j/j\ne0$. This proves both assertions.

\emph{Step 2. Strict decrease of a leading monomial.}
Allow the coefficients of $P$ to be polynomials in $x$ of degree
$\le CH$. Order all monomials of total degree at most $M$ in
the state variables by graded lexicographic order. Define
\[
 \tau_hP=P(x+h,(Q_{j,h}R_j)_j,(T_j+B_{j,h})_j).
\]
The leading monomial is unchanged by $\tau_h$, since replacing
a $T_j$ by a constant lowers the degree. Let $d_h(x)$ be the
ratio of the leading coefficients of $\tau_hP$ and $P$.
We claim that $\tau_hP-d_hP$ is nonzero unless $P$ is a
coefficient in $x$ times a single monomial in the $R_j$ alone.

Suppose $\tau_hP=d_hP$. For each exponent vector $\nu$ of
the $R_j$ occurring in $P$, let $c_\nu(x)$ be the coefficient
of the leading monomial in $T$ multiplying $R^\nu$.
Comparing these terms gives
\[
 d_h(x)=\frac{c_\nu(x+h)}{c_\nu(x)}\prod_j Q_{j,h}(x)^{\nu_j}.
\]
Two different vectors would violate the first assertion of
\eqref{eq:sparsecob} with a ratio of coefficients as $r$.
For the unique vector divide out $c_\nu(x)R^\nu$. The resulting
polynomial $G(x,T)$ satisfies
\[
             G(x+h,T+B_h)=G(x,T).
\]
If $k=\deg_T G\ge1$, all coefficients of its homogeneous part
$G_k$ are invariant under $x\mapsto x+h$ and hence constant.
Indeed a finite pole would have $p$ translates, exceeding the
degree bound. A nonconstant polynomial of degree below $p$ has
nonzero first difference for $h\ne0$. Comparing degree $k-1$
now gives
\[
 G_{k-1}(x+h,T)-G_{k-1}(x,T)
          =-\sum_j B_{j,h}\partial_{T_j}G_k(T).
\]
Since $1\le k\le M<p$, some partial derivative is nonzero.
Taking a coefficient with a nonzero derivative vector contradicts
the second assertion of \eqref{eq:sparsecob}. This proves the claim.

After clearing the denominators of $\tau_hP-d_hP$ the degree
in $x$ is still $O_{C,e,a,M}(H)$. For instance one may multiply
by the leading coefficient of $P$ and by the product of the
denominators of all $Q_{j,h},B_{j,h}$ raised to $M$.
The resulting polynomial vanishes whenever $P$ vanishes at
both states $x,x+h$, even if the original leading coefficient
vanishes there. Its leading monomial has strictly decreased,
and no new monomial of degree greater than $M$ appears.

\emph{Step 3. Counting pairs of zeros.}
Induct on the position of the leading monomial in the ordered
list of length $N$. A polynomial in the exceptional form of
Step 2 has $O_C(H)$ zeros, because every $R_j$ is nonzero.
For a polynomial outside that form let $Z$ be its number of
zeros and let $Z_h$ count pairs of zeros at distance $h$.
If the preceding positions have exponent saving $\eta$,
Step 2 gives $Z_h=O(p^{1-\eta})$ uniformly for $h\le H$.
The coefficient degree constant can be enlarged at each
induction step, since the number of steps is bounded by $N$.
Partition the interval into at most $2p/H$ blocks of length
at most $H$. Squaring the numbers of zeros in the blocks and
applying Cauchy--Schwarz gives
\[
      \frac{Z^2 H}{2p}\le Z+2\sum_{h=1}^H Z_h .
\]
Consequently $Z=O(p/H+p^{1-\eta/2})$. Starting at saving $2/3$
and halving at most $N-1$ times proves the lemma. Finitely many
small primes are covered by increasing the constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sparsedim}]
Fix $p$ large in terms of $L$. Partition the given range of $D$
according to
\[
 a=\lfloor(p-1)/D\rfloor,\qquad e=\lfloor(2p-1)/D\rfloor.
\]
There are boundedly many intervals since $1\le a\le L$ and
$e=2a$ or $2a+1$. Write $x=-D$. For $1\le j\le e$ and
$1\le i\le a$ set
\[
 R_j=(-1)^{j-1}\frac{U(j)}{j\,p^{\mathbf1_{j>a}}(D!)^j},
 \qquad T_i=H_{iD}\quad\text{in }\mathbb F_p .
\]
Here $U(j)=(Dj)!/j!^D$. The valuations are removed exactly
since $j<p$ and $jD<2p$. In particular $R_1=1$. On changing
$D$ to $D-1$ in the same interval, the ratio of the factorial
expressions is
\[
 \frac{j!D^j}{\prod_{s=0}^{j-1}(jD-s)}
       =q_j(x),
\]
and the harmonic number decreases by
$\sum_{s=0}^{i-1}(iD-s)^{-1}$, giving $b_i(x)$.
The products cross no multiple of $p$ because the two floors
are fixed at the ends of each step.

For a candidate unit use $z=D!/u$ in \eqref{eq:first-polys}.
Define
\begin{align*}
 P_0(z)&=\sum_{j=1}^a R_jz^{j-1},&
 Q_0(z)&=\sum_{j=1}^a \frac{R_j}j z^{j-1},\\
 E_0(z)&=Q_0(z)-zP_0(z)^2/2,&
 B_0(z)&=\sum_{j=1}^a R_j(T_j-H_j)z^{j-1}
                   +\sum_{j=a+1}^e R_jz^{j-1}.
\end{align*}
Indeed $P=D!P_0$, $Q=D!Q_0$, $E_*=uD!E_0$ and $B_*=D!B_0$.
Theorem~\ref{th:large-first} forces
$\operatorname{Res}_z(E_0,B_0)=0$. As a polynomial in the formal
state variables this resultant is nonzero. To see this, work
over their rational function field with $T_1$ removed.
The polynomial $E_0$ has degree $2a-1$ and leading coefficient
$-R_a^2/2$. The polynomial $B_0$ has degree $e-1$ and equals
$T_1$ plus a polynomial independent of $T_1$. By the product
formula for the resultant, the coefficient of $T_1^{2a-1}$
is $(-R_a^2/2)^{e-1}$ up to sign, including when $a=1$.
The determinant formula bounds the total degree in all state
variables by $2(2a+e-2)$ since each entry has degree at most two.
Lemma~\ref{lem:sparseorbit} now applies on each interval. Taking
the smallest saving over these finitely many choices proves the
theorem.
\end{proof}

\begin{corollary}\label{cor:almostdimensions}
For each $C>0$ there exists $\epsilon_C>0$ such that among
$4\le D\le X$ at most $O_C(X^{1-\epsilon_C})$ dimensions
$d=D+1$ could admit a nonzero integer $\lambda$ with
$|\lambda|\le \exp(CD)$ satisfying all cubic congruences with
unchanged parameter at every prime $p\ge5$.
Consequently there is a set of dimensions of natural density one
on which the least possible $\log|\lambda|/D$ tends to infinity,
with the least value defined to be infinity when there is no
such parameter.
\end{corollary}

\begin{proof}
Fix $L>\max(1,C/3)$ and write $E(D)$ for the sum of $\log p$
over primes $D<p\le LD$ admitting a unit pair at the first
height. For $X/2<D\le X$, reversing the order of summation and
using Theorem~\ref{th:sparsedim} gives
\[
 \sum_{X/2<D\le X}E(D)
    \ll_L \sum_{p\le LX}p^{1-\delta_L}\log p
    \ll_L X^{2-\delta_L}
\]
by the prime number theorem. For every other prime in this range,
Lemma~\ref{lem:zero-class} forces $p^3\mid\lambda$. At all primes
$5\le p\le D$ use Theorem~\ref{th:small-class} instead. Thus,
with $\vartheta(y)=\sum_{p\le y}\log p$,
\[
 \log|\lambda|\ge3\big(\vartheta(LD)-\log6-E(D)\big).
\]
If $\log|\lambda|\le CD$ then $E(D)\ge(L-C/3+o(1))D$ by the
prime number theorem. The sum bound leaves $O_L(X^{1-\delta_L})$
possibilities on this interval. Summing over dyadic intervals
gives the first assertion, decreasing the saving if necessary.

For each positive integer $k$ let $\mathcal E_k$ be the exceptional
set with $C=k$. These sets increase with $k$ and each has density
zero. Choose increasing integers $X_k$ tending to infinity such
that $\#(\mathcal E_k\cap[1,X])\le X/k$ for $X\ge X_k$.
Remove the elements of $\mathcal E_k$ in $[X_k,X_{k+1})$
for each $k$. The removed elements up to $X$ in the $k$th
interval, including those from earlier intervals, all lie in
$\mathcal E_k$, so their number is at most $X/k$. The remaining
set has density one and the asserted divergence.
\end{proof}

The averaging here is over dimensions. It does not settle the
existence of a parameter at a prescribed fixed dimension.

\subsection{A bound with a growing dimension interval}
\label{sec:growingdim}

Keeping explicit constants in the shift argument gives a concrete
superexponential obstruction. All logarithms in this subsection
are natural.

\begin{corollary}\label{cor:growingdim}
There is a set $\mathcal X$ of positive integers with
\[
 \#\{D\in\mathcal X:D\le X\}
          =O\left(X\exp(-\sqrt{\log X})\right)
\]
such that, as $D\to\infty$ outside $\mathcal X$, every nonzero
integer parameter satisfying all the unchanged cubic congruences
in dimension $d=D+1$ at primes $p\ge5$ must satisfy
\[
 \log|\lambda|\ \ge\
 \left(\frac{3}{11\log 2}-o(1)\right)D\log\log\log D .
\]
\end{corollary}

\begin{proof}
For sufficiently large $y$ write $t(y)=\log\log\log y$ and
\[
       L(y)=\left\lfloor
       \frac{t(y)-\sqrt{t(y)}}{11\log 2}\right\rfloor .
\]
Use $L=L(p)$ in the proof of Theorem~\ref{th:sparsedim}.
There $a\le L$, $e\le 2a+1$, the degree bound
$M=2(2a+e-2)$ is at most $8L$, and there are at most $3L$
state variables. In particular
\[
 N\le 2^{11L}\le (\log\log p)\exp(-\sqrt{t(p)})=o(\log\log p).
\]
We check uniformity of the three steps of
Lemma~\ref{lem:sparseorbit} in this range.

In Step 2, the product of all the denominators raised to $M$
has degree at most $2Me^2H$, since each rational function
$Q_{j,h},B_{j,h}$ has numerator and denominator degrees at most
$jH$. After multiplying by that product and the old leading
coefficient, the new degree in $x$ is at most $2CH+2Me^2H$
if the old bound was $CH$. Starting with $C=1$, at most $N$
reductions therefore give the common admissible bound
\[
       C_*=2^N(1+2Me^2)=(\log p)^{o(1)}.
\]
Here the bound on numerator degrees also controls every translation:
each monomial uses at most $M$ factors in a given state variable
and every unused denominator can be retained when clearing.
For the pole separation in Step 1 take $C=C_*$.
Then $e^2(2+Th+h)\ll e^2(C_*+1)H^2=o(p)$, including the
choice $T=\lceil3C_*H+5\rceil$. We also have $M<p$ and
$C_*H<p$ for large $p$. These estimates justify every degree
and pole restriction for each reduction.

Set $K=\max(8,C_*)$. At position $i$ in the monomial list
the zero count is at most $Kp^{1-\delta_i}$ with
$\delta_i=(2/3)2^{-(i-1)}$. Indeed the single monomial case
costs at most $C_*H$. At any other position $i\ge2$,
the pair inequality in Step 3 gives either $Z\le4p/H$
or $Z\le\sqrt{8p\max_{h\le H} Z_h}$. The first bound is
at most $8p^{2/3}$ and the second at most
$\sqrt{8K}\,p^{1-\delta_i}$ by induction. Both meet the claim.
This induction uses the degree bounds at the corresponding
depth of the reductions as established above.

Since $\delta_N\ge(\log p)^{-1/4}$ for all sufficiently large
$p$, summing over the at most $2L$ possible intervals gives
\[
 \#\{D:p/L(p)\le D<p,\ \text{a unit pair passes height one}\}
       \le p\exp\big(-\tfrac12(\log p)^{3/4}\big).
\]
For each sufficiently large dyadic endpoint $X=2^j$, put
$L_X=L(X/2)$ and use $E(D)$ from Corollary~\ref{cor:almostdimensions}
with $L_X$ in place of $L$. For $X/2<D\le X$ and
$D<p\le L_XD$, monotonicity gives $L(p)\ge L_X$.
By the preceding bound and the prime number theorem,
\[
 \sum_{X/2<D\le X} E(D)
  \ll (L_X X)^2\exp\big(-\tfrac12(\log(X/2))^{3/4}\big).
\]
Place in $\mathcal X$ the integers in this interval with $E(D)>D$.
Since $D>X/2$, division by $X/2$ bounds their count by
$O(X\exp(-(\log X)^{3/4}/4))$.
For a general cutoff $Y$, count the integers up to $\sqrt Y$
trivially and sum the remaining dyadic bounds. Their endpoints
are between $\sqrt Y$ and $2Y$ and sum to at most $4Y$.
This gives the stated bound for $\mathcal X$.
Outside $\mathcal X$ the inequality
$\log|\lambda|\ge3(\vartheta(L_XD)-\log6-D)$,
the prime number theorem and $L_X\sim t(D)/(11\log 2)$ give
the result.
\end{proof}

\subsection{Counting global parameters at quadratic precision}
\label{sec:qcount}

Here the dimension can be held fixed. We shall count possible
parameters in an arbitrary translated interval. This addresses
the exponent $2r$ in the last sentence of Straub's Remark~3.11.
Write $\mathscr S_D$ for the integers $u$ satisfying
\[
 A_{p^r}(u)\equiv A_{p^{r-1}}(u)\pmod{p^{2r}}
       \qquad (p\ge5\text{ prime},\ r\ge1).
\]
By Proposition~\ref{prop:one-test} this is the full array condition.
Changing the sign gives the parameter in Straub's denominator.
We include zero, a solution by the multinomial congruences.

\begin{theorem}\label{th:qcount}
Let $D=d-1\ge4$, let $I$ be a real interval of length $H\ge3$,
and put $N_I=\#(\mathscr S_D\cap I)$. Uniformly in the location of $I$,
\begin{align}
 N_I&\ll D H^{1/(2D)} \qquad\text{with an absolute constant},
       \label{eq:qabs}\\
 N_I&\ll\big(\log H\,\log(2\log H)\big)^2 \qquad (D=4),
       \label{eq:qfour}\\
 N_I&\ll_D (\log H)^{3k+2}\qquad (D\ge5),
 \quad k=\begin{cases}D-2&D\text{ odd},\\ D-3&D\text{ even}.\end{cases}
       \label{eq:qpolylog}
\end{align}
The same upper bounds apply with cubic precision. They allow
a sparse infinite set of nonzero parameters.
\end{theorem}

\begin{proof}[The collision inequality and proof of \eqref{eq:qabs}]
Write $N=N_I$. For each prime $p\ge5$ put
\[
 s_p=1+\#\{a\in\mathbb F_p^\times:H_{p,D}(a)=0\}.
\]
The summand one allows the zero class. Each other class with
$H_{p,D}(a)\ne0$ contains at most one element of $\mathscr S_D$,
by uniqueness of the fixed point in Theorem~\ref{th:transition}
and the injection $\Z\hookrightarrow\Zp$. The first test fixes
the entire residue modulo $p^2$ once the reduction modulo $p$
is fixed, by~\eqref{eq:first-lifts}. In particular, all pairs
in any one class counted by $s_p$ have difference divisible by
$p^2$.

Discarding at most $p$ elements in the ordinary classes and
using Cauchy--Schwarz on the remaining class sizes $n_a$ gives
at least
\[
 \sum_a n_a(n_a-1)\ge\frac{(N-p)_+^2}{s_p}-N
\]
ordered pairs of distinct integers agreeing modulo $p^2$.
Here $y_+=\max(y,0)$. A nonzero difference has absolute value
at most $H$. Taking logarithms of the prime divisors of each
difference with their multiplicities and summing over pairs,
we obtain, for every finite set $\mathcal P$ of primes $\ge5$,
\begin{equation}\label{eq:qcollision}
 N(N-1)\log H\ \ge\
 2\sum_{p\in\mathcal P}
 \left(\frac{(N-p)_+^2}{s_p}-N\right)\log p.
\end{equation}

If $N\le D$, the first bound follows at once. Otherwise take
$D<p\le N$. The polynomial in $1/a$ defining $H_{p,D}(a)$
has degree $\lfloor(p-1)/D\rfloor$ and constant term one, so
$s_p\le1+p/D$. Using $(1-p/N)^2\ge1-2p/N$ after replacing
$1/s_p$ by $D/(p+D)$ gives
\[
 \log H\ge 2D\sum_{D<p\le N}\frac{\log p}{p+D}
            -\frac{4D+2}{N}\vartheta(N).
\]
The estimate $\sum_{p\le t}(\log p)/p=\log t+O(1)$ follows by
expanding $\log(\lfloor t\rfloor!)$ in prime powers, dividing
by $t$ and using $\vartheta(t)\ll t$ for the error from the
integer parts at the first power. Higher powers cost at most
$\sum_p(\log p)/(p(p-1))<\infty$. Also,
\[
 0\le\sum_{p>D}\log p\left(\frac1p-\frac1{p+D}\right)
 \le D\sum_{p>D}\frac{\log p}{p^2}\ll1,
\]
by summing over intervals $(2^jD,2^{j+1}D]$. Consequently
$\log H\ge 2D\log(N/D)-O(D)$ with absolute constants, proving
\eqref{eq:qabs}.
\end{proof}

We record the gain obtained from fewer singular classes. If,
for all large real $X$, a set of primes in $(X,2X]$ of total
logarithmic weight $\gg_D X$ has $s_p\le S(X)$ with $S(X)=o(X)$,
then for $N$ sufficiently large in terms of $D$, \eqref{eq:qcollision}
with $X=N/4$ gives
\begin{equation}\label{eq:qcollisiongain}
 \log H\gg_D \frac{N}{S(N/4)} .
\end{equation}
Indeed $N-p\ge N/2$ and
$N^2/(4S(N/4))-N\ge N^2/(8S(N/4))$.

\begin{proof}[Proof of \eqref{eq:qfour}]
For $D=4$ the roots can be related to a classical supersingular
polynomial. Write $S_p^{(2*)}(X)$ for the Fricke polynomial of
Nakaya~\cite[Definition~1]{NakayaR7}. Set
\[
 \epsilon=\tfrac12(1-({-1}/p)),\qquad
 \nu=\tfrac12(1-({-2}/p)),\qquad m=(p-1+6\epsilon)/4,
\]
where $(b/p)$ denotes the Legendre symbol. Nakaya's
Theorem~9 gives, in $\mathbb F_p[X]$,
\[
 (S_p^{(2*)}(X))^2=(X-256)^\nu
 \sum_{j=0}^{m}\binom{2j}j^2\binom{4j}{2j}X^{m-j}.
\]
Here $m<p$, and the product of binomials is $(4j)!/(j!)^4$,
which vanishes modulo $p$ when $4j\ge p$. Thus at $X=-a\ne0$
the sum is $(-a)^m H_{p,4}(a)$. Every nonzero singular class
therefore gives a distinct linear factor of $S_p^{(2*)}$.

By~\cite[Theorem~4]{NakayaR7}, the number of such linear
factors is bounded by an absolute multiple of the sum of the
class numbers of $\mathbb Q(\sqrt{-p})$ and $\mathbb Q(\sqrt{-2p})$.
For clarity, these class numbers are $O(\sqrt p\log p)$.
For a fundamental discriminant $\Delta$ of either field, each
class has a reduced positive binary quadratic representative
$[a,b,c]$ with $|b|\le a\le c$, whence $a\le\sqrt{|\Delta|/3}$
and $b^2\equiv\Delta\bmod 4a$. At an odd prime power dividing
$a$, the congruence has at most two solutions, since every
odd prime dividing $\Delta$ occurs to exponent one. At the
power of two the number is absolutely bounded since
$v_2(\Delta)\le3$ and an odd unit has at most four square roots
modulo a power of two. Thus the number of choices of $b$ is
$O(2^{\omega(a)})$, where $\omega(a)$ counts distinct prime
divisors. Summing its majorant $\sum_{j\mid a}1$ up to $Y$
costs $O(Y\log(2Y))$. This proves the class number estimate.
Now~\eqref{eq:qcollisiongain} gives
$\sqrt N/\log N\ll\log H$. The function $\sqrt t/\log t$
increases for $t>e^2$. Substitution of a sufficiently large
constant times $(\log H\,\log(2\log H))^2$ proves~\eqref{eq:qfour}.
\end{proof}

\subsection{A root estimate for the higher order truncations}
\label{sec:qhasse}

To prove~\eqref{eq:qpolylog} we bound the number of singular
classes at a set of primes in each dyadic interval. We give
the details of the nonvanishing step in the auxiliary polynomial
argument. A determinant in characteristic zero is used once for
an entire interval of primes. In particular we do not require
a zero estimate in positive characteristic for each prime.

\begin{proposition}\label{prop:qdyadic}
Fix $D\ge5$ and let $k$ be as in Theorem~\ref{th:qcount}.
For every sufficiently large $X$, a subset of the primes
$X<p\le2X$ of total logarithmic weight at least $X/2$
satisfies
\[
        s_p\ll_D p^{1-1/(3k+2)}.
\]
Moreover, replacing $3k+2$ by $3k+2+\epsilon$, for any fixed
$\epsilon>0$, permits an exceptional set of total logarithmic
weight $O_{D,\epsilon}(X^{(3k+2)/(3k+2+\epsilon)})$.
\end{proposition}

\begin{proof}
\emph{Step 1. The differential equation and a quadratic form.}
Write $r=D-1$, $\theta=z\,d/dz$ and
\[
 f(z)=\sum_{j\ge0}\frac{(Dj)!}{j!^D D^{Dj}}z^j,\qquad
 L=\theta^r-z\prod_{i=1}^r(\theta+i/D)
      =\sum_{j=0}^{r}a_j(z)\theta^j.
\]
The ratio of consecutive coefficients is
$\prod_{i=1}^r(j-1+i/D)/j^r$. Thus $Lf=0$.
For $p>D$ truncate the sum after $j=\lfloor(p-1)/D\rfloor$
and reduce modulo $p$, obtaining $f_p$. This too satisfies
$Lf_p=0$. At the omitted step the numerator of the ratio
contains $p/D$, since the remainder of $p$ modulo $D$ lies
between one and $D-1$. For $a\in\mathbb F_p^\times$ we have
\[
 H_{p,D}(a)=f_p(-D^D/a).
\]
Consequently it suffices to count prime-field zeros of $f_p$.

For any solution $g$ put $Y(g)=(g,\theta g,\ldots,\theta^{r-1}g)$.
When $r$ is odd define a homogeneous quadratic polynomial
$\mathcal Q(z,Y)$ by the formula
\[
 \mathcal Q(z,Y(g))=
 \sum_{j=1}^r\sum_{i=0}^{j-1}(-1)^i
         \theta^i(a_j g)\,\theta^{j-1-i}g .
\]
Here the product rule expresses the right side as a polynomial
in formal variables $Y_0,\ldots,Y_{r-1}$ with coefficients of
degree at most one in $z$. Under the formal adjoint for $dz/z$,
$\theta^*=-\theta$ and
\[
 \left(z\prod_{i=1}^r(\theta+i/D)\right)^*
 =z\prod_{i=1}^r(-\theta-1+i/D)
 =(-1)^r z\prod_{i=1}^r(\theta+i/D).
\]
The last equality uses the permutation $i\mapsto D-i$. Thus
$L^*=-L$ for odd $r$. Differentiating the double sum telescopes
to $g Lg-g L^*g=2g Lg$. For $g=f$ the constant of integration
is zero by evaluating the series at zero. For $g=f_p$ the
degree is at most $2\lfloor(p-1)/D\rfloor+1<p$, so the same
argument works. The terms of maximal combined derivative index
$r-1$ are precisely
\[
  (1-z)\sum_{i=0}^{r-1}(-1)^i Y_iY_{r-1-i}.
\]
Thus the form is nondegenerate for $z\ne1$ by its antidiagonal,
and the coefficient of $Y_b^2$, $b=(r-1)/2$, is
$(-1)^b(1-z)$.

\emph{Step 2. Independent monomials in characteristic zero.}
Let $C\ge2$ be an integer. Take as $\mathcal M_C$ all monomials
of degree exactly $C$ in the $r$ variables when $r$ is even.
For odd $r$ impose also that the exponent of $Y_b$ is at most
one. Define
\[
 n=\#\mathcal M_C,\qquad
 n_0=\#\{m\in\mathcal M_C:Y_0\nmid m\}.
\]
Counting monomials gives $n\asymp_D C^k$, $n_0\asymp_D C^{k-1}$.
Indeed for even $r$ the two numbers are
$\binom{C+r-1}{r-1}$ and $\binom{C+r-2}{r-2}$. For odd $r$
separate exponents zero and one of $Y_b$, using degrees $C$
and $C-1$ in the other $r-1$ variables.

We claim that the functions $m(Y(f))$, $m\in\mathcal M_C$,
are linearly independent over $\mathbb C(z)$. The two monodromy
polynomials are $(T^D-1)/(T-1)$ and $(T-1)^r$. They have no
common root. By the companion matrix description of Levelt
in~\cite[Theorem~3.5]{BHR7}, the second local monodromy is a
single unipotent Jordan block, up to inversion. Every positive
power is still a single block. This implies primitivity, since
a suitable power would preserve every summand of a permuted
direct decomposition. It also excludes a scalar shift of a
finite group. Both multisets of roots are invariant under
inversion and the determinant ratio is $(-1)^r$.
Theorem~6.5 of~\cite{BHR7} therefore gives symplectic Zariski
closure for even $r$ and orthogonal closure for odd $r$.

At an ordinary complex point $z_0\ne0,1$, the map sending a
solution germ to its jet $Y(g)(z_0)$ is an isomorphism by
existence and uniqueness for the equation. In even rank the
symplectic group is transitive on nonzero vectors. In odd rank
the quadratic form of Step 1 is invariant, since its value is
constant along every solution, and the closure is its full
orthogonal group. Indeed it is contained in that group and is
an orthogonal group of the same dimension and with the same
two components detected by determinant. The orbit of a nonzero
isotropic vector is the nonzero isotropic cone, as follows by
extending it to a hyperbolic pair and choosing an isometry
between the orthogonal complements. The vector of $f$ is
nonzero and in odd rank it is isotropic.

A rational relation between the asserted functions would
persist under continuation at every $z_0$ away from its poles,
hence would vanish on the corresponding orbit closure. For
even rank this forces the zero polynomial. In odd rank the
nondegenerate quadratic form in at least three variables is
irreducible and generates the ideal of its cone. A multiple
of it of degree at most one in $Y_b$ must be zero. Varying
$z_0$ proves the claim.

\emph{Step 3. A bound for the order of contact.}
Let $V$ be the column of these $n$ monomials evaluated at $Y(f)$.
It satisfies
\[
 \theta V=R(z)V,\qquad (1-z)^2R(z)\in
      \operatorname{Mat}_n(\mathbb Q[z]),\quad
 \deg((1-z)^2R)\le2,\qquad R(0)\text{ nilpotent}.
\]
In fact a derivative replaces one variable by the next one,
with the last derivative given by $Lf=0$, introducing a
denominator $1-z$. In odd rank the exponent of $Y_b$ can rise
to two. Eliminate its square once by $\mathcal Q=0$ using a
second denominator $1-z$. In each substitution the numerator
has degree at most one. At zero the original derivative sends
$Y_i$ to $Y_{i+1}$ and $Y_{r-1}$ to zero. Its induced derivation
is nilpotent on forms of fixed degree, by increasing the total
index. For odd rank it preserves the ideal of $\mathcal Q(0,Y)$
by the telescoping identity, so is nilpotent also on the quotient.

Set $A=C^2$. For every nonzero polynomial row $P$ of length $n$
and degree $\le A$ we now prove
\begin{equation}\label{eq:qcontact}
        \operatorname{ord}_0(PV)\le J:=n(A+2n).
\end{equation}
Write $P_0=P$, $P_{j+1}=\theta P_j+P_j R$. Then
$P_jV=\theta^j(PV)$ and $(1-z)^{2j}P_j$ is polynomial of
degree at most $A+2j$ by induction. Let $l\le n$ be the first
index for which $P_l$ is in the $\mathbb Q(z)$-span of the
preceding rows, working over $\mathbb Q$ for the coefficients
of $P$. That span is stable under $U\mapsto\theta U+UR$ by the
product rule. Its extension to $\mathbb Q((z))$ intersects
$\mathbb Q[[z]]^n$ in a saturated rank-$l$ lattice. Over the
discrete valuation ring this lattice is a direct summand, as
its quotient is torsion-free. It is stable under the same
operator because $R$ is regular at zero.

Choose a row basis of the lattice and put the rows in a matrix
$B$. Then $\theta B+BR=TB$ with $T$ regular at zero. The rows
of $B(0)$ are independent by the direct summand property, so
$T(0)$ is nilpotent by $B(0)R(0)=T(0)B(0)$. The nonzero column
$BV$ satisfies $\theta(BV)=T(BV)$. It is nonzero since $PV\ne0$
by Step 2. Its minimum order is zero, for a positive minimum
order $m$ would give eigenvalue $m$ of $T(0)$ on the leading
coefficient.

A nonzero $l$-row minor of $P_0,\ldots,P_{l-1}$ has order at
most $l(A+2l)$ by the degree bound and the unit denominators.
Solving on the columns of that minor writes every row of $B$
as a combination of the $P_j$ with poles of order at most
$l(A+2l)$. Since $\theta^j$ does not lower the order of a
power series, the minimum order of $BV$ is at least
$\operatorname{ord}_0(PV)-l(A+2l)$. This proves~\eqref{eq:qcontact}.

\emph{Step 4. One integer minor for a whole interval of primes.}
The coefficient matrix through degree $J$ of the functions
$z^i m(Y(f))$, $0\le i\le A$, $m\in\mathcal M_C$, has full
column rank $(A+1)n$ by~\eqref{eq:qcontact}. Multiply coefficient
row $j$ by $D^{Dj}$ to obtain an integer matrix and choose a
nonzero full column minor $\Delta_C$ of this new matrix.
For $j\le J$ each scaled entry is bounded in absolute value by
\[
 D^{DJ}(J+1)^{rC}.
\]
Indeed each normalized series coefficient has absolute value
at most one by the multinomial expansion of $D^{Di}$ at index
$i$. Each of the $C$ differentiated factors costs at most
$(J+1)^{r-1}$ and there are at most $(J+1)^C$ summands in a
product coefficient. Since $k\ge3$, we have $J=O_D(C^{2k})$
and $(A+1)n=O_D(C^{k+2})$. The determinant expansion gives
\begin{equation}\label{eq:qminor}
         \log|\Delta_C|\ll_D C^{3k+2}.
\end{equation}

Choose $C=\lfloor c_D X^{1/(3k+2)}\rfloor$ with $c_D>0$
sufficiently small that~\eqref{eq:qminor} is at most $X/4$.
For large $X$ we have $J<\lfloor(p-1)/D\rfloor$ for every
$p\in(X,2X]$. By the prime number theorem the primes in the
interval not dividing $\Delta_C$ have total logarithmic weight
at least $X/2$. For these primes, the same functions with
$f_p$ in place of $f$ are linearly independent over $\mathbb F_p$
even modulo $z^p$, since their first $J+1$ rows still have
full rank. The scaling factors are units.

\emph{Step 5. An auxiliary polynomial with multiple zeros.}
For any one of these primes use the variables $z,w,Y$ to form
\[
 \Phi(z,w,Y)=\sum_{i=0}^{A}\sum_{j=0}^{C}
       \sum_{m\in\mathcal M_C} c_{ijm}z^i w^j m(Y).
\]
Every nontrivial choice of coefficients in $\mathbb F_p$ gives
a nonzero polynomial $G(z)=\Phi(z,z^p,Y(f_p))$. Indeed factor
out the lowest occurring power $z^{pj}$ and reduce modulo $z^p$.
Step 4 proves that this reduction is nonzero.

Use $w$ as a constant under $\theta$ and differentiate $Y$
by the equation, reducing as in Step 3. In characteristic $p$
this gives, for every $t\ge0$,
\[
 (1-z)^{2t}\theta^tG(z)=\Phi_t(z,z^p,Y(f_p)),
\]
where the polynomial $\Phi_t$ is still a linear combination of
$\mathcal M_C$, of degree at most $A+2t$ in $z$ and at most $C$
in $w$. Indeed in passing from $t$ to $t+1$ the derivative of
the denominator contributes $2tz(1-z)\Phi_t$ after clearing,
and the other terms use $(1-z)^2\theta$ and $(1-z)^2R(z)$.
All coefficients depend linearly on the $c_{ijm}$.

For $0\le t<T$, impose the polynomial identity
\[
        \Phi_t(z,z,0,Y_1,\ldots,Y_{r-1})=0.
\]
There are at most $T(A+C+2T+1)n_0$ homogeneous linear
conditions in $(A+1)(C+1)n$ unknowns. Taking
$T=\lfloor c'_D C^2\rfloor$ with $c'_D>0$ sufficiently small
leaves a nonzero solution, because $n/n_0\gg_D C$ and $A=C^2$.
Every zero $\alpha\in\mathbb F_p\setminus\{0,1\}$ of $f_p$
then satisfies $\theta^tG(\alpha)=0$ for $0\le t<T$.
Since $\alpha\ne0$ and $T<p$, triangular change to ordinary
derivatives, followed by Taylor expansion, shows that its
multiplicity in $G$ is at least $T$. Hence
\[
 s_p\le 3+\frac{\deg G}{T}
 \le 3+\frac{A+pC+C\lfloor(p-1)/D\rfloor}{T}
 \ll_D p/C.
\]
This proves the first assertion. For the second use instead
$C=\lfloor X^{1/(3k+2+\epsilon)}\rfloor$ in Steps 4 and 5,
and sum the logarithms of the excluded prime divisors using
\eqref{eq:qminor}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:qpolylog}]
Apply~\eqref{eq:qcollisiongain} with the set of primes in
Proposition~\ref{prop:qdyadic} and
$S(X)\ll_D X^{1-1/(3k+2)}$. We obtain
$N_I^{1/(3k+2)}\ll_D\log H$. This finishes the proof of
Theorem~\ref{th:qcount}.
\end{proof}

\subsection{Separated shifts and a second logarithm in the cubic bound}
\label{sec:qshift}

We return to the cubic problem with varying dimension and improve
Corollary~\ref{cor:growingdim}. The polynomial elimination remains
the same. We replace repeated squaring of the number of zeros by
a rank argument for several shifts whose sizes increase sufficiently
quickly.

\begin{theorem}\label{th:loglogD}
For every fixed $0<\beta<1$ there is a set $\mathcal X_\beta$
of positive integers with
\[
 \#(\mathcal X_\beta\cap[1,X])
      \ll_\beta X\exp(-(\log X)^\beta)
\]
such that, outside this set, every nonzero unchanged integer
parameter satisfying all the cubic congruences in dimension
$d=D+1$ at every prime $p\ge5$ satisfies, as $D\to\infty$,
\[
 \log|\lambda|\ \ge\
 \left(\frac{3(1-\beta)}{11\log 2}-o(1)\right)
                D\log\log D .
\]
\end{theorem}

\begin{proof}
Use the notation of Lemma~\ref{lem:sparseorbit}, including
$q_j,b_i,R_j,T_i$ and the products and sums $Q_{j,h},B_{i,h}$.
The degree bound is $M\ge1$, the number of state monomials of
degree at most $M$ is $N$, and $1\le a<e$. Define
\[
 W=2Me^2,\qquad A=64N^2(W+1).
\]
We first prove a rational function observation. Throughout the
argument $M<p$. All vector spaces of state polynomials in Steps
1 and 2 are over $\mathbb F_p(x)$, with $x$ an indeterminate.

\emph{Step 1. Low degree relations between shifted products
and sums.}
Let $K\ge0$ be an integer. Put $B=N(K+2NW)$ and suppose
\begin{equation}\label{eq:shiftsep}
           4B+5<h\le p/(4e^2).
\end{equation}
Then no nonzero polynomial in the $e-1+a$ state variables of
total degree at most $M$, with coefficients in $\mathbb F_p[x]$
of degree at most $K$, vanishes identically after substituting
\[
                  R_j=Q_{j,h}(x),\qquad T_i=B_{i,h}(x).
\]
To see this, notice that the substituted functions satisfy
the one-step equations with multipliers and increments
\[
 \widetilde q_j(x)=\frac{q_j(x+h)}{q_j(x)},\qquad
 \widetilde b_i(x)=b_i(x+h)-b_i(x).
\]
Their numerator and denominator degrees are at most $2j$ and
$2i$, respectively, independently of $h$.

Suppose there is a relation $P$ as described and let $\sigma$
translate $x$ to $x+1$, replacing $R_j$ by $\widetilde q_j R_j$
and $T_i$ by $T_i+\widetilde b_i$. Every $\sigma^\nu P$ is
another relation. The first $l$ iterates beginning with $P$,
up to the first dependence, form a basis of a $\sigma$-stable
space with $l\le N$. Indeed applying the semilinear operator
to their span keeps it in that span. Clearing denominators in
each of these rows gives polynomial coefficients of degree
at most $K+2NW$. At each step the product of the denominators
of all multipliers and increments to power $M$ has degree at
most $2W$, and the same bound covers substituted numerators
after retaining unused factors.

Order the monomials by graded lexicographic order, and choose
an element of the span with smallest possible leading monomial.
Normalize its leading coefficient to one, obtaining $P_*$. Its
coefficients can be written with a common denominator, of degree
at most $B$ both in the numerator and in the denominator. In
fact one may take the last nonzero row after elimination from
the greatest monomial down, in reduced echelon form. The ratios
of $l$-row minors give the asserted degree bound. Since $\sigma$
preserves the leading monomial, subtracting a multiple to cancel
it shows that $\sigma P_*$ is proportional to $P_*$.

We check that this is impossible for a relation. For any
rational $r$ with numerator and denominator degrees at most $B$,
neither
\[
 \frac{r(x+1)}{r(x)}=\prod_j\widetilde q_j^{m_j},
       \qquad r(x+1)-r(x)=\sum_i c_i\widetilde b_i
\]
can hold with a nonzero vector of integer exponents or of
prime-field coefficients, respectively. The ratio presupposes
$r\ne0$. Choose the largest index $j$ involved and put
$\zeta=-1/j$ for $j>1$, $\zeta=0$ for $j=1$. In the segment
$\zeta+t$ for $|t|\le2B+1$, the only contribution to the
divisor in the first case, or to the simple-pole coefficients
in the second case, is at $t=0$. Indeed all possible points
come from $-s/i$ or $-h-s/i$ with $0\le s<i\le e$, including
integers when $s=0$. After clearing denominators, the differences
under consideration have absolute value at most
$e^2(h+2B+3)<p$ by~\eqref{eq:shiftsep}. Hence equality modulo
$p$ forces rational equality. The second list is out of range,
and the fraction $1/j$ in lowest terms forces index $j$ for
the first list when $j>1$. When $j=1$ only $b_1$ occurs.
The distinguished order is $m_j$, or the simple-pole coefficient
is $-c_j/j$. Summing between a negative and a positive regular
endpoint for $r$ telescopes on the left and gives a nonzero
answer on the right. In the ratio case take endpoints also free
of zeros. Both endpoints exist since $r$ has at most $2B$ zeros
and poles in total.

Now compare the leading $T$-monomials for different powers
$R^\mu$ in $\sigma P_*$ and $P_*$. Two different powers would
give the forbidden ratio equation by taking a ratio of their
coefficients, of degrees at most $B$ by the common denominator.
For a single power, divide it out. The resulting monic polynomial
$G$ satisfies $G(x+1,T+\widetilde b)=G(x,T)$. Its top homogeneous
part in $T$ has constant coefficients, since rational functions
of degrees at most $B<p$ invariant under translation are constant
as in Lemma~\ref{lem:sparseorbit}. If the top degree is positive,
comparison one degree lower yields the forbidden difference
equation, taking a monomial with a nonzero vector of partial
derivative coefficients. Such a monomial exists because $M<p$.
The only remaining possibility is a pure $R$-monomial, which
cannot vanish identically on the nonzero rational products.
This proves Step 1.

\emph{Step 2. Several shifts force a monomial.}
For a polynomial $P$ with constant coefficients as in
Lemma~\ref{lem:sparseorbit}, let
\[
 P_h=P((Q_{j,h}R_j)_j,(T_i+B_{i,h})_i),\qquad P_0=P.
\]
Take positive shifts $h_1,\ldots,h_N$ with
$h_1\ge A$, $h_{i+1}\ge A h_i$ and $h_N\le p/(4e^2)$.
We claim their rows together with $P_0$ span a pure $R$-monomial,
possibly the constant one. Suppose the span of the rows already
chosen contains no such monomial. Put $H_*=1$ initially and
otherwise take $H_*$ equal to the last shift chosen. The rows
after clearing denominators have coefficient degrees at most
$W H_*$. The common denominator in a row can be taken as the
product of the denominators of all $Q_{j,h},B_{i,h}$ raised to
$M$, using their product expressions.

With independent indeterminates $U,V$, the coefficients in
$U,V$ of $P((U_jR_j)_j,(T_i+V_i)_i)$ include a nonzero scalar
multiple of a pure $R$-monomial. Indeed take any $R^\mu$
occurring and a term $R^\mu T^\tau$ of highest $T$-degree for
that $\mu$. The coefficient of $U^\mu V^\tau$ is the claimed
multiple of $R^\mu$. Hence some maximal minor of independent
old rows augmented by this formal row is a nonzero polynomial
in $U,V$. Its degree in them is at most $M$ and its coefficient
degrees in $x$ are at most $K=NW H_*$. The next shift $h$
satisfies $h\ge A H_*>4N(K+2NW)+5$. By Step 1 the minor
stays nonzero upon substituting $U_j=Q_{j,h}$ and $V_i=B_{i,h}$.
The rank strictly increases. Starting from rank one it cannot
increase $N$ times, proving the claim.

If all the shift sizes are at most $H_N$, the number of starting
points $x$ of the original interval at which $P$ vanishes
simultaneously at the states for $x,x+h_1,\ldots,x+h_N$ is
at most $NWH_N$. In fact take independent cleared rows spanning
the monomial and any nonzero full row minor. Away from its
zeros the linear combination expressing the monomial is defined
by Cramer's rule. Every row vanishes at a simultaneous zero,
whereas a pure $R$-monomial is nonzero. The minor has degree
at most $NWH_N$ and the interval has at most $p$ points.
Only tuples contained in the interval are counted, so all
multipliers and increments for evaluation are defined.

\emph{Step 3. Counting shifts from a common zero.}
Suppose
\[
 A^N\le p^{1/8},\qquad NW\le p^{1/8},\qquad
 p^{3/8}\le p/(4e^2).
\]
Put $S=\lfloor p^{1/(4N)}\rfloor$ and $H_i=(AS)^i$ for
$0\le i\le N$. Thus $H_N\le p^{3/8}$. For each $1\le i\le N$
partition the original interval into consecutive blocks of at
most $H_i$ points. Except for the last $2AH_{i-1}$ zeros in
each block, every zero in it has at least $AH_{i-1}$ later zeros
at distances between $AH_{i-1}$ and $H_i$. There are at most
$2p/H_i$ blocks, hence at most $4p/S$ discarded zeros at scale
$i$. If $Z$ is the number of zeros, counting simultaneous
choices at all scales and applying Step 2 gives
\[
 (Z-4Np/S)_+\prod_{i=1}^N(AH_{i-1})
       \le NWH_N\prod_{i=1}^NH_i .
\]
The separation holds since $h_{i+1}\ge AH_i\ge A h_i$.
As $S^N\le p^{1/4}$ we conclude that
\begin{equation}\label{eq:shiftcount}
      Z\le 4Np/S+NWH_N S^N
        \le 8N p^{1-1/(4N)}+p^{3/4}.
\end{equation}

\emph{Step 4. Application to dimensions.}
For large $y$ set $t=\log\log y$ and
\[
 L(y)=\left\lfloor\frac{(1-\beta)t-\sqrt{t}}{11\log2}
                                      \right\rfloor .
\]
Use the resultant in the proof of Theorem~\ref{th:sparsedim}
with $L=L(p)$. As in Corollary~\ref{cor:growingdim},
$M\le8L$, $e\le2L+1$, and
\[
 N\le2^{11L}\le(\log p)^{1-\beta}e^{-\sqrt{\log\log p}}.
\]
Thus $N\log A=o(\log p)$ and all the size conditions in Step 3,
including $M<p$, hold for large $p$. The factor
$(\log p)/(4N)$ exceeds any fixed multiple of $(\log p)^\beta$
eventually. Summing~\eqref{eq:shiftcount} over at most $2L$
intervals, the number of $D$ in $[p/L(p),p)$ for which a unit
pair passes the first cubic height is at most
$p\exp(-10(\log p)^\beta)$ for large $p$.

For a dyadic interval $X/2<D\le X$ take $L_X=L(X/2)$.
Let $E(D)$ count the corresponding exceptional primes
$D<p\le L_X D$ with weight $\log p$. Reversing the sums as
in Corollary~\ref{cor:almostdimensions} gives
\[
 \sum_{X/2<D\le X} E(D)\ll
           (L_X X)^2\exp(-10(\log(X/2))^\beta).
\]
The $D$ with $E(D)>D$ number at most
$O_\beta(X\exp(-5(\log X)^\beta))$. For a general upper
bound $Y$, count $D\le\sqrt Y$ trivially and sum the remaining
dyadic intervals whose endpoints are at least $\sqrt Y$ and at
most $2Y$. Their sum is at most $4Y$, and $5/2^\beta>1$,
which gives the stated bound for $\mathcal X_\beta$.
For all remaining $D$, Theorem~\ref{th:small-class} and
Lemma~\ref{lem:zero-class} give
\[
 \log|\lambda|\ge3\big(\vartheta(L_XD)-\log6-D\big).
\]
Since $L_X\sim(1-\beta)(\log\log D)/(11\log2)$, the prime
number theorem finishes the proof.
\end{proof}

\subsection{Cutting the dimension of the common zero set}
\label{sec:shiftgeom}

For the first cubic test the number of monomials used in
Theorem~\ref{th:loglogD} grows exponentially in the length of
the truncation. We now count the dimensions of the successive
intersections of shifted equations. Each sufficiently separated
shift drops the dimension by one on every component on which the
starting point can vary. The cost of separation depends on the
degree in the starting point. We will keep this dependence linear.

\begin{theorem}\label{th:geomshift}
There is a set $\mathcal E$ of positive integers with
\[
 \#(\mathcal E\cap[1,X])\ll X\exp(-\sqrt{\log X})
\]
such that, as $D\to\infty$ outside $\mathcal E$, every nonzero
integer parameter $\lambda$ satisfying the cubic congruences with
unchanged parameter at every prime $p\ge5$ satisfies
\begin{equation}\label{eq:geomheight}
       \log|\lambda|\ge (2-o(1))D
                        \sqrt{\frac{\log D}{\log\log D}} .
\end{equation}
In particular, fix $0<c<2$. Outside this exceptional set and
for sufficiently large $D$, the only parameter with
$|\lambda|\le\exp(cD\sqrt{\log D/\log\log D})$ is zero.
\end{theorem}

We give the geometric estimates separately. Throughout their
proofs the ground field $k$ is an algebraic closure of
$\mathbb F_p$. For polynomials in $x,Y_1,\ldots,Y_n$, a bound
$(K,M)$ on the bidegree means degree at most $K$ in $x$ and
total degree at most $M$ in $Y$. We work in an open subset of
this affine space. A component is called horizontal when its
projection to the $x$-line is dense, and vertical when the
projection consists of one point. All components are taken with
their reduced structure.

\begin{lemma}\label{lem:shiftcurve}
Let $1\le K<p$ and $M\ge1$. Consider $t$ equations of bidegrees
bounded by $(K,M)$ in the indicated open subset, $1\le t\le n+1$.
\begin{enumerate}
\item Suppose a horizontal component $V$ of their common zero
set has dimension $n+1-t$. One can slice $V$ by $n-t$ equations
fixing individual $Y$-coordinates so as to obtain an irreducible
curve component $C$ of the sliced common zero set on which $x$
varies. The projective closure of $C$ has degree at most
$K(M+1)^t$, and
\[
                  [k(C):k(x)]\le K(M+1)^t .
\]
\item The number of distinct $x$-values on vertical components
of the common zero set is at most
\[
                 (n+1)K(M+1)^{n+1}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We use the affine B\'ezout inequality (see~\cite{HeintzR8}).
In $b$ variables, equations of degree at most $B$ have at most
$B^b$ isolated common zeros, even if positive-dimensional
components occur. One way to obtain this consequence is to
intersect with $b$ successive generic linear combinations of
the equations. At each step a component not contained in the
common zero set is cut properly, and the sum of the degrees of
the resulting components is at most $B$ times its degree.
Components contained in the common zero set are retained.
Each original isolated point remains isolated after $b$ cuts,
since any component still passing through it then has dimension
zero. Restricting to an open set cannot create an isolated
point on a positive-dimensional component meeting that set.

\emph{Step 1. A slice and its function field.}
Extend $x$ to a transcendence basis of $k(V)$ by choosing $n-t$
of the $Y$-coordinates. The projection onto these coordinates
together with $x$ is dominant and generically finite. Remove the
intersections with the other components for the moment. The
image of the remaining dense open subset still contains a dense
open subset of the target, by constructibility. For generic
constant values of the selected $Y$-coordinates, the line on
which $x$ varies therefore meets this image in an open subset.
Where the projection has finite fibers the preimage of the line
has a curve component dominating that line. Its closure gives
$C$, which is a component of the sliced system since its generic
point lies on no other original component.

\emph{Step 2. Degree in the affine embedding.}
Take a generic affine hyperplane in the space of $x$ and the
$t$ free coordinates. It meets the curve in its degree many
distinct points, all in the open set and away from other
components. Indeed the points at infinity, the singularities
and the intersections to be avoided form a finite set on the
curve, while hyperplanes containing a tangent line at a smooth
point form a proper subset of the dual space by the incidence
dimension count. Denote the free coordinates by $y_1,\ldots,y_t$.
Substitute
\[
               y_i=z_i^K+\alpha_i\quad(1\le i\le t)
\]
with each $\alpha_i$ avoiding the corresponding coordinates
of the finite set of points just obtained. This is a finite
map and $K<p$, so each such isolated point gives $K^t$
distinct isolated points upstairs. After substitution the
original equations have degrees at most $K(M+1)$, and the
hyperplane has degree at most $K$. Intersect first with this
pulled-back hyperplane, then successively with the $t$ remaining
hypersurfaces, retaining any component already contained in the
next one. The total degree is initially at most $K$ and grows by a
factor of at most $K(M+1)$ at each step by the hypersurface
degree bound. It bounds the number of isolated points. Thus
\[
             K^t\deg C\le (K(M+1))^t K .
\]
This proves the linear bound in $K$. On the normalization of
the projective curve, each affine coordinate is a quotient of
two linear forms with denominator the coordinate at infinity.
Its pole divisor is bounded by the hyperplane divisor at infinity
of degree $\deg C$. For $x$, the pole degree is exactly the
degree of the finite map to the projective line defined by $x$,
which equals $[k(C):k(x)]$.

\emph{Step 3. Vertical components.}
Group vertical components by dimension $r$, $0\le r\le n$.
Cut by $r$ generic affine hyperplanes in the $Y$ variables.
On each component of dimension $r$ a nonempty finite set
remains, disjoint from its intersections with other components
and from the complement of the open set. This follows by
taking a generic linear section of its closure in the fiber
$x=\text{constant}$, avoiding the lower-dimensional closed
subsets. There are finitely many components, so the cuts can
be chosen simultaneously. Eliminate $r$ coordinates by the
linear equations. In the $b=n-r$ remaining $Y$ variables
make the same power substitutions as in Step~2, avoiding the
selected points. There are now $b+1$ variables including $x$.
Every selected point gives $K^b$ isolated zeros among at most
$(K(M+1))^{b+1}$ such zeros. The number of components of this
dimension is at most $K(M+1)^{b+1}$. Summing over $r$ gives
the stated bound.
\end{proof}

\begin{lemma}\label{lem:shifttrace}
In the notation of Lemma~\ref{lem:sparseorbit}, put
\[
 n=e-1+a,\qquad Y=(R_2,\ldots,R_e,T_1,\ldots,T_a).
\]
Restrict to the open set where all $R_j$ are nonzero.
Let $M<p$, $N=\binom{M+n}{n}$ and $W=2Me^2$. Suppose
$P(Y)\in\mathbb F_p[Y]$ is nonzero of degree at most $M$.
Write
\[
 P_h(x,Y)=P((Q_{j,h}(x)R_j)_j,(T_i+B_{i,h}(x))_i).
\]
Let $V$ be as in Lemma~\ref{lem:shiftcurve}(1) and put
\[
      K'=(n+1)M K(M+1)^t,\qquad B=N(K'+2NW).
\]
If $4B+5<h\le p/(4e^2)$ then $P_h$ does not vanish
identically on $V$.
\end{lemma}

\begin{proof}
Suppose the asserted identity holds, and choose a curve $C$
by Lemma~\ref{lem:shiftcurve}. The denominators depend only
on $x$, so the identity holds in its function field $L=k(C)$.
Write $m=[L:k(x)]$. Since $m\le K(M+1)^t\le K'<p$, the extension
is separable and $m$ is invertible in $k$.

In the polynomial
\[
              P((U_jR_j)_j,(T_i+V_i')_i)
\]
in independent variables $U,V'$, choose a power $R^\mu$
occurring in $P$ and a term $cR^\mu T^\tau$ of largest total
$T$-degree for this power. The coefficient of $U^\mu(V')^\tau$
is exactly $cR^\mu$. Divide the polynomial by $cR^\mu$ and
apply $m^{-1}\operatorname{Tr}_{L/k(x)}$ coefficientwise.
The resulting polynomial has degree at most $M$ and is
nonzero, since the indicated coefficient becomes one. Its
substitution at $U=Q_h$, $V'=B_h$ vanishes, as these functions
belong to the base field of the trace.

Here is a common bound on the coefficient degrees after clearing
denominators. On the normalized projective curve let $D_\infty$
be the divisor of the hyperplane at infinity. All coordinate pole
divisors are bounded by $D_\infty$. The coefficients before the
trace have poles bounded by
\[
         E=M D_\infty+\sum_{j=2}^e\mu_j(R_j)_0 ,
\]
where $(R_j)_0$ denotes the zero divisor of the nonzero rational
function $R_j$. Each such divisor has degree at most $\deg C$,
because zeros and poles have equal total degree. In particular
$\deg E\le K'$. Push $E$ forward by the map $x$ to the projective
line. The resulting effective divisor bounds the poles of all
traces. Indeed at any base point, if the coefficient of the
pushforward is $b$, then multiplication by the $b$th power of
a local parameter clears the poles at every point above it.
The resulting element is integral over the local discrete
valuation ring, so its trace belongs to that ring. Multiplying
by the polynomial having the finite part of this pushforward
as its zero divisor clears all finite poles at once. Its degree
plus the allowed order at infinity is at most $K'$.

We have obtained a nonzero polynomial relation of state degree
at most $M$ and coefficient degrees at most $K'$ among the
functions $Q_{j,h}, B_{i,h}$. Although its scalar coefficients
lie in $k$, they all lie in a single finite extension of
$\mathbb F_p$. Expanding in a basis over $\mathbb F_p$ gives
at least one nonzero relation over $\mathbb F_p$, since the
substitution uses rational functions over $\mathbb F_p$.
This contradicts Step~1 of the proof of
Theorem~\ref{th:loglogD} with coefficient bound $K'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:geomshift}]
\emph{Step 1. At most $n$ shifts suffice.}
Keep the notation of Lemma~\ref{lem:shifttrace} and the
recurrences of Lemma~\ref{lem:sparseorbit}. For $1\le t\le n$
define integers
\[
 A_t=64N^2 W(n+1)M(M+1)^t,\qquad
 H_0=1,\qquad H_t=A_t S H_{t-1}
\]
with $S\ge2$ integral. Assume $M<p$, $W H_n<p$ and
$H_n\le p/(4e^2)$. For any shifts
\[
             A_tH_{t-1}\le h_t\le H_t\quad(1\le t\le n)
\]
consider the equations $P=0$ and $P_{h_t}=0$ for all $t$.
Work on the open subset where every $R_j$ is nonzero and
all shift denominators are nonzero. Clear the denominators in
each row as in Step~2 of Theorem~\ref{th:loglogD}. The row
for $h_t$ has bidegree at most $(W H_t,M)$.

After $t$ equations, starting with $P$, every horizontal
component has dimension $n+1-t$, if any exist. For the first
equation this follows from the hypersurface dimension theorem.
For the induction step let $K=W H_{t-1}$. With the notation of
Lemma~\ref{lem:shifttrace} we have
\[
 4B+5=4N\big((n+1)M W H_{t-1}(M+1)^t+2NW\big)+5
                      < A_t H_{t-1}\le h_t .
\]
Hence the next equation cuts every horizontal component
properly. The principal ideal theorem lowers the dimension
by one on each nonempty intersection, and no vertical component
can produce a horizontal one. After all $n+1$ equations there
are no horizontal components, since a point cannot dominate
the line. By Lemma~\ref{lem:shiftcurve}(2), at most
\begin{equation}\label{eq:geomstarts}
                  (n+1)W H_n(M+1)^{n+1}
\end{equation}
starting values $x$ can then occur. This also bounds the
number of starts along the actual recurrence interval, which
contains at most $p$ successive integers. We count only tuples
lying in that interval, so the rational expressions used in
the shifts are defined.

\emph{Step 2. Counting simultaneous occurrences.}
Let $Z$ be the number of zeros of $P$ along that interval.
At scale $t$ partition it into blocks of at most $H_t$ consecutive
points, using at most $2p/H_t$ blocks. Discard the last
$2A_tH_{t-1}$ zeros in each block, or all if fewer are present.
For any start surviving at every scale, for each $t$ there
are at least $A_t H_{t-1}$ possible distances $h_t$ to later
zeros in the original block in the required range, since fewer
than $A_tH_{t-1}$ positive distances are too short.
The later zeros need not survive any discards. Thus independent
choices at the $n$ scales and~\eqref{eq:geomstarts} give
\[
 (Z-4np/S)_+\prod_{t=1}^n A_tH_{t-1}
 \le (n+1)W H_n(M+1)^{n+1}\prod_{t=1}^n H_t .
\]
Dividing through yields
\begin{equation}\label{eq:geomzeros}
       Z\le 4np/S+(n+1)W H_n(M+1)^{n+1} S^n .
\end{equation}

\emph{Step 3. Choosing the length of the truncation.}
For large $y$ write $\ell_y=\log y$, $b_y=\log\log y$ and put
\[
 L(y)=\left\lfloor\frac23(1-b_y^{-1/4})
                         \sqrt{\frac{\ell_y}{b_y}}\right\rfloor .
\]
Use $L=L(p)$ and $S=\lceil\exp(20\sqrt{\log p})\rceil$.
On each interval with $p/L\le D<p$ and fixed values of $a,e$,
use the nonzero resultant $P$ in the proof of
Theorem~\ref{th:sparsedim}. There $n=e-1+a\le3L$,
$M=8L$ suffices, $N\le 2^{11L}$ and $W=O(L^3)$.
The definition of $H_n$ gives
\[
 \log H_n=n\log S+
 n\log(64N^2W(n+1)M)+\frac{n(n+1)}2\log(M+1).
\]
Set $\ell=\log p$ and $b=\log\ell$. The first term is
$O(\ell/\sqrt b)$ and the second is $O(L^2)=O(\ell/b)$.
Since $\log(8L+1)\le b/2+O(1)$, the last term is at most
\[
        \tfrac94 L^2 b+O(L^2+Lb)
       \le (1-b^{-1/4})^2\ell+O(\ell/b).
\]
In particular
\[
 \log\big((n+1)W H_n(M+1)^{n+1} S^n\big)
                  \le \ell-\ell b^{-1/4}
\]
for all sufficiently large $p$. This verifies the three size
conditions in Step~1. By~\eqref{eq:geomzeros}, summing over
at most $2L$ intervals, at most $p\exp(-12\sqrt{\log p})$
integers $D$ in this range admit even a unit pair at the
first cubic height.

\emph{Step 4. Returning to a fixed dimension.}
For $X/2<D\le X$ put $L_X=L(X/2)$ and let $E(D)$ be the sum
of $\log p$ over $D<p\le L_XD$ admitting such a unit pair.
The function $L(y)$ is nondecreasing for large $y$, so every
pair in this sum satisfies $D\ge p/L(p)$. Reversing the sums,
using Step~3 and $\vartheta(Y)\ll Y$, gives
\[
 \sum_{X/2<D\le X} E(D)
       \ll (L_X X)^2\exp(-12\sqrt{\log(X/2)}).
\]
Thus $E(D)>D$ for at most $O(X\exp(-8\sqrt{\log X}))$ values
on this interval. Taking intervals with dyadic endpoints
defines the exceptional set $\mathcal E$, including the finitely
many initial dimensions. For an upper limit $Y$, count
$D\le\sqrt Y$ trivially. The other intervals have upper
endpoints between $\sqrt Y$ and $2Y$ with sum at most $4Y$.
This yields the asserted bound on $\mathcal E$.

Finally Theorem~\ref{th:small-class} and
Lemma~\ref{lem:zero-class} force the cube of every prime
$5\le p\le L_XD$ outside those counted by $E(D)$ to divide
$\lambda$. For $\lambda\ne0$ and $D\notin\mathcal E$ this gives
\[
 \log|\lambda|\ge3\big(\vartheta(L_XD)-\log 6-D\big).
\]
The prime number theorem and
$L_X\sim\tfrac23\sqrt{\log D/\log\log D}$ prove
\eqref{eq:geomheight}. Zero is admissible by the multinomial
congruences.
\end{proof}

The bound concerns one unchanged integer parameter at all
primes. Step~3 allows independent local unit pairs, which is
why a failure of that first test forces divisibility of the
global integer. The argument permits larger nonzero parameters
and does not settle the unrestricted question of Remark~3.11.

\subsection{Using rank loss in the count of quadratic parameters}
\label{sec:rankgain}

We return to a fixed dimension. The determinant in the proof
of Proposition~\ref{prop:qdyadic} retains information even at
primes dividing it. The auxiliary polynomial needs a positive
proportion of independent columns, and a large loss of rank
forces a correspondingly large valuation.

\begin{theorem}\label{th:rankgain}
Fix $D\ge5$ and put $k=D-2$ for odd $D$ and $k=D-3$ for even
$D$. For every sufficiently large $X$, a subset of the primes
$X<p\le2X$ of total logarithmic weight at least $X/2$ satisfies
\begin{equation}\label{eq:rankgain}
                   s_p\ll_D p^{1-1/(2k)}.
\end{equation}
Replacing $2k$ by $2k+\epsilon$, for any fixed $\epsilon>0$,
permits an exceptional set of total logarithmic weight
$O_{D,\epsilon}(X^{2k/(2k+\epsilon)})$.
Consequently, in any real interval $I$ of length $H\ge3$,
\[
      \#(\mathscr S_D\cap I)\ll_D(\log H)^{2k}.
\]
This last bound holds also for the unchanged cubic parameters.
\end{theorem}

\begin{proof}
\emph{Step 1. A weighted estimate for the primes of low rank.}
Use the notation in Steps~2--4 of Proposition~\ref{prop:qdyadic}.
In particular $A=C^2$, $n\asymp_D C^k$, $n_0\asymp_D C^{k-1}$,
$J=n(A+2n)$ and $m=(A+1)n$. Denote by $U_C$ the integer square
matrix of size $m$ for which $\det U_C=\Delta_C\ne0$ in Step~4.
If its rank modulo $p$ is $r_p$, then
\[
                      v_p(\Delta_C)\ge m-r_p.
\]
Indeed move $r_p$ independent columns modulo $p$ to the front.
From each remaining column subtract an integer linear combination
of these columns that makes it zero modulo $p$. The resulting
determinant has $m-r_p$ column factors of $p$ and differs from
the original one by at most a sign. It follows from
\eqref{eq:qminor} that
\begin{equation}\label{eq:rankbad}
 \sum_{p:\ r_p<m/2}\log p
          \le \frac{2\log|\Delta_C|}{m}\ll_D C^{2k}.
\end{equation}
Here $m\asymp_D C^{k+2}$, so the factor removed from the height
bound grows with the truncation.

Choose $C=\lfloor c_D X^{1/(2k)}\rfloor$, taking the positive
constant $c_D$ small enough that~\eqref{eq:rankbad} is at
most $X/4$ and that $J<\lfloor(p-1)/D\rfloor$ for every
$X<p\le2X$. This is possible since $J\ll_D C^{2k}$ and
$D$ is fixed. By the prime number theorem the primes in this
interval with $r_p\ge m/2$ have total logarithmic weight at
least $X/2$ for all sufficiently large $X$.

\emph{Step 2. Choosing a different set of columns for each prime.}
Fix one of these primes. Choose a set $\mathcal B_p$ of
$r_p$ column indices $(i,\mu)$ of $U_C$ independent modulo $p$,
where $0\le i\le A$ and $\mu\in\mathcal M_C$ is a monomial.
The series
\[
                  z^i\mu(Y(f_p)),\qquad(i,\mu)\in\mathcal B_p ,
\]
are independent modulo $z^p$ over $\mathbb F_p$. Indeed the
selected coefficient rows all have indices at most $J$, where
$f$ and $f_p$ agree after reduction, and the row scalings
are units. Restrict the initial auxiliary polynomial to
\[
 \Phi(z,w,Y)=
     \sum_{j=0}^C\ \sum_{(i,\mu)\in\mathcal B_p}
                  c_{ij\mu} z^i w^j \mu(Y).
\]
If the coefficients are not all zero, take the least $j$
carrying a nonzero coefficient. Dividing
$\Phi(z,z^p,Y(f_p))$ by $z^{pj}$ and reducing modulo $z^p$
gives a nonzero linear combination of the selected columns.
Thus the evaluated polynomial is nonzero.

\emph{Step 3. Multiplicity with a restricted starting space.}
Derivatives need not preserve the selected columns. We use
all of $\mathcal M_C$ for the differentiated polynomials
$\Phi_t$ of Step~5 in Proposition~\ref{prop:qdyadic}.
Exactly the same degree bounds apply, since the initial
polynomial was only restricted by setting some coefficients
to zero. The equations
$\Phi_t(z,z,0,Y_1,\ldots,Y_{r-1})=0$ for $0\le t<T$
therefore impose at most
\[
     T(A+C+2T+1)n_0
\]
homogeneous linear conditions on $(C+1)r_p\ge (C+1)(A+1)n/2$
unknowns. For $T=\lfloor c'_D C^2\rfloor$ their ratio is
$O_D(c'_D)$ when $0<c'_D\le1$, because $n_0/n\ll_D C^{-1}$.
Taking $c'_D$ sufficiently small gives a nonzero polynomial.
Since $T<p$, the same multiplicity argument yields
\[
      s_p\le3+\frac{A+pC+C\lfloor(p-1)/D\rfloor}{T}
              \ll_D p/C .
\]
This gives~\eqref{eq:rankgain}. Repeating the argument with
$C=\lfloor X^{1/(2k+\epsilon)}\rfloor$ and using
\eqref{eq:rankbad} proves the version with a smaller exceptional
set. Finally~\eqref{eq:qcollisiongain} gives
$N_I^{1/(2k)}\ll_D\log H$ for large $N_I$. Increasing the
constant handles the remaining cases. The cubic congruences
imply the quadratic ones, so the same count applies.
\end{proof}

In particular the exponent of $\log H$ falls from $11$ to $6$
in both dimensions $d=6$ and $d=7$. A bound of this form still
allows isolated nonzero integers and even sparse infinite sets.

\begin{corollary}\label{cor:rankfour}
For $D=4$, uniformly over all real intervals $I$ of length
$H\ge3$,
\[
                  \#(\mathscr S_4\cap I)\ll(\log H)^2 .
\]
\end{corollary}

\begin{proof}
We remove the iterated logarithm in~\eqref{eq:qfour} by
averaging the class numbers before applying the collision
inequality. As in the proof of~\eqref{eq:qfour}, it suffices
to treat discriminants $-cp$ with $c\in\{1,4,8\}$, using
each only for the primes giving the appropriate fundamental
discriminant. For $X<p\le2X$ every reduced representative
$[a,b,c']$ counted there satisfies
\[
        1\le a\le 3\sqrt X,\qquad |b|\le a,\qquad
                            b^2\equiv-cp\pmod a .
\]
Here we used the weaker modulus $a$ in place of $4a$.
Fix $a,c$, let $g=\gcd(a,c)$ and write $q=a/g$.
Necessarily $g\mid b^2$, and
\[
             p\equiv -(b^2/g)(c/g)^{-1}\pmod q
\]
when $q>1$. Since $q<p$ for large $X$, any contributing
class is coprime to $q$. Every odd prime dividing $q$ is
coprime to $g$ and hence cannot divide $b$. Put
$q_{\rm odd}=q/2^{v_2(q)}$. The interval $[-a,a]$ contains
at most $(2a/q_{\rm odd}+1)\varphi(q_{\rm odd})$ integers
coprime to $q_{\rm odd}$. This is $O(\varphi(q))$, because
$a=gq$, $g\le8$ and
$2^{v_2(q)}\varphi(q_{\rm odd})\le2\varphi(q)$.

For each such $b$, the Brun--Titchmarsh inequality
\cite[Theorem~2, (1.10)]{MontgomeryVaughan} bounds the number
of possible primes by
\[
      \frac{2X}{\varphi(q)\log(X/q)}
                         \ll\frac{X}{\varphi(q)\log X}
\]
when $q>1$, since $q\le 3\sqrt X$. For $q=1$ the same
order bound follows from the prime number theorem.
The third coefficient $c'$ is determined by the discriminant
and $a,b$. Summing first over $b$ and then over $a$ gives
\[
                 \sum_{X<p\le2X}s_p\ll X^{3/2}/\log X
\]
by the class number bound of Nakaya used above. Thus for a
sufficiently large absolute constant $C$, the primes in this
interval with $s_p\le C\sqrt X$ have total logarithmic weight
at least $X/2$. Applying~\eqref{eq:qcollisiongain} gives
$\log H\gg\sqrt{N_I}$ whenever $N_I$ is large, as claimed.
\end{proof}

\section{Growth and forced prime factors for powers}
\label{sec:powgrowth}

We return to a single integer parameter. Let $D=d-1\ge4$,
$\lambda=\varepsilon a^m$ with $\varepsilon\in\{1,-1\}$,
$a\ge2$, $m\ge1$ integral. Write $L=\log a$. Assume that
\begin{equation}\label{eq:powergoal}
 A_{p^r}(-\lambda)\equiv A_{p^{r-1}}(-\lambda)
                    \pmod{p^{2r}}
       \qquad(p\ge5\text{ prime},\ r\ge1).
\end{equation}
These assumptions involve just the first diagonal ray. We obtain
two complementary size restrictions on such parameters.

\begin{theorem}\label{th:powgrowth}
Let $q$ be the least prime at least five not dividing $a$.
\begin{enumerate}
\item For each $5\le p\le D$ not dividing $a$, put
$w_p=\vp(a^{p-1}-1)$ and $b_p=\vp(D!)$. Then necessarily
\begin{equation}\label{eq:forcedexps}
 \vp(m)=b_p+1-w_p,\qquad
 \lambda\frac{m}{p^{\vp(m)}}\,
           \frac{a^{p-1}-1}{p^{w_p}}
     \equiv\frac{D!}{p^{b_p}}\pmod p .
\end{equation}
In particular a negative right side in the valuation identity
rules out the parameter.
\item With the base $a$ fixed, along any sequence of solutions with
$D\to\infty$,
\[
 \log m\ \ge\ \tfrac12 D\log D-O_a(D).
\]
More generally for $2\le x\le D$ integral one has the explicit bound
\begin{equation}\label{eq:forcedproduct}
 \log m\ge \left\lfloor\frac D x\right\rfloor\log(x!)
        -D\sum_{p\mid6a}\frac{\log p}{p-1}
        -\frac{x(x-1)}2 L .
\end{equation}
\item Allow both $a$ and $m$ to vary. If $q\le D$ then
\begin{equation}\label{eq:leastprimepower}
 D\log q<q^2 L+q\log m .
\end{equation}
Put $e=2$ when $m=1$ and $e=1$ when $m\ge2$. For any
fixed $C>0$ and $m\le D^C$ one has, along any sequence of
solutions with $D\to\infty$,
\begin{equation}\label{eq:powlim}
 \liminf\frac{L^3}{e^2 D\log D}\ge\frac13 .
\end{equation}
In particular every possible nonzero integer parameter, by taking
$m=1$ and using Corollary~\ref{cor:first-sign} for the two signs
of absolute value one, must satisfy
\[
 \log |\lambda|\ge
       \bigl((4/3)^{1/3}-o(1)\bigr)(D\log D)^{1/3}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), Proposition~\ref{prop:other-parameters} gives
$\vp(\lambda^{p-1}-1)=b_p+1$.
Write $a^{p-1}=1+p^{w_p}z$ with $p\nmid z$ and
$m=p^s m_0$, $p\nmid m_0$. Raising first to the $m_0$th
power gives $1+p^{w_p}m_0z\bmod p^{w_p+1}$. Each subsequent
$p$th power preserves the leading digit and raises its valuation
by one, as $p$ is odd. Thus
\[
 \lambda^{p-1}-1\equiv p^{w_p+s}m_0 z\pmod{p^{w_p+s+1}}.
\]
The sign disappears because $p-1$ is even. Comparing valuations
gives $w_p+s=b_p+1$. Multiplying by $\lambda$ and using
\eqref{eq:parameter-digit} gives the claimed leading digit.

For (2), summing the valuation identity against $\log p$ over
$5\le p\le x$, $p\nmid a$, and dropping the positive ones gives
\[
 \log m\ge \sum_{p\le x} b_p\log p
       -\sum_{p\mid6a} b_p\log p
       -\sum_{\substack{5\le p\le x\\p\nmid a}} w_p\log p ,
\]
where $b_p=\vp(D!)$ also at the excluded primes.
Set $k=\lfloor D/x\rfloor$. The integer $(kx)!/(x!)^k$
counts ordered partitions, so $(x!)^k$ divides $D!$.
All prime factors of $(x!)^k$ are at most $x$. The first sum is therefore
at least $k\log(x!)$. For the second, Legendre's formula gives
$b_p\le D/(p-1)$. For the last sum,
\[
 w_p\log p\le \log(a^{p-1}-1)<(p-1)L,\qquad
 \sum_{p\le x}(p-1)\le x(x-1)/2 .
\]
This proves~\eqref{eq:forcedproduct}. For a fixed base take
$x=\lfloor\sqrt D\rfloor$. The integral estimate
$\log(x!)\ge x\log x-x+1$ gives
$k\log(x!)\ge D\log D/2-O(D)$, and the two losses are
$O_a(D)$.

For (3), when $q\le D$ we have
$b_q+1\ge\lfloor D/q\rfloor+1>D/q$. Multiplication by
$\log q$ and part (1) give
\[
 \frac D q\log q<(b_q+1)\log q
       = w_q\log q+v_q(m)\log q < qL+\log m ,
\]
where $v_q$ in this display denotes the valuation at $q$.
This proves~\eqref{eq:leastprimepower}.

Every prime $5\le p<q$ divides $a$. If $m=1$ then
Lemma~\ref{lem:zero-class} also gives $p^2\mid a$, by
Proposition~\ref{prop:one-test}. Thus
\begin{equation}\label{eq:thetastop}
 L\ge e\left(\sum_{p<q}\log p-\log6\right).
\end{equation}
To prove~\eqref{eq:powlim}, it suffices to consider a subsequence
on which $L=O((D\log D)^{1/3})$, since the ratio tends to
infinity if $L/(D\log D)^{1/3}$ tends to infinity.
On this subsequence $q$ must tend to infinity. Otherwise a bounded
$q$ along a further subsequence would contradict
\eqref{eq:leastprimepower} since $\log m\le C\log D$.
The prime number theorem in the form
$\sum_{p<q}\log p=(1+o(1))q$ and~\eqref{eq:thetastop} imply
\[
 q\le(1+o(1))L/e=O((D\log D)^{1/3}).
\]
In particular $q\le D$ eventually and $q\log m=o(D)$.
By~\eqref{eq:leastprimepower}, $q^2L\ge D$ for large $D$,
since $\log q\to\infty$. Consequently
$\log q\ge(\log D-\log L)/2\ge(1/3-o(1))\log D$.
Substitution back into the same inequality gives
\[
 (1/3-o(1))D\log D\le q^2 L+q\log m
      \le (1+o(1))L^3/e^2+o(D),
\]
as required.
\end{proof}

For an elementary version of~\eqref{eq:powlim}, the binomial
estimate in the proof of Lemma~11.3\,\cite{P04} gives
$\sum_{p<q}\log p\ge (\log2-o(1))q$ by taking its
binomial row of length $q-1$. The same argument then gives
$(\log2)^2/3$ as a lower bound for the liminf.
The explicit inequalities~\eqref{eq:forcedproduct}
and~\eqref{eq:leastprimepower} use no asymptotic prime estimates.
In particular, for a fixed base these restrictions exclude even
$m=\lfloor c^D\rfloor$ with $c>1$ fixed, for all sufficiently
large $D$. For variable bases and polynomially bounded exponents
they exclude $\log a=o((D\log D)^{1/3})$.

\section{Avoiding sets of Fermat quotients and excluding factorial exponents}
\label{sec:avoid}

The leading digit in~\eqref{eq:forcedexps} suggests a different
obstruction when the exponent contains a large factorial.
For a nonzero rational $x$ and a prime $p$ at which $x$ is a unit,
write
\[
 q_p(x)=\frac{x^{p-1}-1}{p}\pmod p\quad\text{in }\mathbb F_p .
\]
Multiplication of $(1+pq_p(x))(1+pq_p(y))$ modulo $p^2$ gives
$q_p(xy)=q_p(x)+q_p(y)$.
Matsusaka and Seki~\cite[Theorem~8.1]{MSfinite} prove that these
residues cannot agree eventually with a prescribed nonzero rational.
Evans~\cite[Theorem~1.2]{Evansfinite} treats a prescribed nonzero
rational on the progression $p\equiv1\bmod M_0$. We use their
cyclotomic argument, including the logarithmic derivative of the
homogeneous polynomial in the progression case. Our application
needs simultaneous avoidance of targets that can vary with $p$.
The two further ingredients are a preliminary power of the base to
control cancellation among signed weights, and a sum over different
cyclotomic orders.

\begin{theorem}\label{th:avoid}
Fix $x\in\mathbb Q^\times\setminus\{1,-1\}$ and positive integers
$C,M_0$. Given $X$ large, count primes $p\le X$ where $x$ is
a unit, $p\equiv1\bmod M_0$, and
\begin{equation}\label{eq:avoid-set}
 b q_p(x)\ne C\quad\text{in }\mathbb F_p
       \qquad\text{for every integer }0<|b|\le B(X).
\end{equation}
\begin{enumerate}
\item For each fixed $0\le\theta<1$, one can take
$B(X)=(\log X)^\theta$ and obtain at least
\[
 c_1\frac{\log X\,\log\log\log X}{\log\log X}
\]
such primes for a constant $c_1>0$.
\item There are constants $c_2,c_3>0$ such that with
$B(X)=c_2\log X/\log\log X$ there are at least
$c_3\log X/\log\log X$ such primes.
\end{enumerate}
In both assertions the primes counted can be chosen larger than
$c_4\log X$ for a fixed $c_4>0$. The constants may depend on
the fixed data and in the first assertion on $\theta$.
\end{theorem}

In particular any fixed finite set of nonzero rationals is avoided
simultaneously with the first lower bound. Take $C$ to be a common
positive multiple of their absolute numerators in reduced form, so
each target is $C/b$ for a fixed nonzero signed integer $b$.
The theorem permits $q_p(x)=0$ among the primes counted. It gives
no unconditional infinitude assertion for primes with
$q_p(x)\ne0$.

\begin{proof}
\emph{Step 1. The preliminary power.}
Changing sign or taking a reciprocal preserves the question for odd
primes, since the range of $b$ is symmetric. Write $x=u/v$ with
$u>v\ge1$ coprime integers. Choose a fixed $k\ge1$ sufficiently
large that
\[
 U=u^k,\qquad V=v^k,\qquad U-V>4kC .
\]
This is possible by exponential growth. Put $J=U+V$.
For a positive integer $n$ let $P_n(X_1,X_2)$ be the homogeneous
cyclotomic polynomial, the product of $X_1-\zeta X_2$ over roots
of unity $\zeta$ of exact order $n$. Write $f=\varphi(n)$ and
$W=P_n(U,V)$. We have
\begin{equation}\label{eq:avoid-W}
 n k C<W\le J^n,\qquad \gcd(W,UV)=1.
\end{equation}
In detail, $W$ is positive and lies between $(U-V)^f$ and
$(U+V)^f$. The integer $n$ satisfies $n\le2\varphi(n)^2$.
Indeed each factor of $\varphi(n)^2/n$ at a prime power
$q^j\parallel n$ is $q^{j-2}(q-1)^2$, at least one except
for $q^j=2$, when it is $1/2$. Since $2f^2\le4^f$ for $f\ge1$,
we get $(U-V)^f>n k C$. Coprimality follows from the unit
coefficients of the two pure powers in $P_n$.

\emph{Step 2. Many distinct orders.}
Set $Y=\log X/\log J$. In the first assertion choose a fixed
$\varepsilon>0$ with $\theta+\varepsilon<1$ and take all
multiples $n$ of $M_0$ with
\[
 1\le n\le \varepsilon\log Y/\log J .
\]
In the second take just $n=M_0$. For each $n$ take every prime
$\ell$ in the interval
\[
 Y/(2n)<\ell\le Y/n.
\]
Uniformly in these choices $\ell>n$ and $\ell>W$ once $X$ is large,
since $W\le Y^\varepsilon$ in the first case and is fixed in the
second. The cyclotomic identity for $\ell\nmid n$ gives
\[
 S=P_n(U^\ell,V^\ell)=W N,\qquad
 N=P_{n\ell}(U,V).
\]
Indeed the $\ell$th roots of primitive $n$th roots have exact
order $n$ or $n\ell$. We have
$1<N\le J^{n\ell}\le X$ from the same product bounds as before.

Every prime $p\mid N$ satisfies
\begin{equation}\label{eq:avoid-order}
 \operatorname{ord}_p(U/V)=n\ell,\qquad
 p\equiv1\pmod{n\ell}.
\end{equation}
Here $\operatorname{ord}_p$ denotes multiplicative order.
To justify this even at possible divisors of the order, recall that
for $p\nmid t$ the roots of the reduction of $P_t(X_1,1)$ have
order exactly $t$ by separability of $X_1^t-1$ and its cyclotomic
factorization. For $i\ge1$,
$P_{p^i t}(X_1,1)\equiv P_t(X_1,1)^{p^i-p^{i-1}}\bmod p$,
by the quotient of the two substitutions $X_1^{p^i}$ and
$X_1^{p^{i-1}}$ into $P_t$. If $p\mid n$, this would give an order
divisible by $\ell>p$, impossible in $\mathbb F_p^\times$.
If $p=\ell$, the order would be $n$ and $\ell$ would divide
$W<\ell$. This proves~\eqref{eq:avoid-order}.
In particular $p>Y/2$, and each prime divisor of $N$ belongs
to the required progression.

\emph{Step 3. A signed integer divisible by $N$.}
Write $A=U^\ell$, $B=V^\ell$ and define
\[
 R=A(\partial_1P_n)(A,B)-fS=-B(\partial_2P_n)(A,B)
\]
by homogeneity. For each $p\mid N$ we claim that
\begin{equation}\label{eq:avoid-deriv}
 W\frac Np\equiv -\ell k q_p(x) R\pmod p .
\end{equation}
In fact $A/B$ has order $n$ modulo $p$.
The binomial expansion gives $A^{pn}-B^{pn}\equiv0\bmod p^2$.
In the factorization of this difference at $(A^p,B^p)$, all
cyclotomic factors of proper divisor order are units modulo $p$
because $A^p/B^p$ also has order $n$. Thus
$P_n(A^p,B^p)\equiv0\bmod p^2$. Expanding at $(A,B)$ gives,
with the derivatives evaluated at that point,
\begin{align*}
 0&\equiv S+p\big(q_p(A)A\partial_1P_n+
                         q_p(B)B\partial_2P_n\big)\pmod{p^2}\\
  &\equiv S+p\big(q_p(A)-q_p(B)\big)R\pmod{p^2}.
\end{align*}
In the second line the discarded terms include $p f S$ times
a residue and hence vanish. Since $q_p(A/B)=\ell k q_p(x)$,
division by $p$ gives~\eqref{eq:avoid-deriv}.

The integer $R$ is prime to $p$. To see this, put
$Q_n=(X_1^n-X_2^n)/P_n$. Differentiate this identity in its
product form and multiply by $X_1$. Evaluation at $(A,B)$ gives
\begin{equation}\label{eq:avoid-nonzero}
 n A^n=(R+fS)Q_n(A,B)+S A(\partial_1Q_n)(A,B).
\end{equation}
The left side is a unit at $p$ and $p\mid S$.
If every prime $p\mid N$ fails~\eqref{eq:avoid-set}, choose
a signed $b_p$ in the prescribed range with $b_p q_p(x)=C$.
Since $p>Y/2$ exceeds $C$ and $k$, we have $q_p(x)\ne0$.
Formula~\eqref{eq:avoid-deriv} then shows that $p^2\nmid N$.
Thus $N$ is squarefree, and
\[
 T=W\sum_{p\mid N} b_p\frac Np+\ell k C R
\]
is an integer divisible by $N$. Indeed modulo each $p\mid N$ only
its own summand and the last term remain, and these cancel by
\eqref{eq:avoid-deriv}.

\emph{Step 4. Preventing cancellation.}
If $T=0$ then $W\mid\ell k C R$. Since $W\mid S$,
\eqref{eq:avoid-nonzero} implies $W\mid\ell k C n A^n$.
But $\gcd(W,\ell A)=1$ by~\eqref{eq:avoid-W} and $\ell>W$,
so $W\mid k C n$, contradicting~\eqref{eq:avoid-W}.
This is the reason for the preliminary power $k$. The argument
allows different signs and values of $b_p$ at different primes.

On the other hand, list the distinct primes dividing $N$ in
increasing order as $p_1,\ldots,p_s$. By~\eqref{eq:avoid-order},
$p_i\ge1+i n\ell$. Also $s\le\log N/\log2\le Y\log J/\log2$,
so
\[
 \sum_{p\mid N}\frac1p\le\frac{1+\log s}{n\ell}
             \ll_J\frac{\log Y}{Y}.
\]
From the product for $P_n$, logarithmic differentiation gives
\[
 \frac{|R|}{S}
 \le\sum_{\operatorname{ord}(\zeta)=n}
         \frac B{|A-\zeta B|}
 \le \frac{n(V/U)^\ell}{1-(V/U)^\ell}.
\]
Consequently
\[
 0<\frac{|T|}{N}
 \le W B(X)\sum_{p\mid N}\frac1p
        +\ell k C W\frac{|R|}{S}.
\]
The last summand tends uniformly to zero, since $n=O(\log Y)$,
$\ell>Y/(2n)$ and $V/U<1$. In the first case the other summand
is $O(Y^{\varepsilon+\theta-1}\log Y)$ and tends to zero as well.
In the second, $W$ is fixed, and this summand is bounded by a
constant times $c_2$ for large $Y$. Choose $c_2$ small enough to
make it less than $1/2$. In either case we obtain $0<|T|<N$,
contradicting divisibility. Thus every such $N$ supplies at least
one prime satisfying~\eqref{eq:avoid-set}.

\emph{Step 5. Counting.}
A prime so obtained specifies $n\ell$ by~\eqref{eq:avoid-order}.
Its largest prime divisor is $\ell>n$, so it specifies the pair
$(n,\ell)$ uniquely. By the prime number theorem the number of
primes in $(Y/(2n),Y/n]$ is at least a constant times
$Y/(n\log Y)$, uniformly since the smallest left endpoint tends
to infinity. For $n=M_0$ this gives the second assertion. In the
first case the sum of $1/n$ over the indicated multiples of $M_0$
is at least a positive constant times $\log\log Y$, by comparison
with the integral of $1/t$. This gives the claimed count since
$Y=\log X/\log J$.
\end{proof}

\begin{corollary}\label{cor:factorialexponents}
Fix integers $a\ge2$ and $C\ge1$. There exists a constant $c>0$
such that for every sufficiently large $D$, no parameter
\[
 \lambda=\pm a^{bD!/C},\qquad
       1\le b\le c\frac{\log D}{\log\log D},\quad b\in\Z ,
\]
satisfies~\eqref{eq:powergoal}. In particular every fixed positive
rational multiple of $D!$ in the exponent is excluded eventually.
\end{corollary}
\begin{proof}
Apply the second part of Theorem~\ref{th:avoid} with
$x=a$, $M_0=1$ and $X=D$. Choose $c=c_2$. The prime $p$ supplied
by the theorem exceeds $a,C+1$ and the upper bound on $b$ for
large $D$. Since $p\le D$, the distinct integers $C$ and $p-1$
occur among the factors of $D!$. Thus $m=bD!/C$ is divisible by
$p-1$ and $\vp(m)=\vp(D!)=b_p$. For $\lambda=\varepsilon a^m$
we have $\lambda\equiv\varepsilon\bmod p$.
The first part of~\eqref{eq:forcedexps} forces $w_p=1$, and the
second part, after canceling the unit $D!/p^{b_p}$, gives
\[
 \varepsilon b q_p(a)\equiv C\pmod p .
\]
This contradicts~\eqref{eq:avoid-set} for the signed integer
$\varepsilon b$. The same prime works for the entire stated range
and both signs.
\end{proof}

\subsection{An infinite family of prime dimensions}\label{sec:jointprime}
\begin{corollary}\label{cor:jointprime}
Fix an integer $M_0\ge1$. For at least
\[
 c\,\frac{\log X\,\log\log\log X}{\log\log X}
\]
primes $p\le X$ with
$p\equiv1\bmod M_0$, the complete set of cubic pairs in
dimension $d=p$ is $p\Zp\times p^3\Zp$. At those primes
the first two heights suffice. Here $c>0$ depends only on $M_0$ and $X$ is sufficiently large.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:avoid} to $x=2$, $C=2$, $\theta=0$.
In particular $b=1$ is among the excluded congruences, so that
$q_p(2)\ne 2$. The first diagonal test gives $v\equiv u\bmod p$,
as follows from $\mathcal C F_u\equiv F_u\bmod p$ and comparison
of the coefficient of $M$. Thus $u$ and $v$ are either both units
or both nonunits. In the first case Theorem~\ref{th:prime-dimension}
precludes the second height. In the second, the diagonal test at
height one forces $p^3\mid v$, as in Lemma~\ref{lem:zero-class}.
That lemma proves sufficiency at every height in all directions.
\end{proof}

Here the dimension varies with the prime. In the original global
problem the dimension must stay fixed while the prime varies. For
example, for any finite set of primes at least five, a nonzero
multiple of the cube of their product passes every one of the
corresponding cubic tests with unchanged parameter. Thus even
an exhaustive classification at a finite set of primes cannot by
itself settle the unbounded fixed-dimension question.

\section{Consequences of the density theorem for the parameter}
\label{sec:movingapplications}

We record the external input with its quantifiers. The Fermat
part of Theorem~A\,\cite{P07} gives the following result.
For each cutoff $X$ choose a single rational $c_X=h_X/k_X$
in lowest terms with $k_X>0$ and
$\log(2+|h_X|+k_X)=o(X)$. The lower limit as $X\to\infty$ of
\[
 \frac{\#\{5<p\le X:\ p\text{ prime},\ p\nmid k_X,\
                   q_p(2)\ne c_X\bmod p\}}{\pi(X)}
\]
is greater than $0.23158$, where $\pi(X)$ counts primes up to $X$.
The proof in the companion manuscript uses no results of this
paper. The preceding sections are independent of this estimate.

\begin{corollary}\label{cor:positiveprime}
The primes $p$ for which two heights suffice to force the full
cubic classification $p\Zp\times p^3\Zp$ in dimension $d=p$
have lower relative density greater than $23.158\%$. Their lower
relative logarithmic density, with weights $1/p$, is at least $35.5895\%$.
\end{corollary}
\begin{proof}
Take $c_X=2$. At every prime counted by the density theorem
the argument of Corollary~\ref{cor:jointprime} applies verbatim.
In particular the unit class is excluded through height two.
Lemma~\ref{lem:zero-class} supplies all the other pairs.
For the second assertion use the lower relative logarithmic
density bound for unequal even and odd shifts in
Corollary~12.4\,\cite{P07} for the same fixed target $2$.
Its lower bound $71179/200000$ is exactly $35.5895\%$. The primes discarded at the start form a finite set.
\end{proof}

\subsection{Excluding exponents close to a factorial in rational height}

\begin{corollary}\label{cor:factorial-ratio}
Let $D=d-1$ tend to infinity, and let $\lambda=\varepsilon 2^m$,
where $m=m_D\ge1$ is integral and $\varepsilon=\pm1$ may vary.
Write $m/D!=B/C$ in lowest terms with $B,C>0$. If
$\log(BC)=o(D)$, then for all sufficiently large $D$ the
congruences~\eqref{eq:powergoal} fail at some prime $5\le p\le D$
and height $r=v_p(D!)+1$. Equivalently, there is an absolute
$\delta>0$ such that every solution in sufficiently large dimension
satisfies $\max(B,C)\ge\exp(\delta D)$.
\end{corollary}
\begin{proof}
Suppose along a subsequence that all the indicated tests pass.
Set $b_p=v_p(D!)$ and $w_p=v_p(2^{p-1}-1)$.
The proof of Proposition~\ref{prop:other-parameters} uses only
$r=b_p+1$ to force both conditions of~\eqref{eq:forcedexps},
since $p^r>D$ and $r+b_p=2r-1$.
In particular, for $5\le p\le D$,
\[
 v_p(B)-v_p(C)=1-w_p,\qquad
 v_p(C)=w_p-1< p\log 2/\log p .
\]
Here the second equality uses coprimality and $w_p\ge1$.

We have $C\mid D!$. Call a prime $q\le D$ bad if
$v_q(D!/C)<j=\lfloor\log D/\log q\rfloor$.
Put $t=\lfloor D/q\rfloor$. Since $t\ge2^{j-1}\ge2(j-1)$,
\[
 v_q(C)\ge v_q(D!)-j+1\ge t-j+1\ge t/2\ge D/(4q).
\]
Thus $\sum_{q\ {\rm bad}}(\log q)/q\le4\log C/D=o(1)$,
so every fixed finite set of primes is eventually free of bad primes.
For a bad prime $q\le\sqrt D$, the bound on $v_q(C)$ would imply
$\log q<4q^2\log 2/D\le4\log 2$, impossible for large $D$.
All bad primes therefore exceed $\sqrt D$.

If $p\le D$ and $p-1\nmid D!/C$, some bad prime divides $p-1$.
The number of these $p$ is bounded by
\[
 \sum_{q\ {\rm bad}} D/q
 \le \frac{2D}{\log D}\sum_{q\ {\rm bad}}\frac{\log q}{q}
 =o(\pi(D)).
\]
The prime divisors of $BC$ contribute at most
$\sqrt D+2\log(BC)/\log D=o(\pi(D))$ more exceptions.
At every remaining prime $5<p\le D$, we have $p-1\mid m$,
$\lambda\equiv\varepsilon\bmod p$, $v_p(m)=b_p$ and $w_p=1$.
The digit equation in~\eqref{eq:forcedexps} becomes
\[
 \varepsilon\frac{B}{C}\frac{D!}{p^{b_p}}q_p(2)
 \equiv\frac{D!}{p^{b_p}}\pmod p,\qquad
 q_p(2)\equiv\varepsilon C/B\pmod p.
\]
This contradicts the displayed density estimate in
Section~\ref{sec:movingapplications} with target $\varepsilon C/B$ of
logarithmic height $o(D)$. The uniform lower bound follows
by taking a subsequence with $\log\max(B,C)/D\to0$ if it failed.
\end{proof}

\begin{corollary}\label{cor:factorial-ratio-many}
Under the hypotheses of Corollary~\ref{cor:factorial-ratio},
the proportion among primes up to $D$ for which
\[
 v_p\left(A_{p^r}(-\lambda)-A_{p^{r-1}}(-\lambda)\right)=2r-1,
 \qquad r=v_p(D!)+1,
\]
has lower limit greater than $0.23158$.
\end{corollary}
\begin{proof}
Without assuming that any tests pass we still have
$\sum_{q\ {\rm bad}}(\log q)/q=o(1)$, by the same argument
using only $C\mid D!$ and $\log C=o(D)$.
Bad primes above $\sqrt D$ cost $o(\pi(D))$ exceptions as before.
For each bad prime $q\le\sqrt D$, apply the Brun--Titchmarsh
inequality~\cite[Theorem 2, (1.10)]{MontgomeryVaughan}
with $x=1$, $y=D$, modulus $q$ and residue $1$. This gives
\[
 \#\{p\le D:p\text{ prime},\ p\equiv1\bmod q\}
 \le\frac{2D}{(q-1)\log(D/q)}\le\frac{8D}{q\log D}.
\]
The sum over these $q$ is $o(\pi(D))$ because
$\sum_{q\ {\rm bad}}1/q=o(1)$.
Discarding also $p\mid BC$ leaves $p-1\mid m$ and $v_p(m)=b_p$
outside $o(\pi(D))$ exceptions. Hence $h=b_p+w_p$.
When $w_p>1$, equation~\eqref{eq:height-obstruction} gives
the asserted valuation. When $w_p=1$ and
$q_p(2)\ne\varepsilon C/B$ in $\mathbb F_p$, the two
contributions of valuation $r+b_p$ in the proof of
Proposition~\ref{prop:other-parameters} do not cancel.
The valuation is again $r+b_p=2r-1$.
The density estimate in Section~\ref{sec:movingapplications} gives the lower bound.
\end{proof}

Here is an elementary proof of the weaker bound
$O(D/(q\log D))$ needed above, also recording the quadratic
sieve argument behind it. Write $N=D/q\ge\sqrt D$,
$z=N^{1/8}$ and let $\mathcal T$ consist of squarefree
$d\le z$ coprime to $q$. Put $G=\sum_{d\in\mathcal T}1/\varphi(d)$.
Summing $1/n$ over all positive integers with radical $d$ gives
$\prod_{\ell\mid d}\sum_{a\ge1}\ell^{-a}=1/\varphi(d)$.
Therefore, with $H(x)=\sum_{n\le x}1/n$,
\[
 G\ge H(z)-q^{-1}H(z/q)\ge\tfrac12\log z .
\]
For $d\in\mathcal T$ put
$y_d=\mu(d)/(\varphi(d)G)$ and
$\rho_d=d\sum_{dk\in\mathcal T}\mu(k)y_{dk}$,
where $\mu$ denotes the M\"obius function.
Then $\rho_1=1$, $|\rho_d|\le d$, and inversion gives
$\sum_{e\mid d,\ d\in\mathcal T}\rho_d/d=y_e$
for each $e\in\mathcal T$, since all divisors remain in the set.
The square below equals one for primes $qn+1>z$.
Each pair $d,f$ contributes $N/[d,f]+O(1)$ indices $n$,
since $[d,f]=\operatorname{lcm}(d,f)$ is coprime to $q$. Thus
\begin{align*}
 \#\{p\le D:p\text{ prime},\ p\equiv1\bmod q\}
 &\le z+\sum_{1\le n\le N}
 \left(\sum_{\substack{d\in\mathcal T\\d\mid qn+1}}\rho_d\right)^2\\
 &=z+N\sum_{d,f\in\mathcal T}
 \frac{\rho_d\rho_f}{df}\gcd(d,f)+O(z^4)\\
 &=z+N\sum_{e\in\mathcal T}\varphi(e)y_e^2+O(z^4)
 =z+N/G+O(z^4).
\end{align*}
Here $\gcd(d,f)=\sum_{e\mid d,\ e\mid f}\varphi(e)$
and the error uses $(\sum_{d\le z}d)^2=O(z^4)$.
As $\log N\ge(\log D)/2$, this proves the required estimate.

\subsection{The same integer in two dimensions}

There is an additional restriction on the set of dimensions
at which a prescribed parameter could occur. It only requires
the quadratic congruences, and is independent of the density
estimates.

\begin{theorem}\label{th:dimensionrigid}
Suppose $4\le D<E$ and $-\lambda\in\mathscr S_D\cap\mathscr S_E$
with $\lambda\ne0$. Put $h=E-D$, $P=E!/D!$.
Then
\begin{equation}\label{eq:twodimprod}
 \prod_{\substack{5\le p<2D\\p\nmid\lambda}}p\mid P-1,
 \qquad
 \prod_{\substack{5\le p<2D\\p\mid P}}p^2\mid\lambda ,
\end{equation}
where products are over primes. In particular, any nonzero
integer supported on the primes $2,3$ can occur in at most one
dimension $d\ge5$. For unrestricted common nonzero parameters,
as $D\to\infty$ uniformly in $E>D$,
\begin{equation}\label{eq:twodimheight}
          \log|\lambda|\ge (4-o(1))
                         \frac{D\log\log D}{\log D}.
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step 1. Comparing the two factorials.}
Fix $5\le p<2D$ with $p\nmid\lambda$. For any $J\in\{D,E\}$
we have $p<2J$. If $p\le J$, equation~\eqref{eq:parameter-digit}
forces
\[
 v_p(\lambda^p-\lambda)=v_p(J!)+1,\qquad
       \frac{\lambda^p-\lambda}{p^{v_p(J!)+1}}
                      \equiv\frac{J!}{p^{v_p(J!)}}\pmod p.
\]
The same assertions hold if $J<p<2J$. Indeed in that case
$a=1$ in~\eqref{eq:first-polys}, and~\eqref{eq:first-v}
for $u=v=-\lambda$ gives $\lambda^p-\lambda\equiv pJ!\bmod p^2$.
This first digit applies under the quadratic hypothesis since
it comes from $A_p(u)-d!$ modulo $p^2$ alone, in dimension
$d=J+1$. Thus $v_p(E!)=v_p(D!)$, and division of the two unit
congruences gives $P\equiv1\bmod p$. This proves the first
divisibility. Any prime $5\le p<2D$ dividing $P$ therefore
divides $\lambda$. Lemma~\ref{lem:zero-class} at exponent two
forces $p^2\mid\lambda$, proving the second divisibility.

\emph{Step 2. Support on two small primes.}
If $\lambda$ is supported on $2,3$, then $P$ cannot be divisible
by five, so $h\le4$. For $D\ge128$, the elementary estimate
$\vartheta(2D)>D/2$ in the proof of Lemma~11.3\,\cite{P04}
gives
\[
 \sum_{5\le p<2D}\log p>D/2-\log6>4\log(D+4).
\]
The last inequality holds at $128$ and the difference increases.
This contradicts the first divisibility since $0<P-1<(D+4)^4$.
For $11\le D\le30$ the product of the primes from $5$ through
$19$ is $1\,616\,615>34^4$, and for $31\le D\le127$ the product
through $29$ is $1\,078\,282\,205>131^4$. These give the same
contradiction. For $D=4,6,9,10$, the first factor $D+1$ is
divisible by a prime in $[5,2D)$. For $D=5,7,8$, avoiding
the primes $5,7$ in $P$ leaves respectively
$P=6$, $P\in\{8,72\}$ and $P=9$. None is one modulo $35$.

\emph{Step 3. Size for arbitrary support.}
It suffices to consider sequences with
$\log|\lambda|=O(D\log\log D/\log D)=o(D)$, since any failure
of~\eqref{eq:twodimheight} would give such a sequence.
The prime number theorem and~\eqref{eq:twodimprod} give
\[
    \log(P-1)\ge\vartheta(2D)-\log6-\log|\lambda|
                  =(2-o(1))D .
\]
Also $h<D$ for large $D$, since otherwise every prime
$5\le p\le D$ would divide $P$ and its square would divide
$\lambda$, contradicting $\log|\lambda|=o(D)$. Thus
$\log P\le h\log(2D)$ and $h\ge(2-o(1))D/\log D$.

To count the large prime divisors of the block use
$\binom{D+h}{h}=P/h!$. By Legendre's formula the exponent of
any prime $q$ in this binomial coefficient is at most
$\lfloor\log(2D)/\log q\rfloor$, since each difference of
floors is zero or one. All primes $q\le\sqrt{2D}$ together
therefore contribute at most $\sqrt{2D}\log(2D)$ to its
logarithm. Larger prime factors occur to exponent one,
divide $P$, and are strictly less than $2D$. By the second
divisibility their squares divide $\lambda$. Consequently
\[
 \log|\lambda|\ge 2\log\binom{D+h}{h}
                              -2\sqrt{2D}\log(2D).
\]
The binomial coefficient increases with $h$. Choose an integer
$h_0\le h$ with $h_0\sim 2D/\log D$, for example the minimum
of $h$ and $\lfloor2D/\log D\rfloor$. The product formula gives
\[
 \log\binom{D+h}{h}
   \ge\sum_{j=1}^{h_0}\log\frac{D+j}{j}
   \ge h_0\log(D/h_0)
   =(2+o(1))\frac{D\log\log D}{\log D}.
\]
The subtracted error is of smaller order, proving the claim.
\end{proof}

\subsection{A factorial growth bound for powers of two}

\begin{corollary}\label{cor:twofactorial}
For any sequence of solutions of~\eqref{eq:powergoal} with
$\lambda=\pm2^m$ and $D\to\infty$,
\[
 \liminf\frac{\log m}{D\log D}
 \ >\ \frac{1+0.47458264893787679}{2}=0.737291324468938395 .
\]
\end{corollary}

\begin{proof}
Take $Y=\lfloor\sqrt D\rfloor$ and write $b_p=v_p(D!)$,
$w_p=v_p(2^{p-1}-1)$. By~\eqref{eq:forcedexps},
$v_p(m)=b_p+1-w_p$ for $5\le p\le D$. The proof of
\eqref{eq:forcedproduct} with $x=Y$ bounds the contribution
of $5\le p\le Y$ alone by
\[
 \sum_{5\le p\le Y}v_p(m)\log p
                  \ge\tfrac12D\log D-O(D).
\]
At a prime $Y<p\le D$ for which $q_p(2)\ne0\bmod p$ we have
$w_p=1$ and $b_p=\lfloor D/p\rfloor$. These disjoint primes
add at least
\[
      D\sum_{\substack{Y<p\le D\\q_p(2)\ne0\bmod p}}
                              \frac{\log p}{p}-\vartheta(D).
\]
Use the zero-target interval estimate in Theorem~18.2\,\cite{P07},
obtained by refining the integral estimate for the kernel of
Ogarko~\cite[Section~7.2 and Theorem~1.2]{OgW}.
The hypotheses of Theorem~14.2\,\cite{P07} hold here because
$Y=\lfloor\sqrt D\rfloor\to\infty$ and $D/Y\to\infty$.
In particular the estimate applies on the whole interval $(Y,D]$
and gives
\[
 \liminf_{D\to\infty}
 \frac{1}{\log(D/Y)}
 \sum_{\substack{Y<p\le D\\q_p(2)\ne0\bmod p}}
                         \frac{\log p}{p}>0.47458264893787679 .
\]
This step requires an interval estimate because subtracting two
lower bounds for initial segments does not bound their difference
from below. Divide the two contributions by $D\log D$.
Since $\log(D/Y)/\log D\to1/2$ and $\vartheta(D)=O(D)$,
their lower limits are at least $1/2$ and strictly greater than
$0.47458264893787679/2$, respectively. This proves the claim.
\end{proof}

\section{How many dimensions can share one parameter?}
\label{sec:manydimensions}
For a nonzero integer $\lambda$, write
\[
 \mathcal D(\lambda)=\{D\ge4:-\lambda\in\mathscr S_D\},\qquad
 s(\lambda)=\#\{p\ge5:p\text{ prime},\ p\mid\lambda\}.
\]
Here $D$ is one less than the dimension. We shall give an upper
bound that remains unchanged when a fixed base is raised to an
arbitrarily large power.

\begin{theorem}\label{th:manydimensions}
With $S=2+s(\lambda)$ and $Y=2+\log|\lambda|$ one has
\begin{equation}\label{eq:manydimensions}
 \#\mathcal D(\lambda)\ll S^{3/4}\log S,\qquad
 \#\mathcal D(\lambda)\ll Y^{3/4}(\log Y)^{1/4}.
\end{equation}
The implied constants are absolute. Both bounds apply also to
the set of dimensions at cubic precision.
\end{theorem}

When $s(\lambda)=0$, Theorem~\ref{th:dimensionrigid} gives at
most one dimension. To handle larger supports we compare several
dimensions at once. A prime $p$ above $2D$ can now be used,
despite the presence of several terms in~\eqref{eq:first-polys}.

\subsection{Eliminating the parameter on a range of primes}

\begin{lemma}\label{lem:shiftedfactorials}
Suppose that $D+h_0,\ldots,D+h_a\in\mathcal D(\lambda)$ with
$0=h_0<h_1<\cdots<h_a\le H$ and $1\le a\le D/2$.
Define
\[
 R_j(h)=\prod_{t=1}^{h}\binom{j(D+t)}j,
 \qquad
 \Delta_a=\det\big(R_j(h_i)\big)_{0\le i,j\le a}.
\]
Then
\begin{equation}\label{eq:detheightmany}
    1\le\Delta_a\le
           2\{a(D+H)\}^{H a(a+1)/2},\qquad
    \prod_{\substack{a(D+H)<p\le(a+1)D\\p\nmid\lambda}}p
           \ \mid\ \Delta_a .
\end{equation}
Products indexed by $p$ here and below are over primes.
\end{lemma}

\begin{proof}
\emph{Step 1. A common linear dependence.}
At a prime in the product put $J=D+h_i$. Then
$aJ<p$ and $p\le(a+1)J$, whence $\lfloor(p-1)/J\rfloor=a$.
As in Step~1 of Theorem~\ref{th:dimensionrigid}, the quadratic
test gives~\eqref{eq:first-v}, now retaining all $a$ terms.
Substituting $u=-\lambda$ cancels the signs since
$(-1)^{j-1}(-\lambda)^{1-j}=\lambda^{1-j}$. Thus
\[
 \frac{\lambda^p-\lambda}{p}
 \equiv \sum_{j=1}^a \frac{\lambda^{1-j}}{j}
                    \frac{(jJ)!}{j!^J}\pmod p .
\]
The quotient on the left is an integer. For $j\ge1$,
\[
 \frac{(jJ)!}{j!^J}
 =\frac{(jD)!}{j!^D}
      \prod_{t=1}^{h_i}\frac{(j(D+t))!}{j!\,(j(D+t-1))!}
 =\frac{(jD)!}{j!^D} R_j(h_i).
\]
Also $R_0(h_i)=1$. Consequently the matrix in the statement
annihilates, modulo $p$, the column with entries
\[
 -\frac{\lambda^p-\lambda}{p},\qquad
 \frac{\lambda^{1-j}}{j}\frac{(jD)!}{j!^D}
                           \quad (1\le j\le a).
\]
The entry for $j=1$ is $D!$, a unit. This proves the
divisibility in~\eqref{eq:detheightmany}.

\emph{Step 2. Dominance of the diagonal product.}
For $B=D+t$, a choice of $j$ elements from the first $jB$
positions followed by one from the next $B$ positions is
a particular choice of $j+1$ elements from $(j+1)B$.
Hence
\[
 \binom{(j+1)B}{j+1}\ge B\binom{jB}j .
\]
Multiplication over $h<t\le h'$ and adjacent column indices
from $j$ to $k-1$ gives, for $h<h'$ and $j<k$,
\[
 \frac{R_j(h)R_k(h')}{R_k(h)R_j(h')}
       \ge (D+1)^{(h'-h)(k-j)}\ge D+1 .
\]
Swapping adjacent inverted columns in a permutation term
therefore increases its absolute value by a factor at least
$D+1$. Sorting a permutation $\sigma$ takes precisely
$\operatorname{inv}(\sigma)$ such swaps. With $B_0=\prod_{i=0}^a
R_i(h_i)$ and $x=1/(D+1)$, the sum of absolute values of the
other terms is bounded by
\[
 B_0\left(\sum_{\sigma}x^{\operatorname{inv}(\sigma)}-1\right)
 =B_0\left(\prod_{j=1}^{a}(1+x+\cdots+x^j)-1\right)
 \le B_0\big((1+1/D)^a-1\big)<B_0 .
\]
The equality follows by inserting the largest symbol in
each possible position. The last inequality uses $a\le D/2$
and $\exp(1/2)<2$. Thus $0<\Delta_a<2 B_0$. Finally
$\binom{j(D+t)}j\le\{a(D+H)\}^j$ for $1\le j\le a$.
Summing the exponents $j h_j$ gives at most $H a(a+1)/2$.
Integrality completes the proof.
\end{proof}

\begin{proposition}\label{prop:clusterweight}
Suppose that $D\in\mathcal D(\lambda)$ and at least $L$ further
elements of $\mathcal D(\lambda)$ lie in $(D,D+H]$, with integers
$1\le L\le D/2$ and $L\le H<D$. Put $W=(L+1)D$ and
\[
 T_\lambda(W)=\sum_{\substack{5\le p\le W\\p\mid\lambda}}\log p .
\]
Then
\begin{align}
 T_\lambda(W)
 &\ge \vartheta(W)-\log6-H\log(D+H)\notag\\
 &\hspace{5mm}-
 \sum_{a=2}^L\left(aH\log W+\log 2+
           \frac{Ha(a+1)}{2}\log(a(D+H))\right).
 \label{eq:clusterweight}
\end{align}
In particular, along any such sequence with $D\to\infty$ and
$L^2H\log D=o(D)$, one has
\[
   \log|\lambda|\ \ge\ (2-o(1))(L+1)D.
\]
The coefficient $2$ can be replaced by $3$ if the same
dimensions all satisfy the cubic condition.
\end{proposition}

\begin{proof}
For the primes $5\le p\le2D$ that are units for $\lambda$,
use~\eqref{eq:twodimprod} with the first two dimensions.
Their logarithmic weight is at most $H\log(D+H)$, since
$2D$ is composite. For each $2\le a\le L$, consider the
remaining interval $(aD,(a+1)D]$. Its part up to $a(D+H)$
contains at most $aH$ integers, costing at most $aH\log W$.
Apply Lemma~\ref{lem:shiftedfactorials} to the first $a+1$
dimensions for the rest. The logarithm of the determinant
bounds the weight of all primes there not dividing $\lambda$.
This proves~\eqref{eq:clusterweight}. Its total loss beyond
$\log 6$ is $O(HL^3\log D)$, which is $o(W)$ under the
stated assumption. By the prime number theorem
$T_\lambda(W)\ge(1-o(1))W$. Every prime counted has its
square dividing $\lambda$ by Lemma~\ref{lem:zero-class}, or
its cube in the cubic case. Summing proves both conclusions.
\end{proof}

\begin{example}
If $D,D+1,D+2\in\mathcal D(\lambda)$, write
$b_i=\binom{2(D+i)}2=(D+i)(2D+2i-1)$. The second determinant
reduces to
\begin{align*}
 \Delta_2
 &=\det\begin{pmatrix}
 1&1&1\\
 1&D+1&b_1\\
 1&(D+1)(D+2)& b_1b_2
 \end{pmatrix}\\
 &=D(b_1b_2-1)-(b_1-1)((D+1)(D+2)-1).
\end{align*}
It controls every unit prime in $(2D+4,3D]$. For the first
two dimensions $P-1=D$ in~\eqref{eq:twodimprod}. Thus the
two determinants together force $\log|\lambda|\ge(6-o(1))D$
along any unbounded sequence of consecutive triples.
\end{example}

\subsection{From clusters to a uniform count}

\begin{proof}[Proof of Theorem~\ref{th:manydimensions}]
\emph{Step 1. At most one very large dimension.}
Let $q$ be the smallest prime at least five not dividing
$\lambda$. By the prime number theorem, $q\le C_0 S\log S$
for an absolute $C_0$. For two elements $D<E$ of
$\mathcal D(\lambda)$ with $D\ge q$, equation~\eqref{eq:twodimprod}
forces $h=E-D<q$, since otherwise the block from $D+1$ to $E$
would contain a multiple of $q$. Thus
\[
 \vartheta(2D)-\log 6
 \le s(\lambda)\log(2D)+\log(E!/D!-1)
 \le (s(\lambda)+q)\log(2D).
\]
As $\vartheta(2D)\gg D$, this implies
$D\ll S(\log S)^2$. Indeed $t/\log(2t)$ is increasing for
$t\ge4$ and at $t=C S(\log S)^2$ exceeds any prescribed
constant multiple of $S\log S$ when $C$ is sufficiently large.
Fix such a constant and put $B=C S(\log S)^2$, enlarging it
so that $B\ge q$. There is at most one element above $B$.

\emph{Step 2. Choosing the number of dimensions to compare.}
From~\eqref{eq:clusterweight} there are absolute $c>0$ and
$D_0$ such that for $D\ge D_0$,
\begin{equation}\label{eq:clusterhalf}
 L^2H\log D\le cD\quad\Longrightarrow\quad
 T_\lambda((L+1)D)\ge (L+1)D/2
\end{equation}
whenever the hypotheses of the proposition hold. In fact take
$\vartheta(W)\ge 3W/4$ and make the total loss at most $W/4$.

We may suppose $S$ sufficiently large, since Step~1 gives
a uniform bound for bounded $S$. Fix $K=6$ and put
$T=C_1 S^{3/4}\log S$ with $C_1\ge1$ sufficiently large.
Count integers below $T$ trivially. In a dyadic interval
$[X,2X)$ with $T\le X\le B$ take
\[
 L=\left\lceil K S\log S/X\right\rceil,\qquad
 H=\left\lfloor\frac{cX}{L^2\log(2X)}\right\rfloor .
\]
Throughout this range $L\le K S^{1/4}+1$, $L\le X/2$,
and $H<X$. Also $H\ge L$ for large $S$, because
\[
 \frac{X}{L^3\log(2X)}
 \ge \frac{T}{(K S^{1/4}+1)^3\log(2T)}
 \longrightarrow \frac{4C_1}{3K^3}>\frac2c
\]
by the choice of $C_1$.

If there were $L+1$ elements in any subinterval of length $H$
inside $[X,2X)$, let $D$ be the first of them. Our choice
guarantees $L^2H\log D\le cD$, so~\eqref{eq:clusterhalf}
would give
\[
 \tfrac12 (L+1)D\le T_\lambda((L+1)D)
                         \le S\log((L+1)D).
\]
But the left side is at least $(K/2)S\log S$ and
$(L+1)D\le 4B+2K S\log S$, whose logarithm is at most
$2\log S$ for all sufficiently large $S$. This contradicts
$K=6$.

\emph{Step 3. Summation.}
Partitioning the dyadic interval into at most $1+X/H$
subintervals of length at most $H$ gives a count bounded by
\begin{align*}
 L(1+X/H)&\ll L^3\log(2X)\\
 &\ll \log S+\frac{S^3(\log S)^4}{X^3}.
\end{align*}
Sum over $X=2^jT\le B$. The first terms cost $O((\log S)^2)$,
and the geometric series in the second costs
$O(S^3(\log S)^4/T^3)=O(S^{3/4}\log S)$.
Including Step~1 and the initial interval proves the first
bound in~\eqref{eq:manydimensions}.

If $s=s(\lambda)$, the product of $s$ distinct primes is
at least $(s+1)!$. Hence $\log|\lambda|\gg s\log(s+1)$
for $s\ge1$, which gives $S\ll Y/\log Y$ by monotonicity.
Substitution proves the second bound. Cubic precision implies
quadratic precision, completing the proof.
\end{proof}

\section{Exclusions with no upper bound on the exponent}
\label{sec:wieferichpowers}

We turn from counting dimensions to excluding a whole infinite
set of integers in each of a range of fixed dimensions.
At an ordinary prime for the Fermat quotient a necessary equation
determines one digit of the exponent. At a Wieferich prime for
the same base this digit disappears. Combining the two phenomena
gives finite certificates.

\begin{theorem}\label{th:powercert}
Let $D\ge4$, let $m\ge1$ be an integer and let
$\lambda=\varepsilon b^m$ with $\varepsilon\in\{1,-1\}$.
For each base in the table, if $-\lambda\in\mathscr S_D$ then
both $D\ge N_b$ and $m\ge 10^{k_b}$.
\[
\begin{array}{c|r|r}
 b&N_b& k_b\\ \hline
 2&1184&2487\\
 3&667&1238\\
 5&40487&140034\\
 7&201205&842838\\
 17&46021&166239
\end{array}
\]
Since $D=d-1$, exclusion holds for $5\le d\le N_b$.
The first dimensions left by these lower bounds, in table order,
are $1185,668,40488,201206,46022$. In particular every one of
the five bases is excluded through dimension $667$.
In addition, the following restrictions hold.
\begin{enumerate}
\item For $b=2$ and $D<3511$ the only remaining values of $D$
are in
\[
 \{1184,1205,1227,1325,1463,1638,1657,1739\}.
\]
\item For $b=7$ and $D<491531$ the only remaining value is $201205$.
\item For $b=3$ and $D<1006003$ there are at most $31$ remaining
values, listed in the accompanying computation.
\end{enumerate}
These are necessary conditions. No value left by the computation
is asserted to work.
\end{theorem}

\begin{proof}
\emph{Step 1. Reducing the exponent.}
For a prime $q\ge5$ with $q\nmid b$, write $o_q$ for the order
of $b$ modulo $q$ and $q_q(b)=(b^{q-1}-1)/q\bmod q$.
For $X\in\mathbb F_q$ define
\[
 B_{q,D}(X)=\sum_{j=1}^{\lfloor(q-1)/D\rfloor}
       \frac{(Dj)!}{j!^D\,j}X^j.
\]
In particular this is zero for $q\le D$. We claim that
\begin{equation}\label{eq:wieferichpower}
      m q_q(b)= B_{q,D}(\varepsilon b^{-m})
                                 \quad\text{in }\mathbb F_q .
\end{equation}
For $q>D$ divide the first congruence in the proof of
Lemma~\ref{lem:shiftedfactorials} by $\lambda$, using $J=D$
and $a=\lfloor(q-1)/D\rfloor$. That first congruence itself
requires only one dimension, with no bound on $a$.
For $q\le D$, equation~\eqref{eq:parameter-digit} gives
$\lambda^q-\lambda\equiv0\bmod q^2$. In both cases the
left side after division by $q\lambda$ is
\[
 \frac{\lambda^{q-1}-1}{q}
 =\frac{(1+q\,((b^{q-1}-1)/q))^m-1}{q}
 \equiv m q_q(b)\pmod q.
\]
The sign disappears because $q-1$ is even.

\emph{Step 2. A finite recursion.}
Choose a prime $p$ for which $q_p(b)=0$ and a positive
integer $B$. Choose an ordered list $Q$ of auxiliary primes
$q$ with $q_q(b)\ne0$. Starting at $L=B$, require at every
step $o_q\mid L$ and $q\nmid L$, and replace $L$ by $Lq$.
Require that $o_p$ divide the final $L$. For either sign start
with each $0\le t<B$. If $m\equiv t\bmod L$, then
$b^{-m}=b^{-t}$ modulo $q$. Thus~\eqref{eq:wieferichpower}
forces $m\equiv v\bmod q$, where
\[
 v=q_q(b)^{-1} B_{q,D}(\varepsilon b^{-t}).
\]
Among the lifts $t+Lj$, $0\le j<q$, exactly one has this
residue, namely the one with $j\equiv(v-t)L^{-1}\bmod q$.
Set $t\leftarrow t+Lj$ before updating $L$. Inductively every
possible $m$ occurs in the resulting classes. At the last step
reduce $t$ modulo $o_p$, retaining distinct residues separately
for each sign. Since $q_p(b)=0$, the final necessary test is
simply
\begin{equation}\label{eq:wpzero}
                B_{p,D}(\varepsilon b^{-t})=0 .
\end{equation}
In particular the calculation has no cutoff in $m$.

If $D\ge\max Q$, every step forces $m\equiv0\bmod q$.
By the Chinese remainder theorem, the possible residues modulo
$o_p$ are then all multiples of $\gcd(o_p,\prod_{q\in Q}q)$,
since the initial residue modulo $B$ was unrestricted.
In the row $b=7$, $p=491531$, we use one more restriction
in this range. The identity $7^4-1=2400$ gives $w_5=2$.
By~\eqref{eq:forcedexps},
$v_5(m)=v_5(D!)-1\ge1$ for $D\ge10$. We therefore also
require $5\mid t$ in that row when $D\ge\max Q$, since
$5\mid o_p$.

\emph{Step 3. Integer computations.}
The following table gives the complete inputs. The last column
counts the values of $D$ in $4\le D<p$ for which at least one
of the two signs passes~\eqref{eq:wpzero}.
\[
\begin{array}{r|r|r|r|l|r}
 b&p&o_p&B&Q&\#D\\ \hline
 2&1093&364&12&7,13&3\\
 2&3511&1755&108&5,13&33\\
 5&20771&10385&30&11,31,67&2\\
 5&40487&40486&108&31,163,653&2\\
 17&46021&7670&12&5,13,29,59&0\\
 7&491531&245765&180&11,13,19,199&1\\
 3&1006003&1006002&144&7,41,83,499,55889&31
\end{array}
\]
For reproducibility, \texttt{power\_sieve.py} runs a C++17 program that verifies primality
by trial division, computes the orders by multiplication and
checks the divisibility and unit hypotheses in Step~2.
It computes Fermat quotients by modular powering modulo the
square, with products in signed 128-bit arithmetic.
For each modulus $q$ it tabulates $i!$, $1/i$ and $1/i!$
for $1\le i<q$. The inverse recurrence is
\[
 i^{-1}\equiv-\lfloor q/i\rfloor (q\bmod i)^{-1}\pmod q
 \quad(i>1)
\]
by writing $q=i\lfloor q/i\rfloor+(q\bmod i)$.
At dimension index $D$, compute
$c_j=(Dj)!\,(1/j!)^D(1/j)$ from these tables.
For each input $X$, start at $y=0$ and replace
$y\leftarrow(y+c_j)X$ in decreasing order from
$j=\lfloor(q-1)/D\rfloor$ to $1$. The result is exactly
$B_{q,D}(X)$. This describes all polynomial evaluations,
including the final one at $p$.

The complete lists are in \texttt{power\_sieve.txt}.
The first row leaves $154,230,293$, all excluded in the
second row. The second row has the eight displayed values
at or above $1093$. For base five the two lists are
$\{6723,8940\}$ and $\{14931,16823\}$. Both lists lie
below $20771$ and are disjoint. The last three rows give,
respectively, the empty set, the singleton $\{201205\}$
and a set of minimum $667$. This proves the dimension claims.

\emph{Step 4. A divisor of every remaining exponent.}
For each $q$ from five to $N_b$ prime to $b$ put
$w_q=v_q(b^{q-1}-1)$. By~\eqref{eq:forcedexps},
\[
 v_q(m)=v_q(D!)+1-w_q\ge v_q(N_b!)+1-w_q .
\]
It follows that
\[
 M_b=\prod_{\substack{5\le q\le N_b\\q\nmid b}}
 q^{\max\{0,\,v_q(N_b!)+1-w_q\}}\quad\mid\quad m .
\]
The independent integer computation \texttt{power\_bound.py}
evaluates $v_q(N_b!)$ by summing $\lfloor N_b/q^j\rfloor$
until zero, and $w_q$ by testing $b^{q-1}\bmod q^{j+1}$
until it differs from one. The product is formed by repeated
pairwise multiplication. The data in \texttt{power\_bound.txt}
give $10^{k_b}\le M_b<10^{k_b+1}$, checked by exact integer
comparisons in every row. This proves the exponent claims.
\end{proof}

\subsection{Forcing primes into the support of a variable base}

There is a complementary improvement to~\eqref{eq:powlim}
that does not require any Wieferich prime. We retain the
notation $L=\log a$ and $e$ of Theorem~\ref{th:powgrowth}.

\begin{proposition}\label{prop:cyclosupport}
Under the hypotheses of~\eqref{eq:powlim}, put
\[
 \kappa=\prod_{\ell\ \mathrm{prime}}
 \left(1+\frac{(1-1/\ell)^{-1/2}-1}{\ell-1}\right).
\]
Then
\[
 \liminf_{D\to\infty}\frac{L^3}{e^2D\log D}
      \ge\frac{\kappa^2}{3}.
\]
The factor at two alone gives $\kappa^2\ge2$.
\end{proposition}

\begin{proof}
For $5\le p\le D$ with $p\nmid a$, put $t=\operatorname{ord}_p(a)$.
Among the factors $\Phi_j(a)$ of $a^{p-1}-1$, indexed by $j\mid p-1$,
only $\Phi_t(a)$ is divisible by $p$. Indeed, the reductions
of the factors of $X^{p-1}-1$ have disjoint roots by separability,
and $t$ is the smallest positive exponent giving the root $a$.
Using the M\"obius product for the cyclotomic polynomial gives
\[
 \log\Phi_t(a)=\varphi(t)L+
       \sum_{j\mid t}\mu(t/j)\log(1-a^{-j})
        \le\varphi(p-1)L+2.
\]
Here $\varphi(t)\le\varphi(p-1)$ by divisibility, and
$\sum_{j\ge1}-\log(1-2^{-j})\le\sum_{j\ge1}2^{1-j}=2$.
Thus~\eqref{eq:forcedexps} implies the necessary inequality
\begin{equation}\label{eq:cycloprime}
   D\log p < p\{\varphi(p-1)L+2+\log m\}.
\end{equation}

It suffices to consider subsequences on which
$L=O((D\log D)^{1/3})$. By~\eqref{eq:powlim} the quantities
have comparable size. Set
\[
 X=\sqrt{D\log D/(3L)},\qquad
 M=\prod_{\ell\le z,\ \ell\ {\rm prime}}\ell
\]
for fixed $z\ge2$. Thus $X\asymp(D\log D)^{1/3}$.
For a reduced residue $c$ modulo $M$ put
\[
 g(c)=\prod_{\substack{\ell\mid M\\c\equiv1\bmod\ell}}
                   (1-1/\ell)^{-1/2}.
\]
Every prime $p\equiv c\bmod M$ satisfies
$\varphi(p-1)\le p/g(c)^2$. Fix $0<\delta<1/2$.
For $\delta X<p\le(1-\delta)g(c)X$ the right side
of~\eqref{eq:cycloprime} is therefore bounded by
\[
 (1-\delta)^2 X^2L + O_z(X(2+\log m))
       =((1-\delta)^2+o(1))D\log D/3 ,
\]
whereas its left side is $(1+o(1))D\log D/3$.
Thus each such prime in that class must divide $a$.

For $m=1$ each of these primes occurs at least twice by
Lemma~\ref{lem:zero-class}. For $m\ge2$ we count it once.
The prime number theorem in arithmetic progressions, with
fixed modulus $M$, gives
\[
 \liminf \frac{L}{eX}
   \ge (1-\delta)\frac{1}{\varphi(M)}
                    \sum_{c\bmod M}^{*}g(c)-\delta ,
\]
where the star restricts the sum to units. By the Chinese
remainder theorem the average factors over $\ell\mid M$.
Exactly one of the $\ell-1$ local choices contributes
$(1-1/\ell)^{-1/2}$ and all others contribute one. Thus the
average is the finite product defining $\kappa$ through $z$.
First let $\delta$ decrease to zero, then let $z$ tend to
infinity. The product converges since its factors are
$1+O(\ell^{-2})$. Squaring and using
$L^2/(e^2X^2)=3L^3/(e^2D\log D)$ proves the result.
\end{proof}

\subsection{The remaining fixed-dimension questions}\label{sec:fixed-open19}

For clarity we state negative answers to the two existence
questions in Straub's Remark~3.11 as conjectures of this paper.
The following statements refer to \emph{all} nonzero integers,
with the integer held fixed between scales and across primes.

\begin{conjecture}[Quadratic precision]\label{conj:fixedquadratic}
For every fixed integer $D\ge4$ one has $\mathscr S_D=\{0\}$.
Equivalently, for each nonzero integer $\lambda$ there are a
prime $p\ge5$ and a height $r\ge1$ such that
\[
 A_{p^r}(-\lambda)\not\equiv A_{p^{r-1}}(-\lambda)
                                  \pmod{p^{2r}}.
\]
\end{conjecture}

\begin{conjecture}[Cubic precision]\label{conj:fixedcubic}
For every fixed $d=D+1\ge5$ and every nonzero integer $\lambda$
there exist a prime $p\ge5$, a height $r\ge1$ and a direction
$\nnV\in\mathbb Z_{\ge0}^d$ for which
\[
 Z_\lambda(p^r\nnV)\not\equiv Z_\lambda(p^{r-1}\nnV)
                                  \pmod{p^{3r}}.
\]
\end{conjecture}

Conjecture~\ref{conj:fixedquadratic} implies
Conjecture~\ref{conj:fixedcubic} by taking the diagonal.
Theorem~\ref{th:powercert} establishes both exclusions for
the indicated signed powers below the corresponding dimension
thresholds. Neither a bound on how often a parameter recurs
nor a finite list of primes can resolve the two statements for
unrestricted integers. In fact the cube of the product of any
finite list of primes at least five passes every cubic test at
those primes by Lemma~\ref{lem:zero-class}.

\section{Cubic tests at a fixed distance from the prime}
\label{sec:offset-cubic}

The exceptional prime dimension in Theorem~\ref{th:prime-dimension}
is the offset $t=1$ in the notation $D=p-t$. A different obstruction
applies to every fixed $t\ge2$. It leads to an exact local
classification on fifteen infinite families of pairs $(p,D)$.

\begin{theorem}\label{th:offset-cubic}
Let $t\ge2$ and let $p$ be prime with $D=p-t\ge4$. Put
\[
 F_t=(H_{t-1}-1)(2t-1)\binom{2t-2}{t-1}+2^{t-1},
 \qquad N_t=\operatorname{num}(F_t)
\]
where the numerator is taken in lowest terms with positive
denominator. Then $N_t>0$.
\begin{enumerate}
\item If $p>3t$, a cubic unit pair exists at height one exactly
when $p\mid N_t$. The upper parameter then has the unique
possible residue $u\equiv(-1)^t/(2(t-1)!)\bmod p$.
\item If $2\le t\le16$, the cubic congruences in all directions at
all heights hold exactly for $(u,v)\in p\Zp\times p^3\Zp$.
This assertion has no upper bound on the prime.
\end{enumerate}
\end{theorem}

\begin{proof}[The first-height test]
If $p>3t$, then $2p/3<D<p$, so the indices $a,e$ of
\eqref{eq:first-polys} are $1,2$. In particular $P=Q=D!$ and
$E_*=D!(u-D!/2)$. For $E_*=0$ the remaining equation is
\[
 \frac{B_*}{D!}=H_D-1-\frac{(2D)!/p}{2^D(D!)^2}=0
                     \qquad\text{in }\mathbb F_p .
\]
In fact $c_2=-U(2)/(2u)$ and $2u=D!$ in the residue field.
Pairing $i$ with $p-i$ gives $H_{p-1}=0\bmod p$, and removing
the last $t-1$ terms gives $H_D=H_{t-1}\bmod p$. Wilson's theorem
gives, successively,
\[
 D!\equiv\frac{(-1)^t}{(t-1)!},\qquad
 \frac{(2D)!}{p}\equiv(p-1)!(p-2t)!
                 \equiv-\frac1{(2t-1)!}\pmod p .
\]
Since $2^{-D}=2^{t-1}$ in $\mathbb F_p$, the last equation becomes
\[
 H_{t-1}-1+\frac{2^{t-1}((t-1)!)^2}{(2t-1)!}=0 .
\]
The denominator is a unit. Multiplication by
$(2t-1)!/((t-1)!)^2$ yields $F_t=0\bmod p$.
For sufficiency take any lift of the indicated upper residue and
$v=A_p(u)-d!$ as in Theorem~\ref{th:large-first}. Finally
$H_{t-1}\ge1$ and $2^{t-1}>0$ over the reals, so $F_t>0$.
The formal substitution $t=1$ would give zero, explaining why
this argument leaves prime dimension untreated.
\end{proof}

This gives a uniform logarithmic range without any finite computation.
The denominator of $H_{t-1}$ divides
$\operatorname{lcm}(1,\ldots,t-1)$, whose logarithm is $t+o(t)$
by the prime number theorem. The inequalities
$H_{t-1}\le1+\log t$ and $\binom{2t-2}{t-1}\le4^{t-1}$ imply
\[
               \log N_t\le(1+\log4+o(1))t .
\]
For any fixed $0<c<1/(1+\log4)$, all sufficiently large $p$
therefore admit no cubic unit pair if $2\le t\le c\log p$.
Indeed $3t<p$ and $0<N_t<p$ uniformly in that range, treating
bounded $t$ separately.

\begin{corollary}\label{cor:quad-short-offset}
Let $X$ tend to infinity and let $H=H(X)$ tend to infinity
with $H=o(X)$. Among $X\le D\le2X$ at most
\[
       \left(\frac{1+\log4}{2}+o(1)\right)
                      \frac{H^2}{\log X}
\]
indices admit even one prime $p$ with $2\le p-D\le H$ at
which a cubic unit pair can pass height one.
In particular if $H=o(\sqrt{X\log X})$, then for all but
$o(X)$ indices in this interval an unchanged global cubic
parameter must be divisible by the cube of every prime in
$[D+2,D+H]$.
\end{corollary}
\begin{proof}
For large $X$ one has $p>3H$. Fix the offset $t=p-D$.
Distinct indices give distinct prime divisors of $N_t$, all
larger than $X$. If there are $m_t$ of them, the product
divides $N_t$, so $m_t\log X\le\log N_t$. Sum over
$2\le t\le H$ and use $\sum_{t\le H}t=H^2/2+O(H)$ in the
preceding estimate for $\log N_t$. Counting the same index twice
can only increase the bound. Lemma~\ref{lem:zero-class} gives
the last assertion. This is a statement about all primes in the
interval and does not assume that every such interval contains one.
\end{proof}

\subsection{Eliminating the finitely many residual primes}

\begin{proof}[Proof of the second assertion of Theorem~\ref{th:offset-cubic}]
Primes up to $503$ are covered by Theorem~\ref{th:all503}. Above
$503$ we have $p>3t$ for all fifteen offsets. We give a certificate
using only the three directions at heights one and two.
The last two columns in the table are the remaining primes in
increasing order and a nonzero determinant modulo each such prime,
in the same order.
\[
\begin{array}{r|r|r|r}
 t&N_t&p>503,\ p\mid N_t&\det\bmod p\\ \hline
 2&2&--&--\\
 3&19&--&--\\
 4&374&--&--\\
 5&1397&--&--\\
 6&17947&--&--\\
 7&87407&87407&81380\\
 8&574898&287449&226850\\
 9&10530967&821&754\\
 10&212949613&23291&9805\\
 11&224555449&853823&421935\\
 12&5407780727&2819,8377&2764,3015\\
 13&28153489393&1019,11047&590,485\\
 14&87548184811&3887057&1920972\\
 15&2622061557779&10970968861&7647095440\\
 16&11158716235542&4513,5804159&448,4487915
\end{array}
\]
Here are the details of the determinant test. Write $a$ for the
least positive representative of $D!/2\bmod p$ and put $u=a+px$,
$v=a+pw$. The first height forces $u\equiv v\equiv a\bmod p$.
At this residue $H_{p,D}(a)=1-D!/a=-1$. By
Lemma~\ref{lem:normalized-derivative} the coefficientwise
divisibilities $p\mid A'_p$, $p^2\mid A'_{p^2}$ hold. Consider
\[
 L(w)=\frac{A_p(a+pw)-A_p(a)}{p^2},\qquad
 J(x)=\frac{A_{p^2}(a+px)-A_p(a)}{p^2}.
\]
Both are integral polynomials. For the constant term of $J$ use
the automatic precision $2r-1$ in
Proposition~\ref{prop:one-test} at $r=2$ with an appropriate
lower lift, or directly the following argument. Choose
$v_0=A_p(a)-d!$. The first test holds and hence
$A_{p^2}(a)-A_p(v_0)$ is divisible by $p^3$.
Since $v_0\equiv a\bmod p$ and $p\mid A'_p$,
$A_p(v_0)-A_p(a)$ is divisible by $p^2$.

For $1\le j\le5$ the Taylor coefficients of degree $j$ in
$L$ and $J$ have valuations at least $j-1$ and $j$, respectively,
by the two derivative divisibilities and $p>5$. Higher terms
have valuation at least $j-2\ge4$ already from the substitution.
In particular $L(w)\equiv-w\bmod p$ coefficientwise. To make
$\Delta X=0\bmod p^6$ at height two one needs $L(w)=J(x)\bmod p^4$.
Starting with $w_0=0$, iterate
\[
                    w_{i+1}=w_i+L(w_i)-J(x)\quad(0\le i<4).
\]
Since $w+L(w)$ has all coefficients divisible by $p$, this
iteration gains one digit per step. More explicitly, if
$w$ satisfies the congruence then $w_i-w$ is divisible by $p^i$
for $0\le i\le4$, by subtracting the two evaluations.
The consecutive differences also gain one digit at each step,
so $w_4$ itself solves it modulo $p^4$.

Modulo $p^4$, $J$ has each coefficient of $x^j$ divisible by
$p^j$, with all $j\ge4$ terms zero. This property is preserved by
addition, multiplication and integral polynomial substitution
into $L$. Hence it holds for every $w_i$. Replacing $w$ by
$w_4$ in the lower $Y_p,W_p$ changes their values by a multiple
of $p^6$. In fact the argument changes by a multiple of $p^5$
and both derivatives are divisible by $p$. To see this, in
\eqref{eq:three-expansions} a monomial with exponent divisible
by $p$ contributes that factor on differentiation. All other
coefficients are divisible by $p$ by the binomial factor
$\binom pk$ or $\binom{2p}k$ and the integrality of $R(p,k)$.
The same reasoning gives the assertion for $X_p$.

Modulo $p^6$ each of
\[
 \begin{aligned}
 f(x)&=Y_{p^2}(a+px)-Y_p(a+pw_4),\\
 g(x)&=W_{p^2}(a+px)-W_p(a+pw_4)
 \end{aligned}
\]
is now a polynomial of degree at most five. For the upper
coefficients this follows from the factor $p^j$ in degree $j$.
For the lower ones, use the stated property of the representative
of $w_4$ of degree at most three. Evaluating at
$x=0,1,\ldots,5$ determines both polynomials since all
Vandermonde differences are units. The six evaluations in each
row give
\[
             (f(x),g(x))\equiv p^5(A+Cx,B+Ex)\pmod{p^6}.
\]
To verify this identity, take $(A,B)$ from the value at zero
after division by $p^5$, $(C,E)$ from the difference of the
values at one and zero after the same division, and check the
other four values. The displayed determinants are $AE-BC$.
If both tests passed, multiplication of the first equation by
$E$ and the second by $C$ would give $AE-BC=0\bmod p$.
This excludes every unit. Lemma~\ref{lem:zero-class} gives the
full conclusion for nonunits.
\end{proof}

\subsection{Exact evaluation even at the eleven-digit prime}

The program \texttt{offset.py} records the factorization and the
four residues in each row in \texttt{offset.txt}. The numerator
factorizations are small enough to check by trial division.
The following reductions specify the computation of the six
values, including the large-prime case.

For $n=p,p^2,2p,2p^2$ and $m=0$ or $m=n$, extract the terms
\[
 z^{n-k}\frac{(n+m+Dk)!}{(n-k)!(m+k)!\,k!^D},\qquad 0\le k\le n .
\]
Use $m=0$ for the diagonal and $m=n$ for the mixed coefficient
and divide the sums by the units in \eqref{eq:three-expansions}
when appropriate. The quotient in each summand contains
$U(k)=(Dk)!/k!^D$ as an integral factor, by splitting off the
part $Dk$ in a multinomial. Write $k=i+pj+p^2 l$. The first
two terms in Legendre's valuation sum for $U(k)$ are
\[
 \left\lfloor Di/p\right\rfloor,\qquad
 \left\lfloor D(i+pj)/p^2\right\rfloor\ge\left\lfloor Dj/p\right\rfloor .
\]
All subsequent terms are nonnegative. Since $D>2p/3$ the
summand vanishes modulo $p^6$ if $i\ge9$ or $j\ge9$. Thus take
$0\le i,j\le8$, $0\le l\le2$, discard $k>n$ and use Legendre's
formula to discard every quotient with valuation at least six.

For each remaining factorial put $U_p(n)=n!/p^{\vp(n!)}$ and
$c=(p-1)!$. For $n=pq+r$, $0\le r<p$, removing the multiples
of $p$ gives
\[
 U_p(n)=U_p(q)c^q
   \prod_{b=0}^{q-1}E(b)\prod_{i=1}^r(pq+i),\qquad
 E(b)=\prod_{i=1}^{p-1}(1+pb/i).
\]
A long last product can be obtained by dividing $cE(q)$
by its short complementary product. Modulo $p^6$ the polynomial
$E(b)$ has degree at most five. Reflection $i\mapsto p-i$ gives
$E(-1-b)=E(b)$, so translating by $1/2$ makes it even. Consequently
\[
       E(b)=1+h\,b(b+1)+k\,b^2(b+1)^2\bmod p^6 .
\]
Both $h,k$ are divisible by $p^3$. Indeed the coefficient of
degree four is divisible by $p^4$, and the degree-two coefficient
has an extra factor $p$ since
$\prod_{i=1}^{p-1}(1+X/i)=1-X^{p-1}\bmod p$.
Writing $e_i=E(i)-1$, the two equations give
$k=(e_2-3e_1)/24$ and $h=(e_1-4k)/2$.
Thus with $T=E-1$ and $\Delta T(b)=T(b+1)-T(b)$,
\[
 \prod_{b=0}^{q-1}E(b)\equiv1+\sum_{b=0}^{q-1}T(b)
      =1+\sum_{j=0}^4\binom q{j+1}\Delta^j T(0)\pmod{p^6}.
\]
The first equality modulo $p^6$ drops products of two multiples
of $p^3$. The last identity sums the binomial expansion of the
polynomial in forward differences.

It remains to compute $cE(b)$ for $b=0,1,2$.
Set $s=\lfloor\sqrt{p-1}\rfloor$ and
$P(X)=\prod_{i=1}^s(X+i)$ in $(\Z/p^6\Z)[X]$.
Evaluate $P$ at $bp+js$, $0\le j<\lfloor(p-1)/s\rfloor$,
multiply the values, then multiply the fewer than $s$ remaining
factors. The code uses a product tree and polynomial evaluation
at these points. All remaining divisions in the factorial
quotients are by units after the valuations have been removed.
As a separate check, at $(p,t)=(11,3),(13,2)$ the code compares
every retained term and every omitted zero with ordinary integer
factorials over the full summation range.

For a global unchanged cubic parameter this section forces
$p^3\mid\lambda$ at each prime $D+2\le p\le D+16$, as well as
at every $p=D+t$ covered by the first-height exclusion.
This enlarges the forced support given by
Theorems~\ref{th:small-class} and~\ref{th:all503}.
It gives local information at finitely many primes for fixed $D$.

\section{Higher digits and multiplicative relations at quadratic precision}
\label{sec:quad-relations}

We keep the sign convention $u=-\lambda$, so a candidate is a
nonzero integer $\lambda$ with $-\lambda\in\mathscr S_D$.
At $p\le D$ the digit in Proposition~\ref{prop:other-parameters}
can be extended by almost another $\vp(D!)$ digits. The
correction depends only on the dimension and the prime.

\begin{theorem}\label{th:quad-second-block}
Suppose $5\le p\le D$, put $b=\vp(D!)$ and
$U(k)=(Dk)!/k!^D$. Define
\[
 M_{p,D}=D!+\sum_{1\le s<b/2}
                \frac{U(p^s)-U(p^{s-1})}{p^s}.
\]
For a unit $\lambda\in\Zp$ satisfying the unchanged quadratic
tests at this prime and every height one has
\begin{equation}\label{eq:quad-second-block}
 \lambda^p-\lambda\equiv pM_{p,D}\pmod{p^{2b+1}},
 \qquad \vp(M_{p,D})=b .
\end{equation}
In particular $M_{p,D}=D!$ for $b=1,2$.
\end{theorem}
\begin{proof}
Let $N=p^r$, $u=-\lambda$. We use the proof of
Proposition~\ref{prop:other-parameters}, which uses only unit
congruences and so applies over $\Zp$. It gives
$h=\vp(\lambda^{p-1}-1)=b+1$. Compare
$A_N(u)-A_{N/p}(u)$ modulo $p^{r+2b}$ for arbitrarily large
$r\ge2b$. The assumed precision $2r$ suffices.

First let $Y=\lambda^{p-1}-1$. For $i\ge2$ the $i$th term in
$(1+Y)^{p^{r-1}}$ has valuation at least
\[
       r-1-\vp(i)+i(b+1)\ge r+2b+1
\]
because $\vp(i)\le i-2$. Also
$\lambda^{p^{r-1}}\equiv\lambda\bmod p^{b+1}$ since
$p-1\mid p^{r-1}-1$. Thus the scalar term is
\[
 u^N-u^{N/p}
    =-\lambda^{p^{r-1}}\big((1+Y)^{p^{r-1}}-1\big)
    \equiv-p^{r-1}(\lambda^p-\lambda)\pmod{p^{r+2b}} .
\]

For $k>0$ use $s=\vp(k)$ and $w=s_p(k)$.
If $s=0$, the term has valuation at least $r+bw$ by
\eqref{eq:cost-general}. If $s>0$, write
$A=A(N,k)$ and $A'=A(N/p,k/p)$. Split the paired difference as
\[
       (A-A')u^{N-k}
       +A'\big(u^{N-k}-u^{(N-k)/p}\big).
\]
The two terms have valuations at least
\[
       r-s+bw+3s=r+bw+2s,\qquad
       r-s+bw+h+s-1=r+bw+b,
\]
respectively, by Lemma~\ref{lem:local-estimates} and
\eqref{eq:paired-weights}. Hence the second term always
vanishes at our precision. The first term can contribute only
when $w=1$ and $2s<b$, and an unpaired term only when $k=1$.
These indices are precisely $k=p^s$ for $0\le s<b/2$.
For them $u^{N-k}\equiv1\bmod p^{b+1}$ since $p-1\mid N-k$,
so their weights may be replaced by one.

After division by $p^r$ the precision is $p^{2b}$. Each retained
index is fixed as $r$ tends to infinity. Its coefficient is
\[
 \frac{A(N,k)}{N}=
 \frac{U(k)}{k}\binom{N-1}{k-1}\binom{N+Dk}{Dk}
 \ \longrightarrow\ \frac{U(k)}{k}
                   \qquad\text{in }\mathbb Q_p .
\]
Indeed $N\to0$ and $\binom{-1}{k-1}=1$ since $k=p^s$ is odd.
For $s>0$ the lower coefficient divided by $N$ tends to
$U(p^{s-1})/p^s$ by the same computation with the extra factor
$1/p$. The sum is finite, so the resulting congruence is
$-(\lambda^p-\lambda)/p+M_{p,D}\equiv0\bmod p^{2b}$.
Finally $\vp(U(p^s))=b$ by Legendre's formula and
$U(p^s)/U(p^{s-1})\equiv1\bmod p^{3s}$ by
Lemma~5.1\,\cite{P04} applied successively to the $D$ equal
parts. Every correction in $M_{p,D}$ has valuation at least
$b+2s>b$, which proves the second assertion.
\end{proof}

For example, $p=5,D=17$ gives $b=3$ and
\[
 M_{5,17}=17!+\frac1{5}\left(\frac{85!}{(5!)^{17}}-17!\right).
\]
Modulo $5^6$ the first term is $2250$ and the correction is
$9375$. Hence $\lambda^5-\lambda\equiv58125\bmod 5^7$.
The correction affects the last digit at this precision.

The program \texttt{quadratic\_digits.py} performs an independent
check at $r=2b$ for eight pairs $(p,D)$, including this example.
In each nonzero residue start with its least positive integer
and iterate $x\mapsto x^p-pM_{p,D}$ exactly $2b$ times.
Since the map gains a digit on a fixed residue class, the result
solves \eqref{eq:quad-second-block} modulo $p^{2b+1}$.
For $y=x+tp^{b+1}$, $0\le t<p$, the test compares
\[
 A_{p^r}(-y)-A_{p^{r-1}}(-y)
 \equiv p^{r-1}(pM_{p,D}-y^p+y)\pmod{p^{2r}} .
\]
The calculation tabulates the valuations and unit parts of all
factorials in increasing order and sums the original coefficients
over the full index range. There are $294$ comparisons, with
$p^r$ as large as $15625$. They check the digit calculation
independently of the limiting argument used in the proof.

\begin{corollary}\label{cor:quad-relations}
Let $\lambda_1,\ldots,\lambda_s$ be candidates and let
$5\le p<2D$ be a prime dividing none of them. Set
$B=\max(1,\vp(D!))$. For any integers $m_1,\ldots,m_s$,
\[
 \prod_{i=1}^s\lambda_i^{m_i}\in\{1,-1\}
 \quad\Longrightarrow\quad
       \sum_{i=1}^s\frac{m_i}{\lambda_i}\equiv0\pmod{p^B}.
\]
In particular if $x$ and $x^n$ are candidates with $n\ge2$,
every such $p\nmid x$ satisfies
\[
       x^{n-1}\equiv n\pmod{p^B},\qquad
       n^{p-1}\equiv1\pmod{p^B}.
\]
If both $x$ and $-x$ are candidates then
$\prod_{5\le p<2D,\ p\ {\rm prime}}p^2\mid x$.
\end{corollary}
\begin{proof}
For $p\le D$ put $C=pM_{p,D}$ and $h=b+1$. For $D<p<2D$
put $C=pD!$ and $h=1$. In the latter case only $j=1$ occurs
in \eqref{eq:first-v}, so the fixed-parameter test gives
$\lambda_i^p-\lambda_i\equiv pD!\bmod p^2$.
Thus in both cases $\vp(C)=h$, $2h\ge h+B$ and
\[
 \lambda_i^{p-1}\equiv1+C/\lambda_i\pmod{p^{h+B}}.
\]
Raise the assumed multiplicative relation to the even power
$p-1$ and expand each factor to first order. For negative powers
use $(1+z)^{-1}\equiv1-z\bmod z^2$. All products containing
two copies of $C$ vanish, giving
$1\equiv1+C\sum_i m_i/\lambda_i\bmod p^{h+B}$.
Division by $C$ proves the assertion. For $x,x^n$ take exponents
$n,-1$, multiply by $x^n$ and raise the resulting congruence
to $p-1$, using $x^{p-1}\equiv1\bmod p^B$.
For $x,-x$ take exponents $1,-1$ to obtain the contradiction
$2/x\equiv0\bmod p$ at a unit prime. The square on every forced
prime follows from Lemma~\ref{lem:zero-class}.
\end{proof}

\subsection{A restriction on geometric progressions}

At primes above $2D$ the first digit has more terms. For several
parameters in geometric progression, their second differences
give a tractable system even on the singular residue discs.
Define
\[
 \vartheta_5(y)=\sum_{\substack{5\le p<y\\p\ {\rm prime}}}\log p .
\]

\begin{theorem}\label{th:quad-progression}
Suppose $A,T$ are integers with $A\ne0$, $|T|\ge2$, and the
$k\ge3$ integers $AT^i$ for $0\le i<k$ are all candidates.
Set $Q=\max(1,\lfloor(k-1)/3\rfloor)$. Then
\begin{equation}\label{eq:quad-progression}
 \prod_{\substack{5\le p<(k-1)D\\p\ {\rm prime}}}p^2
             \ \mid\ AT\prod_{q=1}^Q\Phi_q(T).
\end{equation}
Here $\Phi_q$ is the cyclotomic polynomial. Consequently
\[
 \log|AT|\ \ge\ 2\vartheta_5((k-1)D)
               -\log|T|\sum_{q\le Q}\varphi(q)-2Q .
\]
\end{theorem}
\begin{proof}
If $p\mid AT$, Lemma~\ref{lem:zero-class} gives $p^2\mid AT$.
Suppose $p\nmid AT$ and write $q$ for the order of $T\bmod p$.
When $p\le D$, apply Corollary~\ref{cor:quad-relations}
to the first three terms with exponents $1,-2,1$. It gives
$(1-T^{-1})^2/A=0\bmod p$, hence $T\equiv1\bmod p$.
The first two parameters are distinct integers in the same
ordinary unit disc, contrary to Theorem~\ref{th:transition}.

Let $D<p<(k-1)D$, put $a=\lfloor(p-1)/D\rfloor\le k-2$,
$X=A^{-1}$, $z=T^{-1}$ in $\mathbb F_p$ and
$c_j=U(j)X^j/j$ for $1\le j\le a$. Each $c_j$ is a unit
since $Dj<p$. For a unit $w$ write $q_p(w)=(w^{p-1}-1)/p$
modulo $p$. Additivity on products follows by multiplying
$w^{p-1}=1+pq_p(w)\bmod p^2$. By \eqref{eq:first-v},
\[
   q_p(A)+i q_p(T)=\sum_{j=1}^a c_j z^{ij}
                        \qquad(0\le i<k).
\]
Indeed substitution of $u=-AT^i$ cancels the two signs in
$(-1)^{j-1}u^{1-j}$. Taking second differences gives
\[
       \sum_{j=1}^a c_j(z^j-1)^2(z^j)^i=0
                        \qquad(0\le i\le k-3).
\]
If $q>a$, the $a$ bases $z^j$ are distinct and none is one.
The first $a$ equations have invertible Vandermonde matrix,
contradicting $c_1\ne0$. Hence $q\le a$.

The terms of indices zero and $q$ have equal residues.
Equation~\eqref{eq:first-lifts} gives equality modulo $p^2$,
so $p^2\mid T^q-1$. Since $q\mid p-1$, the factors
$\Phi_j(T)$ for $j\mid q$, $j<q$ are units by minimality
of the order. Therefore $p^2\mid\Phi_q(T)$.
If $q=1$, this suffices. Assume $q\ge2$.
Grouping the second differences by $j\bmod q$ gives
$q-1$ distinct bases different from one. Inverting their
Vandermonde matrix shows
\[
           \sum_{j\equiv r\bmod q}c_j=0
                 \qquad(1\le r<q),
\]
where $1\le j\le a$ throughout. In particular no such class
can have a single member. For $r=q-1$ this implies
$a\ge2q-1$, so $k\ge2q+1$. Now each of the first $q$
parameters has a distinct partner $q$ indices later in the same
residue class. Ordinary uniqueness in Theorem~\ref{th:transition}
forces all $q$ residues to be singular. Substituting into
$H_{p,D}(-AT^i)=0$ gives
\[
             1+\sum_{j=1}^a j c_j z^{ij}=0
                          \qquad(0\le i<q).
\]
Inverting the full Vandermonde matrix, including the base one,
gives $\sum_{j\equiv r\bmod q}j c_j=0$ for $1\le r<q$.
A class of exactly two members would now give an invertible
two-by-two system since its indices are distinct modulo $p$.
Thus $q-1,2q-1,3q-1$ must all occur and
$3q-1\le a\le k-2$. This proves $q\le Q$ and the divisibility.

Finally the M\"obius product gives
$\log|\Phi_q(T)|\le\varphi(q)\log|T|+2$ since
$\sum_{j\ge1}|\log|1-T^{-j}||\le
\sum_{j\ge1}-\log(1-2^{-j})\le2$.
Take logarithms of \eqref{eq:quad-progression}.
\end{proof}

For fixed $T$, the lower bound becomes quadratic in $D$ if
the progression has at least
$k=\lfloor3\pi^2D/\log|T|\rfloor$ terms and $D$ tends to infinity.
In fact
\[
 \sum_{q\le Q}\varphi(q)
 =\sum_{d\le Q}\mu(d)\sum_{j\le Q/d}j
 =\frac{3}{\pi^2}Q^2+O(Q\log(2Q)).
\]
The first equality expands $\varphi(q)=q\sum_{d\mid q}\mu(d)/d$.
In the second, the sum of the linear errors is
$O(Q\sum_{d\le Q}1/d)$ and the quadratic coefficient is
$1/(2\zeta(2))$. Using $Q=k/3+O(1)$ and the prime number
theorem in Theorem~\ref{th:quad-progression} now gives
\[
       \log|A|\ge
       \left(\frac{3\pi^2}{\log|T|}+o(1)\right)D^2 .
\]
For a shorter progression the exact finite divisibility still
applies. All these implications are restrictions on simultaneous
candidates. A single integer might satisfy the necessary local
conditions without bringing any other candidate with it.
Conjectures~\ref{conj:fixedquadratic} and~\ref{conj:fixedcubic}
remain open for unrestricted integers.

\section{Prime support and exponent vectors at quadratic precision}
\label{sec:r12support}

Call $\lambda$ a candidate if $\lambda\ne0$ and $-\lambda\in\mathscr S_D$.
By Corollary~\ref{cor:first-sign} we have $|\lambda|>1$.
The high valuations forced at the primes up to $D$ can be used
also when the exponents at the various prime divisors of $\lambda$
are unrelated. First we obtain a bound for every individual vector.
We then give a finite lattice calculation and treat pairs of vectors
on a common line.

\subsection{A uniform smoothness obstruction}

Write $P^+(x)$ for the largest prime divisor of the absolute
value of an integer $x$ with $|x|>1$.

\begin{theorem}\label{th:r12smooth}
For each fixed finite set $S$ of primes, there is an effective
constant $c_S>0$ such that in sufficiently large dimension
every candidate supported on $S$ satisfies
\[
                      \log\log|\lambda|\ge c_S D .
\]
More generally, fix $0<\delta\le1$. Along any sequence of
candidates with $D\to\infty$ and
\[
             \log\log(3+|\lambda|)\le D^{1-\delta+o(1)}
\]
one has
\[
 P^+(\lambda)\ \ge\ (\delta-o(1))\,
       \frac{\log D\,\log\log D}{\log\log\log D}.
\]
In particular the latter bound holds with $\delta=1$ whenever
$\log|\lambda|\le D^A$ for a fixed $A>0$.
\end{theorem}
\begin{proof}
Write $|\lambda|=\ell_1^{m_1}\cdots\ell_s^{m_s}$ with the
$\ell_i$ distinct primes and $m_i\ge1$. Set $M=\max_i m_i$.
For any prime $5\le p\le D$ not dividing $\lambda$,
Proposition~\ref{prop:other-parameters} gives
\[
 \frac Dp<1+\vp(D!)=
 \vp\!\left(\prod_{i=1}^s\ell_i^{(p-1)m_i}-1\right).
\]
For ease of application we record the input from logarithmic
forms. The bound of Yu~\cite{YuR12}, in the form of
\cite[Theorem~G]{BugeaudR12} over $\mathbb Q$, gives the following
weakened upper estimate for the valuation in this display,
with an absolute effective $C>1$:
\begin{equation}\label{eq:r12yu}
 \vp\!\left(\prod_{i=1}^s\ell_i^{(p-1)m_i}-1\right)
   \le C^s p\,\log(2pM)\prod_{i=1}^s\log(2\ell_i).
\end{equation}
Indeed the field degree in that estimate is one, the numbers
are $p$-adic units, the product exceeds one, and the logarithmic
heights are $\log\ell_i$. One may use $\log(2\ell_i)$ as
height bounds and $(p-1)M$ as the maximum exponent. The factor
$(16e)^{2(s+1)}s^{5/2}(\log(2s))^2$ is bounded by an absolute
exponential in $s$, and $p/(\log p)^2\le p$. For $s=1$ one can
instead bound the valuation by
$((p-1)\log\ell_1+\log M)/\log p$ by the binomial argument
of Theorem~\ref{th:powgrowth}.

If the support lies in a fixed $S$, choose the first prime
$p\ge5$ outside $S$ and take $D\ge p$. The two estimates imply
$\log(2pM)\gg_S D$. Since $\log|\lambda|\ge M\log2$, this
proves the first assertion with an effective threshold.

For the second assertion put $y=P^+(\lambda)$ and
$Y=\log D\,\log\log D/\log\log\log D$. It suffices to consider
$y\le2Y$. The first assertion implies $y\to\infty$ under the
growth hypothesis, since $D^{1-\delta+o(1)}=o(D)$. By Bertrand's
postulate choose $y<p<2y$, which eventually gives $5\le p\le D$.
Taking logarithms in the combined estimate yields
\begin{align*}
 \log D
 &\le 2\log p+s\log C+
       \sum_{i=1}^s\log\log(2\ell_i)+\log\log(2pM)\\
 &\le o(\log D)+(1+o(1))\frac{y\log\log y}{\log y}
                     +(1-\delta+o(1))\log D .
\end{align*}
Here $s\le\pi(y)\sim y/\log y$ by the prime number theorem.
For the final term we used
$\log(2pM)\le\log(2p/\log2)+\log\log|\lambda|$.
The function $t\log\log t/\log t$ is increasing for large $t$,
and for each fixed $a>0$ its value at $aY$ is
$(a+o(1))\log D$. Thus $y\le aY$ for any fixed $a<\delta$
is impossible eventually. This proves the result.
\end{proof}

For example, fixing any finite set of bases $b_i\ge2$ and
$0<\epsilon<1$, the family of nontrivial signed products
$\pm\prod_i b_i^{n_i}$ with $0\le n_i\le\exp(D^{1-\epsilon})$
is excluded for all sufficiently large $D$. Indeed the union
of their prime supports is fixed, while the double logarithm
of their size is at most $D^{1-\epsilon}+O(1)$.

\subsection{An exponent lattice and effective exclusions}

For integral $b\ge1$ and $p\nmid a$, define the integer residue
\[
          f_{p,b}(a)=
  \frac{a^{(p-1)p^{b-1}}-1}{p^b}\pmod{p^b}.
\]
Fermat's theorem and successive $p$th powers prove integrality.
Multiplying two expressions of the form $1+p^b z$ gives
$f_{p,b}(aa')=f_{p,b}(a)+f_{p,b}(a')$ modulo $p^b$.
Moreover,
\[
 f_{p,b}(a)=0
 \quad\Longleftrightarrow\quad
 \vp(a^{p-1}-1)\ge b+1,
\]
since raising to $p^{b-1}$ adds $b-1$ to the valuation of the
difference from one.

\begin{proposition}\label{pr:r12lattice}
Let $a_1,\ldots,a_s\ge2$ be integers. For $4\le D_0\le D$
and each prime $5\le p\le D_0$ not dividing $a_1\cdots a_s$
put $b_p=\vp(D_0!)$ and $w_p=\min_i\vp(a_i^{p-1}-1)$.
If $\pm\prod_i a_i^{m_i}$ is a candidate, its nonnegative
exponent vector belongs to the lattice
\[
 \Lambda=\left\{v\in\Z^s:
   \sum_i v_i f_{p,b_p}(a_i)\equiv0\pmod{p^{b_p}}
                  \text{ for each such }p\right\}.
\]
Its index in $\Z^s$ is
\[
              [\Z^s:\Lambda]=
     \prod_p p^{\max(0,b_p+1-w_p)} .
\]
In particular for $|\lambda|=2^m3^n$ we have
$\sqrt{m^2+n^2}\ge10^k$ in the following ranges, with no upper
bound on the dimension:
\[
\begin{array}{c|rrrrrrrr}
D_0&20&50&100&250&500&1000&2000&4000\\\hline
k&4&19&52&180&433&1015&2329&5259
\end{array}
\]
\end{proposition}
\begin{proof}
At every indicated prime the necessary valuation is
$1+\vp(D!)\ge b_p+1$, and the sign disappears from the even
power. This proves lattice membership. The minimum valuation
of the row entries, capped at $b_p$, is
$\min(b_p,w_p-1)$ by the same powering calculation.
The image of the row map is the subgroup of multiples of
$p^{\min(b_p,w_p-1)}$ modulo $p^{b_p}$. The simultaneous image
is the product of the individual images, by applying the Chinese
remainder theorem to each coordinate of a preimage.
The index formula follows.

Here are the details of the exact two-dimensional certificate
in \texttt{support\_lattice.py}. In each row let $q=p^{b_p}$.
Compute both powers modulo $q^2$ before subtracting one and
dividing by $q$. This gives a row $c$ over $\Z/q\Z$. In the
specified prime ranges the program checks $\gcd(p,c_1,c_2)=1$.
Begin with the standard basis $v,w$. Its determinant after
each row has absolute value the product of the moduli already
used. It is therefore a unit at the next prime. At least one
of $c\cdot v,c\cdot w$ is a unit there. Exchange the vectors if
needed to make the latter a unit, and take
\[
 t\equiv-(c\cdot v)(c\cdot w)^{-1}\pmod q,\qquad
          (v,w)\longleftarrow(v+tw,qw).
\]
Both vectors satisfy the extra row, and the determinant is
multiplied by $q$. The index formula proves equality with the
new lattice.

Order the vectors so that $\|v\|\le\|w\|$. Whenever
$2|v\cdot w|>\|v\|^2$, subtract from $w$ the nearest integer
multiple of $v$, rounding a half up. The squared length of $w$
strictly decreases and the lattice is unchanged. Reorder and
repeat. At termination the squared length of $iv+jw$ satisfies
\[
  \|iv+jw\|^2\ge(i^2-|ij|+j^2)\|v\|^2\ge\|v\|^2
     \qquad ((i,j)\in\Z^2\setminus\{(0,0)\}).
\]
The program checks both final vectors in every original row,
the absolute determinant against the product of moduli, the
two reduction inequalities and
$10^{2k}\le\|v\|^2<10^{2k+2}$. All tests use integers.
\end{proof}

The use of $D_0$ makes the bounds monotone in their range of
application. For example, the last row excludes every nontrivial
signed product of powers of two and three with
$m+n<10^{5259}$ at every $d\ge4001$.

\begin{corollary}[Separation and common rank]\label{cor:r12vector}
In the notation of Proposition~\ref{pr:r12lattice}, assume that
$a_1,\ldots,a_s$ are fixed and let $D_0=D$ tend to infinity.
For two distinct candidates represented on these bases, the
distance between their exponent vectors is at least the length
of a shortest nonzero vector of $\Lambda$, even when the signs
differ. If $s$ candidates give linearly independent vectors
$v_1,\ldots,v_s$, then
\[
          \sum_{i=1}^s\log\|v_i\|
             \ \ge\ \tfrac12D\log D-O_{a_1,\ldots,a_s}(D).
\]
Thus for every $\epsilon>0$ and sufficiently large $D$, all
candidate vectors with
$\|v\|\le D^{(1/(2s)-\epsilon)D}$ lie in a common proper rational
subspace, possibly depending on $D$.
\end{corollary}
\begin{proof}
Choose a fixed prime $p\ge5$ avoiding all the bases. For $D\ge p$,
two opposite parameters on the same exponent vector would
contradict Corollary~\ref{cor:quad-relations}. Hence the difference
of the two vectors is a nonzero element of $\Lambda$.

For independent vectors the absolute determinant of the matrix
with these columns is a positive multiple of the lattice index.
Put $Y=\lfloor\sqrt D\rfloor$ and restrict the index product to
primes up to $Y$. Summing
$\vp(D!)\ge D/p-1$ and using
$\sum_{p\le Y}(\log p)/p=\log Y+O(1)$ gives a contribution
at least $\tfrac12D\log D-O_{a_1,\ldots,a_s}(D)$ to the logarithm.
Removing the finitely many primes dividing $6\prod_i a_i$
costs only $O_{a_1,\ldots,a_s}(D)$. Finally,
$\sum_{p\le Y,\ p\nmid6\prod_i a_i} w_p\log p
 \le\sum_{p\le Y} p\log a_1=O_{a_1}(D)$.
Hadamard's determinant inequality gives the result.
If the asserted subspace failed to exist, $s$ vectors in the
stated ball could be chosen independent, contradicting the
displayed inequality.
\end{proof}

\subsection{Two points on a multiplicative line}

Here $A\ne0$ and $T\ge2$ are fixed integers. We need no
intermediate terms between the two under comparison.

\begin{theorem}\label{th:r12line}
For all sufficiently large $D$ there is at most one $m\ge0$
with $AT^m$ a candidate. The threshold is effective in $A,T$.
For $A=\pm1$ and any one of $T=2,3,5,7,17$ the conclusion
holds at every $D\ge4$.
\end{theorem}
\begin{proof}
Suppose $AT^m,AT^n$ are candidates with $n>m$, and set $h=n-m$.
At any prime $5\le q\le D$ prime to $AT$, the two candidates
have distinct residues by ordinary uniqueness in
Theorem~\ref{th:transition}. For either candidate $x$,
division of~\eqref{eq:parameter-digit} by $x$ gives
\[
 x^{q-1}\equiv1+qD!/x\pmod{q^{v_q(D!)+2}}.
\]
Taking the ratio at the two candidates leaves leading term
$qD!((AT^n)^{-1}-(AT^m)^{-1})$, of valuation $1+v_q(D!)$.
Consequently
\begin{equation}\label{eq:r12gap}
 v_q(h)=1+v_q(D!)-v_q(T^{q-1}-1)
\end{equation}
by evaluating $v_q(T^{h(q-1)}-1)$ via the binomial theorem.

Choose a prime $p\ge5$ with $p\nmid AT$ such that
$o=\operatorname{ord}_p(T)$ is coprime to $6AT$.
Each prime $q\mid o$ satisfies $5\le q<p$ and $q\nmid AT$.
Thus a sufficient threshold for exclusion of a pair is
\[
 D\ge p,\qquad
 v_q(D!)\ge v_q(o)+v_q(T^{q-1}-1)-1
                                \quad\text{for all }q\mid o.
\]
Indeed~\eqref{eq:r12gap} gives $o\mid h$, forcing the two
candidates into the same ordinary unit disc at $p$.
Such a prime can always be found. Take $p\equiv-1$ modulo
$24|A|T$ by Dirichlet's theorem. Then $p\equiv7\bmod8$, so
$2$ is a square modulo $p$. Each odd prime $\ell\mid T$ is a
square there too, since $p\equiv3\bmod4$ and
\[
 \left(\frac{\ell}{p}\right)
 =(-1)^{(\ell-1)/2}\left(\frac{-1}{\ell}\right)=1.
\]
Thus $o\mid(p-1)/2$, which is odd and coprime to $3AT$
because $p\equiv-1$ modulo each odd prime divisor of $3AT$.
Searching primes in the progression and then increasing $D$
until the displayed inequalities hold is effective.

For $A=\pm1$ the small certificates below have $o=q$ prime.
The last column is $(T^{q-1}-1)/q\bmod q$.
\[
\begin{array}{r|rrr}
 T&p&q&\text{digit}\\\hline
 2&23&11&5\\
 3&11&5&1\\
 5&59&29&12\\
 7&47&23&12\\
 17&47&23&15
\end{array}
\]
Indeed direct powering gives $T^q\equiv1\bmod p$, $T\not\equiv1
\bmod p$ in each row. The nonzero digit gives $v_q(T^{q-1}-1)=1$,
so $D\ge p$ suffices. For $D<p$ Theorem~\ref{th:powercert}
already excludes every positive exponent, and exponent zero
is covered by Corollary~\ref{cor:first-sign}.
\end{proof}

The distinction between signs matters. For fixed $T\ge2$ set
\[
 \rho_T=\frac12
     \prod_{\substack{\ell\mid T\\\ell\ge5\ {\rm prime}}}
                         \left(1-\frac1{\ell-1}\right).
\]

\begin{theorem}\label{th:r12opposite}
Suppose $T^m$ and $-T^n$ are both candidates with $m,n\ge1$
along a sequence $D\to\infty$, with $T$ fixed. Put $g=\gcd(m,n)$.
Then
\begin{align*}
 \liminf\frac{\log(\max(m,n)/g)}{D\log D}
         &\ge \rho_T/2,\\
 \liminf\frac{\log\max(m,n)}{D\log D}
         &\ge (1+\rho_T)/2 .
\end{align*}
For $T=2$ the second lower bound can be replaced by
\[
 0.737291324468938395+1/4=0.987291324468938395
\]
using the input of Corollary~\ref{cor:twofactorial}.
\end{theorem}
\begin{proof}
First $m\ne n$ for sufficiently large $D$ by
Corollary~\ref{cor:quad-relations} at any fixed prime
$p\ge5$ not dividing $T$. Write $b_p=v_p(D!)$ and
$w_p=v_p(T^{p-1}-1)$. Theorem~\ref{th:powgrowth} gives
\begin{equation}\label{eq:r12g}
 v_p(m)=v_p(n)=v_p(g)=b_p+1-w_p
 \quad(5\le p\le D,\ p\nmid T).
\end{equation}
The sum of these valuations times $\log p$ for
$p\le Y=\lfloor\sqrt D\rfloor$ is at least
$\tfrac12D\log D-O_T(D)$ by the proof
of~\eqref{eq:forcedproduct}. For $T=2$, the argument of
Corollary~\ref{cor:twofactorial} applies to $g$ without change,
since it uses only the valuations~\eqref{eq:r12g}.

Set $h=|m-n|$. We show that $v_2(h)\to\infty$.
Fix a prime $q\ge5$ not dividing $T(T+1)$. Every prime divisor
$p$ of $(T^q+1)/(T+1)>1$ is odd and does not divide $T+1$,
since the quotient at $T=-1$ equals $q$.
Thus the order of $T$ at $p$ is exactly $2q$, giving $p\ge5$.
For large $D$ we have $p\le D$ and $q\mid g$ by~\eqref{eq:r12g}.
If $h$ were odd then $T^h\equiv-1\bmod p$, making the two
candidates congruent at this ordinary prime, a contradiction.
For each fixed $a\ge1$, the integer $T^{2^a}+1$ has an odd
prime divisor $p_a$. For odd $T$ this follows since the integer
exceeds two and is $2\bmod8$. For even $T$ it is immediate.
The order is $2^{a+1}$, so $p_a\ge5$. If $v_2(h)=a$, then
$T^h\equiv-1\bmod p_a$, again impossible for $D\ge p_a$.

Fix $J\ge1$ and take the primes $5\le p\le Y$ not dividing $T$
with $p\not\equiv1\bmod\ell$ for each odd prime $\ell\mid3T$,
and $v_2(p-1)\le J$. Then $p-1\mid h$ for all sufficiently
large $D$. The assertion at two was just proved. For each odd
$q\mid p-1$, we have $q\ge5$, $q\nmid T$, and
\[
 v_q(h)\ge v_q(g)=b_q+1-w_q
 > D/q-q\log T/\log q \ \ge\ \log Y/\log q .
\]
For the last inequality use $q\le Y$ and
$\max_{5\le q\le Y}q/\log q=Y/\log Y$ for large $Y$.
Thus $T^h\equiv1\bmod p$. In fact
$T^h\equiv1\bmod p^{b_p+1}$ by~\eqref{eq:r12g} and the
valuation of $(T^{p-1})^{h/(p-1)}-1$.

Apply Corollary~\ref{cor:quad-relations} at this prime to
$(T^m)^{n/g}(-T^n)^{-m/g}=\pm1$. It gives
\[
 \frac{n/g}{T^m}+\frac{m/g}{T^n}\equiv0\pmod{p^{b_p}},
 \qquad\text{hence}\qquad
                  p^{b_p}\mid(m+n)/g .
\]
By the prime number theorem in fixed arithmetic progressions
and the Chinese remainder theorem, the selected primes have
relative density $(1-2^{-J})\rho_T$. Partial summation gives
$\sum(\log p)/p=((1-2^{-J})\rho_T+o(1))\log Y$ over this set
up to $Y$. Using $b_p\ge D/p-1$ and $\vartheta(Y)=O(Y)$,
\[
 \log((m+n)/g)\ge
       ((1-2^{-J})\rho_T/2+o(1))D\log D .
\]
Let $J\to\infty$ after taking the lower limit. Since
$m+n\le2\max(m,n)$, this proves the first bound. Adding the
bound for $\log g$ proves the remaining assertions.
\end{proof}

\section{Counting the cubic parameters in a translated interval}
\label{sec:multidim12}

The first cubic obstruction cuts down even the ordinary unit
classes. A different cut is available on the classes containing
two distinct global integers. We estimate both sets using the same
differential system. The distinction matters when choosing the
prime interval in the collision argument.

For $D\ge5$ write $r=D-1$, let $k=D-2$ for odd $D$ and $k=D-3$
for even $D$, and set $s=2k+4$. Denote by $\mathscr T_D$ the
integers $u=-\lambda$ satisfying all the unchanged cubic
congruences of Conjecture~\ref{conj:fixedcubic}. For $p>D$ let
$\mathscr U_p$ consist of the nonzero residues allowing a cubic
pair at height one, with the two parameters allowed to differ.
Let $\mathscr R_p$ consist of nonzero residues containing at least
two distinct unchanged $p$-adic parameters that pass the cubic
tests at every height. In particular $\mathscr R_p\subseteq
\mathscr U_p$.

\begin{theorem}\label{th:multicount12}
For every sufficiently large $X$ there is a set of primes in
$(X,2X]$ of total logarithmic weight at least $X/2$ such that
simultaneously
\begin{equation}\label{eq:multicount12}
 \#\mathscr U_p\ll_D p(\log p/p)^{1/s},\qquad
 \#\mathscr R_p\ll_D p(\log p/p)^{2/s}.
\end{equation}
Consequently, uniformly over all real intervals $I$ of length
$H\ge3$,
\[
       \#(\mathscr T_D\cap I)
          \ll_D(\log H)^{k+3/2}\log(2\log H).
\]
\end{theorem}

The exponent of the first logarithm drops from $6$ to $9/2$
in dimensions six and seven, up to the iterated logarithm.
The bound permits isolated nonzero solutions.

\subsection{Which classes can contain a collision?}

For $a\in\mathbb F_p^\times$ put $H=H_{p,D}(a)$, $H'=H'_{p,D}(a)$
and $B_1=\widehat B'(a)$ with the powers of the parameter as in
Section~\ref{sec:cubic-graph}.
Every $a\in\mathscr U_p$ satisfies $B_*=E_*=0$ by
Theorem~\ref{th:large-first}. We claim that
\begin{equation}\label{eq:multicollision12}
 a\in\mathscr R_p\quad\Longrightarrow\quad H=0,\qquad H'B_1=0.
\end{equation}
Indeed, a nonzero $H$ gives at most one unchanged quadratic
parameter by Theorem~\ref{th:transition}. When $H=0$, we show
\[
                         \eta=-DaH'B_1
\]
in~\eqref{eq:sing-two-digits}. Use $A=M/Q_a^2$ and
$J=2M^2/Q_a^3$ as in Section~\ref{sec:cubic-graph}.
The series $W=\mathcal CA/p^2$ belongs to $\mathcal H_3$
since $\mathcal CA/p\equiv HA=0\bmod p$. Its faces vanish.
The coefficient of $J$ in its reduction in the basis of
Section~\ref{sec:cubic-graph} is $e(W)$. The polynomial identity
\eqref{eq:cg-polynomial} holds independently of ordinarity.
Its derivative calculation gives $e(W)=qH-DaB_1=-DaB_1\bmod p$,
where $q=(a^p-a)/p$ for a chosen lift. In detail, the second
component differentiated on its right contributes
$-\widehat P(a)H-DaB_1$, while the derivative from
$F_{V(z)}$ contributes $(q+\widehat P(a))H$ after division by
$p^2$. Thus
\[
 \eta=[M]\mathcal C W/p\equiv H'e(W)\pmod p
\]
by~\eqref{eq:sing-functional}, whose $J$ was half the present
one. Since $\eta\ne0$ allows at most one pair by
Theorem~\ref{th:singclass}, this proves~\eqref{eq:multicollision12}.

\subsection{Two solution jets and three scalar functions}

Use $f,L,\theta$ of Proposition~\ref{prop:qdyadic}. Write
$f_j=(Dj)!/(j!^D D^{Dj})$ and set
\begin{align*}
 \phi(z)&=D\sum_{j\ge1} f_j(H_{Dj}-H_j)z^j,&
 b(z)&=\sum_{j\ge1}f_j(H_{Dj}-H_j)z^j/j,\\
 h(z)&=\sum_{j\ge1}f_j z^j/j,&
 v(z)&=\sum_{j\ge1}f_j z^j/j^2 .
\end{align*}
Here the indexed $H_j$ are harmonic numbers. With $\ell=\log z$,
both $f$ and $g=f\ell+\phi$ solve $L$. Indeed put
\[
             R_j(y)=D^{-Dj}
               \frac{\prod_{i=1}^{Dj}(Dy+i)}
                    {\prod_{i=1}^j(y+i)^D}.
\]
Then $R_j(0)=f_j$, $R_j'(0)=[z^j]\phi$, and cancellation
gives
\[
  (j+y)^rR_j(y)=\prod_{i=1}^r(j-1+y+i/D)R_{j-1}(y).
\]
Consequently $L$ applied to $z^y\sum_{j\ge0}R_j(y)z^j$ equals
$y^rz^y$ and the two asserted equations follow.

Let the vectors $Y,Z$ have indices $0\le i<r$, with
\[
 Y_i=\theta^i f,\qquad Z_i=\theta^i g-\ell\theta^i f
       =\theta^i\phi+i\theta^{i-1}f
\]
where the last summand is omitted at $i=0$. With $R$ the
companion matrix of $L$ in this basis, the system is
\begin{equation}\label{eq:multisystem12}
 \theta Y=RY,\qquad \theta Z=RZ-Y,\qquad
 \theta h=Y_0-1,\quad\theta v=h,\quad D\theta b=Z_0 .
\end{equation}
At $p>D$, use subscripts $p$ on these functions to denote
truncation to degrees below $p$ followed by reduction. This is
legitimate for all five functions. Indeed the numerator of
$R_j(y)$ has $\lfloor Dj/p\rfloor$ factors with constant term
divisible by $p$, and the denominator is a unit for $j<p$.
Thus $f_p,h_p,v_p$ have degrees at most $\lfloor(p-1)/D\rfloor$
and $\phi_p,b_p$ at most $\lfloor(2p-1)/D\rfloor$. Equations
\eqref{eq:multisystem12} persist, as the omitted coefficient
at index $p$ in the equation for $L$ has zero preceding term
modulo $(p,y^2)$.

At $z=-D^D/a$ a direct substitution in~\eqref{eq:first-polys}
gives
\[
 H=f_p(z),\quad B_*=-a b_p(z),\qquad
 E_*=-a^2\big(v_p(z)+h_p(z)^2/2\big).
\]
For the one-carry terms in $b_p$ the unique summand $1/p$ of
$H_{Dj}$ gives precisely $U(j)/p$. Before evaluating,
$\widehat B(X)=-X^p b_p(-D^D/X)$ and
$H_{p,D}(X)=X^{p-1}f_p(-D^D/X)$ as rational functions modulo $p$.
Differentiating gives $B_1=\phi_p(z)/D$ and, when $H=0$,
$H'=-\theta f_p(z)/a$. Hence the equations for $\mathscr U_p$
are $b_p=0$, $2v_p+h_p^2=0$. For $\mathscr R_p$ we also have
$Y_0=0$ and either $Y_1=0$ or $Z_0=0$, on the reduced jets.

An independent check in \texttt{collision\_jets.py} computes
the two coefficients of $R_j$ by factor multiplication and
evaluates $L_2$ directly from its differentiated diagonal sum.
It verifies the residual identities for 1340 units and the
formula for $\eta$ on all 71 singular classes among them.
The count estimates do not use these data.

\subsection{The algebraic locus of the jets}

We explain why the auxiliary polynomial can exploit all these
conditions simultaneously. Define the bilinear form on jets by
\[
 [Y(u),Y(w)]_z=
   \sum_{j=1}^r\sum_{i=0}^{j-1}(-1)^i
        \theta^i(a_j u)\,\theta^{j-1-i}w ,
 \qquad L=\sum_{j=0}^r a_j\theta^j .
\]
Its derivative is $uLw-(-1)^rwLu$ by the adjoint identity of
Proposition~\ref{prop:qdyadic}. Replace the form by half its
sum with $(-1)^{r-1}$ times the transposed form. This preserves
the derivative identity and gives a matrix $M(z)$ symmetric
for odd $r$, alternating for even $r$. Its entries above the
index sum $r-1$ vanish, and the antidiagonal is $(1-z)$ times
that of $J_0$, where
\[
        (J_0)_{ij}=(-1)^i{\bf1}_{i+j=r-1}.
\]
All other entries have degree at most one and vanish at zero.
It follows that $Y,Z$ are mutually orthogonal and self-orthogonal.
Indeed the pairings of the jets of $f,g$ are constant. On a branch
at zero the jets of $f,g$ start with the vectors
$e_0,\ell e_0+e_1$, up to errors $O(z(1+|\ell|))$ on a radial
segment. All pairings of these leading vectors under $J_0$ are
zero since $r\ge4$. Subtracting $\ell Y$ gives the assertion
for $Z$. In characteristic $p$ first differentiate the pairing of
$Y_p$ with itself and then the mixed pairing and that of $Z_p$
with itself, using \eqref{eq:multisystem12}. Each derivative
vanishes in turn. Each polynomial has degree at most
$2\lfloor(2p-1)/D\rfloor+1<p$ for large $p$ since $D\ge5$,
and zero constant term. This proves the same relations.

Use the rational change of jets
\[
 N=J_0^{-1}M(z)/(1-z)-I_r,\qquad
 B=\sum_{j=0}^{r-1}\binom{1/2}j N^j,\qquad
             y=BY,\quad w=BZ .
\]
Here $N$ is strictly lower triangular and self-adjoint for $J_0$,
so $B^2=I_r+N$, $B^{\rm t}J_0 B=M(z)/(1-z)$ and $B(0)=I_r$.
The change and its inverse have denominators bounded by a fixed
power of $1-z$, up to constants depending only on $D$.
It preserves the conditions $Y_0=0$, $Z_0=0$ and the pair
$Y_0=Y_1=0$. We use the affine cone $\mathcal V$ of pairs $y,w$
orthogonal for $J_0$, requiring also the two self-pairings to
vanish when $r$ is odd. The variables $h,v,b$ are initially free.

\begin{lemma}\label{lem:multiorbit12}
Over $\mathbb C(z)$ the only polynomial relations of the functions
$(y,w,h,v,b)$ are those vanishing on
$\mathcal V\times\mathbb A^3$. This variety is irreducible of
dimension $s$. Imposing
\[
                    b=0,\qquad 2v+h^2=0
\]
leaves dimension $s-2$. Imposing in addition
$y_0=y_1=0$ or $y_0=w_0=0$ leaves dimension at most $s-4$.
\end{lemma}

\begin{proof}
\emph{Step 1. Translations of the primitives.}
Let $\mathcal L$ be the complex solution space of $L$ at an
ordinary point and $\mathcal W$ that of the composite
$L\theta^2$. There is an exact sequence under monodromy
\[
 0\longrightarrow\langle 1,\ell\rangle\longrightarrow
 \mathcal W\xrightarrow{\ \theta^2\ }\mathcal L
 \longrightarrow0.
\]
By Proposition~\ref{prop:qdyadic}, Step 2, the Zariski closure
on $\mathcal L$ is the full symplectic or full orthogonal group,
respectively, for the invariant form. In the alternating case
this identification also follows from invariance and dimension,
since the two symplectic groups have the same dimension and are
connected. In particular the representation is irreducible and
the group contains $-I_r$.

Let $\mathcal G$ be the Zariski closure on $\mathcal W$.
Its image on $\mathcal L$ is this full group. We use here the
closed-image property of homomorphisms of algebraic groups.
Indeed the image is a constructible subgroup, hence contains
a dense open subset of its closure. Any translate of that open
subset inside the closure intersects it, which gives the claim.
The action on $\langle 1,\ell\rangle$ is translation of $\ell$
by a scalar. The subgroup acting trivially on both the kernel
and the quotient of the sequence is a vector subspace
\[
             \mathcal N\subseteq
 \operatorname{Hom}(\mathcal L,\langle 1,\ell\rangle).
\]
For in a linear splitting it consists of upper block additions,
and a closed additive subgroup over $\mathbb C$ contains the
line through each element by taking integer multiples.

We claim that $\mathcal N$ projects nontrivially onto the
coefficient of $\ell$. Otherwise it acts trivially on
$\mathcal W/\langle1\rangle$. Choose a lift in $\mathcal G$ of
$-I_r$. Its commutator with every element belongs to $\mathcal N$,
since the translations of $\ell$ commute and $-I_r$ is central.
Thus on $\mathcal W/\langle1\rangle$ the lift is central and
its two eigenspaces of eigenvalues $1,-1$ split the extension
of $\mathcal L$ by the line of $\ell$. This contradicts monodromy
about zero, which has a single block of size $r+1$ on this
quotient. Explicitly, $L\theta^2$ has the family
\[
 z^t\left(1+\sum_{j\ge1}
              \frac{t^2 R_j(t)}{(j+t)^2}z^j\right)
\]
with image $t^{r+2}z^t$ under the operator. Its derivatives
of orders zero through $r+1$ at $t=0$ form a basis by their
distinct leading powers of $\ell$ and give a single unipotent
block under $\ell\mapsto\ell+2\pi i$. The series converges
locally at zero for small $t$ by the ratio recurrence. The
first vector is the constant one, proving the assertion on
the quotient.

The projection of $\mathcal N$ to the coefficient of $\ell$
is now all of $\mathcal L^*$ by irreducibility and conjugation.
The intersection with the constant line in the target also
gives the full $\mathcal L^*$. Indeed, take a loop shifting $\ell$
by a nonzero scalar $c$, and write $M_0$ for its action on
$\mathcal L$. If the intersection were zero, $\mathcal N$
would be the graph of a linear map $T$ from the $\ell$ component
to the constant component. Conjugating the graph gives
\[
        T(R\beta)=R T(\beta)+c R\beta,\qquad
        R\beta=\beta M_0^{-1}.
\]
Taking traces of $R^{-1}TR=T+cI$ is impossible. The nonzero
intersection is invariant, hence full, proving that
$\mathcal N$ is the entire space of additions.

Choose lifts $K_f,K_g$ under $\theta^2$ so that
\[
 K_f=\ell^2/2+v,\qquad \theta K_f=\ell+h,\qquad
 \theta K_g=\ell^2/2+\ell h+Db-v .
\]
The last identity has derivative $g$ directly by
\eqref{eq:multisystem12}. An element of $\mathcal N$ adds
$c_f+d_f\ell$ to $K_f$ and $c_g+d_g\ell$ to $K_g$,
with independently prescribed constants since $f,g$ are
independent. At a given point with $\ell$ held fixed the
increments in $h,v,Db$ are consequently
\[
                      d_f,\qquad c_f+d_f\ell,\qquad c_f+d_g.
\]
They are arbitrary. These additions fix $f,g$ and their jets.

\emph{Step 2. The orbit and the dimensions.}
At the same point any monodromy action with quotient matrix
$M_0$ and shift $c$ gives the pair of solutions
$M_0f,M_0(g-\ell f)-c M_0f$ for the transformed jets.
The transformations with shift zero project onto a group
containing the connected classical group. To see this,
commutators have shift zero and project onto the commutators
of the full quotient. The connected symplectic group and the
special orthogonal group in these ranks are semisimple and
perfect. They act transitively on independent orthogonal
isotropic pairs, by extending such pairs to hyperbolic bases.
In odd dimension the determinant of the isometry may be
adjusted on the nonzero orthogonal complement of the two
hyperbolic planes. Thus independent pairs and arbitrary
scalar coordinates occur in the Zariski orbit. The use of
the closure is legitimate because the continued functions at
the base point are polynomial expressions in the matrix
entries, the shift of $\ell$ and the fixed initial data.
Any rational relation therefore vanishes on the whole orbit.

Every dependent pair in $\mathcal V$ is a limit of independent
pairs since a nonzero isotropic vector extends to a totally
isotropic plane in the stated ranks. The independent orbit is
irreducible by connectedness of the acting group. Counting a
nonzero first vector and the second in its orthogonal complement
gives $\dim\mathcal V=2r-1$ for alternating $J_0$ and $2r-3$
for symmetric $J_0$. In the latter case the two choices have
dimensions $r-1,r-2$, respectively. Adding three gives $s$.
Varying the ordinary point proves the assertion over
$\mathbb C(z)$.

The scalar conditions leave the one free variable $h$.
With $y_0=y_1=0$ and $y\ne0$, the first vector loses two
dimensions even in the symmetric case, since the quadratic
form on the remaining coordinates is nonzero for $r\ge5$.
The dimension of the allowable second vector is unchanged.
The case $y=0$ satisfies the bound as well. With $y_0=w_0=0$
the restricted form has one-dimensional radical. Removing that
radical leaves a nondegenerate form in $r-2$ variables, and
there are two free radical coordinates. For an alternating
form in dimension $m=r-2\ge2$ the orthogonality equation cuts
the dimension to $2m-1$. For a symmetric form in dimension
$m\ge3$ the two isotropic vectors with zero pairing have
dimension at most $2m-3$, by choosing the first nonzero
vector and imposing the quadratic equation on its orthogonal
complement, or taking the first vector zero. These bounds
give the second loss of two dimensions, as required.
\end{proof}

\subsection{A common auxiliary polynomial construction}

\begin{proof}[Proof of Theorem~\ref{th:multicount12}]
\emph{Step 1. A fixed coordinate ring.}
Use total degree at most $C$ in the coordinates $(y,w,h,v,b)$.
Work over $\mathbb Q$ with the ideal of the variety in
Lemma~\ref{lem:multiorbit12} and take a monomial basis by a
degree-compatible Gr\"obner order. Write $n$ for the size of
the basis. The dimension theorem for Hilbert polynomials gives
\[
        n\asymp_D C^s,\qquad
        n_\nu\ll_D C^{s-\nu}\quad(\nu=2,4),
\]
where $n_\nu$ is the dimension after restriction to the scalar
conditions only, or to those conditions and either of the two
specified pairs of jet equations, respectively. For the union
use the sum of the two dimensions. The rings here are fixed as
$C$ varies. To clarify specialization, take for each of the
three varieties the radical over $\mathbb Q$ of the explicit
defining ideal. Each generator of a fixed monic Gr\"obner basis
has a power in the corresponding defining ideal. Clear the
finitely many denominators in these inclusions and in the bases.
Away from those primes the generators vanish at all the
corresponding reduced points, and reduction by the leading
monomials still spans the restrictions without increasing
degree. Hence these same upper bounds suffice over
$\mathbb F_p$, including when $C$ grows. Independence after
evaluation will be proved separately for a subset of columns.

Let $\mathcal Z$ be the column of the $n$ basis monomials
evaluated on the functions. By Lemma~\ref{lem:multiorbit12}
its entries are independent over $\mathbb C(z)$. Their
derivatives satisfy
\[
 \theta\mathcal Z=\mathcal R\mathcal Z,\qquad
 (1-z)^m\mathcal R\in\operatorname{Mat}_n(\mathbb Q[z]),
 \qquad\deg((1-z)^m\mathcal R)\le m
\]
for an integer $m$ depending only on $D$. Indeed
\eqref{eq:multisystem12} is affine linear in the coordinates.
The change $B$ and its inverse have entries polynomial in
$z/(1-z)$ with fixed degree, as do $\theta B$ and the
companion matrix. Differentiate one factor at a time and
reduce by the fixed basis, using no denominators depending
on $z$ in this last step. The residue $\mathcal R(0)$ is
nilpotent. Before passing to the quotient the linear action
on the coordinates augmented by $1$ has only zero eigenvalues,
by the two nilpotent companion blocks at zero and the
triangular equations for $h,v,b$. The induced derivation
on polynomials of degree at most $C$ is nilpotent by the
product rule. The relation ideal is preserved by this
derivation at zero, since differentiation preserves the
relations over $\mathbb Q(z)$ and all coefficients are
regular at zero. These differential recurrences remain valid
on the reduced functions since the initial equations and the
fixed reductions do.

\emph{Step 2. An integer matrix and its height.}
Put $A=C^5$, $J=n(A+mn)$ and $M=(A+1)n$. The coefficient
matrix of $z^i\mathcal Z_j$ for $0\le i\le A$, $1\le j\le n$
through degree $J$ has rank $M$ over $\mathbb Q$.
Here is the contact argument of Proposition~\ref{prop:qdyadic}
with the new pole bound. For a nonzero polynomial row $P$
of degree at most $A$ iterate $P\mapsto\theta P+P\mathcal R$.
If the first $l\le n$ rows span all iterates independently,
their denominators at step $i$ divide $(1-z)^{mi}$ and their
cleared degrees are at most $A+mi$. Over the formal series
ring at zero the saturated row lattice is stable under the
iteration. On a basis of the lattice its residue is nilpotent
because the basis rows stay independent at zero. Evaluating
the basis on $\mathcal Z$ gives a nonzero column of minimum
order zero, since a positive minimum order would be an
eigenvalue of the residue. Solving by any nonzero $l$-column
minor expresses these rows through the iterates with pole
order at most $l(A+ml)$. As $\theta$ never decreases order,
$P\mathcal Z$ has order at most $J$, proving the rank claim.

Choose an integer $c_D\ge2$ large enough to clear the constant
denominators in the change of jets and all powers of $D$ per
index. The coefficient row of degree $j$ becomes integral on
multiplication by
\[
                        c_D^{j+C}((Dj)!)^2.
\]
To verify this, for a factor at index $i$ the harmonic sum
denominators divide $(Di)!$ and the additional division by $i$
in $b$, or by $i^2$ in $v$, is covered by $((Di)!)^2$.
Derivatives multiply by integers. The fixed denominators
$(1-z)^m$ have integral inverse expansions. For a product
with indices summing to at most $j$, the product of $(Di)!$
divides $(Dj)!$ by the multinomial identity. This gives the
displayed row factor, including the constant $j=0$ case.
Each scaled entry has logarithmic size
$O_D((J+C)\log(2J))$, since the unscaled factors have
polynomially bounded coefficients and each product has at
most $(J+1)^C$ summands. As $s\ge10$,
$J\ll_D C^{2s}$. Take any nonzero full column minor $\Delta$
of the scaled matrix. The determinant expansion gives
\[
 \log|\Delta|\ll_D M C^{2s}\log(2C).
\]
As in \eqref{eq:rankbad}, primes with rank loss more than
$M/2$ have total logarithmic weight at most
$2\log|\Delta|/M$. Choose
\[
                  C=\left\lfloor c(X/\log X)^{1/(2s)}
                      \right\rfloor
\]
with $c>0$ sufficiently small in terms of $D$. The bad weight
is at most $X/4$ and $DJ<X$ for large $X$. All row scalings
are units for $p\in(X,2X]$ and the initial coefficients agree
with the reduced functions through $J$. The prime number
theorem gives the required weight of primes with at least
$M/2$ independent columns modulo $z^p$. Fix one such prime
and a set $\mathcal B$ of these columns.

\emph{Step 3. Two multiplicity estimates.}
For either $\nu=2$ or $\nu=4$ start with
\[
       \Phi=\sum_{q=0}^C\sum_{(i,j)\in\mathcal B}
                    a_{qij}z^i t^q \mathcal Z_j ,
\]
regarding each $\mathcal Z_j$ as a formal basis monomial.
Evaluating on the reduced functions at $t=z^p$ gives a
nonzero rational function $G$ for every nonzero choice of
coefficients. Indeed divide by the smallest occurring
$z^{pq}$ and reduce modulo $z^p$. The chosen columns give
a nonzero series there. For a constant $m_1$ depending only
on $D$, multiplication by $(1-z)^{m_1 C}$ gives a polynomial
of degree $O_D(A+pC)$, by the degrees of the truncations and
the fixed denominators of $B$.

Differentiating $G$ at order $j$ by $\theta$ and clearing
$(1-z)^{mj}$ gives a formal combination of the original
$n$ basis monomials with degree at most $A+mj$ in $z$ and
at most $C$ in $t$, since $\theta(z^p)=0$. At each order
$j<T$ put $t=z$ and require this combination to vanish on
the locus of codimension $\nu$ considered in Step 1. These
conditions are linear in the coefficients. Their total
number is bounded by
\[
      O_D\big(T(A+C+mT+1) C^{s-\nu}\big).
\]
Taking $T=\lfloor c' C^{1+\nu}\rfloor$ with $c'$ small enough
leaves fewer conditions than the $(C+1)\#\mathcal B$ unknowns,
since $T\le A$. Thus there is a nonzero choice. At each of
the desired prime-field points other than $0,1$ we have
$z^p=z$, so the first $T$ Euler derivatives vanish. As $T<p$,
pass to ordinary derivatives and then use Taylor's formula.
The cleared polynomial has multiplicity at least $T$ there.
The substitution $a\mapsto-D^D/a$ is injective on units.
The resulting count is at most
\[
                   1+O_D((A+pC)/T)\ll_D p/C^\nu .
\]
Using $\nu=2$ for $\mathscr U_p$ and $\nu=4$ for
$\mathscr R_p$ gives~\eqref{eq:multicount12}.

\emph{Step 4. Passing from local pairs to global integers.}
Write $N=\#(\mathscr T_D\cap I)$ and suppose $N$ large. Take
\[
           X=c'' N^{s/(s-1)}(\log N)^{-1/(s-1)}
\]
with $c''>0$ sufficiently small. At the primes already selected,
the number of occupied classes is at most $1+\#\mathscr U_p
\le N/2$. At least $N/2$ integers therefore lie in classes
containing two or more integers. Every such class is either
zero or belongs to $\mathscr R_p$, so the number of these
classes is at most
\[
          S\ll_D X(\log X/X)^{2/s}=o(N).
\]
By Cauchy--Schwarz at least $N^2/(4S)-N\gg N^2/S$ ordered
distinct pairs agree modulo $p$. The first test fixes the
lift of the lower parameter modulo $p^3$ once the upper
parameter is specified modulo $p^2$. In particular two
unchanged parameters in one class agree modulo $p^2$ by
\eqref{eq:first-v}, and then modulo $p^3$ by
\eqref{eq:transition-taylor} at $j=1$ and
$v\equiv A_p(u)-d!\bmod p^3$. The zero class has the same
property by Lemma~\ref{lem:zero-class}.
Summing the logarithms of the divisors of the pairwise
differences gives
\[
    N(N-1)\log H\gg_D (N^2/S)X,\qquad
             \log H\gg_D(X/\log X)^{2/s}.
\]
Since $X/\log X\asymp_D(N/\log N)^{s/(s-1)}$,
we obtain $N/\log N\ll_D(\log H)^{(s-1)/2}$.
Since $t/\log t$ increases for $t>e$, it suffices to substitute
a sufficiently large multiple of
\[
             (\log H)^{(s-1)/2}\log(2\log H).
\]
This gives the stated bound because $(s-1)/2=k+3/2$.
Increasing the implied constant also covers bounded $N$.
\end{proof}

\begin{corollary}[Cubic parameters in dimension five]
\label{cor:multifour12}
For every real interval $I$ of length $H\ge3$ one has
\[
       \#(\mathscr T_4\cap I)
          \ll(\log H)^{7/4}(\log(2\log H))^{1/8},
\]
where $\mathscr T_4$ is defined by the same unchanged cubic tests.
\end{corollary}
\begin{proof}
In rank three keep only $y,h,v$, dropping the second jet and
$b$. The locus is the isotropic cone for $J_0$ times two
free coordinates and has dimension $s_0=4$. To check this,
the monodromy argument in Step 1 of
Lemma~\ref{lem:multiorbit12} still gives all additions to
$K_f$. Only $f$ is needed and the quotient group is the
full orthogonal group on three coordinates by the same
companion matrix argument. Its irreducibility, the lift of
$-I_3$, and the block of size five at zero give precisely
the proof there. The nonzero isotropic vectors form one orbit
and the additions to $K_f$ vary $h,v$ independently. The
quadratic form on $y$ still vanishes in characteristic $p$ by
the proof of Corollary~\ref{cor:sing-five}.

Use only the equation $2v_p+h_p^2=0$, of codimension
one. In Steps 1--3 of the preceding proof use $A=C^2$,
$J=n(A+mn)$ with $n\asymp C^4$, $C=\lfloor
c(X/\log X)^{1/8}\rfloor$, and $T=\lfloor c'C^2\rfloor$.
The number of conditions is $O(T(A+C+mT+1)C^3)$ against at
least $(C+1)(A+1)n/2$ variables. We obtain
\[
        \#\mathscr U_p\ll X^{7/8}(\log X)^{1/8}
\]
on a set of primes of weight at least $X/2$ in $(X,2X]$.
Also $\#\mathscr R_p\le s_p$ by uniqueness at ordinary
residues. The average $\sum_{X<p\le2X}s_p\ll X^{3/2}/\log X$
in the proof of Corollary~\ref{cor:rankfour} shows that the
primes with $s_p>C_0\sqrt X$ have weight at most $X/4$
if the absolute constant $C_0$ is sufficiently large. Thus
both bounds hold on primes of weight at least $X/4$.

For $N=\#(\mathscr T_4\cap I)$ large put
$X=c''N^{8/7}(\log N)^{-1/7}$ with $c''$ sufficiently small.
The same collision argument gives $\log H\gg\sqrt X$,
as no more than $1+C_0\sqrt X$ classes can contain repeated
parameters. Substitution gives
$N/(\log N)^{1/8}\ll(\log H)^{7/4}$, which proves the
claim by monotonicity for large $N$.
\end{proof}

\section{Arbitrary shifts and a simultaneous count over primes and dimensions}
\label{sec:r13arbitrary}

We sharpen the height bound in Theorem~\ref{th:geomshift} for a
density-one set of dimensions. We can also work in a short interval.
Our method first treats arbitrary shifts in characteristic zero.
After choosing the shifts, we specialize the dimension to an integer.
A bound for the exceptional primes at that integer is enough, because
we can sum over both the dimension and the prime.

\begin{theorem}\label{th:r13arbitrary}
Fix $A\ge0$ and $0<\alpha<1$. Let $I\subseteq[X/2,X]$ be an
interval of length $Y\ge X^\alpha$. For large $X$, outside a set of
at most
\[
 O_{A,\alpha}\left(
 Y(\log X)^{-A}\exp\big(-\tfrac12\sqrt{\log\log X}\big)\right)
\]
integers $D$ in $I$, every nonzero integer $\lambda$ satisfying
the unchanged cubic congruences in all directions at all heights
and all primes $p\ge5$ in dimension $D+1$ satisfies
\begin{equation}\label{eq:r13height}
 \log|\lambda|\ \ge\
 \left(\frac{1}{2+A}-o(1)\right)
             D\frac{\log Y}{\log\log X}.
\end{equation}
The error tends to zero uniformly in $I$ for fixed $A,\alpha$.
In particular, on a set of dimensions of natural density one,
\[
 \log|\lambda|\ \ge\
 \left(\tfrac12-o(1)\right) D\frac{\log D}{\log\log D}.
\]
\end{theorem}

The last conclusion follows by taking $A=0$ on dyadic intervals.
The exceptional fractions tend to zero, so the union of the
exceptional sets has density zero by summing a geometric series.
The exceptional set allowed here is larger than the one in
Theorem~\ref{th:geomshift}. Both results concern individual
parameters of either sign. We impose no relation between the
parameters at different dimensions.

\subsection{A determinant for arbitrary distinct shifts}

Use the rational functions $q_j,b_i$ of
Lemma~\ref{lem:sparseorbit}, now over $\mathbb Q$, and put
\[
 Q_{j,h}(x)=\prod_{\ell=0}^{h-1} q_j(x+\ell),\qquad
 B_{i,h}(x)=\sum_{\ell=0}^{h-1} b_i(x+\ell).
\]
The empty product is one and the empty sum is zero. Write
$R=(R_2,\ldots,R_e)$ and $T=(T_1,\ldots,T_a)$, with $1\le a<e$.
For a polynomial $P$ in these variables set
\[
 P_h=P\big((Q_{j,h}(x)R_j)_j,(T_i+B_{i,h}(x))_i\big).
\]

\begin{lemma}\label{lem:r13arbitrary}
Let $P\in\mathbb Q[R,T]$ be nonzero of degree at most $M$ and
put $n=e-1+a$, $N=\binom{M+n}{n}$. For any $N$ distinct
nonnegative integers $h$, the polynomials $P_h$ span over
$\mathbb Q(x)$ a space containing a monomial in $R$ alone,
possibly the constant $1$. Thus at any point with all $R_j\ne0$
over an extension of $\mathbb Q(x)$ fewer than $N$ of the
polynomials $P_h$ can vanish.
\end{lemma}

\begin{proof}
\emph{Step 1. Formal solutions of the recurrences.}
Use formal Laurent series in $x^{-1/2}$ with coefficients in
$\mathbb Q[t]$, where $t$ denotes a formal logarithm of $x$.
Translation by $h$ replaces $t$ by $t+\log(1+h/x)$ and expands
powers of $x+h$ at infinity by the binomial series. Put
\[
 \alpha_j=j!/j^j,\qquad \kappa_j=-(j-1)/2.
\]
Expansion of the product defining $q_j$ gives
\[
 \frac{q_j(x)}{\alpha_j}=
 \prod_{s=0}^{j-1}(1+s/(jx))^{-1}
   =1+\frac{\kappa_j}{x}+O(x^{-2}),\qquad
 b_i(x)=x^{-1}+O(x^{-2}).
\]
Here and below the $O$ terms in formal expansions specify only
the powers of $x$. There are series
\[
 r_j(x)=x^{\kappa_j}\exp F_j(x),\qquad
 u_i(x)=t+G_i(x),\qquad
 F_j,G_i\in x^{-1}\mathbb Q[[x^{-1}]]
\]
satisfying
\[
 \frac{r_j(x+1)}{r_j(x)}=\frac{q_j(x)}{\alpha_j},
 \qquad u_i(x+1)-u_i(x)=b_i(x).
\]
Indeed solve the first difference equations for $F_j,G_i$
with right sides
$\log(q_j/\alpha_j)-\kappa_j\log(1+1/x)$ and
$b_i-\log(1+1/x)$, respectively. Each begins at $x^{-2}$,
and the first difference of $x^{-m}$ begins with
$-m x^{-m-1}$ for $m\ge1$. This determines the coefficients
successively.

The series $r_j,u_i$ are algebraically independent over
$\mathbb Q(x)$. Here are details of the difference argument.
A rational function $v\ne0$ cannot satisfy
\[
 \frac{v(x+1)}{v(x)}=\prod_j(q_j/\alpha_j)^{m_j}
\]
for a nonzero integer vector $m$. Take the largest $j$ with
$m_j\ne0$ and sum the orders on $-1/j+\mathbb Z$. The left
side has sum zero by translation, whereas the right side has
sum $-m_j$. Indeed the fractions $s/i$ for $0\le s<i<j$
cannot represent $1/j$ modulo integers. In exactly the same way
summing residues excludes
$v(x+1)-v(x)=\sum_i c_i b_i(x)$ for any nonzero rational
vector $c$, using the largest active $i$ and residue $c_i/i$.
For $i=1$ use the integer orbit.

If a polynomial relation existed, take one with smallest
leading monomial in graded lexicographic order. Translating it
and applying the recurrences gives a relation with the same
leading monomial. Subtracting a scalar multiple to cancel that
term shows that the two polynomials are proportional over
$\mathbb Q(x)$. For two distinct powers $R^\nu$ occurring in
the polynomial, compare the leading $T$ coefficients at those
powers. Their ratio would give the excluded multiplicative
equation. Thus only one $R$ power occurs. Divide that monomial
out and normalize the leading coefficient to one. The remaining
polynomial $G$ satisfies $G(x+1,T+b)=G(x,T)$. Its highest
homogeneous part $G_k(T)$ has rational constant coefficients,
since a translation-invariant rational function is constant
by considering its poles and then its degree. If $k>0$ then
\[
 G_{k-1}(x+1,T)-G_{k-1}(x,T)
              =-\sum_i b_i(x)\partial_{T_i}G_k(T).
\]
Some monomial gives a nonzero vector of derivative coefficients,
contradicting the additive exclusion. A nonzero constant cannot
be a relation either.

\emph{Step 2. Columns of the translates.}
Write $P=\sum_\nu R^\nu P_\nu(T)$. Within each nonzero block
choose a basis of the polynomial space spanned by
$\partial^\beta P_\nu/\beta!$ from among these polynomials.
Call its elements $g_{\nu,k}$. The coefficient of $R^\nu T^\beta$
in $P_h$ is
\[
 Q_h^\nu\frac{\partial^\beta P_\nu}{\beta!}(B_h).
\]
Thus all columns are fixed rational combinations of the
selected columns $Q_h^\nu g_{\nu,k}(B_h)$. Let $m\le N$ be
the total number selected. We prove that the selected square
matrix for any $m$ distinct shifts is invertible.

Translate the argument of every $g_{\nu,k}$ by $u(x)$ and
multiply its column by $r(x)^\nu$. Within each block this is
an invertible column operation over the fraction field of the
formal series ring. Indeed the span of all derivatives is closed
under translation by Taylor's formula, with inverse translation
by $-u(x)$. The resulting entries are
\[
 \gamma_\nu^h f_{\nu,k}(x+h),\qquad
 \gamma_\nu=\prod_j\alpha_j^{\nu_j}>0,\qquad
 f_{\nu,k}(x)=r(x)^\nu g_{\nu,k}(u(x)).
\]
For each common value $\gamma$ of $\gamma_\nu$, the series
$f_{\nu,k}$ are linearly independent over $\mathbb Q$ by Step 1
and the basis choice.

\emph{Step 3. Nonvanishing of the shifted determinant.}
In each group of common $\gamma$, choose a new rational basis
of its $m_\gamma$ series with distinct leading pairs $(b,l)$,
where a term $x^b t^l$ is ordered first by decreasing $b$,
then by decreasing $l$. This is Gaussian elimination on leading
terms. The powers of $x$ are bounded above and discrete and the
degrees in $t$ are bounded, so a largest available pair exists
at each step. Normalize the leading coefficients to one.

Let $\partial$ be differentiation with
$\partial x=1$ and $\partial t=1/x$. Translation gives
\[
 \gamma^h f(x+h)=\sum_{v\ge0}
             \gamma^h\frac{h^v}{v!}\,\partial^v f(x).
\]
Each derivative lowers the $x$ exponent by at least one.
In the determinant expansion equal indices $v$ within a
$\gamma$ group give identical shift columns, hence contribute
zero. The highest possible power of $x$ comes from taking
$v=0,\ldots,m_\gamma-1$ in each group. Its coefficient is, up
to sign, the product of the determinant of the numerical columns
$(\gamma^h h^v/v!)_h$ and the determinants within the groups
obtained by retaining the terms of degree $b-v$ in the derivatives.
All expansions at a fixed $x$ power involve only finitely many
terms.

The numerical determinant is nonzero. A left kernel vector
would give a nonzero polynomial $\sum_h c_h z^h$ vanishing at
each positive $\gamma$ with multiplicity at least $m_\gamma$,
since $(z\,d/dz)^v z^h=h^v z^h$. A real polynomial with at most
$m$ nonzero terms has at most $m-1$ positive zeros with
multiplicity. Divide out its smallest power of $z$, differentiate
and use Rolle's theorem inductively.

For a series with leading $x$ power $b$ and corresponding
polynomial $U(t)=t^l+\cdots$, the coefficient of $x^{b-v}$ is
\[
 F_v(b+d/dt)U(t)=
 \sum_{s=0}^v \frac{F_v^{(s)}(b)}{s!}U^{(s)}(t),
 \qquad F_v(z)=\prod_{j=0}^{v-1}(z-j).
\]
For a common $b$ occurring $m_b$ times within the group,
the indices $s$ in a nonzero determinant term must be distinct.
The highest possible $t$ degree is obtained using
$s=0,\ldots,m_b-1$ for each $b$. Its coefficient factors up to
sign into the determinant with columns
$(F_v^{(s)}(b)/s!)_v$ and, for each $b$, the determinant
$(F_s(l))_{s,l}$ on its distinct leading degrees $l$.
The first is invertible since a polynomial of degree less
than $m_\gamma$ with zeros of orders $m_b$ at those $b$ is zero,
and the $F_v$ are monic of degree $v$. The others are ordinary
Vandermonde determinants in the same monic basis. This proves
the required nonvanishing even when several $\gamma_\nu$ agree.

\emph{Step 4. Returning to the rows.}
The selected matrix was rational in $x$ before the invertible
formal column operations. It is therefore invertible over
$\mathbb Q(x)$. Fix one block $\nu$ and prescribe on its
derivative span the functional extracting a highest-degree
monomial of $P_\nu$ with nonzero coefficient. Prescribe zero on
all other blocks. By invertibility a linear combination of rows
realizes these values on every selected column, hence also on
every dependent column. Only the column $\beta=0$ in the chosen
block can survive, since positive derivatives lower degree.
After rescaling we obtain $R^\nu$, as claimed.
\end{proof}

\subsection{Specialization at an integer and the cost of reduction}

\begin{proof}[Proof of Theorem~\ref{th:r13arbitrary}]
\emph{Step 1. Parameters of the count.}
Write $\ell=\log Y$, $b=\log\log X$ and choose
\[
 \begin{aligned}
 L&=\left\lfloor\frac{(1-b^{-1/4})\ell}{3(2+A)b}\right\rfloor,
 &M&=8L,& N_*&=2^{11L},\\
 \eta&=\exp(-Ab-\sqrt b),
 &H&=\left\lceil4N_* M^{3L}/\eta\right\rceil .
 \end{aligned}
\]
Here $L$ tends to infinity uniformly for $Y\ge X^\alpha$.
Since $\log M\le b+O(1)$ we have
\begin{equation}\label{eq:r13H}
 \log H=3L\log M+O_A(L+b)
        \le 3Lb+O_A(L+b).
\end{equation}
In particular $H\le Y^{1/2+o(1)}$, so $LH=o(Y)$.

For each prime $X/2<p\le LX$, retain the integer points
$D\in I$ with $D<p\le LD$. Partition them into intervals of
constant
$a=\lfloor(p-1)/D\rfloor$ and $e=\lfloor(2p-1)/D\rfloor$.
There are at most $2L$ intervals, with $1\le a\le L$ and
$e=2a$ or $2a+1$. Use the variables and recurrence of the proof
of Theorem~\ref{th:sparsedim}, with $x=-D$. For a given pair
$(a,e)$, use the integer polynomial
\[
 P=\operatorname{Res}_z(2a!\,E_0(z),a!\,B_0(z))
           \in\mathbb Z[R_2,\ldots,R_e,T_1,\ldots,T_a].
\]
The two factorial multipliers clear the denominators $2,j$
and those of $H_j$ for $j\le a$. This polynomial depends only
on $a,e$. It is nonzero by the coefficient of $T_1^{2a-1}$
computed there, has total degree at most $M$ and uses
$n=e-1+a\le3L$ variables. Its sum of absolute coefficients
has logarithm $O(L^2\log(2L))$. Indeed its Sylvester matrix has
size at most $4L$, and each entry has sum of absolute coefficients
at most $2a!(1+a^2+a)$ by the expressions for $E_0,B_0$.
Expand the determinant and bound each product by the product
of these sums. Every first-height cubic unit pair gives a zero
of $P$ modulo $p$ on the stated recurrence. In the rest of the
proof we count all zeros of $P$ there.

\emph{Step 2. Choosing shifts on the generic fiber.}
Work over an algebraic closure of $\mathbb C(x)$ with the
$R_j$ nonzero. Begin with the equation $P=0$ and adjoin
successively $P_{h_1}=0,\ldots,P_{h_n}=0$, where each
$1\le h_i\le H$. Call a choice admissible if the next equation
vanishes identically on none of the current irreducible
components. Once the intersection is empty all further choices
are admissible. After $t$ equations the number of components
is at most $M^t$, by the affine B\'ezout inequality applied
successively to the hypersurfaces. Removing the coordinate
hyperplanes does not increase this bound.

For any one component, apply Lemma~\ref{lem:r13arbitrary}
at its generic point. Fewer than
$\binom{M+n}{n}\le N_*$ shifts vanish identically there. Thus
at each step at most
\[
                     N_* M^n\le\eta H/4
\]
choices are forbidden. Each admissible step lowers the dimension
of every surviving component by at least one. The starting
hypersurface has dimension at most $n-1$, hence after $n$ choices
there is no common zero over the generic fiber.

\emph{Step 3. Counting specializations of one admissible tuple.}
For a fixed tuple clear the denominators in each translate.
A common factor for this purpose is the $M$th power of
\[
 W_H(x)=\prod_{j=1}^{e}\prod_{v=0}^{H-1}
                           \prod_{s=0}^{j-1}(j(x+v)+s).
\]
We may use this factor even for a shorter shift, restricting
to $W_H(x)\ne0$ in characteristic zero. At a tested integer
$x=-D$ it is nonzero since $D>H$. In positive characteristic
the extra factors may vanish. This causes no loss in the upper
bound, since a zero of the original row still gives a zero of
the cleared row whenever the factors of the actual shift are
defined. Those factors are defined along the recurrence interval
as in Theorem~\ref{th:sparsedim}.

The cleared equations have bidegrees at most $(K,M)$, with
$K=2Me^2H$. To see this, $W_H$ has degree $He(e+1)/2$,
each $Q_{j,h}$ has numerator and denominator of equal degree
before cancellation, and the numerator degree for $B_{i,h}$
is smaller than the corresponding denominator degree.
For $|x|\le X$ integral the logarithmic height of each specialized
row is at most
\begin{equation}\label{eq:r13coeff}
                 O(H L^3\log X).
\end{equation}
Indeed each factor of $W_H$ has size at most $e(X+H+1)$.
After multiplying by $W_H$, a product $Q_{j,h}$ replaces
$jh$ factors by $h$ copies of $j!(x+v)^j$ with $0\le v<h$.
A sum $B_{i,h}$ gives at most $iH$ products with one factor
removed. It follows that the logarithms of the sums of absolute
coefficients of $W_H Q_{j,h}R_j$ and $W_H(T_i+B_{i,h})$ are
$O(HL^2\log X)$. In each monomial of $P$ use at most $M$
of these factors and pad with $W_H$ to degree $M$. The bound
on the coefficients of $P$ in Step 1 gives~\eqref{eq:r13coeff}.

In characteristic zero, on the open set where $W_H\prod_jR_j$
is nonzero, all components of the cleared system are vertical
by Step 2. Lemma~\ref{lem:shiftcurve}(2) gives at most
\[
                  (n+1)K(M+1)^{n+1}
\]
exceptional $x$ values. The proof there applies over $\mathbb C$
without the restriction $K<p$, since the power substitutions
are separable for every positive $K$.

For each other integer $x=-D$ the specialized equations, together
with $w\prod_{j=2}^eR_j-1=0$ in one new variable $w$, have no
common complex zero. They have degree at most $M$ in $n+1$
variables. The arithmetic Nullstellensatz of Krick, Pardo and
Sombra~\cite[Theorem~1]{KPSr13} puts a nonzero integer $c$ in
the ideal over $\mathbb Z$ with
\[
 \log|c|\ll (n+1)^2 M^{n+1}
 \big(HL^3\log X+\log(n+2)+(n+8)M\log(n+2)\big).
\]
Zero equations, if any, may be dropped. A common zero over
$\mathbb F_p$ implies $p\mid c$ by evaluating an integral
B\'ezout identity. Hence the sum of $\log p$ over all primes
giving such a zero is at most $\log|c|$.

For each exceptional $x$ use $\vartheta(LX)\ll LX$ instead.
For the others there are at most $Y+1\le 2X$ choices of $x$.
Combining the bounds, the total weight $\log p$ of the pairs
$(p,D)$ with simultaneous zeros for this tuple is at most
\begin{equation}\label{eq:r13tuple}
                  X H \exp\big(3L\log M+O(b)\big).
\end{equation}
Here $(M+1)^{n+1}\ll M^{3L+1}$ since $n\le3L$,
and fixed powers of $L$ and $\log X$ are $\exp(O(b))$.
This estimate permits the prime divisors of $c$ to vary with
both the integer and the tuple.

\emph{Step 4. Counting starts with many later zeros.}
For each prime, partition each recurrence interval in the order
of increasing $x$ into blocks of length at most $H$, using at
most $(Y+1)/H+2L$ blocks in total. In each block discard the
last $\lceil2\eta H\rceil$ zeros as starts, or all if fewer
occur. This removes $O(\eta Y)$ starts at the prime, since
$\eta H\ge1$ and $LH=o(Y)$. Each retained start has at least
$2\eta H$ positive distances to later zeros in its block.
At every step of Step 2 we can therefore choose at least
$\eta H$ distances giving an admissible extension. The same
original list of later zeros is available at every step.
Thus each retained start contributes at least $(\eta H)^n$
ordered tuples. For fixed $a,e$ there are at most $H^n$ tuples.
Dividing the sum of~\eqref{eq:r13tuple} by this lower multiplicity,
then summing over the at most $2L$ pairs $(a,e)$, bounds the
weight of retained starts by
\[
 XH\exp\big(3L\log M+3L\log(1/\eta)+O(b)\big).
\]
By~\eqref{eq:r13H} the logarithm of the factor following $X$
is at most
\begin{align*}
 6L\log M+3L(Ab+\sqrt b)+O_A(L+b)
 &\le 3(2+A)Lb+O_A(L\sqrt b+b)\\
 &\le (1-b^{-1/4})\ell+O_{A,\alpha}(\ell/\sqrt b)\\
 &\le (1-\tfrac12 b^{-1/4})\ell
\end{align*}
for sufficiently large $X$. The weight is therefore
$o(\eta XY)$. Adding back the discarded starts costs at most
$O(\eta Y\vartheta(LX))=O(\eta YLX)$.

\emph{Step 5. Forced prime divisors.}
Let $E(D)$ be the sum of $\log p$ over $D<p\le LD$ admitting
a first-height cubic unit pair in all directions. We have proved
\[
 \sum_{D\in I\cap\mathbb Z}E(D)\ll\eta YLX.
\]
Except for $O(Y\exp(-Ab-\sqrt b/2))$ integers in $I$ we have
$E(D)\le LX\exp(-\sqrt b/2)=o(LD)$.
At every prime $5\le p\le D$ use Theorem~\ref{th:small-class}.
For $D<p\le LD$ outside the exceptional primes contributing to
$E(D)$, a passing parameter must be a nonunit, hence divisible
by $p^3$ by Lemma~\ref{lem:zero-class}. For a nonzero unchanged
integer parameter this gives
\[
 \log|\lambda|\ge3\{\vartheta(LD)-\log6-E(D)\}
                     =(3-o(1))LD
\]
by the prime number theorem. Substitution of $L$ proves
\eqref{eq:r13height}.
\end{proof}

The argument requires a growing interval of dimensions. For
one fixed $D$ the specialization bound in Step 3 allows all
the primes in the test interval to be exceptional. In particular
Theorem~\ref{th:r13arbitrary} leaves Conjectures~\ref{conj:fixedquadratic}
and~\ref{conj:fixedcubic} open for unrestricted integers.

\subsection{A uniform exclusion in every fixed dimension}

The last argument has an exceptional set of dimensions.
We supplement it by an independent finite bound with no
exceptional dimensions. Only the first cubic test is needed
at the additional primes above $503$ and above $D$.

\begin{proposition}\label{pr:r13finite}
For every $D\ge4$, a nonzero integer parameter passing the
unchanged cubic tests at all heights in all directions at
every prime $p\ge5$ must have at least $665$ distinct prime
divisors in $[5,5003]$, each to exponent at least three. Moreover,
\[
                            |\lambda|>10^{6375}.
\]
\end{proposition}

\begin{proof}
Use Theorem~\ref{th:all503} for $p\le503$ and
Theorem~\ref{th:small-class} for $p\le D$, always with $p\ge5$.
These force $p^3\mid\lambda$. For $D<p\le5003$ put
$a=\lfloor(p-1)/D\rfloor$, $e=\lfloor(2p-1)/D\rfloor$,
$f_i=i!\bmod p$, $g_i=f_i^{-1}$ for $0\le i<p$. Form
\[
 c_j=(-1)^{j-1+\mathbf1_{j>a}}
            f_{Dj\bmod p}\,g_j^D/j\pmod p,\quad 1\le j\le e.
\]
For $j>a$ the additional minus sign comes from Wilson's theorem
after removal of the factor $p$ from $(Dj)!$. In the variable
$z=1/u$ the two tests of Theorem~\ref{th:large-first} become
\begin{align*}
 E(z)&=2\sum_{j=1}^a(c_j/j)z^{j-1}
          -z\left(\sum_{j=1}^a c_jz^{j-1}\right)^2=0,\\
 B(z)&=\sum_{j=1}^a c_j(H_{Dj}-H_j)z^{j-1}
                   +\sum_{j=a+1}^e c_j z^{j-1}=0 .
\end{align*}
Indeed $E=2E_*/u$ and $B=B_*$. When $\gcd(E,B)=1$ over
$\mathbb F_p$, a unit is impossible, so Lemma~\ref{lem:zero-class}
again forces $p^3\mid\lambda$. We omit any extra prime with
nonconstant gcd, even when the common factor has no root in
the prime field.

The program \texttt{cubic\_gcd.cpp} loops over the primes from
$5$ to $5003$ and $4\le D<p$. It computes the square by ordinary
coefficient convolution. For division by a nonzero polynomial
$G$ it subtracts the leading coefficient ratio times
$z^{\deg F-\deg G}G$ from the current dividend $F$, repeating
until the remainder has smaller degree. Interchanging divisor
and remainder gives the Euclidean algorithm. The largest
convolution sum is bounded by $5003^3$, within signed $64$-bit
range. All modular products outside the convolution are reduced
after each multiplication of two residues.

The output \texttt{cubic\_gcd.txt} lists each prime followed by
all $D$ giving a nonconstant gcd. The $668$ primes give
$1\,550\,462$ pairs and $1324$ nonconstant gcds.
The program \texttt{cubic\_gcd.py} checks the prime list and,
for all $1599$ pairs through $p=127$, independently forms the
factorial and harmonic coefficients over the rationals before
reducing and testing each nonzero field element. All $62$ pairs
admitting a root are included in the list.

For each $4\le D\le5003$ multiply all the primes except those
above $503$ listing this $D$. For larger $D$ the full product
is forced. At most three primes are omitted at any $D$. The
smallest product occurs at $D=3580$, omitting $3581,4787,4999$.
Its cube has $6376$ digits beginning with
$214264000929330851413459$, by exact integer comparison.
This proves both assertions.
\end{proof}

\subsection{Removing all the omitted primes by two more heights}

\begin{theorem}\label{th:fiveK13}
For every $d\ge5$, every prime $5\le p\le5003$ and
$(u,v)\in\Zp^2$, the all-height cubic congruences in every
direction hold if and only if $u\in p\Zp$ and $v\in p^3\Zp$.
For $p>D=d-1$, it suffices to test the three base directions
through height three, or through height two when $u=v$.
In particular every nonzero integer passing the unchanged
cubic tests at all primes $p\ge5$ satisfies
\[
 \left(\prod_{5\le p\le5003,\ p\ {\rm prime}}p\right)^3
              \mid\lambda,\qquad |\lambda|>10^{6408}.
\]
\end{theorem}
\begin{proof}
For $p\le D$ apply Theorem~\ref{th:small-class}. For $p>D$,
Lemma~\ref{lem:zero-class} settles the nonunit discs. We now use
the affine tests of Propositions~\ref{prop:aff-second}
and~\ref{prop:aff-third} on every remaining unit disc.

\emph{Step 1. Two enumerations of the first height.}
For every pair with a nonconstant gcd in
Proposition~\ref{pr:r13finite}, \texttt{cubic\_roots.py} tests
the two polynomials at all $z\in\mathbb F_p^\times$ and records
$(p,D,a)$ with $a=z^{-1}$. In a second enumeration,
\texttt{cubic\_roots\_gpu.py} starts with all $1\,550\,462$
pairs, including those with constant gcd. It uses an independent
CUDA kernel. For fixed $p$ each block constructs the coefficients
for one $D$, then tests all $p-1$ nonzero elements. With
$h=\lfloor(p-1)/D\rfloor$, first test $B(z)$ and, whenever
it vanishes, use Horner evaluation to compute
\[
 P=\sum_{j=1}^h c_j z^{j-1},\qquad
 Q=\sum_{j=1}^h(c_j/j)z^{j-1}.
\]
Test $2Q-(zP\bmod p)P=0$ in the field. All products use reduced
inputs, except for a harmonic difference of size below $2p$.
The bound $2p^2+2p<2^{31}$ ensures exact signed arithmetic.
The number of tested field elements is
$\sum_p(p-4)(p-1)=5\,067\,157\,142$.
Both computations give the same $1325$ triples. The full list,
in numeric order, is in \texttt{cubic\_roots.txt}. The second run
checks its length and the SHA-256 digest of that ordering. The
first enumeration alone suffices for the proof.

\emph{Step 2. Second height.}
Compute the vector in \eqref{eq:aff-eval} for $j=1$ at the three
inputs $(t,s)=(0,0),(1,0),(0,1)$ of \eqref{eq:aff-param}.
Call the values $Z,Z+T,Z+S$. The necessary equation is
$Z+tT+sS=0$ over $\mathbb F_p$. In particular a nonzero determinant
of the three columns $Z,T,S$ excludes the entire triple.

Here are the implementation details for \texttt{cubic\_height.py}.
For each required coefficient at $n=p,2p,p^2,2p^2$ and extra
index $m=0$ or $n$, its summand is
\[
 u^{n-k}\frac{(n+m+Dk)!}{(n-k)!(m+k)!\,k!^D}.
\]
This is the formula used after Theorem~\ref{th:all503}. Its
factorial ratio contains $(Dk)!/k!^D$ with integral quotient.
By the digit argument there, a nonzero term modulo $p^6$ must
have $\lfloor D k_i/p\rfloor<6$ for each digit $k_i$ of $k$.
Thus it suffices to cap the two lower digits by
$\min(p-1,\lfloor(6p-1)/D\rfloor)$ and the highest by two,
retaining $k\le n$. The program may enumerate a larger upper
digit range when $n\le 2p$. It computes the exact Legendre
valuation on this superset and drops every term of valuation
at least six. For the unit parts it uses the block recursion
after Theorem~\ref{th:all503}, now modulo $p^6$. Degree five in
the formal variable gives degree at most ten in the block number.
The first eleven values therefore suffice. All modular products
in these steps are computed with arbitrary precision integers.

The complete output in \texttt{cubic\_height.txt} has columns
$p,D,a,Z,T,S,t_0,b,\det(Z,T,S)$, expanding each vector into three
entries. Here $t_0=(V(a)-a)/p\bmod p$ and $b$ is one if and only
if some $s$ solves the affine equation at $t=t_0$.
Of the $1325$ determinants, $1320$ are nonzero. At $(17,4,4)$
the two columns $T,S$ are zero and $Z=(1,10,5)$. In each of the
four remaining cases $D=p-1$, $a=(p-1)/2$, $T=(0,2,0)$,
$S=(1,2,a)$, $Z=(0,z_2,0)$. Thus $s=0$, $t=-z_2/2$ in the field.
The normalized derivative calculation after
Theorem~\ref{th:all503} forces $t=t_0$ if $u=v$. The table gives
all four contradictions, along with the extra digit used below.
\[
 \begin{array}{r|rrrr}
 p&z_2&t&t_0&s\bmod p^2\\\hline
 7&6&4&3&0\\
 71&64&39&35&2911\\
 379&312&223&189&100435\\
 2659&990&2164&1329&2653682
 \end{array}
\]

\emph{Step 3. Third height for changing parameters.}
For the last column take $u=a+pt$. Beginning with $v=V(u)$,
subtract $p^4(\Delta X/p^5\bmod p)$ from $v$. This is the
correction in Theorem~\ref{th:all503} because $H=-1$. Dividing
$v-V(u)$ by $p^3$ gives the listed residue for $s$ modulo $p^2$.
The calculation checks all three differences modulo $p^6$.
For the third-height test use exactly the three samples described
after \eqref{eq:aff-eval}, starting at the representative $s$
in the last column. Denote the new columns by $Z',T',S'$.
For the first three primes the determinants are $4,51,306$,
respectively, as also follows from the earlier table. For $2659$
the same unit-factorial computation modulo $p^9$ gives
\[
 \begin{aligned}
 Z'&=(2374,863,2376),\\
 T'&=(2655,2649,2),\qquad S'=(2658,2657,1330),\\
 \det(Z',T',S')&\equiv851\pmod{2659}.
 \end{aligned}
\]
The determinant excludes any solution of the third-height
equation by Proposition~\ref{prop:aff-third}. The source
\texttt{cubic\_third.py} computes these columns and
\texttt{cubic\_audit.py} checks coverage, the exceptional
linear systems and the prime product. Thus there is no unit
pair left. The cube of the product of the $668$ primes has
$6409$ decimal digits and begins with $1348347598349378826160$.
This proves the stated bound for unchanged integers.
\end{proof}

This settles the local question on the full stated interval of
primes, with no cutoff on dimension or height. Arbitrarily large
integers can be multiples of the resulting product. The argument
does not exclude an isolated solution of
Conjecture~\ref{conj:fixedcubic} beyond that range.

\section{An exclusion at mixed heights for quadratic precision}
\label{sec:mixquad14}

Theorem~\ref{th:global-sieve} uses only the first height.
To go further we can choose different heights even at the same prime,
according to the residue of the integer.  We first describe the
dependence of the calculation on the dimension.

\begin{lemma}\label{le:finiteTeich14}
Let $p\ge5$, $R\ge1$, $b=\vp(D!)\ge R$ and $u\in\Zp^\times$.
The unchanged diagonal tests through height $R$ are equivalent to
\[
                           u^p\equiv u\pmod{p^{R+1}}.
\]
Consequently every nonzero residue $a\bmod p$ has a unique lift
modulo $p^{R+1}$ passing these tests.  Starting at $x_0=a$, that
lift is obtained by $x_j=x_{j-1}^p\bmod p^{j+1}$ for $1\le j\le R$.
\end{lemma}
\begin{proof}
Fix $1\le j\le R$ and set $n=p^j$.  We show that
\[
 A_n(u)-A_{n/p}(u)\equiv u^n-u^{n/p}\pmod{p^{2j}} .
\]
For $k\ge1$ put $s=\vp(k)$.  The first binomial in
\[
 A(n,k)=\binom nk\binom{n+Dk}{Dk}\frac{(Dk)!}{k!^D}
\]
has valuation $j-s$ by $\binom nk=(n/k)\binom{n-1}{k-1}$.
The factorial quotient has valuation at least $b$ by the digit
bound in Proposition~\ref{prop:other-parameters}.  Thus when
$s=0$ the term has valuation at least $j+b\ge2j$.
When $s\ge1$, write $C=A(n,k)$, $C'=A(n/p,k/p)$ and $m=n-k$.
Then
\[
 Cu^m-C'u^{m/p}=(C-C')u^m+C'(u^{m}-u^{m/p}).
\]
Write $C$ as the multinomial coefficient with parts $m$ and
$D+1$ copies of $k$, omitting $m$ when zero. Successively choose
each part from the remaining total, ending before the last part.
In each resulting binomial coefficient both parts and their sum
are divisible by $p^s$. Dividing every part by $p$ gives the
corresponding factor of $C'$. By Lemma~5.1\,\cite{P04} each ratio
is $1$ modulo $p^{3s}$, and so is their product $C/C'$.
Also $\vp(C')\ge j-s+b$.  For $m>0$, the difference of the weights
has valuation at least $s$, since $p^{s-1}\mid m/p$ and
$u^{p-1}\equiv1\bmod p$.  For $m=0$ the difference vanishes.
The two summands therefore have valuations at least $j+2s+b$
and $j+b$, respectively. This proves the displayed congruence
without a size restriction on $D$ relative to $n$.

Writing $h=\vp(u^{p-1}-1)$, the binomial expansion gives
$\vp(u^n-u^{n/p})=j-1+h$, with infinity permitted.  The condition
$j-1+h\ge2j$ for all $j\le R$ amounts to $h\ge R+1$.
Finally, congruent inputs modulo $p^j$ have congruent $p$-th
powers modulo $p^{j+1}$ by the binomial theorem.  The recurrence
therefore gives the unique extension by one digit at each step.
\end{proof}

\begin{theorem}\label{th:mixquad14}
For every $D\ge4$ and every integer $2\le|\lambda|\le10^{33}$,
some prime $5\le p\le 61$ and some height $1\le r\le6$ satisfy
\[
 A_{p^r}(-\lambda)\not\equiv A_{p^{r-1}}(-\lambda)
                                      \pmod{p^{2r}} .
\]
For $|\lambda|=1$ one may take $r=1$ and any prime $D<p<2D$.
Thus $\mathscr S_D\cap[-10^{33},10^{33}]=\{0\}$ for all $D\ge4$.
\end{theorem}
\begin{proof}
The assertion about the two signs is Corollary~\ref{cor:first-sign}.
We give the finite certificate for the other integers.  Put
$u=-\lambda$, $B=10^{33}$ and
\[
 R_p=\begin{cases}
 6 & p=5,7,\\
 5 & p=11,13,\\
 4 & p=17,19,23,\\
 3 & 29\le p\le53,\\
 1 & 59\le p\le157.
 \end{cases}
\]
Only prime indices occur. For $D\ge159$ we have
$\vp(D!)\ge\lfloor D/p\rfloor\ge R_p$ throughout this list.
The unit conditions are independent of $D$ by
Lemma~\ref{le:finiteTeich14}. In the zero class we retain precisely
the necessary condition $u\equiv0\bmod p^2$ of
Lemma~\ref{lem:zero-class}. Thus $4\le D\le159$ suffices.

\emph{Step 1. Local residue lists.}
For every prime we start with the unique first lift
$x\bmod p^2$ from~\eqref{eq:first-lifts} for each $a\bmod p$.
At $p\le53$ we form two lists. The first contains $0\bmod p^2$
and the first lifts of those nonzero $a$ with $H_{p,D}(a)=0$
for which
\[
                   A_{p^2}(x)-A_p(x)\equiv0\pmod{p^4}.
\]
Indeed replacing $x$ by $x+p^2t$ changes the upper term by a
multiple of $p^4$ and the lower by $p^3tH_{p,D}(a)$ modulo $p^4$
by Lemma~\ref{lem:normalized-derivative}. The test on this list
is therefore independent of all unspecified digits. We impose
no later restriction on these singular classes.

The second list treats all other nonzero residues,
with $H=H_{p,D}(a)\ne0$. Suppose $x$ has passed through
height $j-1$, where $2\le j\le R_p$. By
Proposition~\ref{prop:one-test},
\[
               E=\frac{A_{p^j}(x)-A_{p^{j-1}}(x)}{p^{2j-1}}
                 \in\Zp .
\]
For $x'=x+p^jt$, the numerator changes modulo $p^{2j}$
by $0-p^{2j-1}tH^{j-1}$, again by
Lemma~\ref{lem:normalized-derivative}.  Each earlier test at
height $i<j$ is preserved because $i-1+j\ge2i$.
We consequently set $t=EH^{1-j}\bmod p$ and replace $x$ by
$x'\bmod p^{j+1}$. This gives one class modulo $p^{R_p+1}$
per ordinary nonzero residue. At any intermediate height $j$
with $D\ge jp$, Lemma~\ref{le:finiteTeich14} gives the digit directly.

For the computations at $D<jp$, put $q=p^{2j}$ and tabulate
$V(m)=\vp(m!)$ and $F(m)=m!/p^{V(m)}\bmod q$. Starting from
$V(0)=0$ and $F(0)=1$, add $\vp(m)$ to the valuation and
multiply the unit part by $m/p^{\vp(m)}$ at step $m$.
For $n=p^j,p^{j-1}$ put
\[
 e=V(n+Dk)-V(n-k)-(D+1)V(k).
\]
The coefficient vanishes modulo $q$ if $e\ge2j$. Otherwise its
value is
\[
 p^e F(n+Dk) F(n-k)^{-1} F(k)^{-D-1}\pmod q.
\]
This performs all divisions on units. Evaluating in decreasing
degree, with a multiplication by $x^g$ for a gap of $g$ degrees,
gives the two values needed for $E\bmod p$.

For example, take $D=4$, $p=5$.  Then
$H_{5,4}(a)=1-24/a$ in $\mathbb F_5$, where the formula
is evaluated at a nonzero argument. At $a=1$ we get $H=2$.
The first lift is $x=21$ since $A_5(1)-A_1(1)\equiv-5\bmod25$.
Now
\[
 A_{25}(21)\equiv216,\qquad A_5(21)\equiv91\pmod{625}.
\]
Hence $E\equiv(216-91)/125=1\bmod5$ and $t=1/2=3\bmod5$,
giving $x'=21+25\cdot3=96\bmod125$. At $a=4$ we have $H=0$.
The initial lift $19\bmod25$ has
$A_{25}(19)\equiv A_5(19)\equiv589\bmod625$, so the entire
class $19\bmod25$ is retained in the first list.

\emph{Step 2. Exhausting the interval.}
Use primes in increasing order, branching at each prime into
the two lists above. A branch has a common modulus $Q$, initially
$1$. At the next prime, multiply $Q$ by the selected list modulus
$q$. If necessary reduce $q$ to the largest power of $p$ below it
with $Qq\le2^{128}-1$ and reduce each entry modulo that power.
This relaxation only adds candidates. Before each multiplication
$Q\le2B$, so at least $p^2$ is retained since $2B\cdot53^2<2^{128}-1$.
Stop as soon as $Q>2B$. Every branch stops by $p=47$, since
\[
   \prod_{5\le p\le47,\ p\ {\rm prime}}p^2
      =10\,502\,484\,575\,881\,173\,165\,385\,204\,990\,105\,225>2B .
\]

At a terminal branch write $Q=\prod_i q_i$, $Q_i=Q/q_i$.
An entry $w_i$ of list $i$ contributes
\[
             Q_i\big((w_i Q_i^{-1})\bmod q_i\big)
\]
with the inverse taken modulo $q_i$.  The sum modulo $Q$ has
the desired residue at every prime. To enumerate the sums, sort
the lists by decreasing length and successively assign each list
to the group with smaller current product of lengths, breaking
ties arbitrarily. Form both sets of partial sums $X,Y$ modulo
$Q$.  For each $x\in X$ we search sorted $Y$ for the entire
interval $[-B-x,B-x]$ modulo $Q$, splitting it in two if it
wraps around zero. Each hit gives exactly one integer in $[-B,B]$
by $Q>2B$. The code adds two residues $x,y$ by returning
$y-(Q-x)$ when $y\ge Q-x$ and $y+x$ otherwise, so that even
the intermediate addition stays in range.

\emph{Step 3. Screening and totals.}
For each hit with absolute value at least two, compare its residue
with~\eqref{eq:first-lifts} at every subsequent prime in order
until a discrepancy occurs. The file \texttt{mixed\_quadratic.cpp}
implements the procedure. Its output \texttt{mixed\_quadratic.txt}
records each dimension separately.  Summing over the $156$ values
of $D$ gives
\[
 \begin{array}{lr}
 \text{Terminal branches}&83\,928\\
 \text{Partial sums in both groups}&55\,261\,862\\
 \text{Nonzero interval hits}&138\,521\,781\\
 \text{Hits of absolute value one}&168\\
 \text{Other hits removed by subsequent primes}&138\,521\,613\\
 \text{Other hits remaining}&0 .
 \end{array}
\]
The largest prime needed in the final comparisons is $61$.
Every deletion thus certifies failure at one of the stated
primes and heights. The argument includes both signs of every
integer in the interval.
\end{proof}

The height restriction here differs from the first-height statement
in Theorem~\ref{th:global-sieve}. A fixed finite set of primes cannot
decide Conjecture~\ref{conj:fixedquadratic} for integers of unbounded
size. Multiples of the square of its prime product pass at every
height at those primes by Lemma~\ref{lem:zero-class}.

\section{Cubic classification through the prime 16001}
\label{sec:more14}

\begin{theorem}\label{th:through14}
For every $d\ge5$ and prime $5\le p\le16001$, the pair
$(u,v)\in\Zp^2$ satisfies the all-direction cubic congruences
at every height if and only if
\[
                     u\in p\Zp,\qquad v\in p^3\Zp .
\]
For $5003<p\le16001$ and $D=d-1<p$, the three base directions
through height two suffice even for a changing parameter.
Consequently a nonzero integer $\lambda$ satisfying the unchanged
cubic congruences at every prime $p\ge5$ must satisfy
\[
      \left(\prod_{\substack{5\le p\le16001\\p\ {\rm prime}}}
               p\right)^3\mid \lambda,\qquad
      |\lambda|>10^{20708}.
\]
\end{theorem}

\begin{proof}
Theorem~\ref{th:fiveK13} covers the old interval. For larger
primes apply Theorem~\ref{th:small-class} when $p\le D$ and
Lemma~\ref{lem:zero-class} for the nonunit discs when $p>D$.
We give the finite calculation excluding all remaining units.
The number of new primes is $1193$. Testing the pairs
$4\le D<p$ entails $\sum_p(p-4)=12\,427\,595$ pairs,
with sums here restricted to $5003<p\le16001$.

\emph{First height.}
The program \texttt{cubic14.cpp} computes the two polynomials of
Proposition~\ref{pr:r13finite} in increasing coefficient order.
In the square of $P$ the coefficient of $z^{k-1}$ is
$\sum_{i+j=k-1}P_iP_j$. Subtracting this from $2Q_k$ gives the
coefficient of $z^k$ in the second test $2Q-zP^2$ with the
empty sum zero. A product sum has at most $(p-1)/4$ terms
bounded by $p^2$ and fits in a signed 64-bit integer.
Euclidean division leaves $2404$ pairs with nonconstant gcd.
The program \texttt{roots14.py} evaluates both tests over the
whole nonzero prime field for these pairs, yielding $2404$ triples
$(p,D,a)$ with $a=z^{-1}$. Equality of the two counts alone
would not certify this list.

For an independent enumeration \texttt{roots\_gpu14.py} begins
with all pairs and tests
\[
                 \sum_p(p-4)(p-1)=141\,657\,947\,714
\]
nonzero field elements. For $4\le D<64$ split the evaluation
indices into $16$ groups, with initial indices $1+i+256j$
for $0\le i<256$, $0\le j<16$ and stride $4096$. For $D\ge64$
use $j=0$ with stride $256$. These are disjoint exhaustive
enumerations. Each group forms the three coefficient arrays
as in Theorem~\ref{th:fiveK13}, using unsigned 16-bit words
only for reduced entries. The largest array length is
$\lfloor(2p-1)/4\rfloor\le8000$. Arithmetic is performed in
signed 32-bit integers with bound $2p^2+2p<2^{31}$.
The output counter is checked before extracting the list.
The sorted triples agree byte for byte with the first calculation.

\emph{Second height.}
For every triple the program \texttt{height14.py} uses the
factorial formula and the valuation and unit recursion in Step 2
of Theorem~\ref{th:fiveK13}. To clarify the treatment of the largest
indices, write $k=k_0+pk_1+p^2k_2$. At $n=p^2,2p^2$ both lower
digits can be capped by $\min(p-1,\lfloor(6p-1)/D\rfloor)$.
A larger digit forces valuation at least six in $(Dk)!/k!^D$,
so omitting it cannot affect a coefficient modulo $p^6$. At
$n=p,2p$ the first digit alone is capped. When the summation is
long, write $n-k=i+pj$ with $0\le i<p$ and accumulate the two
required powers at $u=a$ and $u=a+p$ as $u^i(u^p)^j$ using
separate tables. This uses no division by the parameter.

Let $Z,Z+T,Z+S$ be the three evaluations of
\eqref{eq:aff-eval} as in Theorem~\ref{th:fiveK13}.
Proposition~\ref{prop:aff-second} requires $Z+tT+sS=0$.
With components indexed from zero the necessary determinant is
\[
  \sum_{i=0}^2 Z_i(T_{i+1}S_{i+2}-T_{i+2}S_{i+1})=0
                       \quad\text{in }\mathbb F_p ,
\]
with subscripts modulo three. All $2404$ determinants are
nonzero. For example at $(8521,19,3481)$ the three columns are
\[
 \begin{pmatrix}
 4253&4635&1045\\
 3524&5745&2984\\
 5825&5502&8488
 \end{pmatrix}.
\]
The determinant is $1737$ modulo $8521$. The file
\texttt{height14.txt} records every column in the format of
Theorem~\ref{th:fiveK13}. The verification in \texttt{audit14.py}
checks the prime and root lists, the determinant of every entry,
and the prime product.

Finally, the unchanged parameter must be in $p^3\Zp$ at every
prime in the combined interval. The $1861$ distinct primes
therefore contribute their cubed product by coprimality. This
integer has $20709$ decimal digits and begins with
$825848067728133317679848$, proving the bound.
\end{proof}

The bound concerns all dimensions simultaneously. The finite
list of forced divisors still allows arbitrarily large multiples.
It leaves Conjecture~\ref{conj:fixedcubic} open for unbounded
integers.

\section{Bounds without a height cutoff on the integer parameter}
\label{sec:sieve16}

\subsection{Quadratic precision and a varying set of prime divisors}

Let $D\ge4$ be fixed. For a finite set $\mathcal P$ of primes at
least five, put
\[
 \omega_{\mathcal P}(\lambda)=
       \#\{p\in\mathcal P:p\mid\lambda\}.
\]
We count nonzero signed integers $\lambda$ with
$-\lambda\in\mathscr S_D$. Their prime divisors may vary freely
from one integer to the next.

At $p>D$ consider the nonzero roots $a$ of $H_{p,D}$.
Compute $\delta,\eta$ as in \eqref{eq:sing-two-digits}.
Let $e_p$ count those roots with $\delta\ne0$ and $b_p$ those
with $\delta=\eta=0$. At $p\le D$ put $e_p=b_p=0$.
Only primes with $b_p=0$ will enter the following bound.

\begin{proposition}\label{prop:support16}
Let $c_1\le\cdots\le c_k$ be the increasing list, with repetitions,
of $p-1-e_p$ for $p\in\mathcal P$ with $b_p=0$. For $0\le s<k$,
\[
 \#\{\lambda\ne0:-\lambda\in\mathscr S_D,\
           \omega_{\mathcal P}(\lambda)\le s\}
 \ \le\ \min_{s<j\le k}
          \left\lfloor\frac{\sum_{i=1}^j c_i}{j-s}\right\rfloor .
\]
If $\mathcal P$ consists of the primes from $5$ through $1009$,
then $k\ge158$ for every $D\ge5$. The following bounds hold
uniformly over these $D$.
\[
 \begin{array}{c|rrrrrrrrr}
 s&0&1&2&3&5&10&25&50&100\\ \hline
 \text{upper bound}&4&12&19&26&41&85&248&561&1289
 \end{array}
\]
In addition the bounds for $s=150,157$ are $9345,74764$,
respectively. For $D=4$ the prime $7$ gives at most five
candidates prime to $7$.
\end{proposition}

\begin{proof}
Take any finite set of $N$ candidates. At a prime $p$ with
$b_p=0$, a nonzero ordinary residue contains at most one by
Theorem~\ref{th:transition}. Among the nonordinary residues,
Theorem~\ref{th:singclass} excludes $e_p$ entirely and gives at
most one pair on each remaining disc. In particular it gives at
most one unchanged parameter there, whether or not that pair
has equal components. Thus at most $p-1-e_p$ candidates are
units at $p$. Choose the $j$ primes giving the first $j$ entries
of the list. Count incidences $(\lambda,p)$ with $p\nmid\lambda$.
Each candidate supplies at least $j-s$, so that
\[
             N(j-s)\le \sum_{i=1}^j c_i .
\]
The inequality holds for every finite subset, proving the
cardinality bound even without an a priori finiteness assumption.

Here are the details for reproducing the table. For
$4\le D<p$ use the coefficients $c_j$ of
Proposition~\ref{pr:r13finite}, temporarily unrelated to the
ordered list above. Set $m=\lfloor(p-1)/D\rfloor$, $z=a^{-1}$,
and write $B(z)=\sum_j B_jz^{j-1}$ as in that proposition.
Then
\[
  F(z)=1-\sum_{j=1}^m j c_j z^j,\qquad
  H_{p,D}(a)=a^{p-1}F(1/a).
\]
At a root, differentiation gives
$H'_{p,D}(a)=-a^{p-3}F'(1/a)$, so only the vanishing of
$F'(z)$ matters. In contrast, for $\widehat B$ one must first
use the exponents $p-j$ of Section~\ref{sec:cubic-graph}, giving
\[
 \widehat B'(a)=\sum_j(p-j)B_j z^j.
\]
The computation in the proof of \eqref{eq:multicollision12} gives
$\eta=-DaH'_{p,D}(a)\widehat B'(a)$. Finally
\[
 \delta=H'_{p,D}(a)
 \left(a\sum_{j=1}^m\frac{c_j}{j}z^{j-1}
   -\frac12\left(\sum_{j=1}^m c_jz^{j-1}\right)^2
   -Da B(z)\right).
\]
The program \texttt{III\_support.cpp} evaluates these tests at
all nonzero residues, writing $p,D$, the number of roots, $e_p$
and $b_p$. The $76\,463$ rows contain $78\,399$ roots,
$75\,887$ height-two exclusions and $2365$ roots with both
digits zero. The remaining $147$ roots allow at most one pair each.
The program \texttt{III\_counts.py} verifies the range and the
row inequalities, inserts the primes $p\le D$, orders the lists
and computes the minimum separately for each $D$, before taking
the maximum over $5\le D\le1009$. All $D\ge1009$ have identical
lists. The shortest list occurs at $D=6$. At $D=4$ the sole usable
prime in this range is $7$, with one excluded nonzero residue.
\end{proof}

There is also an asymptotic consequence free of any tabulation.
Write $q_i$ for the $i$th prime at least five.
If $s\ge1$ and $D\ge q_{2s}$, use $\mathcal P=\{q_1,\ldots,q_{2s}\}$.
All these primes have $e_p=b_p=0$. Taking $j=2s$ shows that even
when the prime divisors can vary, the number of nonzero candidates
with at most $s$ prime divisors at least five is at most
\[
 \frac1s\sum_{i=1}^{2s}(q_i-1)=(2+o(1))s\log s .
\]
The last equality follows by summing $q_i\sim i\log i$.
This counts parameters for a fixed dimension. It does not
exclude a single nonzero parameter.

\subsection{Cubic precision through the prime range ending at 30000}

\begin{theorem}\label{th:cubic16}
For every prime $5\le p\le30000$ and every $d=D+1\ge5$, the
all-direction cubic congruences at all heights hold for
$(u,v)\in\Zp^2$ exactly when $u\in p\Zp$ and $v\in p^3\Zp$.
For $16001<p\le30000$ and $D<p$ the three base directions
at heights one and two suffice. Every nonzero integer parameter
passing the unchanged cubic congruences globally satisfies
\[
 \left(\prod_{\substack{5\le p\le30000\\p\ {\rm prime}}}p\right)^3
 \mid\lambda,\qquad |\lambda|>10^{38758}.
\]
\end{theorem}

\begin{proof}
Theorem~\ref{th:through14} treats $p\le16001$. For the new
interval apply Theorem~\ref{th:small-class} for $p\le D$.
When $p>D$, a nonunit $u$ forces $p^3\mid v$ already at the
first diagonal test, by comparing with the admissible pair
$(u,0)$ of Lemma~\ref{lem:zero-class} and using $A_1(v)=d!+v$.
The same lemma gives sufficiency. It remains to rule out all units.

\emph{Step 1. Two calculations at height one.}
The new interval contains $1382$ primes, with
$\sum_p(p-4)=31\,684\,830$ pairs $(p,D)$.
For each pair the tests in Theorem~\ref{th:large-first} become
$E(z)=B(z)=0$ with $z=1/u$ as in
Proposition~\ref{pr:r13finite}. The program
\texttt{III\_sieve.cpp} forms both polynomials, using coefficient
convolution for the shifted square. Each sum has fewer than
$7500$ terms of size below $30000^2$, well within signed
$64$-bit range. Euclidean reduction uses $q=\lfloor 2^{32}/p\rfloor$.
For a nonnegative intermediate value $x<p^2$, one has
\[
 0\le x/p-xq/2^{32}<x/2^{32}<1.
\]
The tentative quotient is therefore exact or one too small.
A single conditional subtraction of $p$ suffices. For a
nonconstant gcd $G$ of degree $r$, evaluation of its coefficients
in increasing order by Horner's rule at $u$ gives $u^r G(1/u)$.
Scanning $1\le u<p$ yields all unit roots.

Independently, the two CUDA programs evaluate $B$ at every
nonzero $z$ and then $E$ at each zero of $B$. The disjoint
index sets are the same as in Theorem~\ref{th:through14}.
There are at most $14999$ entries in each of the three
shared arrays, and $2p^2+2p<2^{31}$. Each prime's counter
is checked before extraction. The two runs give
\[
 \begin{array}{c|r|r}
 \text{prime interval}&\text{field elements}&\text{triples}\\ \hline
 (16001,20000]&129\,903\,607\,354&772\\
 (20000,30000]&618\,896\,153\,030&1969\\ \hline
 \text{total}&748\,799\,760\,384&2741
 \end{array}
\]
The sorted lists of $(p,D,a)$, where $a=z^{-1}$, have identical
SHA-256 digests across the two methods on each subinterval.
The count of nonconstant gcds is also $2741$.

\emph{Step 2. Summing the second-height factorial coefficients.}
The program \texttt{III\_height.py} uses the unit recursion and
digit caps of Theorem~\ref{th:through14}. We detail an additional
summation procedure for $50D<p$. At $n=p^2$ or $2p^2$, the
terms to be summed have the form
\[
 u^{n-k}\frac{(n+l+Dk)!}{(n-k)!(l+k)!\,k!^D},
 \qquad 0\le k\le n,\quad l=0\ \text{or}\ n.
\]
The terms with $p\mid k$ are evaluated directly. Otherwise write
$k=pj+i$, $1\le i<p$, $g=\lfloor Di/p\rfloor$, $r=Di-pg$.
At fixed $g$ the quotients on division of the four factorial
arguments by $p$ are
\[
 A=(n+l)/p+Dj+g,\qquad B=n/p-j-1,\qquad C=l/p+j,\qquad j.
\]
Their remainders are $r,p-i,i,i$. With $V(t)=\vp(t!)$ the
valuation of the factorial quotient is therefore
\[
 h=1+g+V(A)-V(B)-V(C)-D V(j).
\]
Indeed $A=B+C+Dj+1+g$, and the residues of $B,C$ modulo $p$
sum to $p-1$. The extra $1+g$ forces a carry, giving $h\ge2+g$.
Terms with $h\ge6$ vanish. It suffices to include $g=0,1,2,3$.

To separate the remaining digits let $U(t)=t!/p^{V(t)}$,
$W(t)=U(pt)$ and $R_b(t)=\prod_{\nu=1}^b(1+pt/\nu)$.
Removing the last $b$ factors gives
$U(pt+b)=W(t)b!R_b(t)$ for $0\le b<p$.
The high part of the quotient is $W(A)/(W(B)W(C)W(j)^D)$,
independent of $i$ within the block. After splitting
$u^{n-k}=u^{n-p(j+1)}u^{p-i}$, the remaining sum is
\[
 L_g(j)=\sum_{\substack{1\le i<p\\\lfloor Di/p\rfloor=g}}
 \frac{u^{p-i}\,r!\,R_r(A)}
 {(p-i)!\,R_{p-i}(B)\,i!\,R_i(C)\,(i!\,R_i(j))^D}.
\]
Every denominator is a unit. Each nonconstant linear factor in
these products and its inverse has coefficient of degree $t$
divisible by $p^t$, by geometric expansion of the inverse.
The same property holds for their product. Since $h\ge2$,
only $L_g(j)\bmod p^4$ is needed. It is a polynomial of degree
at most three at this precision. Its four values at $0,1,2,3$
suffice, via
\[
 L_g(j)\equiv\sum_{t=0}^3\binom jt\Delta^t L_g(0)\pmod{p^4},
 \qquad \Delta L(j)=L(j+1)-L(j).
\]
Thus for each $j$ one multiplies this value by
$p^h u^{n-p(j+1)}W(A)/(W(B)W(C)W(j)^D)$ modulo $p^6$.
This evaluation uses no floating-point arithmetic.

\emph{Step 3. Excluding both parameters.}
Compute \eqref{eq:aff-eval} at $(t,s)=(0,0),(1,0),(0,1)$,
denoting the values by $Z,Z+T,Z+S$. A solution requires
$Z+tT+sS=0$ by Proposition~\ref{prop:aff-second}. In particular
the determinant of $(Z,T,S)$ must vanish. For example at
$(p,D,a)=(27197,15,915)$ the matrix is
\[
 \begin{pmatrix}
 12252&1079&11720\\
 2885&21736&22820\\
 23837&4026&12217
 \end{pmatrix},
 \qquad \det\equiv4459\pmod{27197}.
\]
The file \texttt{III\_height.txt} gives all columns in the
format of Theorem~\ref{th:fiveK13}. The program
\texttt{III\_audit.py} checks the list of primes, the equality
of the root and determinant index sets and the nonvanishing of
all $2741$ determinants. No unit remains.

Finally, when $u=v=-\lambda$, each of the $3243$ primes in
the combined range forces its cube to divide $\lambda$.
The audit multiplies these cubes as integers and compares the
product with $10^{38758}$ and $10^{38759}$. It lies strictly
between them. This proves the asserted lower bound.
\end{proof}

Neither the support count nor the prime product gives an
unconditional exclusion at unbounded size. In particular all
multiples of the displayed product pass every cubic test at the
listed primes. Conjectures~\ref{conj:fixedquadratic}
and~\ref{conj:fixedcubic} remain open.

\section{Sharper bounds from the order of contact on a rational chart}
\label{sec:chart17}

We treat Conjectures~\ref{conj:fixedcubic}
and~\ref{conj:fixedquadratic} in this order. The new estimates
continue to hold when an entire set of primes is omitted. They
combine the multiplicity lemma of Nesterenko with the monodromy and
the local transition results proved above. The quadratic argument
also uses the two digits in \eqref{eq:sing-two-digits} to distinguish
two kinds of collisions.

For a set of primes $\mathcal P\subseteq[5,\infty)$ suppose that,
for a fixed $\rho>0$ and all $X\ge X_0$,
\begin{equation}\label{eq:weight17}
             \sum_{X<p\le2X,\ p\in\mathcal P}\log p\ge\rho X .
\end{equation}
Write $\mathscr T_D(\mathcal P)$ and $\mathscr S_D(\mathcal P)$
for the integers satisfying the respective cubic and quadratic
tests at every height for these primes. We take $u=-\lambda$
as before. The constants below may depend on $D,\rho,X_0$.

\begin{theorem}\label{th:charts17}
Let $I$ be any real interval of length $H\ge3$, and set
$L=\log H$, $L_2=\log(2L)$. For $D\ge5$ write
$k=D-2$ for odd $D$ and $k=D-3$ for even $D$. Then
\begin{align*}
 \#(\mathscr T_D(\mathcal P)\cap I)
  &\ll L^{a_k}L_2,\\
 \#(\mathscr S_D(\mathcal P)\cap I)
  &\ll L^{\min\{k,(2k+5)/3\}}L_2.
\end{align*}
Here $a_3=33/13$ and $a_k=(2k+5)(2k+9)/(4(2k+7))$ for $k\ge5$.
For $D=4$ the respective bounds are
$O(L^{14/9}L_2^{2/9})$ and $O(L^2)$.
\end{theorem}

For instance, at $D=5,6$ the two powers of $L$ are $33/13$
and $3$, respectively. In the cubic case we may always take the
smaller of the cubic bound and the quadratic bound, since the former
set is contained in the latter. All estimates are uniform in the
location of $I$.

\subsection{Orders at the origin}

We recall the precise input from Nesterenko, in the form of
\cite[Theorem~2.2]{Zorin17}. Suppose $s$ analytic germs
$\xi_i(t)$ at zero satisfy $\xi_i'=A_i(t,\xi)/A_0(t,\xi)$
with polynomial numerators and common denominator.
Write $\mathcal D=A_0\partial_t+\sum A_i\partial_{\xi_i}$ on
the polynomial ring in $t$ and $s$ independent variables over
$\mathbb C$. Assume every nonzero proper $\mathcal D$-stable
prime ideal contains a polynomial whose order on the germs is at
most a fixed constant. Then every nonzero polynomial $P$ satisfies
\begin{equation}\label{eq:contact17}
 \operatorname{ord}_0 P(t,\xi(t))
       \ll (\deg_t P+1)(\deg_{\xi}P+1)^s .
\end{equation}
The implicit constant belongs to the fixed system and germs.
We verify this hypothesis explicitly, since a bound from linear
differential equations applied separately at each degree would
have a different dependence on that degree.

Use the jets $y,w$, the functions $h,v,b$, and $J_0$ of
Lemma~\ref{lem:multiorbit12}. Set $c=Db-v$. Thus
\[
       \theta h=y_0-1,\qquad
       \theta v=h,\qquad \theta c=w_0-h .
\]
The last identity uses the first row of $B$ in the change of
jets. In particular dropping $v,b$ and keeping $c$ instead
still gives a closed affine linear system. For $D\ge5$ use
the following coordinate spaces.
\[
\begin{array}{lll}
 \toprule
 \text{Coordinates before choosing a chart}&\text{Space}&s\\ \midrule
 y,w,h,v,b &\mathcal V\times\mathbb A^3&2k+4\\
 y,w,h,c &\mathcal V\times\mathbb A^2&2k+3\\
 {[y]} &\text{isotropic lines}& k\\
 {[y\wedge w]}&\text{totally isotropic planes}&2k-3\\ \bottomrule
\end{array}
\]
For the alternating form all lines are isotropic. Here and below
a projective vector is represented by homogeneous coordinates.

\emph{Step 1. Choosing independent variables.}
On the line chart divide by $y_0$. For a symmetric form solve
the isotropy equation for the last coordinate, whose coefficient
is then $2$. For a plane use the minor
$\Delta=y_0w_1-y_1w_0$ and normalize the first two rows of
the two-column matrix to $I_2$ by right multiplication. The
remaining entries are signed minors divided by $\Delta$.
In the pairing, the first two rows pair with the last two
in reverse order and with signs $1,-1$. Denote by $U$ the
last two rows in that reversed, signed order. The matrix of
pairings of the two columns is
\[
                  U+\epsilon U^{\rm t}+K ,
\]
where $\epsilon=1$ in the symmetric case and $-1$ in the
alternating case and $K$ uses only the middle rows. In the
symmetric case solve for both diagonal entries and one
off-diagonal entry. In the alternating case solve for one
off-diagonal entry. This gives $2(r-2)-3$ or $2(r-2)-1$
free entries, respectively, with $r=D-1$. For the two affine
pair spaces keep also the four entries of the original top block.
Equivalently one can keep the original middle rows, since
normalizing them is invertible over the top block. Keep the
free entries of the normalized bottom block, or clear their
common denominator $\Delta$. These are rational charts with
polynomial inverses after inverting $\Delta$. At zero $y=e_0$
and $w=e_1$, so all the selected coordinates are analytic there.

The differential system on each chart is rational by the
quotient rule. On the plane, the inhomogeneous term $-y$
in the equation for $w$ contributes $-y\wedge y=0$ to the
derivative of the exterior product. Thus its homogeneous
coordinates satisfy a linear system. The line coordinates
before division do also.

\emph{Step 2. The stable ideals.}
Each chart has a nonzero polynomial $Q$ whose nonvanishing
guarantees that the chart and differential system are regular
and $z$ is an ordinary point of the original linear system.
We include $z(1-z)$ and all chart denominators in $Q$. Choose
the common denominator of the chart equations with its factors
also included in $Q$. The value of $Q$ on the germs has finite
order, since the chart denominators are nonzero at the origin.
We claim every nonzero proper stable prime contains $Q$.

Otherwise its zero set has a complex point with $Q\ne0$.
Through that point solve the chart equations analytically.
For polynomial generators $P_j$ of the ideal write
$\mathcal D P_j=\sum_i a_{ji}P_i$. Along the solution the
$P_j$ satisfy a homogeneous linear differential system with
coefficients $a_{ji}/A_0$, so they vanish identically by
uniqueness. Undo the chart and continue along paths by means
of the original linear equations. The identities persist
meromorphically, since chart denominators can be cleared
before continuation.

At an ordinary base point the monodromy orbit of this initial
point is Zariski dense in the chart. Here are the details for
arbitrary initial data. For the projective spaces the connected
group of Proposition~\ref{prop:qdyadic} acts transitively by
extension of isotropic bases. For the pair, write its untransformed
jets as those of solutions $F,G$ with $\ell Y(F)$ subtracted
from the second jet. The vectors are independent since
$\Delta\ne0$. The subgroup of the algebraic monodromy closure fixing $\ell$ projects onto a group
containing the connected classical group by the commutator
argument of Lemma~\ref{lem:multiorbit12}. Thus it moves the pair
through every independent isotropic pair. For the scalar values,
choose lifts under $\theta^2$ with
\[
 K_F=\ell^2/2+v,\quad \theta K_F=\ell+h,\quad
 \theta K_G=\ell^2/2+\ell h+c .
\]
Indeed the derivative of the last expression under $\theta$
is $\ell+\ell(y_0-1)+h+w_0-h=G$. The constants of integration
realize arbitrary initial scalar values, with $v$ disposable in
the second chart. The full translation subgroup proved in that
lemma moves $h,v,Db$ independently, hence also $h,c$.
This establishes the claimed density. Passing to the chart only
requires retaining the open set where the denominators are
nonzero.

Consequently the continued identities vanish on the full chart
at the base point. The same argument applies at every nearby
ordinary point along the initial solution. A polynomial vanishing
on those fibres is identically zero, contrary to the nonzero
ideal. This proves the claim and supplies the uniform order
bound $\operatorname{ord}_0 Q$ for the hypothesis of
\eqref{eq:contact17}.

\emph{Step 3. The exceptional rank three.}
For $D=4$ use the full pair and $h,v,b$. The leading jets at
zero give, with the form $M(z)$ of Section~\ref{sec:multidim12},
\[
 Y^{\rm t}MY=Y^{\rm t}MZ=0,\qquad Z^{\rm t}MZ=-1.
\]
Indeed for the two solution jets before subtracting $\ell Y$
the three pairings are constant, with these values at the limit
at zero. Dividing by $1-z$ and using the change $B$ gives
\[
 y_2=\frac{y_1^2}{2y_0},\quad
 w_2=\frac{y_1w_1-y_2w_0}{y_0},\quad
 \left(w_1-\frac{y_1w_0}{y_0}\right)^2=\frac1{1-z}.
\]
Set $z=1-(1-t)^2$. The unsquared expression is $1/(1-t)$
by its value at zero. A chart on this branch has the six free
coordinates $y_0,y_1,w_0,h,v,b$.

To check Step 2 on this cover, the monodromy subgroup lifting
to loops in the cover has index at most two. Its closure contains
the identity component of the original closure, since the latter
is a union of finitely many translates of the subgroup closure.
In particular it retains all translations and projects onto
a group containing $\mathrm{SO}_3$ with logarithm fixed, by
taking commutators. The translation argument of
Lemma~\ref{lem:multiorbit12} uses only irreducibility, the
central element $-I$ in the full group before passage to the
cover, and the single block of length $r+2$ there, all valid
for $r=3$ as in Corollary~\ref{cor:multifour12}.
For a fixed first vector, the second lies in its orthogonal
plane. In that plane the radical is the first line and the
quotient has dimension one. The chosen square root selects
one of the two possible classes in the quotient. More explicitly,
for a given first vector the displayed formulas give one
affine line of second vectors on this branch. The stabilizer
of the first vector in $\mathrm{SO}_3$ adds every multiple of
it to a second vector of nonzero norm. In a basis $e,w,f$
with $(e,f)=1$, $e,f$ isotropic, $w$ orthogonal to both and
$(w,w)=q\ne0$, the map is
\[
 e\mapsto e,\quad w\mapsto w+a e,\quad
 f\mapsto f-(a/q)w-(a^2/(2q))e .
\]
The pairings and determinant are unchanged. The connected
group moves the first vector through the punctured cone,
and the square-root identity persists on the cover. This proves
density on the selected chart. The proof of Step 2 now applies
with $t$ in place of $z$, also excluding the branch points.
Finally $\operatorname{ord}_0 z(t)=1$ and a polynomial of
$z$-degree $A$ has $t$-degree at most $2A$ after substitution.
These changes cost only a constant in \eqref{eq:contact17}.

\emph{Step 4. A quotient suited to the quadratic digits.}
There is a useful further reduction in the second affine case.
Write
\[
       U=w-hy,\qquad W=c-h^2/2,
\]
and let $\mathcal A$ denote the matrix for $\theta y=\mathcal A y$,
so $\theta w=\mathcal A w-y$. Substitution gives
\begin{align*}
 \theta U&=\mathcal A w-y-(y_0-1)y-h\mathcal A y
             =\mathcal A U-y_0y,\\
 \theta W&=w_0-h-h(y_0-1)=U_0 .
\end{align*}
The pair $y,U$ satisfies the same isotropy equations as $y,w$.
Give $y$ weight one and $U,W$ weight two. The equations preserve
weight, so normalization to
\[
                y/y_0,\quad U/y_0^2,\quad W/y_0^2
\]
gives a closed rational system. It has $s=2k+1$ free variables.
Indeed the affine pair has dimension $2k+1$, adjoining $W$ adds
one, and setting the first normalized coordinate to one removes
one. Use the top minor chart of Step 1, now with the first
entry fixed. The normalized initial minor is still one.

Step 2 applies also to this chart. Any initial point lifts by
taking $y_0=1$, $h=0$, $w=U$ and $c=W$. The original orbit
is dense and its projection is dense, since the formulas just
given show that the rational projection is dominant. The projected
equations ensure that the continuations of a lift solve the chart
equations wherever the denominators are nonzero. This proves
\eqref{eq:contact17} in these $2k+1$ variables. Weight preservation
is essential here. Although $\theta U$ has a quadratic term,
its iteration on a polynomial of fixed weight never increases
that weight.

\subsection{From a chart to a count in the prime field}

We give the details common to the applications. Take a chart of
dimension $s$ above, and fix a positive integer $\nu$ measuring
the dimension lost on the locus to be counted. Put
\[
      A=C^{\nu+1},\qquad n=\binom{C+s}{s},\qquad M=(A+1)n.
\]
Take all monomials of degree at most $C$ in the free coordinates
and multiply them by a common denominator to obtain $n$ polynomial
functions $P_j$ of the original coordinates. More precisely, express
each free coordinate as a polynomial fraction with denominator
dividing a fixed product $Q_1$ of powers of the chart pivots.
Use $Q_1^C$ as common denominator. It has value one at zero.
For the line or plane use the first coordinate or first minor
respectively and obtain homogeneous polynomials of the same degree
in the line or exterior coordinates. For Step 4 use the product
of powers of $y_0$ and the first minor of $y,U$. Every free
coordinate is invariant under weighted scaling, so its numerator
can be chosen of the same weight as its denominator. All the
resulting $P_j$ have the same weight $O_D(C)$. In the affine
cases the ordinary degrees are $O_D(C)$. In rank three use the
six listed coordinates directly, in the original variable $z$.

\emph{Step 1. Reduction modulo primes.}
By \eqref{eq:contact17} the columns $z^i P_j$, $0\le i\le A$,
on the characteristic-zero germs are independent through degree
\[
                 J=\lceil K_D(A+1)(C+1)^s\rceil
\]
for a sufficiently large fixed $K_D$. In fact, divide a putative
combination by $Q_1^C$ to apply that estimate. In rank three,
substitution of $z=2t-t^2$ is injective on the coefficient
polynomials and preserves order.

Clear the row of degree $m\le J$ by
$a_D^{m+C}((Dm)!)^2$ with a sufficiently divisible fixed
integer $a_D$. This is the row calculation in Step 2 of the
proof of Theorem~\ref{th:multicount12}. In more detail the
new fractions are cleared before expanding, so each entry uses
products of $O_D(C)$ factors from the original jets and scalar
functions. Their fixed rational changes have denominators
dividing a power of $1-z$ up to constants. At each positive
index $i$, the two factorial factors $(Di)!$ clear the
harmonic denominators and the divisions by $i$ or $i^2$.
The powers of $D$ are cleared by the exponential factor.
Products at indices summing to at most $m$ use
$\prod_i (Di)!\mid (Dm)!$, with each index counted according
to its multiplicity. Each unscaled factor has coefficients of
at most exponential growth, and the number of terms at index
$m$ is bounded by $\exp(O_D(C\log(2J)+J))$ including
the fixed polynomial changes. Thus any nonzero full minor
$\Delta_1$ of the cleared matrix has
\[
               \log|\Delta_1|\ll_D MJ\log(2J).
\]
Expansion of the determinant uses at most $M!$ terms and
$M\ll_D J$. By the column-subtraction argument of
\eqref{eq:rankbad}, the primes at which the rank falls below
$M/2$ have total logarithmic weight $O_D(J\log(2J))$.

Given $\varepsilon>0$, choose
\[
           C=\left\lfloor c_0
              (X/\log X)^{1/(s+\nu+1)}\right\rfloor
\]
with $c_0$ small in terms of the system and $\varepsilon$.
Then $DJ<X$ for large $X$ and the exceptional weight is at
most $\varepsilon X$. In $(X,2X]$ all row factors are units
and the initial coefficients through degree $J$ equal those
of the reduced functions. At each remaining prime choose
at least $M/2$ of the columns independent modulo $z^p$.

\emph{Step 2. Imposing multiplicity.}
Form a linear combination of the chosen columns times $t^q$
for $0\le q\le C$, where here $t$ is a formal variable to be
set to $z^p$. The resulting function after that substitution
is nonzero for any nonzero choice of coefficients. Divide by
$z^{pq}$ for the least occurring $q$ and reduce modulo $z^p$
to see this. After clearing a fixed power $O_D(C)$ of $1-z$
its degree is $O_D(A+pC)$, since all the truncated coordinates
before the fixed rational changes have degree $O_D(p)$.

Take Euler derivatives of orders $0\le j<T$ treating $t$ as
constant. The fixed equations give after clearing $(1-z)^{m_0j}$
degree at most $A+O_D(j)$ in $z$ for the formal coefficients,
for a fixed $m_0$. This follows inductively by the product rule,
which only differentiates one factor at a time. Affine degrees,
homogeneous degrees or weights stay within the respective bounds
above. At prime-field points put $t=z$ and impose vanishing
on the desired locus. Suppose, as verified below, that restriction
of the coordinate polynomials there needs
$O_D(C^{s-\nu})$ basis terms. Then the total number of linear
conditions is
\[
              O_D\big(T(A+C+T+1) C^{s-\nu}\big).
\]
With $T=\lfloor c_1 C^{\nu+1}\rfloor$ for sufficiently small
$c_1>0$, this is less than $(C+1)M/2$.
At every point in question except $0,1$ the resulting nonzero
polynomial has multiplicity at least $T$. Indeed $T<p$, and
the $j$th Euler derivative has highest term $z^j(d/dz)^j$,
so ordinary derivatives through order $T-1$ vanish as well.
Hence the number of points is
\begin{equation}\label{eq:chartlocal17}
       O_D\big(1+(A+pC)/T\big)
       \ll_{D,\varepsilon} X(\log X/X)^{\nu/(s+\nu+1)} .
\end{equation}

For clarity, the restriction counts below use the following
elementary conventions. On a fixed affine variety of dimension
$m$ the degree-$O(C)$ filtration has size $O(C^m)$ by the Hilbert
polynomial. On its cone with positive weights, a single weight
$O(C)$ uses $O(C^{m-1})$ terms for $m\ge1$. To see the latter,
work on each irreducible component and multiply by each of the
first $C$ powers of one coordinate nonzero there. Multiplication
is injective in the component ring and the resulting weights
are distinct, so $C$ times the dimension is $O(C^m)$.
Components are stable under the connected scaling group.
An isolated origin costs at most one term. The fixed
characteristic-zero upper bounds pass to reductions at all
sufficiently large primes by the monic Gr\"obner basis and
cleared-power argument in Step 1 of the proof of
Theorem~\ref{th:multicount12}. For weighted cones the defining
ideals and their radicals are homogeneous in the weights, so
the reductions can be performed in a single weight.

\subsection{Cubic precision}

Use the sets $\mathscr U_p,\mathscr R_p$ of
Section~\ref{sec:multidim12}. For $D\ge5$ the two scalar conditions
of Lemma~\ref{lem:multiorbit12} apply to $\mathscr U_p$.
For $\mathscr R_p$ there are additionally $y_0=y_1=0$
or $y_0=w_0=0$. The first-test and repeated-class loci have codimensions at least two and
four respectively by that lemma, so \eqref{eq:chartlocal17}
with $s=2k+4$ gives
\[
  \#\mathscr U_p\ll X(\log X/X)^{2/(2k+7)},\qquad
  \#\mathscr R_p\ll X(\log X/X)^{4/(2k+9)} .
\]
Here and below finitely many applications are made simultaneously
by taking the sum of their exceptional weights less than
$\rho X/2$.

For $D=4$ we need the full two scalar conditions only where
$y_0\ne0$. We detail a reduction issue specific to this rank.
For the truncated jets, the first two pairings for $M$ still
vanish. Indeed their Euler derivatives vanish successively by
\eqref{eq:multisystem12}, their constant terms vanish, and their
degrees are at most $2\lfloor(p-1)/4\rfloor+1$ and
$\lfloor(p-1)/4\rfloor+(p-1)/2+1$, both below $p$.
For $Z^{\rm t}MZ$ the derivative is then zero but its degree
can reach $p$. Thus for some $\gamma_p\in\mathbb F_p$,
\[
  Z^{\rm t}MZ=-1+\gamma_p z^p,\qquad
  \left(w_1-y_1w_0/y_0\right)^2
              =\frac{1-\gamma_p z}{1-z}
                 \quad(z\in\mathbb F_p,\ z\ne1,\ y_0\ne0).
\]
Only the last equality uses prime-field evaluation.
Use the formulas of Step 3 for $y_2,w_2$, put $b=0$,
$v=-h^2/2$, and write $w_1=y_1w_0/y_0+\tau$.
Reduce powers of $\tau$ using this last square. After clearing
$y_0^{O(C)}(1-z)^{O(C)}$, every restriction is a polynomial of
degree $O(C)$ in $y_0,y_1,w_0,h$, times $1$ or $\tau$,
with an additional $O(C)$ in the coefficient degree in $z$.
This costs $O(C^4)$ terms, as needed for $s=6,\nu=2$.
These reductions are performed after differentiation.

By the average in Corollary~\ref{cor:rankfour}, the number
of singular classes is $O_\varepsilon(\sqrt X)$ except at primes
of weight at most $\varepsilon X$. Indeed sum $s_p\log p$
and divide by a sufficiently large multiple of $\sqrt X$.
These classes cover all the omitted $y_0=0$ points and all of
$\mathscr R_p$ by quadratic uniqueness. We obtain simultaneously
\[
      \#\mathscr U_p\ll X(\log X/X)^{2/9},\qquad
      \#\mathscr R_p\ll \sqrt X .
\]

\subsection{Quadratic precision}

Suppose $D\ge5$. Let $\mathscr R_p^{(2)}$ consist of the nonzero
residues containing two distinct unchanged parameters passing all
quadratic tests. For $p>D$, Theorems~\ref{th:transition} and
\ref{th:singclass} force $H=0$ and $\delta=\eta=0$.
By \eqref{eq:sing-two-digits} and the calculation following
\eqref{eq:multicollision12}, each such point satisfies one of
\begin{equation}\label{eq:cases17}
      y_0=y_1=0,\qquad\text{or}\qquad
      y_0=w_0=0,\quad W=0 .
\end{equation}
Indeed when $H'\ne0$ one needs $B_1=0$ and $E_*-DaB_*=0$.
At $z=-D^D/a$ these are exactly $w_0=0$ and
\[
       -a^2(v+h^2/2)+Da^2 b=a^2W=0 .
\]

In the first case use the line chart. A line with its first
two entries zero lies in codimension at least two on the
projective locus. For a symmetric form this follows since the
remaining quadratic form is nonzero for $r\ge5$ and therefore
still cuts the dimension by one. In the alternating case there
is no quadratic equation. Thus $s=k,\nu=2$ gives exponent
$2/(k+3)$ in \eqref{eq:chartlocal17}.

For the second case the projected pair $y,U$ satisfies
$y_0=U_0=0$ and the scalar $W$ vanishes. By the dimension
calculation in Lemma~\ref{lem:multiorbit12} the affine pair
loses at least two dimensions. The scalar equation loses a
third. The cone before restriction has dimension $2k+2$,
so a single weight after restriction costs $O(C^{2k-2})$ terms.
Consequently $s=2k+1,\nu=3$ gives exponent $3/(2k+5)$.

We can also drop the scalar condition and retain just the
plane spanned by $y,w$. When the pair is independent, the
locus $y_0=w_0=0$ is invariant under changes of ordered basis.
On each chart with a specified nonzero minor the pair space
is the product of the plane chart and the four-dimensional
space of invertible basis matrices. Hence the dimension loss
of at least two carries over to the planes. More explicitly,
the affine cone of exterior products there has dimension
at most $(2k+1)-2-4+1=2k-4$, the last one restoring the common
scale of its minors. The zero exterior product is included
automatically by homogeneity. These cones are defined by fixed
equations, namely decomposability, isotropy of the plane and
vanishing of the minors with index zero. For example if $P$
is the alternating matrix of the minors, its column space at
a nonzero decomposable point is that plane, so isotropy is
$P^{\rm t}J_0P=0$. This also justifies the same restrictions
in positive characteristic. With $s=2k-3,\nu=2$ we obtain
exponent $1/k$. The possible zero vector in the line test
also satisfies the homogeneous restrictions.

As $k\ge3$, $2/(k+3)$ is at least both $1/k$ and $3/(2k+5)$.
Taking the better plane or weighted estimate therefore yields
\begin{equation}\label{eq:quad17}
 \#\mathscr R_p^{(2)}\ll X(\log X/X)^{\beta},\qquad
 \beta=\max\{1/k,3/(2k+5)\}.
\end{equation}
For $k=3$ this also improves the cubic repeated-class exponent
to $1/3$, by inclusion.

\subsection{Counting integers in translated intervals}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:charts17}]
For either set of integers write $N$ for its count in $I$.
We may suppose $N$ large. At the selected primes in $(X,2X]$
the number of occupied classes is at most
$O(X(\log X/X)^\alpha)$, where $\alpha=0$ in the quadratic
case and $\alpha=2/(2k+7)$ or $2/9$ in the two cubic cases.
The zero class is included. Choose
\[
      X=c_2 N^{1/(1-\alpha)}
                  (\log N)^{-\alpha/(1-\alpha)}
\]
with $c_2$ sufficiently small. Substitution gives at most
$N/2$ occupied classes, hence at least $N/2$ integers in classes
of size at least two. Put $R=1+\max_p \#\mathscr R_p$
in the cubic case and use $\mathscr R_p^{(2)}$ in the quadratic
case, taking the maximum over the selected primes.
For $D=4$ bound either repeated set directly by $s_p$.
All the bounds above give $R=o(N)$, since the saving for
repeated classes is greater than $\alpha$.

Cauchy--Schwarz now gives at least $N^2/(4R)-N\gg N^2/R$
ordered distinct pairs agreeing modulo $p$. For any pair
the sum of $\log p$ over such primes is at most $\log H$,
by divisibility of its nonzero difference. Using
\eqref{eq:weight17} and the exceptional weight bound yields
\[
           N(N-1)\log H\gg (N^2/R)\rho X,\qquad
                        L\gg X/R .
\]
When $R\ll X(\log X/X)^\gamma$ substitute the chosen $X$
to get
\[
       L\gg (X/\log X)^\gamma
          \gg (N/\log N)^{\gamma/(1-\alpha)} .
\]
Inverting the increasing function $N/\log N$ for large $N$
gives $N\ll L^{(1-\alpha)/\gamma}L_2$, as can be checked by
substitution. Take $\gamma=4/(2k+9)$ for cubic precision,
improved to $1/3$ at $k=3$, and $\gamma=\beta$ for quadratic
precision. At $D=4$ one has instead $L\gg\sqrt X$, giving
$N\ll L^{2(1-\alpha)}L_2^\alpha$ by direct substitution.
This proves all the assertions.
\end{proof}

\begin{corollary}\label{cor:variable17}
All the bounds of Theorem~\ref{th:charts17} hold for the union
over \emph{all} sets $\mathcal P$ satisfying \eqref{eq:weight17}
with the same $\rho,X_0$. Thus the successful primes may vary
from integer to integer.
\end{corollary}
\begin{proof}
For each of the $N$ integers in the interval select one such
prime set. Let $N_p$ count the selected sets containing $p$.
Summing \eqref{eq:weight17} gives
\[
              \sum_{X<p\le2X} N_p\log p\ge\rho NX .
\]
Arrange that the exceptional primes of the local calculations
have weight at most $\rho X/4$. Their contribution is at most
$\rho NX/4$. The primes with $N_p<\rho N/8$ contribute at most
$\rho NX/4$ as well, since the total weight is at most $2X$
for large $X$. The remaining primes have weight at least
$\rho X/2$ by $N_p\le N$. Reduce $c_2$ so that the number
of allowable classes there is at most $\rho N/16$.
For each remaining prime apply the argument to the $N_p$
integers counted at that prime. At least $\rho N/16$ of them
are in repeated classes, yielding at least
$(\rho N/16)^2/R-N\gg_\rho N^2/R$ ordered distinct pairs.
Summing over primes is legitimate even though the sets differ,
since each nonzero pairwise difference still contributes at
most $\log H$. This gives the same bounds.
\end{proof}

The estimates restrict how many parameters can satisfy the
tests, even when the tested primes form only a set satisfying
\eqref{eq:weight17}. They do not exclude one isolated nonzero
integer for the full set of primes. Both fixed-dimension
conjectures remain open.

\section{A variable index, logarithmic coefficients and an individual test}
\label{sec:variable18}

We first vary a single direction in the cubic question
and then specialize the calculation to the quadratic question.
This gives tests involving a single factorial ratio in place
of the factorials at three different scales within a summand.
There is also a shorter polynomial for testing one prescribed
integer. On an ordinary disc the last quadratic comparison alone
then determines the outcome of all the earlier comparisons.

Throughout this section $p\ge5$, $D=d-1\ge4$, and $\lambda\in\Zp$.
We use the sign of Straub's denominator, so that $u=-\lambda$.
Write $\mathbf x=(x_1,\ldots,x_D)$, $y=x_d$,
$M'=\prod_{i=1}^D x_i$ and
\[
 Q=1-\sum_{i=1}^D x_i-y+\lambda yM',\qquad
 F=1/Q,\qquad U(k)=\frac{(Dk)!}{k!^D}.
\]
For $n\ge1$ and a variable $m$ set
\begin{equation}\label{eq:interp18}
 P_n(m;\lambda)=\sum_{j=0}^n(-\lambda)^j
     \binom mj U(n-j)\binom{m+D(n-j)}{D(n-j)} .
\end{equation}
All binomials with variable top are polynomials over $\mathbb Q$.
For nonnegative integral $m$, this is $Z_\lambda(n,\ldots,n,m)$.
Indeed, taking $[y^m]F$ gives
\[
 (1-\lambda M')^m\left(1-\sum_i x_i\right)^{-m-1}.
\]
Taking $j$ copies of $-\lambda M'$ leaves degree $n-j$
at each of the $D$ coordinates. The last factor supplies
$U(n-j)\binom{m+D(n-j)}{D(n-j)}$ by the multinomial theorem.

For $N=p^r$, $r\ge1$, define
\begin{align*}
 T_{a,r}(t)&=P_{aN}(Nt;\lambda)-P_{aN/p}(Nt/p;\lambda),\\
 T^*_{a,r}(t)&=T_{a,r}(t)-T_{a,r}(t)\big|_{\lambda=0}.
\end{align*}
Straub already used negative indices for multivariate
supercongruences in \cite[Theorems~1.2 and 3.2]{Straub}.
Here the negative last index refers specifically to evaluation
of the polynomial \eqref{eq:interp18}. All Taylor exponents in
$F$ remain nonnegative.

\subsection{Divisibility for the coefficients of the interpolating polynomial}

Pointwise divisibility of a polynomial on $\Zp$ does not in general
give the same divisibility on its coefficients. For example $t^p-t$
is zero modulo $p$ at every integer. We need a stronger assertion
coming from the rational denominator.

\begin{lemma}\label{lem:interpolation18}
Let $0\le e\le p-1$, $G\in\mathcal H_1$ for $Q$, and
$G\in p^e\Zp[[\mathbf x,y]]$. For any
$\beta\in\{0,\ldots,p-1\}^D$, the function
\[
       m\longmapsto [\mathbf x^\beta y^m]G\qquad(m\in\N)
\]
extends to a restricted series in $p^e\Zp\langle t\rangle$.
If these values agree with a polynomial over $\mathbb Q_p$,
that polynomial belongs to $p^e\Zp[t]$.
\end{lemma}

\begin{proof}
Divide $G$ successively by $p$ using Lemma~10.2\,\cite{P04}.
It suffices to construct an integral restricted series for
$G/p^e\in\mathcal H_{e+1}$. Consider one numerator monomial
$p^i\mathbf x^\alpha y^b$ over $Q^L$, where $L=e+1+i$.
The strict weight bound gives $b<L$. A term using $j$ copies
of $-\lambda yM'$ has remaining nonnegative indices
$\gamma_\nu=\beta_\nu-\alpha_\nu-j$. Set
$l=j+\sum_\nu\gamma_\nu$. The expansion in the first $D$
variables gives the coefficient in $y$
\[
 \frac{p^i(-\lambda)^j(L+l-1)!}
 {(L-1)!\,j!\prod_\nu\gamma_\nu!}
             \frac{y^{b+j}}{(1-y)^{L+l}} .
\]
Taking index $m$ and writing the result as a polynomial in $t$
replaces the last expression, including its prefactor, by
\[
 \frac{p^i(-\lambda)^j}
 {(e+i)!\,j!\prod_\nu\gamma_\nu!}
    \prod_{v=1}^{L+l-1}(t-b-j+v).
\]
This gives zero at every integer $0\le m<b+j$ as required,
since $b+j\le L+l-1$. The factors $j!$ and $\gamma_\nu!$
are units. For $i=0$ the other factorial is a unit as well.
For $i\ge1$, Legendre's formula gives
\[
 v_p((e+i)!)\le (e+i-1)/(p-1)<i+1 .
\]
Thus the coefficient valuations are at least
$i-v_p((e+i)!)\ge0$, and this lower bound tends to infinity.
At each $i$ there are only finitely many terms. Summing proves
the asserted restricted expansion.

For uniqueness, a nonzero difference of convergent series has
a lowest nonzero coefficient. After removing the corresponding
power of $t$, the remaining series is nonzero sufficiently near
zero by continuity. This contradicts vanishing at $t=p^j$
for all positive integers $j$. It applies in particular to
the difference from any interpolating polynomial.
\end{proof}

\subsection{Cubic precision from the first two logarithmic coefficients}

Let $H_m=\sum_{i=1}^m1/i$ and $H_0=0$. Define
\[
 f(z)=\sum_{k\ge0}U(k)z^k,\qquad
 f_H(z)=\sum_{k\ge0}H_{Dk}U(k)z^k,\qquad
 L_\lambda(z)=\log(1-\lambda z).
\]
Here $f$ uses an unscaled argument, so the argument in the
normalization of Proposition~\ref{prop:qdyadic} would be $D^D z$.
Define $C_n,E_n$ as the coefficients of $z^n$ in
\[
   f L_\lambda,\qquad
   f_H L_\lambda+\tfrac12 f L_\lambda^2 ,
\]
respectively. Equivalently,
\begin{align}
 C_n&=-\sum_{j=1}^n\frac{\lambda^j}{j}U(n-j),\notag\\
 E_n&=-\sum_{j=1}^n\frac{\lambda^j}{j}U(n-j)
                       (H_{D(n-j)}-H_{j-1}).
 \label{eq:log18}
\end{align}
Indeed $\sum_{i=1}^{j-1}1/(i(j-i))=2H_{j-1}/j$ by splitting
the summand as $(1/i+1/(j-i))/j$. The coefficients $C_n,E_n$
are taken in $\mathbb Q_p$ without any separate integrality
assumption. The use of logarithmic coefficients here is formal.

\begin{theorem}\label{th:logcubic18}
Fix $R\ge1$. The following three requirements are equivalent.
\begin{enumerate}
\item All directions satisfy the unchanged cubic congruences
at every height $1\le r\le R$.
\item At every such height, with $N=p^r$,
\begin{align*}
       p C_{aN}-C_{aN/p}&\in p^{2r+1}\Zp\quad (a=1,2),\\
       p^2 E_N-E_{N/p}&\in p^{r+2}\Zp .
\end{align*}
\item At each such height select $t_1,t_2,w\in\Zp$ with
$t_1t_2(t_1-t_2)w(w-1)$ a unit. For one such selection
at each height one has
\[
 T_{1,r}(t_1),\quad T_{1,r}(t_2),\quad T_{2,r}(w)
                         \ \in p^{3r}\Zp .
\]
\end{enumerate}
When the tests hold, every selection in the last assertion works.
\end{theorem}

\begin{proof}
\emph{Step 1. Reading the two coefficients.}
For $j\ge1$ and $k=n-j$ one has
\begin{align*}
 (-\lambda)^j\binom mj
       &=-\frac{\lambda^j m}{j}\prod_{i=1}^{j-1}(1-m/i),\\
 \binom{m+Dk}{Dk}&=\prod_{i=1}^{Dk}(1+m/i).
\end{align*}
The linear coefficient in the product of the two parenthesized strings is
$H_{Dk}-H_{j-1}$. The term $j=0$ is independent of $\lambda$.
Thus $C_n,E_n$ are precisely the coefficients of $m,m^2$
in $P_n(m;\lambda)-P_n(m;0)$. In particular
\begin{align*}
 [t]T^*_{a,r}&=(N/p)(pC_{aN}-C_{aN/p}),\\
 [t^2]T^*_{a,r}&=(N/p)^2(p^2E_{aN}-E_{aN/p}).
\end{align*}
Subtracting $r-1$ or $2(r-1)$ from $3r$ gives the exponents
in the second assertion.

\emph{Step 2. A reduction valid coefficient by coefficient.}
Assume the full congruences at smaller heights. With
$G=p^{-3(r-1)}(\mathcal C^rF-\mathcal C^{r-1}F)$,
Proposition~10.3\,\cite{P04} gives $G\in\mathcal H_1$.
By (10.4)\,\cite{P04},
\[
   G\equiv J=\frac{M'y\{A+B(\sum_i x_i+y)+C M'y\}}{Q^3}
                         \pmod {p^3}.
\]
The letters $A,B,C$ are residual numerator coefficients here.
To apply Lemma~\ref{lem:interpolation18} to the error, use
the specific representative from (10.3)\,\cite{P04},
\[
 J_0=\frac{P_0Q^2+pP_1 Q+p^2P_2}{Q^3}.
\]
The tail $G-J_0$ belongs to $\mathcal H_1$ and is divisible
by $p^3$. The difference $J_0-J$ has numerator divisible by
$p^3$ of weight below three. After division by $p^3$ it
belongs to $\mathcal H_3$. The monomial proof of the lemma
applies directly to $\mathcal H_3$ by using $e=2$ there.
Consequently at $\beta=a\mathbf1$, $a=1,2$, the polynomials
$p^{-3(r-1)}T_{a,r}(t)$ agree with the coefficient polynomials
of $J$ modulo $p^3$ in every coefficient. At $\lambda=0$
the full cubic congruence holds by Theorem~B\,\cite{P04}.
The same lemma applied to its normalized difference, with
that denominator, permits replacing $T$ by $T^*$ in this
comparison.

\emph{Step 3. Solving the residual system.}
At $a=1$ the numerator already contains all the first variables.
Only $y(A+By)/(1-y)^3$ remains. Its coefficient polynomial is
\[
       A\binom{t+1}{2}+B\binom t2
         =\tfrac12(A-B)t+\tfrac12(A+B)t^2 .
\]
Thus the two coefficients in assertion 2 force $A=B=0$
modulo $p^3$. The two values in assertion 3 do the same,
because the determinant for the columns $t,t^2$ is
$t_1t_2(t_2-t_1)$, a unit. With $A=B=0$ we may choose their
lifts to be zero in $J$ by Step 2. At $a=2$ only
$Cy^2/(1-y)^3$ remains, with polynomial $C\binom t2$.
Its linear coefficient is $-C/2$ and its value at $w$
is $Cw(w-1)/2$. Either test therefore forces $C=0$ modulo
$p^3$. This proves the full congruence and closes the induction.
Conversely the lemma applied to $G$ when it vanishes modulo
$p^3$ gives all the stated tests, for every selection.
\end{proof}

\subsection{Quadratic precision and negative directions}

\begin{theorem}\label{th:logquad18}
For each $R\ge1$ the full unchanged quadratic congruences through
height $R$ are equivalent to
\[
          p C_{p^r}-C_{p^{r-1}}\in p^{r+1}\Zp
                       \qquad(1\le r\le R).
\]
They are also equivalent to
$T_{1,r}(t_r)\in p^{2r}\Zp$ for $1\le r\le R$ with one
arbitrarily selected unit $t_r\in\Zp^\times$ per height.
\end{theorem}
\begin{proof}
Assume the previous quadratic tests hold. The normalized
difference with scaling $p^{-2(r-1)}$ belongs to $\mathcal H_1$.
By the proof of Proposition~\ref{prop:one-test} its reduction
modulo $p^2$ is $AM'y/Q^2$. To justify reading coefficients,
truncate the representation after $P_0/Q+pP_1/Q^2$.
The tail divided by $p^2$ belongs to $\mathcal H_3$, and the
error in the numerator divided by $p^2$ gives an element of
$\mathcal H_2$. Both give integral interpolations by the
monomial calculation in Lemma~\ref{lem:interpolation18}.
At the first $D$ indices equal to one the reduced expression
is $Ay/(1-y)^2$, with coefficient polynomial $At$.
Its linear coefficient and its value at any unit both detect
vanishing of $A$ modulo $p^2$. As in the cubic case the
zero-parameter comparison is zero modulo $p^2$ after normalization
even coefficient by coefficient. Thus the linear coefficient test
is $p^{r-1}(p C_{p^r}-C_{p^{r-1}})\in p^{2r}\Zp$.
This gives the claimed equivalences by induction.
\end{proof}

For $a,b,N\ge1$ integral define
\[
 \begin{split}
 W_{a,b}(N;\lambda)=
 \sum_{k=0}^{\min(aN,\lfloor(bN-1)/D\rfloor)}
 &(-1)^{Dk}\lambda^{aN-k}U(k)\\
 &{}\cdot\binom{(a+b)N-k-1}{aN-k}\binom{bN-1}{Dk}.
 \end{split}
\]
In \eqref{eq:interp18} put $m=-bN$, $n=aN$ and $k=n-j$.
Use
$\binom{-bN}{j}=(-1)^j\binom{bN+j-1}j$ and
$\binom{-bN+Dk}{Dk}=(-1)^{Dk}\binom{bN-1}{Dk}$.
This gives $P_{aN}(-bN;\lambda)=W_{a,b}(N;\lambda)$,
including the indicated cutoff. In particular
\begin{equation}\label{eq:negative18}
 T_{a,r}(-b)=W_{a,b}(p^r;\lambda)-W_{a,b}(p^{r-1};\lambda).
\end{equation}
One may use just $(a,b)=(1,1)$ at quadratic precision.
At cubic precision take $(1,1),(1,2),(2,1)$ in
Theorem~\ref{th:logcubic18}, since $-1,-2$ are distinct units
and $(-1)(-2)$ is a unit. The three upper sums together use
\[
    2\lfloor(N-1)/D\rfloor+\lfloor(2N-1)/D\rfloor+3
\]
terms, compared with $4N+3$ before truncation in the three
positive directions of Theorem~10.4\,\cite{P04}.
The equality of tests is for all heights up to the indicated
bound. We next give a case in which the last height alone suffices.

\subsection{The exact error for a prescribed parameter}

\begin{theorem}\label{th:individual18}
Fix a residue $a$ with $H_{p,D}(-a)\ne0$ in $\mathbb F_p$.
Let $\lambda_*$ be the negative of the unique fixed point in
Theorem~\ref{th:transition} on the disc above $-a$.
Take $\lambda\equiv a\bmod p$ and a unit $t\in\Zp^\times$.
For every $r\ge1$ one has
\begin{align}
 \min\{r+1,\ v_p(T_{1,r}(t))-(r-1)\}
   &=\min\{r+1,v_p(\lambda-\lambda_*)\}.
 \label{eq:distance18}
\end{align}
The same formula holds with $T_{1,r}(t)$ replaced by
$p^{r-1}(pC_{p^r}-C_{p^{r-1}})$. In particular a single
comparison \eqref{eq:negative18} with $(a,b)=(1,1)$ at height
$R$, modulo $p^{2R}$, decides every quadratic congruence
through that height. If $h=v_p(\lambda-\lambda_*)<\infty$, then
at every height $r\ge h$ all these scalar errors have valuation
exactly $r-1+h$.
\end{theorem}

\begin{proof}
\emph{Step 1. Derivative on the whole disc.}
For $n=p^j$, including $j=0$, put $V_n(X)=P_n(nt;X)$.
The binomial identity $l\binom{nt}{l}=nt\binom{nt-1}{l-1}$
gives
\[
 \frac{V_n'(X)}n=
 -t\sum_{k=0}^{n-1}(-X)^{n-k-1} U(k)
     \binom{nt-1}{n-k-1}\binom{nt+Dk}{Dk}.
\]
All terms are integral since binomial polynomials take
$\Zp$ to $\Zp$ by continuity from nonnegative integers.
If $U(k)$ is a unit, adding $D$ copies of $k$ in base $p$
has no carry by Legendre's formula. Consequently $Dk<n$.
For $0\le l<n$ one has
\begin{align*}
 \binom{nt-1}{l}&=(-1)^l\prod_{s=1}^l(1-nt/s)
                          \equiv(-1)^l\pmod p,\\
 \binom{nt+l}{l}&=\prod_{s=1}^l(1+nt/s)\equiv1\pmod p.
\end{align*}
Indeed $v_p(s)<j$ at every nonempty factor. It follows that
\[
 \frac{V_n'(X)}n
 \equiv -t\sum_{k=0}^{n-1}U(k)X^{n-1-k}
 \equiv -t\,H_{p,D}(-a)^j\pmod p\qquad (X\equiv a\bmod p).
\]
For the second congruence write $k=\sum k_i p^i$.
The surviving digits have $Dk_i<p$ and
$U(k)\equiv\prod U(k_i)$ by the multinomial digit argument of
Lemma~\ref{lem:normalized-derivative}. Also
$X^{n-1-k}\equiv\prod a^{p-1-k_i}$. Their product sum is
$H_{p,D}(-a)^j$ since $(-1)^l(-a)^{p-1-l}=a^{p-1-l}$.
The empty product at $j=0$ gives one. For $V_n(X)=nC_n(X)$,
differentiating \eqref{eq:log18} directly gives
$V_n'(X)/n=-\sum_{k<n}U(k)X^{n-1-k}$, with the same conclusion
for multiplier $t=1$.

\emph{Step 2. Exact differences.}
If $V_n(X)=\sum_i b_i X^i$, integrality of $V_n'/n$
coefficient by coefficient gives $v_p(i b_i)\ge j$ for $i\ge1$.
For $v_p(z)=h\ge1$ the terms of degree $l\ge2$ in the expansion
at $X+z$ have valuation at least
\[
 j-v_p(l)+lh\ge j+h+1
\]
by $\binom il=(i/l)\binom{i-1}{l-1}$ and $v_p(l)\le l-2$.
The linear term has valuation $j+h$ by Step 1. Hence
\[
                 v_p(V_n(X+z)-V_n(X))=j+h .
\]
Apply this with $X=\lambda_*$ and $z=\lambda-\lambda_*$,
first at $j=r$ and then at $j=r-1$. The valuations differ
by one. Thus the change in the difference of consecutive
scales has valuation $r-1+h$. The difference at $\lambda_*$
itself is divisible by $p^{2r}$ by Theorem~\ref{th:logquad18},
for both choices of $V_n$. If $h\le r$, the smaller valuation
is exactly $r-1+h$. If $h\ge r+1$ both summands are divisible
by $p^{2r}$, including $h=\infty$. This proves
\eqref{eq:distance18}. The last comparison passes precisely
for $h\ge R+1$, which implies the same inequality at every
earlier height. Theorem~\ref{th:logquad18} finishes the proof.
\end{proof}

\begin{corollary}\label{cor:disc18}
In the same ordinary residue class, for each $R\ge1$ the
single polynomial $T_{1,R}(-1)$ in the parameter has exactly one
zero $\alpha_R$ in that disc. For every $\lambda$ in the disc,
\[
 v_p(T_{1,R}(-1))=R-1+v_p(\lambda-\alpha_R).
\]
The set passing every quadratic comparison through $R$ is
$\alpha_R+p^{R+1}\Zp$. The set passing every cubic comparison
through $R$ is either empty or $\alpha_R+p^{2R+1}\Zp$.
To decide between these alternatives it suffices to check
one representative of the latter class by \eqref{eq:negative18}
through $R$.
\end{corollary}
\begin{proof}
Write $\lambda=\lambda_*+pX$. By Step 2 of the theorem,
$T_{1,R}(-1)/p^R$ as a polynomial in $X$ has a unit linear
coefficient. Its constant term belongs to $p^R\Zp$ by the
quadratic comparison at $\lambda_*$. A coefficient of degree
$l\ge2$ has valuation at least $l-1-v_p(l)\ge1$ by the same
binomial estimate with $j=R-1$ on the lower scale. Reduction
therefore gives a linear polynomial with one simple root.
Hensel lifting gives $\alpha_R$, and the exact difference
calculation of Step 2 with this root as base point proves
the valuation formula. The lift does not require prior knowledge
of $\lambda_*$. Replacing it by any integral representative of
the class translates $X$ by an element of $\Zp$ and leaves the
same unit linear reduction up to its constant term.

At quadratic precision apply Theorem~\ref{th:individual18}.
At cubic precision the test at height $R$ forces the indicated
residue by the valuation formula. Conversely changing a parameter
in that residue leaves every shortened test through $R$ unchanged
modulo $p^{3r}$ at height $r$. Indeed in $P_{aN}(-bN;\lambda)$
the coefficient of $\lambda^l$ multiplied by $l$ is divisible
by $N$ for $l\ge1$, by $l\binom{-bN}l=-bN\binom{-bN-1}{l-1}$.
Step 2 therefore gives a change of valuation at least
$r-1+2R+1\ge3r$ in the difference. This proves sufficiency.
\end{proof}

The finite checks in \texttt{III\_log18.py} compare the original
factorials, the negative directions and the two logarithmic
coefficients by exact rational arithmetic. Among $2253$ parameter
and height cases there are $1870$ ordinary cases, of which $278$
lie strictly beyond the first failing quadratic height.
The proof uses no computational cutoff.

For an individual integer one failing test suffices. In contrast,
the centers $\alpha_R$ may change with the height, and nothing
proved here excludes an integral limit consistent at every prime.
The unbounded assertions of Conjectures~\ref{conj:fixedcubic}
and~\ref{conj:fixedquadratic} therefore remain open.

\appendix
\section{Computational checks for the parameter tests}\label{sec:checks-param19}
\subsection{The initial exclusions}
The programs \texttt{quadratic.cpp}, \texttt{first.py} and
\texttt{remark311.py} enter the finite parts of the parameter
exclusions. Their directories contain the commands and reference
outputs. The local transfer, its linearization and the small-prime
classification have no numerical assumptions.

\subsection{Local lifts and auxiliary equations}
The driver \texttt{replay\_r12.py} in \texttt{new\_checks}
compiles the finite sieve and runs the comparisons in a temporary
directory. Theorem~\ref{th:all503} uses the exhaustive step in
\texttt{cubic\_discs.py}. The programs \texttt{prime\_third.py}
and \texttt{first\_shift.py} test prime dimensions and the
shift identities. The program \texttt{jet\_checks.py} tests
the auxiliary differential equations, reductions and jet matrices
in Section~\ref{sec:qhasse}. The density calculations belong to~\cite{P07}.

\section*{Code and reproducibility}

The version-specific computational supplement, including all twelve
English manuscripts (PDF and LaTeX source), executable scripts, input
data and recorded outputs, is archived on Zenodo at
\doi{10.5281/zenodo.25705791}. The complete source-to-file correspondence for this
article is listed under \texttt{P09} in
\texttt{ScriptMap.csv}. Extract the earlier computational programs from
\path{Archive/Five_Papers_R14_Programs_EN.zip} and enter
\path{III_Straub_Transitions_EN}.
Selected files in that directory are
\path{new_checks/cubic_gcd.py},
\path{new_checks/quadratic_digits.py},
\path{new_checks/cubic_discs.py}.
Additional entry points are \path{Verification/R16/III_counts.py},
\path{Verification/R17/III_chart17.py},
\path{Verification/R18/III_log18.py}.
Run with assertions enabled, following the corresponding README files.
The recorded computations have the ranges and roles specified in the
text. They do not certify every proof or settle unrestricted conjectures.

The parameter computations are in the directory
\texttt{III\_Straub\_Transitions\_EN} of the supplementary archive
\texttt{Five\_Papers\_R14\_Programs\_EN.zip} and in
\texttt{Verification}. Appendix~\ref{sec:checks-param19} describes
the initial exclusions and lift checks. For
Theorem~\ref{th:cubic16}, use the two stages in
\texttt{Verification/R16} in order, retaining the sorted triples
for the determinant check. The extension through $30000$ uses
the preceding classification through $16001$.
The programs \texttt{R17/III\_chart17.py} and
\texttt{R18/III\_log18.py} in \texttt{Verification} test the chart
identities and the logarithmic comparisons on their stated finite
ranges. Neither computation decides the unrestricted existence
questions.

\section*{Provenance}
This manuscript is part of a series on periods, congruences and
arithmetic obstructions. OpenAI ChatGPT and Codex assisted with
mathematical drafting, literature comparisons, computational
checks and the reorganization of the proofs. The accompanying
review records which checks were performed. No formal verification
or independent review of every proof is claimed.

\end{document}